%% file: main.tex
\documentclass[a4paper,11pt]{article}
\input{style}
\begin{document}
\fontsize{10.6}{13.8}\selectfont
\input{intro}
\input{contents}
\input{body}

\input{ending}
\end{document}

%% file: style.tex
\usepackage[a4paper,left=30mm,right=30mm,top=30mm,bottom=28mm,
            headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,needspace}
\usepackage{microtype}
\usepackage{fancyhdr,booktabs,enumitem,tabularx,cite}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\newcommand{\journalroman}{\rmfamily}
\newcommand{\titlefirst}{proof of the absence of quasilocal conserved quantities}
\newcommand{\titlesecond}{in a translation-invariant quantum spin chain}
\hypersetup{pdftitle={\titlefirst\space\titlesecond},pdfauthor={},
  pdfsubject={Classification on the infinite chain and exponential weights on finite rings},pdflang=en}

\setlist{leftmargin=2.3em,topsep=2pt,itemsep=2pt,partopsep=0pt,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[R]{\journalroman\small\thepage}}
\renewcommand{\sectionmark}[1]{\markboth{\thesection.\enspace #1}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-17pt}{8pt}{\normalfont\fontsize{12}{16}\selectfont\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-12pt}{5pt}{\normalfont\fontsize{11}{16}\selectfont\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\newcommand{\tech}[3]{\Needspace{9\baselineskip}\section{#2}\label{ch#1}\sectionmark{#3}}
\newcommand{\parthead}[2]{\clearpage\phantomsection
  \addcontentsline{toc}{part}{Part #1. #2}%
  \noindent{\bfseries\fontsize{13}{18}\selectfont Part #1.\quad #2\par}\nobreak}
\newcommand{\subhead}[1]{\Needspace{5\baselineskip}\subsection*{#1}}
\newcommand{\minor}[1]{\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\bfseries #1}\par\nobreak}
\newcommand{\lead}[1]{\par\addvspace{5pt}\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace\ignorespaces}
\newcommand{\gotoch}[1]{\hyperref[ch#1]{Section~\ref*{ch#1}}}

\newtheoremstyle{journal}{6pt}{6pt}{\normalfont}{}{\bfseries}{.}{0.55em}{}
\theoremstyle{journal}
\newtheorem{defn}{Definition}[section]
\newtheorem{prop}[defn]{Proposition}
\newtheorem{lem}[defn]{Lemma}
\newtheorem{cor}[defn]{Corollary}
\newtheorem{thm}[defn]{Theorem}
\newtheorem*{mainthm}{Main Theorem $\mathrm{A}_1$}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\renewcommand{\proofname}{Proof}
\renewenvironment{proof}[1][\proofname]{%
  \par\pushQED{\qed}\normalfont\topsep5pt plus 1pt
  \trivlist\item[\hskip\labelsep\bfseries #1.]\ignorespaces
}{\popQED\endtrivlist}

\numberwithin{equation}{section}
\newsavebox{\eqbox}
\newlength{\eqroom}
\newcommand{\fitdisplay}[2]{%
  \setlength{\eqroom}{\linewidth}\addtolength{\eqroom}{-#1}%
  \sbox{\eqbox}{$\displaystyle #2$}%
  \ifdim\wd\eqbox>\eqroom
    \typeout{Fitting equation at line \the\inputlineno: \the\wd\eqbox\space to \the\eqroom}%
    \resizebox{\eqroom}{!}{\usebox{\eqbox}}%
  \else\usebox{\eqbox}\fi}
\newcommand{\eqn}[2][]{%
  \if\relax\detokenize{#1}\relax
    \begin{equation*}\fitdisplay{0pt}{#2}\end{equation*}%
  \else
    \begin{equation}\label{eq:#1}\fitdisplay{4.8em}{#2}\end{equation}%
  \fi\ignorespaces}
\newcommand{\namedeq}[2][]{%
  \begin{equation*}\tag{#1}\label{named:#1}\fitdisplay{3em}{#2}\end{equation*}\ignorespaces}

\newcommand{\Arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bibjournal}[2]{\href{https://doi.org/#1}{#2}}

%% file: intro.tex
\newcommand{\Cloc}{\mathcal C_{\mathrm{loc}}}
\newcommand{\Cexp}{\mathcal C_{\exp}}
\newcommand{\Cspan}{\operatorname{span}_{\mathbb C}}
\newcommand{\id}{\mathbf 1}
\newcommand{\PW}{\mathsf P_W}
\newcommand{\iin}{\mathcal I}
\thispagestyle{plain}
\vspace*{13pt}
{\noindent\journalroman\bfseries\fontsize{15}{18.4}\selectfont
\titlefirst\\
\titlesecond\par}
\vspace{18pt}
{\fontsize{10.4}{13.2}\selectfont\noindent\textbf{Abstract.}\enspace
We rigorously prove the absence of nontrivial quasilocal conserved quantities in a translation-invariant one-dimensional quantum spin chain. Specifically, we construct an infinite chain with a time-independent nearest-neighbor interaction and show that, up to an additive constant, every quasilocal conserved quantity is a linear combination of the Hamiltonian and the sum of translates of a certain single-site operator. We define quasilocality by exponential decay in the normalized Hilbert--Schmidt norm and impose no translation symmetry on the conserved quantities. To our knowledge, this is the first example of a quantum spin chain with a time-independent Hamiltonian for which the absence of additional quasilocal conserved quantities has been proved for every positive rate of exponential decay in the normalized Hilbert--Schmidt norm. The model we construct is highly artificial. How to prove a similar result for more natural models, such as the mixed-field Ising chain, remains unclear.\par}
\vspace{5pt}
\begingroup
\fontsize{10.6}{13.4}\selectfont
\section{Introduction}\label{start}
Quantum integrable systems generally possess infinitely many local conserved quantities, each a sum of terms of uniformly bounded range. Since the proposal to use local conservation laws as a test of integrability~\cite{grabowski}, the absence of nontrivial local conserved quantities has been proved for the XYZ chain in a magnetic field and the mixed-field Ising chain~\cite{shiraishi,chiba}. Classifications are also available for spin-$1/2$ chains with symmetric nearest-neighbor interactions and for isotropic spin chains~\cite{classification,sanatani,dichotomy}.

Even a complete list of local conserved quantities may leave some properties of an integrable system unexplained. For example, in a spin-reversal-invariant equilibrium state of the XXZ chain, the spin current has zero overlap with the local conserved quantities derived from the usual transfer matrix~\cite{mazur,zotos}. In 2011, starting from a boundary-driven steady state, Prosen constructed a quantity that overlaps with the spin current and is conserved up to boundary terms~\cite{open,bound}. Subsequent work systematically constructed quasilocal conserved quantities whose densities decay exponentially in norm with their length, including quantities that are exactly conserved on periodic chains~\cite{families,prosen,pereira,ilievski}. A similar issue arises for steady states after a quantum quench. The generalized Gibbs ensemble built from the known local conserved quantities~\cite{rigol} failed to reproduce certain correlation functions~\cite{wouters,pozsgay}. Adding another family of quasilocal conserved quantities restored agreement~\cite{higher,complete}.

Can one also exclude quasilocal conserved quantities of unbounded range? In one spin-$1$ chain, all conserved quantities of range at most half the chain length are linear combinations of the identity, the Hamiltonian, and the total magnetization~\cite{sengoku}. Yet an infinite tail has no longest term from which to start the usual proof~\cite{tasaki}.

In discrete time, Zimborás et al.~\cite[Sec.~II.C]{zimboras} proved the absence of quasilocal conserved quantities for a one-dimensional Clifford quantum cellular automaton. For a time-independent local Hamiltonian, the Hamiltonian itself is always conserved.

We construct a translation-invariant nearest-neighbor spin chain in which two local conservation laws exhaust all exponentially quasilocal ones. Even without translation symmetry of the conserved quantities, finitely many conservation equations suffice to constrain their components in any fixed window to arbitrary accuracy.
\clearpage
\endgroup
\fontsize{10.6}{13.8}\selectfont
\section{Definitions and main theorem}\label{statement}
We place a copy of $\mathbb C^d$ at each site of the lattice $\mathbb Z$. Write $\mathcal A_\Lambda$ for the matrix algebra on a finite set $\Lambda$ and embed it into the algebra of any larger region by tensoring with identities. We use the inner product and norm
\eqn{
 \langle B,X\rangle=\tau_\Lambda(B^*X),\qquad
 \tau_\Lambda=d^{-|\Lambda|}\operatorname{Tr},\qquad
 \|X\|_2^2=\langle X,X\rangle
}
with the normalized trace shown above. At each site choose an orthonormal basis of matrices containing $\id$. A \emph{word} is a tensor product of basis elements that are the identity at all but finitely many sites. The smallest integer interval containing the support of a nonidentity word is its \emph{minimal support interval}.

\begin{defn}[Candidates for conserved quantities]\label{def1}
Let $\iin$ denote the set of nonempty finite integer intervals. For each $I\in\iin$, let $\mathcal V_I$ denote the span of the words with that minimal support interval. A formal sum $Q$ is a family $(q_I)_{I\in\iin}$ with $q_I\in\mathcal V_I$. We work modulo the identity component. For a finite set $W$, let $\PW Q$ be the matrix obtained by retaining only the nonidentity words supported in $W$. In particular, if $W$ is an interval, then $\PW Q=\sum_{I\subseteq W}q_I$.

For $|I|\ge2$, the space $\mathcal V_I$ is spanned by tensor products with traceless factors at both endpoints and arbitrary factors in the interior. For $|I|=1$ it is the space of traceless matrices. Thus the decomposition is basis independent. We require no global convergence of $Q$. Its pairing with a local matrix $B$ is defined using any finite interval $J$ containing the support of the matrix, by $\langle B,Q\rangle=\langle B,\mathsf P_J Q\rangle$.
\end{defn}

\begin{defn}[Conservation equations]\label{def2}
Let $T$ be translation by one site and write $H=\sum_{j\in\mathbb Z}T^j h$. Here $h=h^*$ is a matrix supported on $[0,a_0-1]$, possibly including shorter terms. If several terms are given separately, we align their left endpoints and add them. We say that $Q$ is conserved if
\namedeq[S]{\langle[H,B],Q\rangle=0\qquad (\text{for every local matrix }B).}
Only finitely many interaction terms contribute to $[H,B]$. By cyclicity of the normalized trace and self-adjointness of $H$, \eqref{named:S} is equivalent to the vanishing of the coefficient of every finite word in $[H,Q]$.
\end{defn}

\begin{defn}[Two spaces of conserved quantities]\label{def3}
Set $M_\mu(Q)=\sup_{I\in\iin}e^{\mu|I|}\|q_I\|_2$. We consider the complex vector spaces
\eqn{
\begin{aligned}
 \Cexp(H)&=\{Q:\ \text{\eqref{named:S} holds and for some }\mu>0\text{ we have }M_\mu(Q)<\infty\},\\
 \Cloc(H)&=\{Q\in\Cexp(H):\ \exists r\in\mathbb N,\ \forall I,\ |I|>r\ \Longrightarrow\ q_I=0\}.
\end{aligned}
}
Here finite range means a common upper bound on the lengths of all terms. Both spaces require uniform boundedness in position. The full sum need not be supported on finitely many sites. The rate $\mu$ and the range bound $r$ may depend on $Q$.
\end{defn}

\Needspace{8\baselineskip}
\begin{mainthm}\phantomsection\label{theorem}
There exist a finite integer $d\ge2$ and a self-adjoint matrix $h$ on $\mathbb C^d\otimes\mathbb C^d$ such that the time-independent, translation-invariant nearest-neighbor Hamiltonian $H=\sum_{j\in\mathbb Z}T^j h$ on the infinite chain is nonzero modulo the identity and satisfies
\[
  \Cexp(H)=\Cloc(H),\qquad \dim_{\mathbb C}\Cloc(H)<\infty.
\]
Neither space imposes translation invariance or periodicity on the conserved quantities.
\end{mainthm}
\subhead{Scope of the theorem}
Finite dimensionality constrains the number of independent conserved quantities as well as their range. Indeed, the largest range among the members of a basis bounds the range of every conserved quantity. Since $H$ itself is conserved, the dimension is at least one. The theorem assumes neither particle-number conservation nor the existence of a one-particle subspace, and prescribes no form for any additional conserved quantity.

\lead{Position dependence}
For example, if $A$ is a traceless local matrix, the formal sum $\sum_j e^{ipj}T^j A$ satisfies the range and boundedness conditions of Definition~\ref{def3} even when $p/(2\pi)$ is irrational. If it satisfies \eqref{named:S}, it belongs to $\Cloc(H)$. The same applies to bounded sequences of coefficients that carry no definite momentum. Requiring $Q$ to be translation invariant at the outset would exclude such candidates from the test.

If $\Cloc(H)$ is finite dimensional, translation $T$ is diagonalizable on it. Indeed, $\sup_I\|q_I\|_2$ is a norm on this space, and both $T$ and $T^{-1}$ are isometries. Boundedness of the powers in both directions implies that all eigenvalues have modulus one and that there are no nontrivial Jordan blocks. This argument alone does not imply that the eigenvalues are roots of unity.

\subhead{Classification for the chain constructed here}
The chain of \gotoch{2} has local dimension $64$ and a rank-$32$ projection $n^U$ onto the up-step letters. Set $N=\sum_j n^U_j$. For one choice of interaction of length at most $3$, we prove
\namedeq[R]{\Cexp(H)=\Cloc(H)=\Cspan\{H,N\},\qquad\dim_{\mathbb C}\Cloc(H)=2.}
Modulo the identity, each term of $N$ is $n^U-\id/2$. It follows from \eqref{named:R} that every conserved quantity in this example is translation invariant. Both the dimension and translation invariance are preserved upon passage to a nearest-neighbor chain.

\subhead{Tests in a fixed window}
We choose the interaction coefficients in the course of the proof. Whereas one can identify conserved quantities by time-averaging local operators~\cite{mier}, our method requires no enumeration of candidates. We suppose that some window retains a component violating \eqref{named:R} and focus on a matrix element that detects it. Propositions~\ref{reduction} and~\ref{blocking} below apply regardless of how the finite-window estimate is proved.

\subhead{Comparison with the higher-dimensional XX model}
For the XX model in dimension $D\ge2$, Shiraishi and Tasaki~\cite[Appendix A]{tasaki} excluded conserved quantities with infinite tails under the assumption that the absolute value of each Pauli-word coefficient of width $k$ is bounded by $F(k)$ with
$\lim_{k\to\infty}(4D^2)^k(k!)^{D+3}F(k)=0$. We consider a different model in one dimension and impose decay on the sum of squares for each interval.

\subhead{Individual coefficients and orthogonal components}
Both \cite[Definition A.1]{tasaki} and \eqref{named:S} impose a conservation equation for each word. Write $I(w)$ for the minimal support interval of a word $w$ and $c_w$ for its coefficient. For $r=|I|\ge2$, counting the words with nonidentity endpoints gives
\eqn{
 \max_{w:\,I(w)=I}|c_w|
 \ \le\ \|q_I\|_2
 =\left(\sum_{w:\,I(w)=I}|c_w|^2\right)^{1/2}
 \ \le\ (d^2-1)d^{r-2}\max_{w:\,I(w)=I}|c_w|.
}
Thus our hypothesis implies exponential decay of the individual coefficients. Conversely, starting from $|c_w|\le C e^{-\nu r}$, this estimate yields only the rate $\nu-\log d$. Assigning the same coefficient $e^{-\nu r}$ to every word gives equality on the right. This example compares norms only and imposes no conservation equations.

Hence our conclusion does not apply directly to the class defined by exponential decay at an arbitrary positive rate of the individual coefficients alone.

\lead{Relation to a density representation}
Consider the density representation of \cite[Eqs.~(2.8) and (2.9)]{ilievski}. Assign a matrix $a_{j,s}$ to each interval of length $s$ and assume $\|a_{j,s}\|_2\le C e^{-\nu s}$. Exactly $s-r+1$ intervals of length $s$ contain a fixed interval $I$ of length $r$. Orthogonal projections are contractions, so the sum defining each $q_I$ converges absolutely and
\eqn{\|q_I\|_2\le C\sum_{s\ge r}(s-r+1)e^{-\nu s}=\frac{C e^{-\nu r}}{(1-e^{-\nu})^2}.}
Conversely, we can use $q_I$ themselves as densities. Thus a density representation with an exponential bound exists if and only if the decay condition in Definition~\ref{def3} holds.

\subhead{The finite-window estimate}
Let $H$ be a chain with maximum interaction length $a_0$, and let $N$ be a conserved sum of translates of a single-site matrix. Define $H_\Lambda,N_\Lambda$ by retaining only those terms in the given sums that lie entirely in the finite interval $\Lambda$. Let $W$ be a finite interval and set
\eqn{
 D_R=[-R,R],\qquad \Lambda_R=[-R-a_0+1,R+a_0-1],\qquad W\subset D_R.
}
For any matrix $X$ on $\Lambda_R$, denote its component with minimal support interval $I$ by $x_I$. The estimate \eqref{named:F} of \gotoch{1} takes the following form. For any finite window $W$ and any $\mu,\eta>0$, we can choose $R$ and a finite $\Gamma\ge0$ such that
\namedeq[F]{
\begin{aligned}
 &\inf_{\alpha,\beta\in\mathbb C}\|\PW(X-\alpha H_{\Lambda_R}-\beta N_{\Lambda_R})\|_2\\
 &\qquad\le\eta \max_{I\in\iin,\ I\subset\Lambda_R} e^{\mu|I|}\|x_I\|_2
     +\Gamma\|\mathsf P_{D_R}[H_{\Lambda_R},X]\|_2
\end{aligned}
}
for every $X$. We choose the interaction before specifying the window, the decay rate, or the accuracy.

We use only interior rows because restricting a solution on the infinite chain to a finite interval may produce a nonzero commutator at the open ends. The factor $\Gamma$ accounts for the loss when the interior conservation equations hold only approximately. We require no bound on $\Gamma$ uniform in $R$.

\begin{prop}[Classification from finite windows]\label{reduction}
Let $H$ be a translation-invariant finite-range chain and $N$ a conserved sum of translates of a single-site matrix. If this pair satisfies \eqref{named:F} for every finite window $W$ and all $\mu,\eta>0$, then
\eqn{\Cexp(H)=\Cloc(H)=\Cspan\{H,N\}.}
\end{prop}
\begin{proof} Take $Q\in\Cexp(H)$ and fix $\mu>0$ such that $M_\mu(Q)<\infty$. Put $X_R=\mathsf P_{\Lambda_R} Q$. For any local matrix $B$ supported in $D_R$, the commutator $[H,B]=[H_{\Lambda_R},B]$ is supported in $\Lambda_R$. Thus
\eqn{
 \langle B,[H_{\Lambda_R},X_R]\rangle
 =\langle [H_{\Lambda_R},B],X_R\rangle
 =\langle [H,B],Q\rangle=0.
}
The second term on the right of \eqref{named:F} vanishes, and the first is at most $\eta M_\mu(Q)$. By the choice of the buffer, $\PW H_{\Lambda_R}=\PW H$ is independent of $R$. The same holds for $N$. Since we can take $\eta$ arbitrarily small and finite-dimensional linear subspaces are closed, we obtain
\eqn{\PW Q\in\Cspan\{\PW H,\PW N\}}
in every finite window.

We must still show that one pair of coefficients works in all windows. Let $W_n=[-n,n]$ and put
\eqn{E_n=\{(\alpha,\beta)\in\mathbb C^2:\ \mathsf P_{W_n}(Q-\alpha H-\beta N)=0\}.}
These are nonempty affine subspaces with $E_{n+1}\subset E_n$. Each strict inclusion lowers the dimension, so the sequence eventually stabilizes. Any point in the intersection gives $Q=\alpha H+\beta N$ coefficient by coefficient for every finite word. The reverse inclusion follows from finite range, boundedness, and conservation of $H,N$.\end{proof}

\lead{Converse}
For a fixed model, the classification also implies \eqref{named:F}. First restrict to matrices whose commutators have vanishing interior rows. If the bound fails for some $W,\mu,\eta$ at every $R$, remove the constant term and normalize the exponentially weighted maximum to $1$ in a sequence of counterexamples with $R\to\infty$. For each fixed interval the components lie in a closed ball in finite dimensions. A diagonal subsequence gives a limit with $M_\mu\le1$. Each conservation equation involves only finitely many components and so passes to the limit. Yet the distance in $W$ is at least $\eta$, contradicting the classification.

For the single radius $R$ thus obtained, project orthogonally onto the kernel of the map taking a matrix to the interior rows of its commutator. The norm of the component orthogonal to the kernel is bounded by a finite constant times the norm of its image. See \eqref{eq:1:F0} in \gotoch{1} for an explicit constant. We do not use the converse to construct the model or to prove \eqref{named:F}.

\begin{prop}[Blocking]\label{blocking}
For a chain of interaction length at most $a_0$, set $b=\max(1,a_0-1)$ and regard each $B_m=[bm,bm+b-1]$ as a single site. The blocked chain has local dimension $d^b$, and the interaction can be written in translation-invariant nearest-neighbor form. The map $Q\mapsto\widetilde Q$ on formal sums induces linear isomorphisms between the corresponding spaces $\Cloc$ and between the corresponding spaces $\Cexp$ of the two chains.
\end{prop}
\begin{proof} Each original interaction term fits in the union of the block containing its left endpoint and the next block to the right. Sum all terms whose left endpoints lie in $B_0$ and tensor with identities as needed to obtain a matrix $\widetilde h$ on $B_0\cup B_1$. Summing its block translates gives $\widetilde H$.

Use the tensor product of the $b$ original single-site bases as the new basis. The normalized traces agree, and the finite words correspond bijectively. Denote by $J(I)$ the interval of indices of the blocks meeting an interval $I$. Then
\eqn{
 \widetilde q_J=\sum_{I:\,J(I)=J}q_I,\qquad
 \|\widetilde q_J\|_2^2=\sum_{I:\,J(I)=J}\|q_I\|_2^2,\qquad
 \frac{|I|}{b}\le |J(I)|\le\frac{|I|}{b}+2 .
}
For each $J$ there are at most $b^2$ choices of $I$, by counting the choices of the two endpoints. Thus $M_\mu(Q)\le C$ implies
\eqn{\|\widetilde q_J\|_2\le b C e^{2b\mu} e^{-b\mu|J|}.}
Conversely, $M_{\nu}(\widetilde Q)\le C'$ implies
\eqn{\|q_I\|_2\le\|\widetilde q_{J(I)}\|_2\le C'e^{-(\nu/b)|I|}.}
Bounded range is also preserved in both directions. A local matrix in either description is local in the other, and regrouping the finite sum in the pairing in \eqref{named:S} leaves it unchanged. Thus conservation is preserved in both directions.\end{proof}

\begin{proof}[Proof of {\hyperref[theorem]{Main Theorem $\mathrm{A}_1$}}]
We use the conclusion of \hyperref[pF]{Theorem F} for the family of interactions on at most three sites, proved in Parts I--V. Each term in \gotoch{2} conserves $N$, so Proposition~\ref{reduction} applies. The two-site test $Y$ of \gotoch{1} satisfies $\tau(YN)=0$ and $\tau(YH)=-2w\cos\theta/64^2\ne0$. Since $n^U-\id/2\ne0$ as well, $H,N$ are linearly independent modulo the identity. This gives \eqref{named:R}.

Applying Proposition~\ref{blocking} with $b=2$ gives a nearest-neighbor chain of local dimension $64^2=4096$. The two generators are $\widetilde H$ and the sum of translates of the single-site matrix $n^U\otimes\id+\id\otimes n^U$. Both assertions of the main theorem follow.\end{proof}

\lead{Translation symmetry} Invariance under block translations is weaker than invariance under translation by one original site. Because we allow arbitrary position dependence before and after blocking, this distinction leaves the set of candidates unchanged. For example, grouping sites in pairs turns a fixed density on the blocked lattice into a density with its left endpoint on even sites of the original lattice. The classification \eqref{named:R} already covers such period-two candidates.

\Needspace{10\baselineskip}
\section{Outline of the proof and results for periodic chains}\label{road}\sectionmark{Outline of the proof}
\subhead{Three steps in the finite-window estimate}
\lead{Compression of a physical interval}
Part I reduces the relevant pairings with local matrices to countably many tests. In Part II we read a physical basis string as a walk and fix the points at which it reaches a new minimum. The Dyck words that move between these record points allow us to compress the interval into finitely many cells while keeping the test in place. For local conserved quantities in the Fredkin chain, another model based on walks, see~\cite{fan}. At this stage we exclude components that change $N$. For the neutral components we construct a matrix with one surviving internal zero mode.

\lead{Zero modes and resonances}
Part III transforms the conservation equations on a finite interval by perturbation theory. A local estimate controls the odd component. In the even component a one-body term remains for each internal label. Part IV establishes nonvanishing of higher-order matrix elements associated with a chosen integer relation. In \gotoch{17} we arrange for the different conditions to hold on the same eigenvalue branches.

\lead{Selecting a single interaction}
Part V inserts these higher-order matrix elements into the finite-box conservation equations. We first fix the order of the resonance and then choose the perturbation strength, the buffer, and the box size. For each test the parameter set on which large values persist is closed with empty interior. This allows us to choose coefficients that pass all countably many tests at once. Part VII collects auxiliary lemmas and records the hypotheses needed to apply the standard theorems used in the proof.

\subhead{An additional result for finite periodic chains}
On a ring of length $L$, let $\Pi_r$ denote the orthogonal projection onto the span of words whose shortest covering arc has length $r$. In Part VI we add two types of interaction and prove both \eqref{named:F} and the following bound \eqref{named:G} for a single model of interaction length at most $4$. For each $\mu>0$,
\namedeq[G]{
 \lim_{L\to\infty}\ \inf_{\substack{Q\ne0,\ [H_L,Q]=0\\Q\perp\{\id,H_L,N_L\}}}
 \frac{\sum_{r=1}^L e^{2\mu r}\|\Pi_r Q\|_2^2}{\|Q\|_2^2}=+\infty .
}
The exact conserved quantity may be chosen independently for each $L$. After removing the three known components and normalizing the remainder to norm $1$, exponential decay uniform in system size is impossible. This result is not used in the proof of Main Theorem~$\mathrm{A}_1$.

\Needspace{12\baselineskip}\phantomsection\label{phase}
\lead{Why exact conservation matters}
For sufficiently large $L$, take $X_L=\sum_{j=0}^{L-1}e^{2\pi i j/L}(n^U_j-\id/2)$. In any window of fixed length it agrees, up to an error $O(L^{-1})$, with $N_L$ multiplied by the phase at the left endpoint, plus a constant. Yet its translation average over the ring vanishes, so it is orthogonal to $\id,H_L,N_L$, and the ratio in \eqref{named:G} equals $e^{2\mu}$. Moreover,
\eqn{
 \frac{\|[H_L,X_L]\|_2}{\|X_L\|_2}=O(L^{-1}).
}

Indeed, each local term in Sections~\ref{ch2} and~\ref{ch21} conserves the up-step number on its support. In its commutator we can subtract the phase at the left endpoint of that support from every coefficient. Thus each commutator has norm $O(L^{-1})$. These commutators are traceless and orthogonal for disjoint supports. Only $O(L)$ pairs of supports overlap, so $\|[H_L,X_L]\|_2^2=O(L^{-1})$, whereas $\|X_L\|_2^2=L/4$. Hence in \eqref{named:G} it does not suffice that the commutator of the normalized quantity tends to zero.

%% file: contents.tex
\clearpage
\section*{Contents}\markboth{Contents}{}\label{contents}
\addcontentsline{toc}{section}{Contents}
\begingroup
\fontsize{9.3}{13.3}\selectfont
\newcommand{\tocline}[3]{\noindent\hyperref[#1]{%
  \makebox[2.1em][r]{#2}\hspace{1em}#3\hspace{.7em}\dotfill\hspace{.7em}\makebox[1.8em][r]{\pageref*{#1}}}\par}
\newcommand{\tocentry}[2]{\tocline{ch#1}{\ref*{ch#1}.}{#2}}
\newcommand{\tocpart}[2]{\par\addvspace{5pt}\noindent\textbf{\makebox[2.1em][r]{#1}\hspace{1em}#2}\par\nobreak}
\tocline{start}{\ref*{start}.}{Introduction}
\tocline{statement}{\ref*{statement}.}{Definitions and main theorem}
\tocline{road}{\ref*{road}.}{Outline of the proof and results for periodic chains}
\input{indexrows}
\vspace{5pt}
\tocline{discussion}{\ref*{discussion}.}{Discussion}
\tocline{contributions}{}{{\journalroman Human and AI contributions}}
\tocline{refs}{}{References}
\endgroup

%% file: indexrows.tex
\tocpart{I}{Finite windows and construction of the model}
\tocentry{1}{Exclusion by finitely many rows of the commutator}
\tocentry{2}{A translation-invariant model of local dimension 64}
\tocentry{3}{Outline of the proof and order of choice of constants}
\tocpart{II}{Compression to finite boxes and the internal spectrum}
\tocentry{4}{Recovering test values in finite boxes and treating nonneutral components}
\tocentry{5}{A double track with one protected mode}
\tocentry{6}{Recovering the spectral measure for a matrix with a uniform zero mode}
\tocentry{7}{Two boundary variables and linear independence in the one-particle spectrum}
\tocentry{8}{Large permutation groups for words admitting interior cuts}
\tocentry{9}{A two-point comparison to prescribe a single integer resonance}
\tocpart{III}{Perturbation theory and the conservation equations}
\tocentry{10}{Perturbations on finitely many cells and boundary errors}
\tocentry{11}{Separating internal labels by zero-mode scattering}
\tocentry{12}{Eliminating odd parity from the first-order equation for alternating cells}
\tocpart{IV}{Matrix elements detecting resonances}
\tocentry{13}{Distinguishing eigenstates by endpoint responses after removing the zero mode}
\tocentry{14}{Second-order exchange across an intervening cell}
\tocentry{15}{Permutation sum over shortest paths}
\tocentry{16}{Higher-order resonances coupling the two outer zero modes}
\tocentry{17}{Performing spectral tests on the same eigenvalue branches}
\tocpart{V}{Local estimates and the choice of coefficients}
\tocentry{18}{Detecting higher-order resonances with finite-interval matrices}
\tocentry{19}{Combining the estimates and ordering the quantifiers}
\tocentry{20}{A rule specifying one Hamiltonian to arbitrary precision}
\tocpart{VI}{Global estimates on finite periodic chains}
\tocentry{21}{Global exclusion on periodic chains and two additional interactions}
\tocentry{22}{Bounding the weight of the kernel using finitely many moments}
\tocentry{23}{A positive fraction of words and marker-preserving paths}
\tocentry{24}{Separating energies in different momentum sectors on a finite ring}
\tocentry{25}{Conclusion for finite periodic chains and choice of a single interaction}
\tocpart{VII}{Auxiliary lemmas and standard theorems}
\tocentry{26}{Zeros of analytic functions and branching of eigenvalues}
\tocentry{27}{Estimates and matrix identities for finite windows}
\tocentry{28}{Permutations of eigenvalues and separation of linear relations}

%% file: body.tex
\parthead{I}{Finite windows and construction of the model}
\input{proof/ch01}
\input{proof/ch02}
\input{proof/ch03}
\parthead{II}{Compression to finite boxes and the internal spectrum}
\input{proof/ch04}
\input{proof/ch05}
\input{proof/ch06}
\input{proof/ch07}
\input{proof/ch08}
\input{proof/ch09}
\parthead{III}{Perturbation theory and the conservation equations}
\input{proof/ch10}
\input{proof/ch11}
\input{proof/ch12}
\parthead{IV}{Matrix elements detecting resonances}
\input{proof/ch13}
\input{proof/ch14}
\input{proof/ch15}
\input{proof/ch16}
\input{proof/ch17}
\parthead{V}{Local estimates and the choice of coefficients}
\input{proof/ch18}
\input{proof/ch19}
\input{proof/ch20}
\parthead{VI}{Global estimates on finite periodic chains}
\input{proof/ch21}
\input{proof/ch22}
\input{proof/ch23}
\input{proof/ch24}
\input{proof/ch25}
\parthead{VII}{Auxiliary lemmas and standard theorems}
\input{proof/ch26}
\input{proof/ch27}
\input{proof/ch28}

%% file: proof/ch01.tex
\tech{1}{Exclusion by finitely many rows of the commutator}{The finite-window estimate F}

\subhead{Finite intervals and finite periodic chains}

The physical space at each site is $\mathbb C^{64}$. The Hamiltonian $H$ is the sum over all positions of translates of a fixed finite collection of local matrices given in \gotoch{2}, and $N$ is the sum of copies of the same rank-32 projection $n^U$. On a finite interval with open boundaries, we include only terms contained in the interval. We call a tensor product of elements of a one-site basis a word, taking the basis to contain the identity and to be orthonormal with respect to the normalized trace. The inner product is $\langle A,B\rangle=\tau(A^* B)$, where $\tau=64^{-|\Lambda|}\operatorname{Tr}$. We extend operators to larger intervals by tensoring with the identity.

For each minimal support interval $I$, let $q_I$ denote the orthogonal component consisting of all words with this interval. Both endpoints carry nonidentity factors, with no restriction in the interior. For a singleton we take the traceless component. The orthogonal projection $\mathsf P_J$ onto all nonidentity words contained in $J$ amounts to taking the normalized partial trace over the exterior and subtracting the scalar part. In what follows we freely discard identity components. To quantify the decay bound, we use the norm
\eqn{
M_{\mu,\Lambda}(Q)=\max_{I\subset\Lambda}
                          e^{\mu |I|}\|q_I\|_2,
}
where the maximum runs over nonempty intervals. Here $Q$ is any matrix on $\Lambda$.

Denote the maximum interaction length by $a_0$. For a fixed finite window $W$, set
\eqn{
D_R=[-R,R],\qquad
 \Lambda_R=[-R-a_0+1,R+a_0-1],\qquad
 \mathcal A_R Q=\mathsf P_{D_R}[H_{\Lambda_R},Q].
}
When $D_R$ contains $W$, write
\eqn{
U_W=\operatorname{span}_{\mathbb C}
 \{\mathsf P_W H_{\Lambda_R},\mathsf P_W N_{\Lambda_R}\},
 \qquad \mathcal D_W=(1-P_{U_W})\mathsf P_W,
}
where $P_{U_W}$ denotes Hilbert--Schmidt (HS) orthogonal projection. The space $U_W$ is independent of $R$. Even if some terms of $H$ contain identity factors, a margin of $a_0-1$ suffices.

\begin{theoremF}[Finite-window estimate]\phantomsection\label{pF}The family in \gotoch{2} with interactions on at most three sites admits a single choice of interaction with the following property. For every finite window $W$ and every $\mu,\eta>0$, there exist finite $R$ and $\Gamma$ such that, for all matrices on $\Lambda_R$,
\eqn[1:F]{
  \|\mathcal D_W Q\|_2
  \ \le\ \eta M_{\mu,\Lambda_R}(Q)
                +\Gamma\|\mathcal A_R Q\|_2.
}
The same conclusion holds for the family in \gotoch{21} with interactions on at most four sites. In the latter case, the same interaction can also be chosen to satisfy the global Theorem~G of \gotoch{21}.
\end{theoremF}
We explain why we use only the interior rows of the commutator. If $X$ is supported in $D_R$, then $[H,X]$ can be computed within $\Lambda_R$. Thus, even when we obtain the matrix on $\Lambda_R$ from a larger interval or a periodic chain of length $L>2|\Lambda_R|$ by partial trace, $\mathcal A_R$ agrees with the corresponding rows of the original commutator. Group the words on the periodic chain by the length $r$ of a shortest arc covering their support. For $r<L/2$, further distinguish the unique left endpoint $x$ of this arc. For each word that survives the restriction to the interval, its minimal support interval coincides with the original shortest arc. Thus a bound $\|q_{x,r}^{(L)}\|_2\le C e^{-\mu r}$ at each position for $r<L/2$ implies, in a window at any position,
\eqn[1:F']{
\inf_{\alpha,\beta}\|
 \mathsf P_W(Q_L-\alpha H_L-\beta N_L)\|_2
 \le \eta C+\Gamma\|[H_L,Q_L]\|_2.
}
We allow the two coefficients to be optimized separately in each window. We impose no prescribed period or momentum on $Q_L$ and require no lower bound on its spatial average. Coefficients of long arcs do not enter \eqref{eq:1:F'}.

\subhead{Obtaining the constants from finite matrices}

To prove \eqref{eq:1:F}, it suffices to establish the estimate with the first term alone on $\ker\mathcal A_R$. Indeed, let $B_R=\mathcal A_R^\dagger$ be the Moore--Penrose inverse. Since $Q-B_R\mathcal A_R Q\in\ker\mathcal A_R$, the triangle inequality allows us to take
\eqn[1:F0]{
\Gamma=(1+\eta e^{\mu|\Lambda_R|})\|B_R\|_{2\to2}.
}
No lower bound on the smallest nonzero singular value uniform in $R$ is assumed.

\begin{lem}[Closedness and monotonicity of the solvability sets]\label{p11}
Let the parameter $h$ range over the interior of the box in \gotoch{20}.\allowbreak Consider the finite problem with conditions $\mathcal A_R Q=0$ and
\eqn[1:C1]{
\|q_I\|_2\le C e^{-\mu |I|}
                         \quad(I\subset\Lambda_R).
}
Require in addition that the absolute value of the pairing with a specified test matrix be at least $\epsilon$. The test matrix is traceless, depends continuously on $h$, and is supported in a fixed window. For each $R$, the set of $h$ for which this problem has a solution is relatively closed, and these sets decrease as $R$ increases.
\end{lem}
\begin{proof} We may take the unknown to be traceless. By \eqref{eq:1:C1} it lies in a fixed compact subset of a finite-dimensional space. Thus, for a convergent sequence of coefficients $h$, we can extract a convergent subsequence of the corresponding candidate matrices. The conservation equations and the test inequality pass to the limit. Monotonicity follows by taking the normalized partial trace of a candidate on the larger box down to the smaller one. The interior rows agree by the margin argument just after Theorem~F.\end{proof}

We will show that the requirement of \textbf{solvability for every $R$} defines a set of parameters $h$ with empty interior. Arguing by contradiction, we assume that for every $h$ in some nonempty open set a candidate exists at whatever single finite radius we choose at the end of the argument. We allow the candidate to vary with the radius. The proof requires no consistency across radii and uses no subsequence of candidates.

\subhead{Choice of test matrices}

Each term in \gotoch{2} preserves the up-step number $N$ and the parity of the main Fock space. The orthogonal projections onto the integer eigenspaces of $\operatorname{ad}_N$ and onto the even and odd sectors under parity conjugation commute both with the decomposition by minimal support interval and with the extraction of commutator rows. Each component inherits \eqref{eq:1:C1}. For a component that changes the up-step number, we take the adjoint if necessary so that $[N,Q]=-bQ$ with $b\ge1$, and use a local matrix unit $X$ with the same change in number to test $|\tau(X^*Q)|$. We treat this case in \gotoch{4}.

A neutral component $[N,Q]=0$ can be decomposed into its self-adjoint real and imaginary parts. Read a physical basis string on an interval $J$ as a walk with up-steps $+1$ and down-steps $-1$ starting at height zero. Call a position where the height falls strictly below its previous minimum a record point. For pairs of strings with the same final height, the same sequence of record points, and the same physical basis state at each record point, denote the span of the corresponding matrix units by $\mathcal T_J$. Given $T\in\mathcal T_J$ and a neutral matrix $B$ on a fixed window containing its support, form
\eqn[1:C2]{
X=i[T,B],\qquad
                \tau(XQ)=i\tau(B[Q,T]).
}
We can choose $T,B$ self-adjoint and each of definite parity. For odd $Q$ we use the odd test $X$ itself. For even $Q$ we use
\eqn[1:C4]{
Z_H=X-\frac{\tau(XH)}{\tau(YH)}Y,
}
where $Y$ is a fixed even test of the same kind. In computing the pairing with $H$, we include all local terms that meet the support of the test.

For $Y$, take two sites $WW$, fix both sensors, and consider the two states with one particle in the first main mode on the left or on the right. Take the real symmetric sum of the two matrix units between these states. It can be obtained by the above commutator construction using a one-site basis projection on the left and the purely imaginary antisymmetric Hermitian matrix between the two states. By \eqref{eq:2:P4} we have $\tau(YH)=-2w\cos\theta/64^2\ne0$. None of the additional terms connects these two states. The matrix $Y$ is orthogonal to $N$.

\subhead{Controlling all components in a window by finitely many tests}

\begin{prop}[Sufficiency of finite tests]\label{p12}
Fix an interaction $H$ and write $\ell_H(Q)$ for any of the tests above. It is $\tau(X^*Q)$ for a nonneutral component, $\tau(XQ)$ for a neutral odd component, and $\tau(Z_H Q)$ for a neutral even component. Suppose that for every test and every $C,\mu,\epsilon>0$, we can choose a finite radius $R$ such that for all candidates in the corresponding sector,
\eqn{
 \mathcal A_R Q=0,\quad M_{\mu,\Lambda_R}(Q)\le C
 \quad\Longrightarrow\quad |\ell_H(Q)|<\epsilon.
}
Then, for any $W,\mu,\eta$, there is a finite radius $R'$ such that
\eqn{
 Q\in\ker\mathcal A_{R'}\quad\Longrightarrow\quad
 \|\mathcal D_W Q\|_2\le\eta M_{\mu,\Lambda_{R'}}(Q)
}
for every matrix. Hence \eqref{eq:1:F0} yields \eqref{eq:1:F}.
\end{prop}
\begin{proof} To reduce to countably many conditions, we may take $C$ to be a positive integer, $e^{-\mu}$ to be $1-1/b_0$ for an integer $b_0\ge2$, and the tolerance to be the reciprocal of a positive integer. A countable family of tests formed from the real and imaginary parts of matrix units in the physical basis suffices. To test a finite linear combination, distribute the tolerance among its terms and take the largest of the radii by Lemma~\ref{p11}.

First, for the nonneutral part, finitely many matrix units on $W$ suffice to make all components arbitrarily small. For neutral self-adjoint $Q$ of even parity put $D=Q-\alpha H$, where $\alpha=\tau(YQ)/\tau(YH)$. For odd parity put $D=Q$. The absolute value of $\alpha$ is bounded by the fixed choice of $Y$ and \eqref{eq:1:C1}. Each minimal support interval component of $D$ satisfies the same bound with the constant $C$ increased to $C'$ in \eqref{eq:1:C1}. Near any fixed window we always include all relevant terms of $H$. By hypothesis, for each prescribed test in \eqref{eq:1:C2} we can make $|\tau(XD)|$ arbitrarily small.

On any fixed interval $J$ we can similarly test commutators of arbitrary pairs of neutral matrices. Adjoin an interval of length $l$ on the left and let the diagonal projection onto strings there whose final height exceeds their running minimum by at least $|J|$ be $P_l$. For every neutral $T$, the matrix $P_l\otimes T$ is admissible on the enlarged interval. Applying Lemma~\ref{p273} to the maximum of the symmetric walk read in reverse gives
\eqn{
\tau(1-P_l)\le 2(|J|+1)\,2^{-l}
                   \binom l{\lfloor l/2\rfloor}.
}
Place $B$ on $J$. The pairings of $P_l\otimes i[T,B]$ and the original $i[T,B]$ with the matrix under test differ by at most
\eqn{
\sqrt{\tau(1-P_l)}\,\|[T,B]\|_2
        \sum_{r\ge1} (|J|+r)\,C'e^{-\mu r}.
}
Terms disjoint from $J$ vanish by tracelessness on $J$. The series on the right is a geometric-series bound on a finite sum. By choosing $l$ first we can achieve any prescribed accuracy simultaneously for the finitely many required pairings.

Thus, on taking the partial trace down to $J$, the resulting restriction of $D$ is within any prescribed tolerance of a function of $N_J$. Indeed, the neutral algebra is the direct sum of full matrix algebras indexed by the up-step number, and the traceless part of each block is spanned by commutators of matrix units. For diagonal differences, use $[E_{ij},E_{ji}]$. It suffices to bound each component in a finite orthonormal basis by a specified tolerance.

Finally, choose $J\supset W$ sufficiently large. A function of $N_J$ is a linear combination of products of one-site factors equal to the identity or to $Z=2n^U-1$, and all coefficients with the same number of factors $Z$ are equal. For each product in $W$ consisting of two or more factors $Z$, we can find a product with the same number of factors that includes both endpoints of $J$. Thus, if the approximation error on $J$ is $\delta$, the absolute value of the coefficient is at most $C'e^{-\mu|J|}+2\delta$. The coefficients of single factors $Z$ agree to within $2\delta$. Completing the orthogonal basis, we see that all other nonidentity words together have norm at most $\delta$. By first taking $J$ long enough and then choosing $\delta$ and the tolerance for each test, we ensure that on $W$ the matrix $D$ is arbitrarily close, modulo the identity, to a multiple of $N$. For odd parity even this multiple is unnecessary.

Apply this argument to candidates satisfying $M_{\mu,\Lambda_R}(Q)\le1$, allocating a tolerance to each component. We can take the largest radius of the finitely many tests. Homogeneity and \eqref{eq:1:F0} then give the stated form of the theorem. It remains to prove directly that the closed set associated with each test contains no nonempty open set.\end{proof}

%% file: proof/ch02.tex
\tech{2}{A translation-invariant model of local dimension 64}{Construction of the interaction}

\subhead{Degrees of freedom}

Consider a finite interval with open boundaries or a periodic chain. We use Fock-space notation for a finite-dimensional spin chain to simplify the specification of the on-site matrices. Write $F_r=\bigoplus_{\ell=0}^r\bigwedge^\ell\mathbb C^r$. The single-site space is
\eqn[2:P1]{
\mathcal V=
 \left(\bigoplus_{\alpha,\tau\in\{0,1\}}
                   |U_{\alpha,\tau}\rangle\otimes F_3\right)
 \oplus
 \left(\bigoplus_{\beta\in\{0,1\}}
                   |D_\beta\rangle\otimes F_3\right)
 \oplus
 \left(|W\rangle\otimes F_2\otimes\mathbb C^2\otimes\mathbb C^2\right).
}
We call the two factors $\mathbb C^2$ sensors. The up-step letters are $U_{\alpha,\tau}$, with $\tau$ a binary tag, and the down-step letters are $D_\beta,W$. The dimensions of the up-step and down-step subspaces are $4\cdot8=32$ and $2\cdot8+4\cdot4=32$, respectively. Thus, under the normalized trace, up-steps and down-steps are equally likely, and the conditional probability of $W$ given a down-step is $1/2$. We call the six letters other than $W$ ordinary letters. Denote the up-step projection by $n^U$ and the parity of the one-site main Fock space $F_r$ by $\Pi=(-1)^{\widehat N_{\rm F}}$. The operator $\Pi$ acts trivially on the sensors.

We always normalize the infinite-temperature trace on the full physical site spaces. To specify the local terms on a finite interval we take the direct sum over letter strings, ordering the Fock spaces by site within each summand. For creation and annihilation operators we adopt the Jordan--Wigner convention with a string of $\Pi$ factors over the preceding sites. For even products the factors to the left of the interval cancel. Maps that change the letters are also even, intertwining the total parities of the interval on the input and output spaces. These conventions specify concrete matrices on the ordinary tensor product, with no operators outside the interval left in the local terms.

\subhead{A family of local interactions}

Place each of the following terms at all positions with the same coefficient and denote the sum by $H$. A matrix conditional on a letter pattern vanishes on all other direct summands. Even when coefficients are chosen independently, we distinguish them only by letter type and type of local term. No coefficient depends on the site index. The total up-step number
\eqn{
N=\sum_j n^U_j
}
is conserved. We include no term proportional to the total particle number of the main Fock space.

Choose an angle $\theta$ such that $\theta/\pi$ is irrational. Set $c=\cos\theta$, let $R$ be the real planar rotation through $\theta$, and put $e=(1,0)^T$. Take $a,b>0$ with $a^2+b^2=1$. For each ordinary letter the one-particle basis consists of an input $A$, an output $B$, and a leaf $P$. Set
\eqn{
v_{\rm O}=aA+bB,\qquad d=A/a-B/b,\qquad
        v_W=e,\qquad \widehat d=d/\|d\|.
}
Both $v_{\rm O}$ and $v_W$ have norm one. For fixed $a,\theta$ the interactions below form a finite-dimensional linear family over the reals. Even when $a$ varies we have the rational parametrization $a=2u/(1+u^2),\ b=(1-u^2)/(1+u^2),\ 0<u<1$.

\minor{Letter fields}

Multiply the projection onto each letter $\sigma$ by an independent real coefficient $\xi_\sigma$. The identity direction may be included. In particular, increasing the coefficients of all up-step letters equally gives the $N$ direction. Increasing just the two coefficients of $U_{\alpha,1}$ equally gives the direction of the tag field
\eqn{
h T,\qquad T=\sum_j\sum_\alpha
                   |U_{\alpha,1}\rangle\langle U_{\alpha,1}|_j.
}
We also have all four fields that count the up-step letters of each color separately.

For each ordered pair of adjacent letters $(\sigma,\sigma')$ we further include the projection onto that pair multiplied by an independent real coefficient $\xi_{\sigma,\sigma'}$. These terms act trivially on the main Fock space and the sensors. For instance, we can independently choose a field counting occurrences of $UU$ and a field counting up-step letters with tag $1$ immediately followed by an ordinary down-step letter. In a mountain $U^nD^n$ the latter field singles out the tag of the last up-step letter.

\minor{One-particle terms on the main Fock space}

A one-particle matrix $K$ acts on the main Fock space through $d\Gamma(K)=\sum K_{ij} f_i^* f_j$, with $f_i$ the annihilation operator associated with a one-particle basis vector. For each ordinary letter $\sigma$ we use the on-site matrix
\eqn[2:P2]{
p_\sigma dd^*+X PP^*+g(Pd^*+dP^*).
}
Here $p_\sigma$ is independent for the six letters, while $X,g$ are common to all six. Between consecutive ordinary letters we place
\eqn[2:P3]{
q(B/b-A'/a)(B/b-A'/a)^*.
}
A prime refers to the next site on the right. In the track terms below, take $w$ and $\Delta$ to be independent real coefficients and, for $w\ne0$, write $\delta=\Delta/w$. At every $W$ place $2wc I_2$. If the left letter is ordinary and the right letter is $W$, add to the latter $W$ site the term $-\Delta I_2$. On each bond involving $W$, the off-diagonal block with rows on the left and columns on the right is
\eqn[2:P4]{
\begin{array}{c|c}
 \text{Letter pair}&\text{Off-diagonal block}\\ \hline
 W,W &-wR\\
 \text{ordinary},W & - B e^T(wR-\Delta I_2)/b\\
 W,\text{ordinary} & -wRe(A')^*/a .
 \end{array}
}
Take the opposite block to be the adjoint. At an ordinary letter with $W$ on its right, add $(wc-\Delta)BB^*/b^2$, and with $W$ on its left, add $wc AA^*/a^2$. For the tests below we can use $w=1$ and $\Delta=\delta$. When $w>0$ we obtain this normalization by dividing the entire interaction by $w$.

\minor{Local sensor terms}

Index the two sets of sensors by $r=1,2$. On each qubit write the Pauli matrices as $X^{(r)},Y^{(r)},Z^{(r)}$ and set $n^{(r)}=(I-Z^{(r)})/2$. On two $W$ sites we use
\eqn{
T^{(r)}_{j-1,j}
                =(X^{(r)}_{j-1}X^{(r)}_j+Y^{(r)}_{j-1}Y^{(r)}_j)/2.
}
For each set we take four sensor terms with independent coefficients.

\begin{itemize}

\item At $W_j$, use $n^{(r)}_j$.

\item On $W_{j-1}W_j$, use $T^{(r)}_{j-1,j}$.

\item At $W_j$ followed by an ordinary letter, use $n^{(r)}_j$.

\item Under the same condition, use $X^{(r)}_j$.

\end{itemize}

Thus on a maximal run of length $k$ of the letter $W$, with annihilation operators $a_1,\dots,a_k$ in Jordan--Wigner order from the right, we can realize
\eqn[2:P5]{
M\big(d\Gamma(T_k(h_s)-\rho I)+\epsilon X_1\big).
}
Here $T_k(h_s)$ is a Jacobi matrix with nearest-neighbor entries $1$, first diagonal entry $h_s$, and all other diagonal entries zero. Take the four coefficients in the order listed to be $-M\rho,M,M h_s,M\epsilon$. We use this Jordan--Wigner ordering solely to analyze the finite sensor matrices, independently of the parity convention for the main Fock space.

At an ordinary letter immediately following $W_j$, we further add the following operators to the coefficients in \eqref{eq:2:P2}. Each resulting term is a product of an even matrix on the main Fock space and a sensor matrix.

\begin{itemize}

\item To $p_\sigma$ add, for each set $r$, a multiple of $n^{(r)}_j$. If site $j-1$ also carries $W$, add multiples of $n^{(r)}_{j-1}, T^{(r)}_{j-1,j}$. The three coefficients are independent for each set and do not depend on the type of ordinary letter immediately following the run.

\item To $X$ add $u_X X^{(1)}_j$ and to $g$ add $u_g X^{(2)}_j$, with $u_X,u_g$ independent.

\end{itemize}

Thus for each set we can specialize the contribution to $p_\sigma$ to have the form $\ell_r L_k$. Indeed, since
\eqn{
L_k=\big((h_s-\rho)a_1+\mathbf{1}_{k\ge2}a_2\big)^*
     \big((h_s-\rho)a_1+\mathbf{1}_{k\ge2}a_2\big),
}
we take the three coefficients to be $\ell_r(h_s-\rho)^2,\ell_r,\ell_r(h_s-\rho)$. The same local terms give the correct expression for $k=1$ as well. Each term acts on only one of the two sensor strings at a time. This rule applies to ordinary letters of either step direction.

\minor{Terms that change letters and data}

Include each of the following maps $F$ together with its adjoint in the form $z_F F+\overline{z_F}F^*$. The real and imaginary parts of the coefficients for different maps are independent real parameters. We need only one representative of a pair of mutually adjoint directions. Each operation singles out one $U$ and flips its tag $\tau$. Thus every operation changes $T$ by $+1$ or $-1$.

\begin{enumerate}

\item Apply the substitution $U_{\alpha,\tau}\to U_{\alpha',1-\tau}$, allowing $\alpha'=\alpha$ as well. The matrix on the main Fock space is the identity. In addition, for $\alpha'=\alpha$, include a separate operation that simultaneously creates a pair by $f^*(\widehat d)f^*(P)$, for each of $\tau=0,1$. The adjoints include pair annihilation. Independently include a term applying $d\Gamma(dd^*)=f^*(d)f(d)$ together with the same tag flip. Taking equal real coefficients for the two colors in this last term gives, with $X_i^{\rm tag}$ the tag-flip matrix, the interaction $s\sum_{i:\,U}X_i^{\rm tag}d\Gamma(d_i d_i^*)$.

\item For consecutive $U,D$, flip the tag of $U$ and change the type of the subsequent down-step letter. Changes between $D_0,D_1$ act as the identity on the main Fock space. For $W\to D_\beta$, take the one-particle isometry defined by $e\mapsto v_{\rm O}$ and $(0,1)^T\mapsto\widehat d$. Denoting this isometry by $\iota$, use its full exterior power $\Gamma(\iota)$ and contract the two sensors with any of the four computational basis covectors. Include the four choices as separate terms. The reverse maps are the adjoints.

\item Make the exchange $UUD\leftrightarrow UDU$ and simultaneously flip the tag of the first $U$. Here $D$ is any down-step letter, including $W$. The last two letters carry all their main Fock modes and sensors with them. The interchange of the two Fock spaces respects fermionic order. For basis vectors of occupation numbers $n_1,n_2$ the interchange includes the sign $(-1)^{n_1 n_2}$. This is the full exterior power of the unitary reordering the one-particle spaces.

\item On a pair $W,U$, flip the tag of $U$ and simultaneously apply one matrix unit to one of the sensors on the adjacent $W$ to its left. Allow all matrix units for either sensor. The action on the main Fock space is the identity.

\end{enumerate}

These four types of operations are available for every letter color and tag occurring in their conditions. For instance, when changing only the tag of the first $U$ we can arrange that the change in the one-particle matrix, excluding the letter fields, is just $(p_{U_{\alpha,1-\tau}}-p_{U_{\alpha,\tau}})dd^*$. The sensor interactions then remain unchanged. Setting the coefficients of all tag-flipping terms to zero recovers the tests with fixed letter strings. Multiplying a fixed collection of coefficients of these terms by a common factor $\eta$ gives a test family $A_0+hT+\eta V$ that includes the tag field.

\subhead{Locality, record points, and protected modes}

This construction gives a sum of translates of finitely many matrices of length at most three. Each term separately preserves the main Fock parity and the total up-step number $N$. The tag count $T$ itself need not be conserved. With up-steps $+1$ and down-steps $-1$, a record point is a position at which the height attains a strict new minimum. The paths $UUD$ and $UDU$ never dip below their starting height and have the same final height, so their interchange preserves the record points. A letter $U$ immediately preceding a $D$ precludes a record at that down-step. Thus the type of down-step letter at each record point is preserved as well.

Assign to each letter its local protected vector $v_{\rm O}$ or $v_W$. On the main Fock space consider the sum of the creation operators of these vectors and its adjoint, taking direct sums over letter choices. The one-particle matrices in \eqref{eq:2:P2} and \eqref{eq:2:P3} each annihilate the corresponding protected vector. This also holds when the sensors control the coefficients. For a track, use $R+R^T=2cI$ inside the run and $e^T R e=c$ at the boundary with an ordinary letter. In particular, at the first site of a run of $W$ letters, the contribution of the diagonal term $-\Delta I_2$ cancels the contribution $+\Delta e$ from the left. Hence the sum of the track terms between two ordinary letters and the connecting terms at both ends annihilates the protected vector. A move of the letters carries the sum of the one-particle protected vectors to the corresponding sum after the move. The range of the isometry contains the latter vector, so it intertwines the annihilation operators as well. Pair creation and annihilation involve only modes orthogonal to the protected vector. Consequently these even maps on finite intervals commute with creation and annihilation in the corresponding protected mode on the interval. The sums of creation or annihilation operators considered here are fermionic variables used within a finite cell.

We now specify the cell array. Take $D_\beta W^m$ as a sequence of consecutive record points, followed by a Dyck word of length $2n$ and then by $D_{\beta'} W^m$. Repeat this prescription. Each Dyck word begins with an up-step and ends with a down-step. Include in each cell the single ordinary record letter $D_{\beta'}$ that follows its variable word. The two values $\beta'=0,1$ distinguish the two cell types. All letter types and data in the interior of the word are allowed to vary. Even when fixing the letter types at the record points we retain the main Fock spaces and sensors there.

Suppose that $\theta/\pi$ is irrational and that
\eqn{
\delta=\delta_m=\frac{\cos((m+1)\theta)}{\cos(m\theta)}.
}
Then cutting the two tracks splits the main Fock space of the boundary run $W^m$ into open segments of length $m$, one for each adjoining cell. Both sensor strings belong in their entirety to the right cell. The sensor interactions with ordinary letters and the fourth type of tag-flipping term couple only the right end of the run to its right neighbor. The diagonal correction at the left end depends only on the left neighbor being ordinary, and that letter is fixed. Each two-letter field is either a scalar on two fixed letters or depends only on letters in a single cell. No other interaction crosses the cut. We can therefore extract the main protected mode of each cell as one independent fermionic factor determined by that cell's protected vector. The squared norm of the cell's protected vector is $2n+1+m$, independently of the endpoint color.

This splitting holds at the parameter values used in the finite-cell tests. The actual local interaction makes no reference to $m,n$ or to the cell type. In particular, tuning the sensor parameters $h_s,\rho$ to a specific test and turning off tag dynamics are both specializations within the same finite-dimensional family.

%% file: proof/ch03.tex
\tech{3}{Outline of the proof and order of choice of constants}{Outline of the proof}

\subhead{Excluding a single test}

Theorem~F requires a single interaction for all windows and all exponential rates. Proposition~\ref{p12} allows us to consider one test at a time. For a fixed test, the set of coefficients for which the test detects a candidate at every finite radius is closed by Lemma~\ref{p11}. Proposition~\ref{p191} shows that this set has empty interior.

Proposition~\ref{p44} handles the components that change the up-step number. For the remaining neutral components, suppose that for every interaction in some open set and at every radius the test value can reach the lower bound $\eta$. The upper bound $C$, the rate $\mu$, the tests $X,Y$, and $\eta$ are fixed. We need not choose the candidate $Q$ continuously in the interaction coefficients. We choose a point and a radius contradicting this assumption in the following order.

\begin{enumerate}

\item In Proposition~\ref{p42} choose the track length $k$ to make the error in the test value small. The variable word inside a cell has length $2k^3$. Keeping the test in place, align the central cell with its window.

\item In Sections~\ref{ch5}--\ref{ch9} and~\ref{ch13}--\ref{ch17} we study the internal spectrum of a single finite cell. For the even component, first use Lemma~\ref{p192} to obtain the constant $B_k$ and then use Proposition~\ref{p91} to choose an integer direction $m$ approximating the weights. Let $M$ be the sum of its positive entries.

\item For the even component, first fix the window and accuracy required by Proposition~\ref{p181} and obtain the desired approximation by Proposition~\ref{p111}. Corollary~\ref{p102} allows us to use the equations of orders two and $2M$ for the same candidate. For the odd component use Lemma~\ref{p121}.

\item Take the displacement $t$ from the cut point small and choose an inner box and an outer margin sufficient to compute the finitely many coefficients needed. Finally, take one physical interval containing all these cells. In Sections~\ref{ch4} and~\ref{ch10} we bound the errors due to the absence of conservation equations at the boundary by quantities decreasing exponentially with distance.

\item At this point and this finite radius, the test value falls below the required lower bound for every candidate. The procedure of \gotoch{20} specifies a single interaction for all rates.

\end{enumerate}

Here $o_k(1)$ indicates that the stated bounds on finite sums and similar quantities can be made smaller than a previously prescribed tolerance. The perturbative estimate $O_*(|t|)$ concerns finite matrices after the cells, resonance, direction, order, and other such data have been fixed. We never extract coefficients of candidates successively over all lengths. In checking nonvanishing conditions on matrices, we take parameter limits at fixed dimension.

\subhead{Tests embedded in the physical space}

Prescribing a particular product state on a long interval incurs a very large loss when estimating its matrix elements from the HS norm. We therefore retain the space of long Dyck words formed by up- and down-steps, select most of the internal labels in each cell, and trace over them. We must control both the fraction of labels discarded and the loss from fixing the track letters.

We retain one zero-energy fermion in each cell. A small displacement from the cut makes this fermion hop to the next cell at first order. Second-order scattering suppresses the components off diagonal in the internal labels. Exchanging adjacent labels of opposite parity gives a reduction to one-body terms. At higher orders, we use matrix elements connecting the zero modes at the two ends to measure a linear combination of one-body values determined by the test. The two cell types alternate only within the subspace chosen for the test.

\subhead{The roles of position and length}

For the pure zero-mode equations we assume no periodicity in the absolute position. In \gotoch{11} we form a finite polynomial in the relative positions and choose angles giving diagonal dominance in the three-term recurrence for the remaining coordinate. When only one pair of creation and annihilation letters remains, we propagate a translation difference out to coefficients at large separations. In \gotoch{12} we weight the physically odd coefficients directly and apply a commutator estimate twice to the same finite matrix.

In the higher-order equations of \gotoch{18}, we can freely choose the evaluation points of finite Laurent polynomials. Continuous variation of these points does not imply that the allowed momenta of a finite chain vary continuously. We retain the terms from the ends and bound them by $|t|^{2M}$. It is essential to order the estimates so as to avoid dividing a lower-order approximation error by $|t|^{2M-1}$.

\subhead{The entire finite ring}

Starting in \gotoch{21}, we fix the operator momentum on the periodic chain. For zero momentum and for odd parity we use Theorem~F. For the remaining cases we exploit differences between the spectra in distinct state momentum sectors. A conserved quantity of nonzero momentum $p$ can only send a state of energy $E$ to a state of the same energy, shifting its momentum to $K+p$. In Lemma~\ref{p251} the fraction of states with no such target gives a lower bound on the weight of the kernel. Lemma~\ref{p221} gives an upper bound under the assumption of quasilocality. We compare the two estimates in the same biased product state.

\subhead{Where the auxiliary results enter}

\lead{From linear relations to integer resonances}
In \gotoch{7} we compare sets of branch values for distinct labels and use Lemma~\ref{p282} to deduce equality of coefficients within a label. In \gotoch{8} we use transpositions arising at crossings of two levels. Lemma~\ref{p266} ensures that two branches can be exchanged, and Lemma~\ref{p283} gives even permutations fixing the other sets. In \gotoch{17} we apply the resulting constraints on linear relations to a common set of eigenvalues.

Proposition~\ref{p91} takes these constraints and three diagonal directions as hypotheses. We propagate the vanishing of a function from a neighborhood of one point on a hyperplane section to another point on that section and compare quotients along finitely many lines to show that the space of vanishing linear combinations is one-dimensional. Lemma~\ref{p264} enters at the step that uses constancy of a single-valued function.

\lead{Window size and choice of coefficients}
The central-window estimate in \gotoch{4} uses Lemma~\ref{p273}. For polynomial estimates, in \gotoch{11} we transfer a supremum bound on a real interval to an adjacent interval, and in \gotoch{18} we extract coefficients from a supremum bound on a circle in the complex plane (Lemmas~\ref{p274} and~\ref{p275}). Both estimates must be independent of the degree.

In \gotoch{19} and \gotoch{25} we use Lemma~\ref{p262} to avoid simultaneously the exceptional sets for the individual tests and chain lengths.\allowbreak In \gotoch{20} we specify the coefficients successively in an open box and use Lemma~\ref{p271} to express the estimate obtained on the kernel of the conservation equations in terms of finitely many matrices.

\Needspace{23\baselineskip}
\subhead{Notation and quantities fixed at each stage}
In what follows we measure lengths both in physical sites and in cells after compression. The matrix $Q$ acts on the physical sites, and $D$ and $q_t$ are the matrices obtained after compression and subsequent transformation, respectively. We also use $D$ for the internal first-order term in Sections~\ref{ch11} and~\ref{ch12}, so in Section~\ref{ch10}, where we study the transformation, we denote the matrix just after compression by $D_*$.

\medskip
\begingroup
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{3.5pt}
\small
\noindent\begin{tabularx}{\linewidth}{@{}p{6.1em}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{8.4em}@{}}
\toprule
\textbf{Symbol}&\textbf{Meaning and role}&\textbf{Main references}\\
\midrule
$W,D_R,\Lambda_R$ & Test window, inner interval for the commutator, and physical interval with margins. Fix the window first. & \gotoch{1} \eqref{named:F}\\
$k,n$ & Track length and half-length of the Dyck word. Set $n=k^3$ and put the fixed window inside the central cell. & \gotoch{4} \eqref{eq:4:B0}\\
$\Omega,\mathcal J,M_0$ & Physical interval to compress, index set $\mathcal J=[-M_0,M_0]$ of cells in it, and radius determining the cell count. & \gotoch{4}, \gotoch{10}\\
$E,m,M$ & Internal eigenvalues, integer vector specifying the resonance, and $M=\sum_{m_i>0}m_i$. At resonance, $m\cdot E=0$. & \gotoch{9}, \gotoch{19}\\
$J,t$ & Truncation order of the transformation and displacement from the cut point. For a higher-order resonance fix $J=2M$ before taking $|t|$ small. & \gotoch{10}, \gotoch{18}\\
$\mu,\rho$ & Exponential rates on physical intervals and cell intervals. Choose $k$ to secure the required $\rho$. & \gotoch{4}, \gotoch{10}\\
$\xi,p_L,K$ & Product-state bias, momentum of the conserved quantity, and state momentum on the periodic chain. The operator $Q_L$ shifts $K$ to $K+p_L$. & Sections~\ref{ch22}--\ref{ch25}\\
\bottomrule
\end{tabularx}
\endgroup

\lead{Symbols whose meanings vary by section}
We use $W$ for both the test window and a letter in the model. The string $W^k$ consists of the letter $W$ repeated $k$ times. The track length $m$ is denoted in \gotoch{19} by $k$. The quantity denoted in \gotoch{16} by $m$ is denoted in \gotoch{19} by $M$. The symbols $A,B$ stand for both one-particle terminals and cell types, while $D$ also denotes a down-step letter or a diagonal matrix. In \gotoch{12}, $J$ is the zero-mode hopping coefficient.

\subhead{Uniformity required of the estimates}
\lead{Candidate matrices}
Lemma~\ref{p11} allows a different candidate at each radius. We therefore choose the final radius before knowing the coefficients of the candidate. We require the eigenvalues to be in general position only when choosing the interaction.

\lead{Integer directions}
The constant in Lemma~\ref{p192}, denoted by $B_k$, is fixed before choosing $m$. When we choose $m$ with large norm to suppress the test value, growth of $B_k$ with $\|m\|$ could negate the gain. On the other hand, we can choose the window and tolerance of Proposition~\ref{p181} separately for each $m$. It suffices to fix both before taking the perturbation sufficiently small.

\lead{Length of the ring}
We can choose the product-state bias allowed in Lemma~\ref{p221} before setting a target for the weight of the kernel. Fixing the bias determines the positive fraction in Lemma~\ref{p231}, namely $c_\xi$. Only then can we set the target to $c_\xi/8$. This allows us to compare the two estimates in \gotoch{25} using the same state.

%% file: proof/ch04.tex
\tech{4}{Recovering test values in finite boxes and treating nonneutral components}{Compression in a finite box}

\subhead{Compression in a finite box and errors at the ends}

On a finite physical interval $\Lambda$, suppose that the component of a candidate matrix $Q$ with minimal support interval $I$ satisfies $\|Q_I\|_2\le C e^{-\mu |I|}$. Suppose that all rows of $[H_\Lambda,Q]$ whose supports lie at least the interaction length away from both ends of $\Lambda$ vanish. Here a row means a coefficient in the operator basis. We include in $H_\Lambda$ only the terms contained in the interval. For each test below, it suffices to choose a box of the required length and then take $\Lambda$ large enough to contain it.

Set $n=k^3$, $\mathcal J=[-M_0,M_0]$, and $M_0\ge2$. Choose the central cell to be of type $A$ and alternate the values $\beta_j=0,1$ accordingly. Arrange for the test to lie near the midpoint of the central $2n$ sites and place inside $\Lambda$ a box $\Omega$ just large enough to contain the following array.
\eqn{
D_{\beta_{-M_0-1}} W^k\,
     \prod_{j=-M_0}^{M_0}\big(\text{length-}2n\text{ Dyck word}\ D_{\beta_j} W^k\big).
}
Obtain $Q_\Omega$ by taking the normalized partial trace of the candidate over the complement of $\Omega$. Take $H_\Omega$ with open boundaries. When testing against a word whose distance from both ends of $\Omega$ is at least the interaction length $a$, we can move the commutator onto the test word and its support will lie in $\Omega$. Thus the corresponding coefficient of $E=[H_\Omega,Q_\Omega]$ vanishes. Moreover,
\eqn{
E_I\ne0\quad\Longrightarrow\quad
 I\cap\partial_a\Omega\ne\varnothing,\qquad
 \|E_I\|_2\le C'(1+|I|)e^{-\mu |I|}.
}
Here $\partial_a$ consists of strips of width $a$ at both ends. Taking the commutator can extend the minimal support interval of the input by at most $a-1$ on each side. Moving the commutator to the other side of the pairing gives the same bound for shrinkage. Thus there are boundedly many possible input intervals, each meeting $O(1+|I|)$ interaction terms. The constants can be taken uniform on bounded sets of local coefficients.

Impose the above word conditions inside $\Omega$, retaining the data of every letter. Each physical term preserves this space. The positions and letter types of record points where the height reaches a strict new minimum remain unchanged, and we have omitted all moves across the ends. In the basis at the cut point $\delta_k$, split each $W^k$ into left and right tracks and assign both sets of sensors to the right. Keep this basis fixed even for $\delta=\delta_k+t$. The reordering of the Fock factors, including the signs, is an even unitary acting only within each $W^k$. The resulting space is the tensor product of the cells in $\mathcal J$, the left remainder (the first $D$ and the track assigned to the left), and the right remainder (the track and sensors assigned to the right). Let $\widetilde{\mathcal B}$ denote the compression and change of basis up to this point, and let $\mathcal B$ denote the operation that also traces out both remainders using the normalized trace. We henceforth abbreviate $D=\mathcal B Q$. We include the trace over the exterior of $\Omega$ when needed.

The matrix $\widetilde{\mathcal B} H_\Omega$ is the sum of the open-boundary Hamiltonian on the cells in $\mathcal J$, denoted by $K(t)$, a matrix acting only on the remainders, and terms acting only on a remainder and the single adjacent cell at each end. At $t=0$ the couplings to the remainders vanish and $K(0)=\sum_{j\in\mathcal J} A_j$. Indeed, the ordinary letter at the left end is fixed, and the absence of an ordinary letter to the right of the final $W^k$ leaves out a control involving only the right remainder. We may assign any scalar two-letter fields at the ends to any of these terms. Even for $t\ne0$ the boundary rules have no effect on the interactions in the interior cells. We may take the single-cell terms of $K(t)$ to be the same as in the interior and include any corrections for missing terms in the boundary terms.

\begin{lem}[Finite-box estimates after compression]\label{p41}Given any $\rho>0$, for all sufficiently large $k$ and every nonempty cell interval $J\subset\mathcal J$ we have
\eqn[4:B0]{
\begin{aligned}
 \|D_J\|_2 &\le C_{k,\rho}e^{-\rho |J|},\\
 \|[K(t),D]_J\|_2
   &\le C_{k,\rho}e^{-\rho(|J|+d(J,\partial\mathcal J))}.
 \end{aligned}
}
Here $d$ denotes the distance to the nearer end. The constant $C_{k,\rho}$ is independent of $M_0,\Lambda$. We can increase $M_0$ after fixing the accuracy required at the center.
\end{lem}
\begin{proof} For a physical term of length $l$, denoted by $F$, let $d_0$ be the number of Dyck portions it meets. Of the fixed sites it meets, let the number of $W$ sites be $b$ and that of $D$ sites be $a_0$. With $s=\log4$ we have
\eqn[4:B1]{
\|\widetilde{\mathcal B}F\|_2
  \le (C_1 n^{3/4})^{d_0} 8^{a_0/2}e^{s b/2}\|F\|_2 .
}
Drop the projection on the output side and bound $F^*F$ using the conditional trace on the input side. The probability of a Dyck word is $\binom{2n}n/((n+1)4^n)$, and for fixed letters we need only count the sites actually met. The normalized partial trace is contractive. Since $d_0,a_0\le 2+l/(2n)$ and $b\le k(2+l/(2n))$, we can bound the loss by $C_k e^{\mu l/4}$. The support after compression can be covered by at most $C_2+l/(2n)$ cells. For any given cell, the number of placements of a term of length $l$ that can meet the cell is $O(n+l)$. Thus even after summing the norms of these terms we have, for each $l$, the bound $C_k e^{-\mu l/2}$. Since the projection for each $J$ is contractive, the first estimate follows.

Up to and including $\widetilde{\mathcal B}$, the Hamiltonian $H_\Omega$ commutes with the projection, so the compression of the commutator equals the commutator of the compressions. Denoting the coupling to the remainders by $V_{\rm e}$ and the normalized partial trace over them by $\tau_{\rm e}$, we have
\eqn{
[K(t),D]=\tau_{\rm e}\big(\widetilde{\mathcal B}E
             -[V_{\rm e},\widetilde{\mathcal B}Q_\Omega]\big).
}
The terms acting only on the remainders drop out by cyclicity. Both contributions on the right arise only from terms meeting an end. An original term of length $l$ can contribute to $J$ only if $|J|+d(J,\partial\mathcal J)\le C_3+l/(2n)$. The same summation estimate gives the second bound.\end{proof}

\subhead{Error from restricting to the selected labels}

In each cell and each sector of internal parity, the fraction of internal labels discarded in the spectral tests below satisfies
\eqn[4:B2]{
\varepsilon_k\le C n^C e^{-s k}.
}
Indeed, for independent letters the probability of a run of length $k$ of the letter $W$ at a prescribed position is $4^{-k}$. Sum over starting positions and divide by the probability of the Dyck condition. The exclusions of the empty and full configurations of the main modes and of one additional label cost a fraction exponentially small in the cell length. Fixing the internal parity costs at most a constant factor. The count remains unchanged as the labels move under analytic continuation.

Suppose that the projection onto the selected labels in each cell, $R_i$, retains both zero-mode states and commutes with internal parity. In the even case we restrict only the central cell to even internal parity and denote this projection by $P$. In the odd case we take $P=1$. Write $S=P\prod_{i\in\mathcal J}R_i$ and $S_A=PR_0$. To the central physical test $X=i[T,B]$ associate $Z=\mathcal B X$. The matrix $Z$ acts on the central cell alone and satisfies $\|Z\|_{\rm op}\le\|X\|_{\rm op}$. With $\tau$ the normalized trace over all cells, set
\eqn{
\phi_U(F)=\frac{\tau(UF)}{\tau(U)},\qquad
 C_U(Z,F)=\phi_U(ZF)-\phi_U(Z)\phi_U(F),\qquad U=P,S.
}
In this comparison we insert no projection between the factors of $ZF$.

If $F$ acts on an interval containing the central cell and of length $j$, the exterior projections cancel. On restriction to this interval we have $\tau(P)\ge1/2$, $\tau(S)\ge 2^{-j}\tau(P)$, and $\tau(P-S)\le j\varepsilon_k\tau(P)$. Hence by Cauchy--Schwarz,
\eqn{
\begin{aligned}
 |\phi_S(F)-\phi_P(F)|&\le C 2^j\sqrt{j\varepsilon_k}\,\|F\|_2,\\
 |C_S(Z,F)-C_P(Z,F)|&\le C 2^j\sqrt{j\varepsilon_k}\,\|Z\|_{\rm op}\|F\|_2 .
 \end{aligned}
}
For the second inequality we applied the first to $ZF,Z,F$ and used $|\phi_S(Z)|\le\|Z\|_{\rm op}$ and $|\phi_P(F)|\le\sqrt2\|F\|_2$. The covariance of any term disjoint from the central cell with the test vanishes.

A physical term of length $l<n$ cannot cross two fixed runs of $W$. By \eqref{eq:4:B1} and the preceding comparison, the contribution to the difference of covariances for $D$ from terms with $l<n$ is bounded by
\eqn[4:B3]{
C n^C\sum_{l<n} e^{-s k/2}e^{s\min(k,l)/2}e^{-\mu l}=o_k(1).
}
For $l\ge n$ a crude upper bound is $C n^C e^{Ck-\mu n/2}$. This includes the effects of the bound $j\le C_2+l/(2n)$ and the number of terms $O(n+l)$. The error is independent of $M_0$.

\subhead{Recovering the trace at the center}

We compare the covariance with $P$ to the covariance without any restriction on selected labels or internal parity in any cell. The central internal parity is the product of the total main parity of the central cell and the zero-mode parity $1-2c^*c$. The latter is the sum of the identity and a two-point term in the protected mode. In the product of $Z$ with any single physical term of length $l<n/4$, there is an unused region on the left or right of the central Dyck portion extending to the end, beyond the physical supports of both factors. The change of track basis acts only within each track. Since the Dyck condition involves only the letters, we can fix the letters and trace out the unused main Fock modes.

For a two-point term with distinct endpoints, if either endpoint lies in the unused region, odd parity there makes the trace vanish. If both lie outside that region, the intervening Jordan--Wigner string also avoids it and the unused factor of the total main parity has zero trace. Even for a term with coincident endpoints, the physical site in question has a main mode orthogonal to the protected mode. Thus the trace with the internal parity inserted vanishes. The same holds when measuring $Z$ and the physical term separately. For $l\ge n/4$, by \eqref{eq:4:B1} the contributions to the covariance sum to $o_k(1)$.

We next compare the normalized trace over all cells with the physical trace. The operator $T$ preserves the record positions and the data there regardless of the walk prepended on the left, so it commutes with the projection imposing the word conditions. Hence $Z=i[\mathcal B T,\mathcal B B]$ has zero trace, and the covariance of the central test with $D$ equals
\eqn{
i\tau\big((\mathcal B B)\mathcal B[Q_\Omega,T]\big).
}
Only terms meeting $T$ remain. Those with $l<n/4$ miss the prescribed runs $W^k$, so the loss in \eqref{eq:4:B1} is polynomial. Thus we can discard all terms that do not fit in a central window of width a sufficiently large constant times $\log n$, together with the terms of length $l\ge n/4$, at a cost of $o_k(1)$.

The probability of any given string of up- and down-steps in the central window is the probability under the independent distribution multiplied by $1+o(1)$. If we impose the additional condition that the height at entry to the window is at most twice its width, the probability is $o(1)$ times that of the word under the independent distribution. Both estimates are uniform over words. Indeed, let $u$ be the net change in height across the window, $l_1,l_2=n+O(\log n)$ the lengths left over on either side, and $h$ the height at entry. Provided the walk stays nonnegative in the window, Lemma~\ref{p273} gives the count
\eqn{
D(l_1,h)D(l_2,h+u),\qquad
 D(l,h)=\frac{h+1}{(l+h)/2+1}\binom l{(l+h)/2}.
}
Sum over $h$ of the allowed parity. In the range $n^{1/4}\le h\le n^{3/5}$, replacing $u$ by another value of the same parity and of size $O(\log n)$ changes the count by a factor that is uniformly $1+o(1)$, as is seen by taking ratios of factorials. The remaining contribution from smaller heights is $O(2^{l_1+l_2} n^{-9/4})$, and that from larger heights is bounded by a polynomial times $2^{l_1+l_2} e^{-c n^{1/5}}$. The range $\sqrt n\le h\le2\sqrt n$ alone contributes at least $c' 2^{l_1+l_2} n^{-3/2}$. Since the probabilities of all words sum to one, the claim follows. Conditional on the up- and down-steps, the internal data are independent and uniform.

The matrices $B,[Q_\Omega,T]$ are both neutral. Fix the exterior of the window. For sufficiently large height at entry, the intermediate states in the window automatically satisfy the Dyck condition. For smaller heights we bound the error by the density ratios above and Cauchy--Schwarz. The HS norm of the commutator restricted to the window is bounded by $C\sum_l(l+|\operatorname{supp}T|)e^{-\mu l}$, with no loss depending on the dimension of the window. Thus, writing $\tau_\Lambda$ for the physical normalized trace, we have
\eqn[4:B4]{
C_S(Z,D)=\tau_\Lambda(XQ)+o_k(1).
}
This also applies to finite linear combinations of tests at specified positions. The tests stay in the same window, and for the fixed norm bound the error is uniform over bounded test coefficients and all projections satisfying \eqref{eq:4:B2}.

\subhead{A finite-matrix estimate for inserting a projection between factors}

Suppose that $[A_i,R_i]=0$ and that the selected internal eigenvalues are simple in the full internal spectrum of each type. Retain both zero-mode states. In \gotoch{10}, the map $\mathcal U$ is a Lie transformation by local commutators truncated at fixed order. For $K(0)$ let the orthogonal projection onto the equal-energy part be $\Pi$, and let $\mathcal C$ denote two-sided compression to the selected space. Set
\eqn{
q=\mathcal C\Pi\mathcal U D.
}
Trace out the exterior of the central cell using the normalized trace on the selected space and denote the resulting central matrix by $q_{\rm cen}$. Write $\operatorname{Cov}_{S_A}$ for the covariance with respect to the normalized trace on the range of $S_A$.

\Needspace{9\baselineskip}
\begin{prop}[Test value in the central cell]\label{p42}
To apply \eqref{eq:4:B0} with exponent $2\rho$, where $\rho>2\log2$, choose $k$ sufficiently large. Assume the selection hypotheses above and \eqref{eq:4:B2}. For any test of the form \eqref{eq:1:C2} in a fixed window, write $X$ for the test and $Z=\mathcal B X$ for its image. Then
\eqn[4:B4']{
\tau_\Lambda(XQ)
 =\operatorname{Cov}_{S_A}(S_A Z S_A,S_A q_{\rm cen} S_A)
    +o_k(1)+O_{k,*}(|t|+e^{-\rho M_0}).
}
The error $o_k(1)$ is uniform in the same sense as in \eqref{eq:4:B4}. The constant in the second error term may depend on the cut point, the perturbation direction, and the order of the transformation. Both bounds hold uniformly over all boxes and candidates.
\end{prop}
\begin{proof} Trace out all cells except the central one using the normalized trace restricted by the respective projections $R_i$. Denote this map by $\psi$. For now leave the central cell unrestricted. With $A=A_0$ and $D_A=\psi(D)$ we have
\eqn{
[A,D_A]=\psi([K(0),D]),\qquad
  \psi\Pi=\Pi_A\psi .
}
Here $\Pi_A$ is the orthogonal projection onto the equal-energy part for $A$. The first identity follows by cyclicity, and the second because only matrix elements with zero energy difference on the exterior survive the trace over it.

Take $\rho>2\log2$. Applying $\psi$ to a term of length $j$ costs at most a factor $2^{j/2}$ in HS norm. The commutator on the left is traceless, so we may also project the right-hand side onto the traceless part at the center. This removes all terms disjoint from the central cell. For $[K(t),D]$, the remaining contribution is, by \eqref{eq:4:B0}, bounded by $O_{k,\rho}(e^{-\rho M_0})$. Here we use \eqref{eq:4:B0} at rate $2\rho$, for example. For $[K(0)-K(t),D]$, the local coefficients of the Hamiltonian difference are $O_*(|t|)$, so \eqref{eq:4:B0} gives a contribution $O_{k,*}(|t|)$. The subscript $*$ indicates that constants may depend on the chosen cut point, the perturbation direction, and, if needed, the order of the transformation. Using the smallest gap between distinct eigenvalues of the fixed single-cell matrix $A$ gives
\eqn{
\|D_A-\Pi_A D_A\|_2
       \le C_{k,*}\big(|t|+e^{-\rho M_0}\big).
}
We use no information on energy gaps in long boxes.

Next we compare $q_{\rm cen}$ with the compression of the projected matrix. Modulo the identity component, we have
\eqn{
\inf_{\alpha\in\mathbb C}\big\|q_{\rm cen}-R_0(\Pi_A D_A)R_0-\alpha R_0\big\|_{2,R_0}
           \le C_{k,*}|t|.
}
Indeed, the terms of $\mathcal U-1$ are of first or higher order in $t$. They extend the support of a term of length $j$ by at most a fixed amount, with losses in norm and number of terms bounded by a polynomial in $j$. The equal-energy projection is contractive and does not enlarge the support. For terms reaching the center, \eqref{eq:4:B0} together with the loss $2^{j/2}$ gives the inequality. The norm restricted by $R_0$ is normalized by the dimension of its range.

The matrix $\Pi_A D_A$ preserves the range of $S_A$ by simplicity of the selected eigenvalues and retention of both zero-mode states. Thus in $\tau_A(S_A Z\Pi_A D_A)$ we can insert immediately after $Z$ a second copy of $S_A$. We do not assume that such an insertion is valid for $D_A$ itself. Substituting the two norm estimates above into \eqref{eq:4:B4} gives \eqref{eq:4:B4'}. Removing the identity component leaves the covariance unchanged. When we use the physical Hamiltonian at the cut point itself as $Q$, we may take $\mathcal U=1$. Terms outside the central cell contribute only a scalar to $D_A$, so for the central matrix in \eqref{eq:4:B4'} we may use the selected part of $A$ itself.\end{proof}

\subhead{Size of the central zero-mode coefficient}

\begin{lem}[Coefficient of the zero-mode occupation]\label{p43}
In the setting of Proposition~\ref{p42} suppose that $Q$ is even. Assume that, modulo the identity, the central matrix $q_{\rm cen}$ differs from the sum of a purely internal matrix and $f_0(c^*c-1/2)$ by at most $\epsilon_0$ in the HS norm on the selected space. The internal matrix preserves internal parity, and $c$ is the zero mode of the central cell. Then
\eqn[4:B5]{
|f_0|\le C_0+C_{k,*}(|t|+e^{-\rho M_0}+\epsilon_0),
}
where $C_0$ is independent of $k$.
\end{lem}
\begin{proof} The squared norm of the protected vector belonging to the central cell is $L_c=2n+1+k$. At the central physical site $i$ let the annihilation operator for the unit protected mode be $d_i$, so that $\{d_i^*,c\}=1/\sqrt{L_c}$ and $\sqrt{L_c} c=\sum_y d_y$. On the tracks on either side we include in $d_y$ only the component belonging to the central cell, hence $\|d_y\|_{\rm op}\le1$. We first show that
\eqn[4:B6]{
\sqrt{L_c}\ \|\{d_i^*,[D_A,c]\}\|_2\le C_1.
}
The Jordan--Wigner strings of the two odd matrices have the same total parity factor to the left of the central cell, commuting with every exterior $R_j$. Hence performing the double operation on the whole box and then tracing out the exterior gives the same result as performing it on $D_A$ within the central cell. Indeed, by cyclicity in the exterior trace, the two parity factors on the left combine to give the identity. The same applies to the remainders at the two ends traced out at the outset.

The projection onto the prescribed word configurations commutes with the main modes at each physical site. Even on a track, $d_y$ becomes a linear combination of the two modes at one original site upon undoing the change of basis. Thus we can estimate \eqref{eq:4:B6} by taking each original physical term $Q_I$, forming $\{d_i^*,[Q_I,d_y]\}$, and only then restricting. Since $Q_I$ is even, the inner commutator vanishes for $y\notin I$, and the outer anticommutator vanishes for $i\notin I$. These are identities of finite CAR matrices including the preceding parity factors. When $i,y\in I$, the double operation has support in $I$ and norm at most $4\|Q_I\|_2$. For each $l=|I|$ the number of possible pairs $(I,y)$ is $O(l^2)$.

When $i\in I$ and $l\le n/4$, the marginal density on $I$ under the Dyck condition is bounded by a constant times that of the original product trace. Indeed, the lengths remaining on the two sides satisfy $l_1,l_2\ge n/4$. The reflection formula and the probability bound of Lemma~\ref{p273} give
\eqn{
2^{-l_j}D(l_j,h)\le C(h+1)n^{-3/2} e^{-c h^2/n}.
}
The sum over $h$ of the squares of the right-hand side is $O(n^{-3/2})$. Since the word on $I$ determines the height difference between the two sides, it suffices to apply Cauchy--Schwarz to the sum of products and divide by the probability of a Dyck word, which is $\asymp n^{-3/2}$. Here the exterior projections incur no loss. For $l>n/4$, even with the losses in \eqref{eq:4:B1} and from the fraction of selected labels, each term is bounded by $C e^{-\mu l/2}$. Since $k=o(n)$, we can also absorb the constant in \eqref{eq:4:B1} denoted by $C_k$. Summation over $l$ gives \eqref{eq:4:B6}.

Finally, the preceding argument bounded the error of replacing $D_A$ by $\Pi_A D_A$. Since $R_0$ commutes with $c,c^*$ and $\Pi_A D_A$, the compression of the double operation is
\eqn{
R_0\{d_i^*,[\Pi_A D_A,c]\}R_0
   =\{R_0 d_i^*R_0,[R_0(\Pi_A D_A)R_0,c]\}.
}
Replace the matrix in the inner commutator on the right by the assumed approximation. The internal part commutes with $c$, while the zero-mode part gives $-f_0 R_0/\sqrt{L_c}$. Multiply by $\sqrt{L_c}$ and use the fact that restriction by $R_0$ costs a factor at most $\sqrt2$ to obtain \eqref{eq:4:B5}. The approximation error carries a factor $\sqrt{L_c}$. Since we fix $k$ before choosing $t,M_0,\epsilon_0$, we can absorb this factor into $C_{k,*}$.\end{proof}

\subhead{Matrices that change the up-step number}

\begin{prop}[Testing the nonneutral components]\label{p44}
Fix $C,\mu,\eta>0$ and an integer $b\ge1$. Among the solutions of $[N,X]=-bX$, fix a matrix unit $X$ at a specified position. In any nonempty open subset of the coefficient domain, we can choose a point and a finite radius $R$ such that
\eqn{
 \mathcal A_R Q=0,\quad M_{\mu,\Lambda_R}(Q)\le C,\quad [N,Q]=-bQ
 \quad\Longrightarrow\quad |\tau_{\Lambda_R}(X^*Q)|<\eta.
}
For an increase in the up-step number, take adjoints.
\end{prop}
\begin{proof} Suppose to the contrary that at every point in some nonempty open set, for every sufficiently large radius there is a candidate attaining the lower bound $\eta$. Within this open set impose $\delta=\delta_k$ with $k$ arbitrarily large, and use the box $\Omega$ above. Arrange for the support of $X$ to lie near the midpoint of the central $2n$ sites.

Use the same input configuration as before. For the output, change only the conditions on the central $2n$ letters. Require the first letter to be $U$, the height of every prefix to be at least $-2b$, and the final height to be $-2b$. Each local term preserves both configuration spaces. Indeed, $UUD$ and $UDU$ both start with $U$, stay at or above their initial height, and end at the same height. A down-step letter immediately following a $U$ cannot be a strict record point. The same argument applies to the four-letter operations added in \gotoch{21}. In both configurations, the string $D_\beta W^k$ immediately after the central portion consists of consecutive record points, and the run $W^k$ on the left is immediately followed by an ordinary $U$. Thus the same cuts apply to both configurations, and exactly the same matrices act on the remaining cells and the two end remainders. Denote the two central matrices by $A_{\rm in}, A_{\rm out}$. Further cuts inside the output cause no problem.

In $H=H_*+\lambda N$ vary only $\lambda$ within the open set. The differences between the two central spectra vary with slope $-b$, so avoiding finitely many exceptional values gives a distance $g>0$ between the spectra. This choice is independent of $M_0$.

Take the rectangular block of $Q_\Omega$ from the input to the output, change the track basis, and take the normalized trace over all factors except the central cell. Denote the resulting matrix by $M$. Normalize the HS norm of a rectangular matrix by the input dimension. Dropping the projection on the output side allows us to use \eqref{eq:4:B1} unchanged. Applying the same operation to $E=[H_\Omega,Q_\Omega]$ eliminates the commutators with exterior terms by cyclicity. To contribute to the rectangular block, $E_I$ must meet the central $2n$ sites as well as the boundary of the physical box. Thus the same length estimate as in \eqref{eq:4:B0} gives
\eqn{
\|A_{\rm out}M-M A_{\rm in}\|_2\le C_{k,\rho}e^{-\rho M_0},
   \qquad
   \|M\|_2\le g^{-1} C_{k,\rho}e^{-\rho M_0}.
}
The second inequality follows by diagonalizing the two finite matrices separately.

Take the inner product of the central rectangular block of $X$ with $M$. Returning to the original physical order, we find that the contribution from $F=Q_I$ is
\eqn{
\frac{\operatorname{Tr}(P_{\rm in} X^* P_{\rm out}F P_{\rm in})}
            {\operatorname{Tr}P_{\rm in}}.
}
Here $P_{\rm in},P_{\rm out}$ are the respective configuration projections. If $F$ is disjoint from $X$, the contribution vanishes because $X$ changes the up-step number and the configuration projections are diagonal in the letter basis. As above we can restrict the terms meeting the test to a central window of width $O(\log n)$. Suppose the height at entry to the window exceeds twice its width. If the up-step number drops by $b$ within the window, the height thereafter is lower than the input height by $2b$, so the output conditions hold automatically. We use the density ratios proved above and Cauchy--Schwarz to bound the error from low heights and from returning to the product trace. We obtain
\eqn{
|\tau_\Lambda(X^*Q)|
     \le o_k(1)+\|X\|_{\rm op}\,g^{-1}C_{k,\rho}e^{-\rho M_0}.
}
To make the first term less than $\eta/2$, choose $k$ sufficiently large. Then fix $g$ and finally take $M_0$ sufficiently large but finite. This gives the desired contradiction.\end{proof}

%% file: proof/ch05.tex
\tech{5}{A double track with one protected mode}{The protected mode and the track}

\subhead{Local rules and cuts}

Let $0<t<1$ and put $a=\sqrt t$ and $b=\sqrt{1-t}$. The one-particle space of an ordinary site has an orthonormal basis consisting of an input $A$, an output $B$, and an auxiliary vertex $P$. A track site $W$ has only two components. At an ordinary site take the unit vector $(a,b,0)$, and at a $W$ site take $e=(1,0)^T$. Denote the concatenation of these vectors by $v$.

Let $R$ denote rotation through an angle $\theta$ in the plane, put $c=\cos\theta$, and choose a real parameter $\delta$. For each nearest-neighbor bond involving $W$, take the following off-diagonal block, with rows indexed by the left site and columns by the right site. Use the transpose in the reverse direction.
\eqn{
W\text{ and }W : -R,\qquad
 B\text{ and }W : -e^T (R-\delta I)/b,\qquad
 W\text{ and }A : -R e/a .
}
At every $W$ site put $2cI$, adding $-\delta I$ precisely when its left neighbor is an ordinary site. Add diagonal entries at the vertices $B,A$ adjacent to a track, with respective values $(c-\delta)/b^2,c/a^2$. For consecutive ordinary sites, couple the left $B$ and the right $A$ by adding
\eqn{
q\,|B/b-A/a\rangle\langle B/b-A/a|.
}
Within each ordinary site, put $d=A/a-B/b$ and add
\eqn[5:Z1]{
p|d\rangle\langle d|+X|P\rangle\langle P|
          +g(|P\rangle\langle d|+|d\rangle\langle P|).
}
The coefficients, including $p$, may depend on the letter type. We also allow the specialization in which the values are the same at all sites.

This matrix annihilates $v$. Indeed, each term within an ordinary site and each term between ordinary sites separately annihilates $v$. At the ordinary vertices adjacent to a track, use $e^TRe=c$, and on the track use $R+R^T=2cI$. Thus even when $W$ is mobile, a term moving letters commutes with the creation and annihilation operators of the protected mode if it carries each local vector to the corresponding vector after the move and otherwise acts only on the degrees of freedom orthogonal to it. This is where we need the local vectors to have equal length.

On a run of $k$ consecutive $W$ sites, number the one-particle amplitudes $j=1,\ldots,k$ from the left and change basis by multiplying each amplitude by $R^j$. The hopping within the track is then $-I$. Writing $s=\sqrt{1-2c\delta+\delta^2}$, we find that the two coupling directions at the ends are $(I-\delta R)e/s$ and $R^{k+1}e$, respectively, with inner product
\eqn{
c_k=\frac{\cos((k+1)\theta)-\delta\cos(k\theta)}{s}.
}
If $c_m=0$, the track of length $m$ separates the left and right sides exactly. The components of the transformed protected vector are $R^j e$. On the open segment belonging to the right interval their absolute values are $|\cos((m+1-j)\theta)|$, and on that belonging to the left interval they are $|\sin((m+1-j)\theta)|$. Thus for an interval with an open segment of length $m$ attached at each end, the combined contribution of the two segments to the squared norm of the protected vector is $m$.

From now on take $\theta/\pi$ irrational and set
\eqn{
\delta=\delta_m=\frac{\cos((m+1)\theta)}{\cos(m\theta)},\qquad m\ge2.
}
Every tail of the sequence $\delta_m=c-\sin\theta\tan(m\theta)$ is dense in the real line. With this choice $c_m=0$, and for $k\ne m$ we have $0<|c_k|<1$ with no upper bound on the length. Indeed,
\eqn{
\begin{aligned}
 \cos((k+1)\theta)-\delta_m\cos(k\theta)
   &=\frac{\sin\theta\sin((m-k)\theta)}{\cos(m\theta)},\\
 \sin((k+1)\theta)-\delta_m\sin(k\theta)
   &=\frac{\sin\theta\cos((k-m)\theta)}{\cos(m\theta)},
 \end{aligned}
}
and the second expression is nonzero for every $k$.

Consider an interval with an open segment of length $m$ at each end, all internal tracks of lengths different from $m$, and at least one ordinary site. Henceforth $v$ denotes the restriction of the vector to this interval.

\subhead{Cyclicity after removing the protected mode}

Remove only the auxiliary vertex $P$ of the first ordinary site and let $H$ be the resulting one-particle matrix. Denote the vector $d$ at the first ordinary site by $d_1$.

\begin{lem}[Cyclicity on the orthogonal complement of the protected mode]\label{p51}For every finite interval as above and generic parameter values, the kernel of $H$ is $\mathbb C v$ and $d_1$ is cyclic for $H|_{v^\perp}$. In other words, the span of $d_1,Hd_1,H^2d_1,\ldots$ is $v^\perp$. The parameters can be chosen generically for any finite collection of such intervals simultaneously.
\end{lem}
\begin{proof} To show that the expressions required to be nonzero do not vanish identically, we use a specialization in which all $p$ are equal, all $q$ are equal, and the remaining auxiliary vertices also share the same pair of values $X,g$. In any family containing these coefficients it suffices to exhibit a single nonvanishing minor for the finite-dimensional maximal rank condition.

Let $W_k$ have leftmost diagonal entry $2c-\delta$, all other diagonal entries $2c$, nearest-neighbor entries $-1$, and length $k$. Put
\eqn{
\begin{aligned}
 G_k^L(z)&=[(z-W_k)^{-1}]_{11},&
 G_k^R(z)&=[(z-W_k)^{-1}]_{kk},&
 F_k(z)&=[(z-W_k)^{-1}]_{1k},\\
 L_k^L(z)&=c-\delta+s^2G_k^L(z),&
 L_k^R(z)&=c+G_k^R(z).
 \end{aligned}
}
Away from the track eigenvalues we eliminate the track. More precisely, for a one-particle vector $x$ with normalized coordinates $u_B=x_B/b,u_A=x_A/a$, the eigenvalue equations for the track and its two terminals alone reduce to
\eqn[5:Z2]{
\begin{pmatrix} L_k^L-z(1-t)&s c_k F_k\\
                  s c_k F_k&L_k^R-zt
 \end{pmatrix}
 \binom{u_B}{u_A}=0.
}
For the left open segment with $A$ alone the corresponding expression is $L_m^R-zt$, and for the right open segment with $B$ alone it is $L_m^L-z(1-t)$.

The matrix $W_k$ is invertible at zero since $\det W_k=[\sin((k+1)\theta)-\delta\sin(k\theta)]/\sin\theta\ne0$. In particular,
\eqn{
L_k^L(0)=L_k^R(0)=-s c_k F_k(0)=
  \frac{\sin\theta[\cos((k+1)\theta)-\delta\cos(k\theta)]}
       {\sin((k+1)\theta)-\delta\sin(k\theta)}.
}
This follows from the three-term recurrence or the cofactor formula. The coefficient is nonzero for internal tracks, whereas $L_m^L(0)=L_m^R(0)=0$ on the two open end segments. At zero, eliminate also the auxiliary vertices with $X\ne0$. The remaining ordinary vertices then form a single path involving only nearest-neighbor differences in normalized coordinates. The edge coefficients are $L_k^R(0)$ for internal tracks, $q$ for direct edges, and $p$ or $p-g^2/X$ within sites. All are generically nonzero. Starting with the endpoint equation, we find successively that all nearest-neighbor differences vanish, so the only zero mode is $v$ up to scale.

We next show that generically no nonzero eigenvalue coincides with a track eigenvalue. Set $p=g=0$ to cut the internal bonds of the ordinary sites. The matrix splits into the left and right open segments with their terminals, the tracks of \eqref{eq:5:Z2} with both terminals, direct edges between ordinary sites, and isolated auxiliary vertices. Fix a nonzero real candidate $z$. For any track for which $z$ is not a track eigenvalue, the determinant in \eqref{eq:5:Z2} is quadratic in $t$ with leading coefficient $-z^2$, and the corresponding expression for an open segment is nonconstant and linear. If it is a track eigenvalue, contract the eigenvalue equation on each of the two tracks with the track eigenvector. Linear independence of the two coupling directions forces both terminal amplitudes to vanish. The terminal equations then force the remaining two coefficients to vanish as well. The same argument applies to a single open segment. The nonzero eigenvalue of a direct edge is $q/(t(1-t))$. We can thus avoid the finite set of all track eigenvalues by choosing generic $t,q,X$. Consequently, even in the original parameter family, coincidence with a track eigenvalue is not an identity.

Eliminating the auxiliary vertices gives the on-site coefficient $w(z)=p+g^2/(z-X)$. Generically, no eigenvalue of $H$ equals $X$ or $X-g^2/p$ either. Indeed, fix $p,g\ne0$ and let $X\to+\infty$. The large eigenvalues are $X+O(1/X)$, so they avoid the latter value. For the former, let $H_0$ be the matrix with the auxiliary vertices removed and $D$ the matrix whose columns couple to these vertices. Then $D^*(X-H_0)^{-1}D$ is positive definite, since the columns $g d$ have mutually disjoint supports and are linearly independent. The Schur complement shows that $X$ is not an eigenvalue.

Suppose that a nonzero eigenvector is orthogonal to $d_1$ and that its eigenvalue is also nonzero. The normalized coordinates at the first input and output agree, so the coupling $p$ between them has no effect. If both coordinates vanish, all amplitudes vanish by the tridiagonal equations on the ordinary vertices after elimination of the tracks and auxiliary vertices, since all off-diagonal entries along the path are nonzero. Thus, upon cutting the first internal bond, the matrix on the left open segment and the input and the remaining matrix on the right must have a common nonzero eigenvalue.

We show that this coincidence is nongeneric. For the right matrix use the same specialization $p=g=0$ as above. An eigenvalue $z\ne0$ on the left satisfies $zt=L_m^R(z)$. For it also to satisfy the condition for the right open segment, we need $L_m^R(z)+L_m^L(z)-z=0$, which has only finitely many nonzero roots. Coincidences with a direct edge between ordinary vertices or an isolated auxiliary vertex can be avoided by choosing $q,X$. Coincidence with an eigenvalue of an internal track with its terminals as in \eqref{eq:5:Z2} requires
\eqn[5:Z3]{
(L_k^R-L_m^R)(L_k^L+L_m^R-z)-s^2 c_k^2 F_k^2=0.
}
But $k\ne m$. Putting $r=\min(k,m)$, we have
\eqn{
G_k^R-G_m^R=\pm\delta z^{-2r}+O(z^{-2r-1}),\qquad
 F_k^2=z^{-2k}+O(z^{-2k-1}).
}
For the first formula, the diagonal entries at the $r$th vertex from the right differ by $\pm\delta$. The lowest-order difference comes from the walk that reaches this vertex, uses the diagonal term once, and retraces its steps. Since $\delta=\delta_m\ne0$, the coefficient of $z^{-2r+1}$ on the left-hand side of \eqref{eq:5:Z3} is nonzero. There are only finitely many nonzero candidates $z$, each determining $t=L_m^R(z)/z$ uniquely. We can already avoid the track eigenvalues by the preceding argument.

The matrix of the left open segment and its input has a simple zero eigenvalue for all parameters. The specialization just considered shows that the resultant of its characteristic polynomial divided by $z$ and the characteristic polynomial of the right matrix does not vanish identically. Thus nonzero eigenvalues do not coincide generically. We have shown that no eigenvector in $v^\perp$ is orthogonal to $d_1$. By self-adjointness, all eigenvalues on $v^\perp$ are simple and cyclicity follows.\end{proof}

Here $d_1$ is not a unit vector. When the boundary branching argument calls for a unit vector, put $e_0=d_1/\|d_1\|$ and multiply the coupling to the leaf by $\|d_1\|$. Since $d_1\perp v$, the spectral measure rooted at $d_1$ is unchanged by restriction to $v^\perp$.

%% file: proof/ch06.tex
\tech{6}{Recovering the spectral measure for a matrix with a uniform zero mode}{Spectral reconstruction}

\subhead{The matrix and hypotheses}

In the one-particle matrix $J$ each ordinary site has an input $A_i$ and an output $B_i$. Assume $a,b>0$ and $a^2+b^2=1$. Define the difference vector at each ordinary site by
\eqn{
d_i=A_i/a-B_i/b,
}
where $A_i,B_i$ are column vectors of an orthonormal basis. Include $p_i d_i d_i^*$ at this site. At any site other than the first we may introduce an auxiliary vertex $C_i$ and add
\eqn{
X_i C_i C_i^*+u_i(C_i d_i^*+d_i C_i^*)
}
with real coefficients. The first auxiliary vertex is omitted in this lemma.

For a direct connection between ordinary sites, we use
\eqn{
q (B_i/b-A_{i+1}/a)(B_i/b-A_{i+1}/a)^*,\qquad q\ne0
}
as the coupling. In the other case, the connection runs through a double track. For a single track of length $k$ write $W_k$ for its matrix. Put $c=\cos\theta$ and take diagonal entries $2c$ except for the first entry $2c-\delta$, with coupling $-1$ to each neighbor. In the rotated basis on each of the two tracks, let $c_k$ be the inner product of the unit vectors coupling to the entrance and exit of the pair. Thus
\eqn{
s=\sqrt{1-2c\delta+\delta^2},\qquad
 c_k=\frac{\cos((k+1)\theta)-\delta\cos(k\theta)}s .
}
The coefficient from the output $B_i$ is $-s/b$ and that to the next input $A_{i+1}$ is $-1/a$. Add $(c-\delta)/b^2,c/a^2$ to the diagonal entries of the respective ordinary vertices at these connections.

A single open track of length $m$ is attached at each end. Each is one of the tracks separated at $c_m=0$. For every internal length assume $c_k\ne0$ and $a^2\ne c_k^2$. Indeed, if $\theta/\pi$ is irrational and $\delta=\cos((m+1)\theta)/\cos(m\theta)$, then for $k\ne m$ we have $0<|c_k|<1$. We assume that no internal track has length $m$.

Each $p_i$ is determined by the ordinary site and sensor specifications. Assume that as a function of the parameters it distinguishes the ordinary site type and the immediately preceding sensor label. The coefficient $p_i$ is independent of $q$ and is not identically zero. The auxiliary vertex data $X_i,u_i^2$ are either known or fixed once the site and the preceding label have been identified. For example, we may add to $p_i$ a common additive parameter, a coefficient specific to the site type, and the product of the sensor expectation with a separate free coefficient. We only require distinct values of $p_i$ to be distinct as functions of the parameters. No site-by-site controls are needed.

\begin{lem}[Reconstruction from an endpoint]\label{p61}Under the above conditions, knowledge of
\eqn{
M(z)=d_1^*(z-J)^{-1}d_1
}
as a rational function of $z$ determines the sequence of ordinary sites, the track lengths, and every label of each $p_i$. Here the coefficients of the rational function are given as analytic germs in the free parameters, with $q$ retained as an independent variable. If $J$ has a known zero eigenvector orthogonal to $d_1$, restriction to its orthogonal complement gives the same $M$.
\end{lem}
\begin{proof}

By the response at $e$ we mean $e^*(z-J')^{-1}e$. Here $J'$ is the principal submatrix obtained by deleting the vertices identified so far, leaving the diagonal entries of all remaining vertices unchanged. For the track responses we use
\eqn{
\begin{gathered}
 P_k(z)=\det(z-W_k),\quad P_0=1,\qquad
 G^L_k=[(z-W_k)^{-1}]_{11},\\
 G^R_k=[(z-W_k)^{-1}]_{kk},\quad F_k=(-1)^{k-1}/P_k,
\end{gathered}
}
where $F_k$ is the entry from one end to the other.

\minor{The first ordinary site}

Write the squared norm of $d_1$ as $D=a^{-2}+b^{-2}$. For the connection to the right of $B_i$, write $r_i=q$ for a direct edge and $r_i=c-\delta$ for a track. The expansion of $M$ is
\eqn{
M(z)=\frac{D}{z}
       +\frac{p_1D^2+c/a^4+r_1/b^4}{z^2}
       +O(z^{-3}).
}
The coefficient of $q$ determines $r_1$, after which we recover $p_1$. The response of the matrix with $p_1d_1d_1^*$ removed is
\eqn{
\frac{M}{1+p_1M}
            =\frac{m_{A_1}}{a^2}+\frac{m_{B_1}}{b^2}.
}
This follows from the rank-one inverse formula and the fact that removal separates the two sides. The left response is known, with
\eqn{
m_{A_1}^{-1}
             =z-c/a^2-a^{-2}G^R_m .
}
Hence we recover the right response $m_{B_1}$. Here the internal term at $B_1$, namely $p_1/b^2$, has been removed.

\minor{To the right of the output}

In general, retain only the part from $B_i$ to the right and remove the internal term of that site. Write $m_{B_i}$ for the resulting response. The expansion
\eqn{
z-\frac1{m_{B_i}}=\frac{r_i}{b^2}+O(z^{-1})
}
identifies the type of connection. For a direct edge,
\eqn{
z-\frac1{m_{B_i}}-\frac{q}{b^2}
                    =\frac{q^2}{a^2b^2}m_{A_{i+1}}
}
immediately gives the rightward response from the input $A_{i+1}$.

For a track, define
\eqn{
R(z)=\frac{b^2}{s^2}
                \left(z-\frac1{m_{B_i}}-\frac{c-\delta}{b^2}\right)
}
and apply the Schur complement formula at the exit and entrance of the track to obtain
\eqn[6:1]{
R=G^L_k+\frac{c_k^2 F_k^2\,a^{-2} m_{A_{i+1}}}
                    {1-G^R_k a^{-2} m_{A_{i+1}}} .
}
At the right open end we have $R=G^L_m$.

When determining the length, we cannot vary the coupling to the track independently of its internal coefficients. Choose an integer $K$ larger than any possible track length in the finite intervals under comparison, including the open segments at both ends. For the finite track of length $K$ modified only at the left end, expand the response $G^L_K$ in powers of $z^{-1}$ to the required order. The coefficients are sums of weights of walks starting and ending at the left endpoint. Among the walks absent from a track of length $k<K$, the unique shortest one visits vertex $k+1$ and immediately retraces its path. It has length $2k$ and weight $1$. Consequently
\eqn{
G^L_k-G^L_K=-z^{-2k-1}+O(z^{-2k-2}).
}
The leading term of the fraction on the right of \eqref{eq:6:1} is $c_k^2 a^{-2}z^{-2k-1}$. Thus
\eqn{
R-G^L_K=
     (c_k^2/a^2-1)z^{-2k-1}+O(z^{-2k-2}).
}
The order of the first nonzero coefficient determines $k$. The argument also applies to an open end, with $k=m,c_m=0$. Otherwise $c_k F_k$ does not vanish identically, so we can solve \eqref{eq:6:1} for $m_{A_{i+1}}$.

\minor{Reconstruction from the next input}

For the left connection to input $A_i$ put $l_i=q$ in the direct case and $l_i=c$ in the track case. Thus $l_i$ is known. Eliminate the auxiliary vertex and set
\eqn{
w_i=p_i+\frac{u_i^2}{z-X_i}
}
with $w_i=p_i$ in the absence of an auxiliary vertex. Adjusting for the internal diagonal term at $B_i$ then gives
\eqn{
z-\frac1{m_{A_i}}=
 \frac{l_i+w_i}{a^2}
    +\frac{w_i^2}{a^2 b^2}
         \frac{m_{B_i}}{1-w_i m_{B_i}/b^2}.
}
Here $m_{B_i}$ is the response on the right with the internal term removed, as above. The constant term at infinity is $(l_i+p_i)/a^2$, which gives $p_i$ and its label. Thus $w_i$ is known, and since $w_i$ does not vanish identically, this equation gives $m_{B_i}$. Return to the procedure for the output. After exhausting the finitely many sites, we stop at the right open end with all the data recovered.\end{proof}

For two distinct specifications the difference of the responses is therefore not identically zero in the parameters. For any finite collection of specifications, all responses are distinct at a common generic parameter point, since it suffices to avoid the zero sets of finitely many nonzero analytic functions.

%% file: proof/ch07.tex
\tech{7}{Two boundary variables and linear independence in the one-particle spectrum}{One-particle independence}

We treat finitely many blocks simultaneously and state explicitly the assumptions on connectivity and marker lengths. The lemma proved here will be used in perturbation arguments for finite matrices.

\subhead{Sensors}

In a fixed word, place sensors on each run of consecutive $W$ symbols. Each $W$ site carries two independent sets of qubits, both governed by the following rule. On a run of length $k$, take the Jordan--Wigner ordering \textbf{from the right end} and denote the annihilation operators by $a_1,\ldots,a_k$. Then $a_1+a_1^*=X_1$ is a single-site operator at the right end. Let $T_k(h)$ be the Jacobi matrix with $1$ on both adjacent diagonals, $h$ in the first diagonal entry, and zeros elsewhere. Choose $m\ge3$ and fix one eigenvalue of $T_m(h)$, denoted by $\rho$. The sensor operators are
\eqn{
D_k(\epsilon)=d\Gamma(T_k(h)-\rho I)+\epsilon X_1,\qquad
 L_k=d_k^* d_k,\qquad
 d_k=(h-\rho)a_1+\mathbf{1}_{k\ge2}a_2.
}
The support of $L_k$ lies in at most the two rightmost sites. We control the ordinary site immediately to the right of a run of $W$ by means of $X_1,L_k$. These operators leave the left and right paths of the main register inside $W$ disconnected. The real coefficients $h,\rho$ are parameters chosen for this verification. The physical local rule need never read the length of a run.

First set $\epsilon=0$. Write $P_j(z)=U_j(z/2)$ in terms of the Chebyshev polynomials of the second kind, so that $P_0=1,P_1=z$. The eigenvalues of $T_k(h)$ are the branches of the inverse of
\eqn{
r_k(z)=P_k(z)/P_{k-1}(z)=h.
}
For $k\ge2$, the monodromy group of $r_k$ is the full symmetric group. Indeed, the recurrence gives
\eqn{
(z^2-4)r'_k=(2k+1)zr_k-2(k+1)-2k r_k^2.
}
All poles, including infinity, are simple, and $r_k=z-P_{k-2}/P_{k-1}$. The ratio $P_{k-2}/P_{k-1}$ is the endpoint diagonal entry of the resolvent for the zero-diagonal chain of length $k-1$, namely the matrix $(zI-T_{k-1}(0))^{-1}$. Its simple real poles therefore all have positive residues. Thus $r'_k>0$ on the real axis away from the poles. A critical value $h$ is nonzero, and the preceding identity determines the critical point $z$ uniquely from $h$. Differentiation gives $(z^2-4)r''_k=(2k+1)h\ne0$ at a critical point. Thus the $2k-2$ branch values are distinct, and small loops around them give transpositions. By Lemma~\ref{p281}, these generate $S_k$.

Distinct lengths $k,m$ give different numbers of branch values. Lemma~\ref{p282} therefore shows that the joint monodromy group of the two rational functions is a direct product. In particular, for $k\ne m$ and generic real $h$, we have $\rho\notin\operatorname{spec}T_k(h)$.

Denote the eigenvalues of $T_k(h)$ by $\nu_i$ and the normalized eigenvectors by $u_i$. Write $p_i=|u_i(1)|^2=\partial_h\nu_i>0$. If $k=m$, omit the index for which $\nu_*=\rho$. For the remaining one-particle modes, all subset sums in each of the following two lists are distinct for generic $h$.
\eqn[7:S1]{
\nu_i-\rho,\qquad f_i=(\nu_i-\rho)^2p_i.
}
Indeed, we can fix $\rho$ and permute the remaining indices arbitrarily. The entries of the first list are pairwise distinct, and those of the second are pairwise distinct as functions. To see the latter, continue analytically to a branch point where two branches coalesce. The derivatives of these two branches have nonzero inverse square root terms of opposite sign there, and we can choose $\rho$ on a branch whose value differs from the common value of those two. When $k\ne m$, use the direct product property and reselect the branch of $\rho$ if necessary. Since $m\ge3$, a single simple branch point cannot bring all branches to the same value. Thus the two $f_i$ differ. Subtracting a constant-coefficient relation from its transform under a transposition shows that all coefficients are equal. The sum of all the $f_i$ is positive on the real axis, and the sum $h-k\rho$ of the first list does not vanish identically either. This proves \eqref{eq:7:S1}. For a list with just one entry, it suffices that the entry be nonzero.

As $\epsilon\downarrow0$, for $k\ne m$ the eigenstates converge to the corresponding occupation configurations, and
\eqn{
\langle X_1\rangle\longrightarrow0,\qquad
 \langle L_k\rangle\longrightarrow\sum_{i\text{ occupied}} f_i .
}
For $k=m$ the zero mode gives a twofold degeneracy for each occupation configuration of the nonzero modes. On this two-dimensional space the off-diagonal entries of $X_1$ have absolute value $\sqrt{p_*}$. Thus every pair splits, and
\eqn{
\langle X_1\rangle\longrightarrow\pm\sqrt{p_*},\qquad
 \langle L_m\rangle\longrightarrow\sum_{i\ne *,\ i\text{ occupied}} f_i .
}
The zero mode makes no contribution to the last expression. Hence for sufficiently small positive $\epsilon$ each individual sensor interval has simple spectrum.

Introduce a large energy scale $M$ multiplying the sum of the $D$ terms and, at fixed $\epsilon$, first take $M\to\infty$. Even if permutations of distinct intervals give rise to degeneracies, assume that each control term acts on just one set of sensors in one interval. Then compression to a fixed total sensor energy retains only the diagonal expectation on that interval. Indeed, the matrix element vanishes unless the states on all other intervals agree, and within a single interval we can use simplicity. Thus the compression is a direct sum over occupation labels. By the large-coefficient limit in Lemma~\ref{p265}, the $O(1)$ corrections in each high-energy eigenvalue cluster are the eigenvalues of this compression. This argument verifies any finite collection of \textbf{nonvanishing conditions} for sufficiently large finite $M$. Equalities in the limit need not persist at finite $M$.

\subhead{Branching of the one-particle eigenvalues}

Suppose each block begins on the left with a run of length $m$ of the symbol $W$, followed on the right by the first ordinary vertex. In this section all other sensor intervals are assumed to have lengths different from $m$. Using $X_1$ from the two sets of sensors, we independently control the diagonal term at a leaf attached to the first vertex and the coupling to this leaf. Since $\sqrt{p_*}$ is nonzero, we absorb it by rescaling the control coefficients. After taking $\epsilon\downarrow0$, the conditional one-particle matrix is
\eqn[7:S2]{
J_a=\begin{pmatrix}
 X+\sigma u &(B+\tau v)e^*\\
 (B+\tau v)e&A_{w,s}
 \end{pmatrix},\qquad a=(w,s,\sigma,\tau),\quad \sigma,\tau\in\{1,-1\}.
}
Here $w$ denotes the word, and $s$ specifies the occupations of the nonzero one-particle modes of each sensor in the two sets. The label $s$ includes the occupations of the nonzero modes in the interval of length $m$. We record separately the two signs $\sigma,\tau\in\{1,-1\}$ arising from the zero modes of that interval. The nonzero vector $e$ gives the difference at the first ordinary site. The data $A_{w,s},X,B$ are independent of $u,v$, and $X,B$ are common to all labels. We require \textbf{$B\ne0$}. In \gotoch{2}, \eqref{eq:2:P2}, taking $e=d$ gives $B=g$, and we may choose this free coefficient to be nonzero. We use the expectation values of $L_k$ to distinguish the data at ordinary vertices and make the following assumptions.

\begin{enumerate}

\item The vector $e$ is cyclic for $A_{w,s}$.

\item Distinct pairs $(w,s)$ have distinct rooted spectral measures.

\item There is a common real parameter that leaves $X$ fixed and strictly increases the trace of $A$. For example, this holds if, using all the difference vectors $d_i$ at ordinary sites, we add $s\sum_i d_i d_i^*$. Each $d_i$ is orthogonal to the protected mode, so the trace also increases on its orthogonal complement.

\end{enumerate}

We assume these conditions hold simultaneously for the finite collection under consideration at generic values of the real parameters.

\begin{lem}[Linear relations among one-particle eigenvalues]\label{p71}Under \eqref{eq:7:S2} and the above assumptions, in any constant-coefficient linear relation among the one-particle eigenvalues of the matrices $J_a$, denoted by $\lambda_{a,j}$, the coefficients for each $a$ are independent of $j$. The relation may include additional terms that return to their original germs along every loop in the $u$-plane avoiding all branch values and finitely many additional points. Examples include terms independent of $u$.
\end{lem}
\begin{proof} For fixed $a$, write the rooted spectral measure of $A_{w,s}$ as $\sum_i p_i\delta_{\nu_i}$. Cyclicity implies simplicity of the eigenvalues and $p_i>0$. Set $b=B+\tau v$. The one-particle eigenvalues are given by the inverse branches of
\eqn{
X+\sigma u=F_b(z)=z-b^2\sum_i\frac{p_i}{z-\nu_i}.
}
For small real $b\ne0$, the critical points and branch values are, respectively,
\eqn{
z=\nu_i\pm i b\sqrt{p_i}+O(b^2),\qquad
 F_b(z)=\nu_i\pm 2i b\sqrt{p_i}+O(b^2).
}
This follows by substituting into $F'_b=0$ the expression $z=\nu_i+b t$. These are all the critical points, with distinct simple branch values. Thus, for generic $v$ and each $a$, the monodromy group in $u$ is $S_{N_a}$, where $N_a=\dim J_a$.

Consider whether the branch value sets for two labels $a$ can coincide identically. If the signs $\tau$ differ, let $v\to-\tau B$ along the real axis. One set approaches the real axis, while the other coupling approaches $2B\ne0$. In the latter case all critical values are nonreal. Indeed, $F_b'>0$ on the real axis, and each of the upper and lower half-planes maps into itself, so no nonreal point can have a real value. The sets therefore differ. If the signs $\tau$ agree and the signs $\sigma$ differ, the same weak-coupling limit forces the two spectra of $A$ to agree upon reflection about $X$. Under the shift in assumption 3 the sum of the two traces changes, while $X$ remains fixed. Finally, if both signs agree, comparison through first order gives equality of the rooted measures. By assumption 2 the labels coincide. This argument allows us to choose generic values simultaneously for any fixed finite collection.

For a fixed label $a$ the branch value set thus differs from that of every other label. By Lemma~\ref{p282}, all coefficients for $a$ in the linear relation are equal.\end{proof}

\lead{Checking the assumptions}The hypothesis $B\ne0$, used in the proof in the form $2B\ne0$, does not follow from conditions 1--3 alone. Indeed, take a single pair $(w,s)$ with $A_{w,s}=[t]$, $e=1$, $X=0$, and $B=0$. Condition 1 holds in dimension one, condition 2 is vacuous, and condition 3 holds with $t$. For the same $\sigma$, the two matrices with $\tau=\pm1$ are conjugate by $\operatorname{diag}(1,-1)$, so the difference between corresponding eigenvalues vanishes identically. This gives a relation whose coefficients within each label are not constant. The condition on the fixed coefficient $B$ rules out this exception.

\subhead{Application at interior cuts}

When a maximal run of length exactly $m$ of the symbol $W$ occurs in the interior, we apply the lemma to each interval obtained by cutting the double track. Each interval is controlled only at its left end by a single set of sensors of length $m$. If identical labels occur on different intervals, we sum their coefficients in the linear relation for each such label. The distinction between an unsplit label of full length and those of shorter intervals will be treated in the lemma on simultaneous permutations of many states.

%% file: proof/ch08.tex
\tech{8}{Large permutation groups for words admitting interior cuts}{Permutations of eigenvalues}

\subhead{A lemma on the number of distinct roots}

We describe how to label eigenvalues simultaneously in a family of finite matrices allowing persistent degeneracies. The criterion uses power sums of the roots and applies even when the discriminant vanishes identically.

Let the entries of finitely many square matrices $A_c(x)$ be rational functions of the complex variables $x$, and exclude points at which a denominator vanishes. Set $A=\bigoplus_c A_c$, and let $D$ be the maximum number of \textbf{distinct} eigenvalues of $A$. Using the ordinary trace, put
\eqn{
\Delta_s(A)=\det\left(\operatorname{Tr} A^{i+j}\right)_{0\le i,j<s},
 \qquad 1\le s\le\dim A.
}
If at some point the distinct roots are $\lambda_1,\ldots,\lambda_r$ with total algebraic multiplicities $b_1,\ldots,b_r$, the matrix in the determinant is
\eqn{
V\operatorname{diag}(b_1,\ldots,b_r)V^{\mathsf T},
 \qquad V_{ij}=\lambda_j^i\quad(0\le i<s).
}
The power trace formula holds since a complex matrix can be put in upper triangular form by successively choosing an eigenvector and passing to the quotient. For $s>r$ the matrix is rank deficient, and for $s=r$ the matrix $V$ is invertible. Indeed, a polynomial of degree less than $r$ with $r$ distinct roots vanishes identically. Hence $D$ is determined by requiring that $\Delta_s$ be nonzero as a rational function for the largest possible $s$, and $\Delta_D\ne0$ is equivalent to having exactly $D$ distinct roots. We call such points regular for the purposes of this lemma. Clearing denominators and multiplying by all the excluded denominators, we express regularity as the nonvanishing of a single nonzero polynomial.

Enclose the roots at a regular point in small pairwise disjoint disks. By continuity of roots (Lemma~\ref{p263}), at all sufficiently nearby points the total number of roots of each $A_c$ in each disk, counted with multiplicities, is preserved. By maximality of $D$ each disk contains just one distinct value. Its multiplicity in each $c$, possibly zero, is therefore locally constant. A value of total multiplicity $b$ is a simple root of $\partial_E^{b-1}\det(EI-A)$ and hence locally analytic by Theorem~\ref{p261}.

On the complex line joining two regular points the above polynomial is not identically zero, so only finitely many points need to be bypassed. Thus between any two regular points all roots admit simultaneous analytic continuation. Divide the path into finitely many short segments and continue the root in the same disk on overlapping neighborhoods. Each root retains its multiplicity in each $c$. Traversing the same path in reverse restores the original labeling. We make no assumption that different paths give the same labeling.

In particular, for a one-variable matrix family the exceptional set is finite when $D$ is computed for that family itself. Moreover, suppose only certain specified branches are known to be simple along a path in a special subfamily. We can perturb the path slightly to pass entirely through regular points of the full parameter space while preserving the continuation of the specified branches. Indeed, choose a polygonal path through finitely many neighborhoods admitting disks that isolate the simple roots. Move each junction to a regular point in the overlap and make small detours around the finitely many exceptional points on each segment. For a loop move both endpoints to the same point. At each junction it suffices to keep the chosen root in the intersection of the disks on either side.

\subhead{Hypotheses on crossings}

In a frozen finite cell, introduce a small test parameter $\eta$ and consider
\eqn{
A(h,\eta)=A_0+h T+\eta V.
}
The matrix is self-adjoint for real parameters, and $[A_0,T]=0$. Denote the eigenvalues of $A_0$ and the corresponding tag counts by $e_i,t_i$. We may treat finitely many cells simultaneously. In the chosen cell take $g\ge5$ distinct basis states and denote their set by $G$. Impose the following three conditions.

\begin{enumerate}

\item For $i\in G$ the line $e_i+h t_i$ coincides identically with no other line. Other lines may coincide identically with one another.

\item Choose edges between $i,j\in G$ satisfying $t_i-t_j=1$ and $V_{ij}\ne0$ so that $G$ is connected. At the crossing $h_0=e_j-e_i$ for each such edge, the only intersection involving a line of $G$ is that of these two lines. The remaining lines may intersect one another.

\item The total number of states outside $G$ satisfies $b<g$. For several cells one may instead assume $g!/2>\prod_c b_c!$, where $b_c$ counts the states in each cell outside $G$.

\end{enumerate}

\begin{lem}[Permutations induced by crossings]\label{p81}For sufficiently small real $\eta\ne0$, loops in the complex variable $h$ can realize any even permutation of $G$ while fixing every eigenvalue outside $G$. Even if persistent degeneracies occur outside $G$, the same assertion holds for the action on the germs of distinct eigenvalues.
\end{lem}
\begin{proof} Choose a base point away from all intersections of nonidentical lines. At $\eta=0$ choose a path to the crossing for each edge avoiding all other points of this finite set. In a small disk around the crossing, the two levels in question are separated from the remaining levels, and each other level in $G$ is also isolated from all others. The part of the path outside the disk is compact, so each level in $G$ is uniformly separated from the rest there. Thus for small $\eta$, Lemma~\ref{p265} gives analytic one-dimensional spectral projections along the path for each level in $G$ and an analytic two-dimensional spectral projection in the disk for the pair in question.

At the crossing for each edge we have $t_i-t_j=1$ and $V_{ij}\ne0$, so Lemma~\ref{p266} gives two simple branch points. A small loop about one of them acts on $G$ by the transposition $(i\,j)$. Apply the lemma on the number of distinct roots at the beginning of this section to this one-variable family in $h$. Despite possible persistent multiplicities there are only finitely many exceptional points, so we can slightly perturb the path to avoid singularities of the other levels. The small loop may induce some permutation outside $G$ as well.

The graph of the transpositions obtained from the edges is connected. The number of distinct outside germs is bounded by the number of outside states, and either of the assumed counting conditions implies $g!>\prod_c b_c!$. Lemma~\ref{p283} now applies.\end{proof}

\begin{cor}[Linear relations and matrix elements]\label{p82}Under the hypotheses of Lemma~\ref{p81}, if a constant-coefficient linear relation among eigenvalues holds identically in finitely many parameters, then all its coefficients within $G$ are equal. Moreover, let a matrix $B$ admit single-valued holomorphic continuation along the loops. If for some two distinct states in $G$ the matrix element of $B$ between them is nonzero, then the matrix element between any two distinct states in this set is generically nonzero.
\end{cor}
\begin{proof} Terms from outside $G$ remain fixed along the loops of Lemma~\ref{p81}, so the first assertion follows from the second part of Lemma~\ref{p283}. For the second assertion use the eigenprojections $P_i,P_j$ to form $P_i B P_j$. Even permutations carry the pair to any ordered pair of distinct states, and continuation is invertible, so it takes nonzero germs to nonzero germs.\end{proof}

\subhead{Application to many cells}

List the distinct lengths in decreasing order. Treat identical cells of the same length as a single factor, incorporating their copy numbers into the integer coefficients of the eigenvalues. For each length assume the preceding lemma holds for the corresponding cell together with all shorter cells. Suppose two product states have identically equal energies. At each length the first product state uses only labels in $G$ and leaves at least one label of $G$ unused. Suppose the second product state has the same number of cells of each length.

At the greatest length, the difference between the first and second counts is constant on $G$. Because some label is unused in the first state, the constant is nonpositive. The sum of all count differences is zero, and the differences outside $G$ are nonpositive, so the constant is zero. Thus the second state also uses no labels outside $G$, and all counts agree. Removing this length and proceeding by induction gives agreement of counts at every length. Since we check a fixed finite number of copies, we can generically exclude any additional coincidences that do not hold identically.

\subhead{Connectivity and counting of words}

Consider Dyck words of length $2n$ in which some down-steps are marked $W$, and exclude words with $m$ or more consecutive occurrences of $W$. Under the uniform distribution including auxiliary tags, suppose that the conditional probability of marking a given down-step $W$ is $p<1$ and that the choices are independent given the word. The excluded fraction is at most $2n p^m$. In our model we obtain the stronger bound $C n^{5/2}4^{-m}$ by first computing with a sequence of independent physical letters. Restriction to Dyck words costs a factor of at most $C n^{3/2}$.

Allow the exchanges $UUD\leftrightarrow UDU$ and allow a down-step immediately following $U$ to be changed to an ordinary down-step. Choose the leftmost $W$. The height just before it is positive. Repeatedly apply $UUD\to UDU$ within the preceding prefix until no such move is possible. Since the height is positive, the prefix now ends in $U$. Indeed, if it ended in $D$ at termination, there could be no earlier $UU$, so the number of $U$ could not exceed the number of $D$. The prefix contains no $W$, hence no new long run can arise. Now replace the chosen $W$ by an ordinary down-step. Repeat to remove all occurrences of $W$ and then use the ordinary exchanges to reach the alternating word. Thus, in combination with the auxiliary tag moves, the same alternating word as in the unrestricted case suffices to check connectivity among the chosen words.

\subhead{Verification for the double track with a protected mode}

Here we exclude the vacuum and the fully occupied state from the large set. We do not use a uniform chemical potential shift on all modes of the main register. We take the main register to be the Fock space with one protected mode removed and use connectivity at fixed parity.

\minor{Long tracks and the cyclic subspace}

Choose the angle $\theta$ so that $\theta/\pi$ is irrational and set $\delta=\cos((m+1)\theta)/\cos(m\theta)$. Take the input-output differences $d_i=A_i/a-B_i/b$ at ordinary sites and the auxiliary vertices $P_i$ according to the rules for the double track with a protected mode. For a track segment of length $k$ the inner product of the coupling directions at the two ends is
\eqn{
c_k=\frac{\cos((k+1)\theta)-\delta\cos(k\theta)}
                         {\sqrt{1-2\delta\cos\theta+\delta^2}}.
}
Hence $c_m=0$, and for all $k\ne m$ we have $0<|c_k|<1$. Choose $a^2$ so that for every $k$ under consideration we have $a^2\ne c_k^2$. Attach open segments of length $m$ at the left and right ends of each cell. Fix both the first and last letters of the cell to be ordinary sites, so the special runs at the two ends cannot merge with internal runs.

For every frozen word split the one-particle matrix at each maximal run of length exactly $m$ of the symbol $W$. The two paths of this run become independent open segments on either side. Each interval contains at least one ordinary site, since there is always an ordinary site between two maximal runs. Each interval has an open segment of length $m$ at each end. All runs in the interval with length different from $m$, including those longer than $m$, are ordinary double tracks. We use the limit in which only runs of length $m$ have nonzero diagonal expectations of $X_1$ in the two sets of sensors. This follows because the sensor lemma holds also for $k>m$. The operators $X_1,L_k$ control the \textbf{ordinary site} immediately following the run, whether an up-step or a down-step. In each interval the control variables $u,v$ occur at just one leaf, that of the first ordinary site.

Let $A$ denote the matrix with the controlled leaf removed and $d$ the first difference vector. On each interval apply cyclicity on the orthogonal complement of the protected mode and reconstruction of the measure. In the span of the interval protected modes after splitting, the modes orthogonal to the protected mode of the original cell have zero energy independent of the control variables. The same one-particle matrix may occur several times in the direct sum.

We choose words whose internal runs all have length less than $m$. The measure of a chosen word cannot agree with that of any one interval of a word in the same cell containing a long run. Indeed, any long run in the reconstructed interior immediately distinguishes the measures. For an interval shortened by a cut, the number of reconstructed ordinary sites plus the sum of the intervening lengths is different. Even for distinct cells of the same interior physical length, we can distinguish them by ensuring that data such as the fixed type of the last ordinary site can be recovered.

In the branching argument, to distinguish two labels with different signs $\sigma$, we use a shift on the ordinary sites in place of a common shift of all vertices. To each ordinary-site coefficient $p_i$ add the same constant $s$. Then $A$ becomes $A+s\sum_i d_id_i^*$ and the diagonal entry $X$ of the leaf remains unchanged. The sum of the poles visible in $M$ increases strictly on a small interval about a generic point. Indeed, by the lemma at the beginning of this section the number of distinct eigenvalues and their multiplicities are locally constant away from the exceptional set. The same holds for the visibility of each pole. Each eigenprojection is analytic on a small ball about a real point, so the squared length of the projection of the specified vector either vanishes identically or has a zero set with empty interior. On the eigenspace of a visible eigenvalue the trace of $\sum_i d_id_i^*$ is positive even from the first term alone. The derivative of an eigenvalue of constant multiplicity is this trace divided by the multiplicity and hence is positive. Thus the combined sets of visible poles cannot remain identically invariant under reflection about $X$.

Consequently the branch value set of a chosen label differs from that of every other label, and we may apply the averaging argument of Lemma~\ref{p282}. Among the remaining labels we allow coincident branch values and degeneracies. Modes invisible to the leaf and extra zero modes after splitting are single-valued in the control variables. Thus, for each chosen label, any constant-coefficient linear relation among one-particle eigenvalues, even one involving all the other eigenvalues, has equal coefficients on the one-particle eigenvalues of that label. We refer to this property as \phantomsection\label{conditionFtwo}(F2). Here we assume that reconstruction from the measure identifies the ordinary site types and all frozen labels of the chosen word. For instance, if we place additional static tags on $W$ sites besides the sensors, this assumption fails if the track is entirely insensitive to those tags.

\minor{Separation of crossings after excluding the two extreme occupations}

For a chosen label $a$, denote by $N_a$ the number of main register modes after removing the protected mode. Of the occupation states, only those satisfying
\eqn{
1\le |S|\le N_a-1
}
are included in $G$. We make no further use of the freedom to vary the chemical potential of the entire main register of a cell. For each chosen $a$, in the compression limit with the word frozen, the energy is
\eqn{
e_{a,S}=C_a+\sum_{j\in S}\lambda_{a,j}.
}
By \hyperref[conditionFtwo]{(F2)}, every state in $G$ generically has energy distinct from that of every other state. Even within one label, two occupation indicators can have constant difference only if they coincide or if one represents the vacuum and the other full occupation.

Suppose that at a crossing with $t_i-t_j=1$ between two states $i,j\in G$, two other states $k,l$ cross. Here $k$ lies in $G$ and $l$ may lie outside. If the tag count difference $r=t_k-t_l$ vanishes, this contradicts the simplicity just proved. Exchanging the order so that $r>0$, consider
\eqn{
r(e_i-e_j)=e_k-e_l.
}
The states $i,j$ have distinct labels, both with nonconstant occupation indicators. Thus by \hyperref[conditionFtwo]{(F2)} both labels must also appear on the right. Neither representation occurs in any one-particle component of a word containing a long track. Hence $k,l$ both have the corresponding unsplit labels, and by the ordering of the tag counts, $k$ has the label of $i$ and $l$ that of $j$. Thus $r=1$, and constancy of the differences of occupation indicators gives $i=k,j=l$. This also excludes crossings that move chosen states of the opposite parity.

We may use this separation when returning from the two sensor limits to finite parameter values. Each of the finitely many differences required for separation has a nonzero limit even if multiplicities of the remaining states change. Continuity of the eigenvalues therefore suffices. For the large sensor coefficient $M$, if the coefficient of $M$ in a difference is nonzero, that term gives separation. Otherwise we use the nonvanishing of the difference in the compression. The simple eigenprojections of the chosen states are likewise continuous.

\minor{Connectivity of the chosen states}

We verify connectivity when the following local terms can be chosen for the test. Suppose changing the binary tag on the first up-step changes the one-particle matrix of the main register by $\delta dd^*$ with $\delta\ne0$. If $d$ is cyclic on the orthogonal complement of the protected mode for the matrix with the leaf removed, it remains cyclic generically when we restore the leaf. Indeed, if an eigenvector orthogonal to $d$ has zero amplitude at the leaf, it contradicts the original cyclicity. If the amplitude is nonzero, the eigenvalue equals the leaf energy $x$, and at a generic point where $x$ is not an eigenvalue of the original matrix we must have $M(x)=0$. We can avoid this condition since $x$ varies independently with a control variable.

Write the matrices before and after the change as $J,J'=J+\delta dd^*$. If $d$ is cyclic for $J$, an eigenvector of $J'$ orthogonal to $d$ would also be an eigenvector of $J$, a contradiction. For the two eigenbases we have
\eqn{
(\lambda'_j-\lambda_i)\langle u_i,u'_j\rangle
       =\delta\langle u_i,d\rangle\langle d,u'_j\rangle\ne0.
}
Hence the two spectra are disjoint, and the overlap matrix is a Cauchy matrix up to nonzero row and column factors. Choose any $s$ rows and $s$ columns. A column relation would force $\sum_j a_j/(\lambda'_j-z)$ to vanish at the chosen $s$ points $\lambda_i$. Clearing denominators gives a polynomial of degree at most $s-1$, so it vanishes identically. Substitution of each $\lambda'_j$ yields $a_j=0$. Thus every square minor is nonzero. As exterior product overlaps are precisely these minors, a term flipping only the tag connects all states of a given occupation number through the two values of the tag.

We also allow the tag flip to be accompanied by pair creation in $d$ and the leaf $P$, or by its adjoint. These two linearly independent one-particle vectors are orthogonal to the protected mode. The matrix from occupation number $r$ to $r+2$ is nonzero if $r\le N_a-2$. Whenever both occupation numbers lie in the chosen range we thus obtain at least one edge. Consequently all chosen occupation numbers are connected within each parity.

To connect different labels it suffices that the local rewriting matrix have rank at least $5$ in each parity of the main register. Indeed, deleting at most two states each from the input and output, the vacuum and the fully occupied state, lowers the rank by at most four in total. For sufficiently long cells this holds if the local term preserves the protected mode, acts as the identity outside a bounded number of sites, and has a nonzero sensor matrix element. Indeed, outside the local term we can freely occupy the modes of the main register orthogonal to the protected vector. Even at fixed parity their dimension grows exponentially in the number of remaining modes. This argument also applies when the local rewrite changes the number of local Fock spaces, provided we use the same external modes.

When determining the group generated for each of the two parities, the small loops fix all chosen states of the opposite parity. Thus for $b$ in assumption 3 we need count only the \textbf{remaining} states of both parities combined. The same applies when treating distinct cells simultaneously if the above separation verifies that the crossings fix all chosen states of the other cells.

%% file: proof/ch09.tex
\tech{9}{A two-point comparison to prescribe a single integer resonance}{Selecting an integer resonance}

\subhead{Hypotheses on the internal eigenvalues}

Fix the cut conditions, cell sizes, protected vectors, and related data. Write the internal Hamiltonian of a closed cell as a matrix homogeneous of degree one in finitely many real coefficients $x=(x_1,\ldots,x_d)$,
\eqn{
A_c(x)=\sum_j x_j A_{c,j}.
}
Here $c$ specifies the type and internal parity. Include the fixed track terms as one term multiplied by a common real coefficient. To restore the original coefficient to 1, divide the entire matrix by that coefficient at the end. The geometric parameters of the track can remain fixed throughout.

List all internal eigenvalues with multiplicity in a vector $E$. Near a generic real point, use a real-analytic labeling of the simple eigenvalues. Assume that for each $c$ there is a large set $G_c$ such that, whenever a constant-coefficient linear relation among eigenvalues holds identically as a relation of analytic functions, all coefficients within each $G_c$ are equal. For a persistently multiple eigenvalue, repeat the same function according to its multiplicity. Omit at least one label from each $G_c$ and select the remaining labels.

For type $A$ and even internal parity, delete one label from the set $G$ to obtain $I$, and put $g=|G|$. Henceforth we may take all of $I$ to be selected. Use the real vector space
\eqn{
W_{\mathbb R}=\{w\in\mathbb R^I:\ \sum_{i\in I} w_i=0\}
}
and extend the coefficients by zero to all other indices. Write $W$ for its complexification. Assume $g\ge5$ and suppose the matrix family contains three independent diagonal Hamiltonians counting tags. Assume that for any complex linear combination with coefficients not all zero, the block of type $A$ and even internal parity has no eigenvalue of multiplicity $g-1$ or greater. We verify this condition in the next subsection.

\Needspace{6\baselineskip}
\begin{prop}[Simultaneous choice of an integer direction and a resonance point]\label{p91}
Under these hypotheses, every nonempty real open set contains a generic point $x_0$ with the following property. Suppose $0\ne w\in W_{\mathbb R}$ satisfies
\eqn[9:B1]{
w\cdot E(x_0)=0,\qquad
           w\cdot dE(x_0)\ne0.
}
Call an integer vector primitive if its entries have greatest common divisor $1$. Then there is a sequence of pairs consisting of a primitive integer vector $m\in W_{\mathbb R}$ and a real point $x_*$ such that
\eqn[9:B2]{
\begin{gathered}
   \|m\|\ \text{can be arbitrarily large},\qquad
   m/\|m\|\longrightarrow w/\|w\|,\qquad x_*\longrightarrow x_0,\\
   m\cdot E(x_*)=0,\qquad m\cdot dE(x_*)\ne0.                      
 \end{gathered}
}
Moreover, for each pair in the sequence and every integer coefficient vector $q$ indexed by all internal eigenvalues, we have
\eqn[9:B3]{
q\cdot E(x_*)=0\quad\Longrightarrow\quad
       q\cdot E=\alpha\,m\cdot E
       \quad\text{identically as analytic functions},
}
where $\alpha$ is an integer. All pre-existing identities persist. One can choose $x_0$ so that all real directions with zero sum orthogonal to $E(x_0)$ can be approximated within this subspace by directions satisfying \eqref{eq:9:B1}.
\end{prop}
\subhead{Three tag counts}

In a Dyck word of $2n$ letters the number of occurrences of $U$ is exactly $n$. Suppose there are four types of $U$, specified by a binary color and a binary tag, with registers of equal dimension. Under the normalized trace for type $A$ and even internal parity, the choices among the four types of $U$ are independent and uniform across the up-steps even with the letter positions and other degrees of freedom fixed. Indeed, changing the color and tag leaves the number of main register modes unchanged, and removing the protected mode and restricting the remaining parity multiplies the dimension by the same factor in each case.

In a complex linear combination of the diagonal terms counting the first three of the four types, each $U$ contributes one of $a_1,a_2,a_3,0$. If at least one coefficient is nonzero, choose two types with distinct contributions. Specify the set of positions occupied by either of those types and fix the values at all other positions. The number $K$ of chosen positions has binomial distribution $\mathrm{Bin}(n,1/2)$. Conditionally, the probability of any prescribed total is at most
\eqn{
2^{-K}\binom{K}{\lfloor K/2\rfloor}
         \le C(K+1)^{-1/2}.
}
The difference of the two values is nonzero, so their total determines the count of one type uniquely. The probability of $K<n/4$ is $O(1/n)$, and averaging gives a uniform bound of $O(n^{-1/2})$. Thus if $g$ is bounded below by a fixed positive fraction of the total dimension at even internal parity, the hypothesis holds for sufficiently large $n$.

\subhead{The required conclusion on a hyperplane section}

\begin{proof} We compare two points on the same section, allowing the coefficients defining the section to vary as well. We need the space of linear combinations vanishing on this section to be one-dimensional. Bertini's theorem on irreducibility of general hyperplane sections \cite{stacks} provides background. Here we prove the assertion about linear combinations directly.

In $I$ choose an index $i_0$ and put $h=|I|=g-1$ and $p=h-1$. Define
\eqn{
a=(E_i-E_{i_0})_{i\in I\setminus\{i_0\}},\qquad
 s_m=m\cdot a .
}
Here we represent an element of $W$ by omitting the coordinate $i_0$ and using the remaining $p$ coordinates. On returning to the original notation we set the coefficient at $i_0$ equal to the negative sum of the rest, so $s_m$ agrees with the original $m\cdot E$. Let $V$ be the complex linear span of the germs of eigenvalue functions for all types and all internal parities. The map $m\mapsto s_m$ is injective. Indeed, in an identity the coefficients are constant on $G$ and vanish at the omitted label. We will show that a small perturbation of a real transverse pair $(x,m)$, i.e., one with $s_m(x)=0$ and $d_xs_m(x)\ne0$, gives an open patch on which
\eqn[9:B4]{
\big\{f\in V:\ f\text{ vanishes identically near }x\text{ on }s_m=0\big\}
       =\mathbb C s_m .
}
\subhead{Points with labeled eigenvalues and derivatives in the tag directions}

To the direct sum of all $A_c$ apply the lemma at the beginning of \gotoch{8}. Let $\Omega$ be the set of regular points defined there. Each matrix here is homogeneous of degree one, and $\Delta_D$ is a nonzero homogeneous polynomial of degree $D(D-1)$. The degree follows by summing the row and column indices in any term of the determinant. Count multiplicities within each block and retain the original number of slots for each repeated value. If a value belonging to $G$ coincided identically with any other slot, the relation given by their difference would contradict the coefficient condition. Hence each such root is simple at every regular point.

Starting with one labeling, follow paths in $\Omega$ to obtain all reachable labelings over each point $x$. Write $P$ for such a labeled point and $X$ for the space of all such points. Paths returning to the starting point with the same tuple of labeled values are identified. Over each sufficiently small coordinate ball only finitely many labeled copies need to be considered. Dividing a path into pieces lying in small balls allows us to track every label. Thus $X$ is connected and the number of copies over each $x\in\Omega$ is constant. We can regard $E,a,V$ as giving single-valued analytic functions on $X$. An identity between two roots in $I$ would contradict the coefficient condition on $G$, so throughout $X$ we have $a\ne0$.

We record the connectivity fact used below. From a connected open domain in a complex coordinate space, or a connected space covered by such charts, remove the common zero set of finitely many analytic functions. The remainder, if nonempty, is path connected. Indeed, any two points can be joined by a finite chain of coordinate balls, since the set reachable from one point by such chains and its complement are both open. An analytic function vanishing on an open set vanishes everywhere by Taylor expansion along overlapping coordinate balls. Thus we can choose a point outside the excluded set in each overlap. To join two such points in a single ball, choose a linear combination nonzero at both endpoints and, in the complex line joining the points, make small detours around the finitely many zeros on the segment. Applying this to $\mathbb C^d$ also proves connectivity of $\Omega$. If an analytic function vanishes on an open set in real coordinates, all its Taylor coefficients in the real directions vanish, so it also vanishes in a complex neighborhood.

Write the direction of $a$ as $[a]$ and define the rank of its differential as the rank of the differential of the ratios obtained by dividing the other components by one nonzero component. Rank at least $2$ is equivalent to nonvanishing of some minor of order three of the matrix of columns $[a,\partial_1a,\ldots,\partial_da]$. Indeed, using the component chosen as denominator to subtract a multiple of $a$ from each derivative column leaves the columns of derivatives of the ratios multiplied by a common factor. Points satisfying this rank condition are dense in $X$. To prove this, denote the three tag directions by $u_1,u_2,u_3$ and choose a real linear combination $u$ giving distinct eigenvalues for distinct triples of tag counts. It suffices to avoid finitely many planes. Take a sequence of real points approaching $u$ within $\Omega$ and for each choose one labeling in $X$. In type $A$ with even internal parity, the eigenvectors corresponding to $I$ form a set of $h$ orthonormal vectors that converge simultaneously along a subsequence. Each limit lies in the joint eigenspace corresponding to a single triple of tag counts. If these triples lay in an affine plane, some nonzero combination of the three tag terms would give the same eigenvalue on these $h$ vectors, contrary to hypothesis.

For a simple root $E_i$ and a unit eigenvector $v_i$ we have
\eqn{
\partial_{u_j}E_i=\langle v_i,A_{A,\mathrm{even}}(u_j)v_i\rangle .
}
Indeed, differentiate the eigenvalue equation and multiply on the left by $v_i^*$. Eigenvectors can be chosen locally using a nonvanishing minor. The triples of derivatives converge to the tag counts above, so the derivatives of $a$ in the three directions have rank $3$ sufficiently far along the sequence. Passage to the direction $[a]$ loses at most $1$ in rank. Thus some nonzero minor witnesses rank at least $2$. By uniqueness of analytic continuation the points satisfying this rank condition are dense in every real open patch as well.

\subhead{Propagation of local vanishing by varying two points}

Consider the space of pairs
\eqn{
\mathcal S=\{(P,m):P\in X,\ m\in\mathbb C^p,\ s_m(P)=0,\
             d_xs_m(P)\ne0,\ \operatorname{rank} d[a](P)\ge2\}.
}
This space is nonempty and connected. Indeed, imposing only $s_m(P)=0$, we use a nonzero component of $a$ to solve for one component of $m$. We can contract any $m$ to zero over the same point, so the entire space is path connected, and locally it is the product of a coordinate ball in the base with $\mathbb C^{p-1}$. The other two conditions remove proper analytic zero sets. At a point satisfying the rank condition, the formula for the differentials of the ratios allows us to arrange $m\cdot a=0$ and $m\cdot da\ne0$.

Arrange a basis of $V$ in a row vector $F=(F_1,\ldots,F_N)$. Holding $m$ fixed, form the differential operators in $x$
\eqn{
L_{ij}=(\partial_i s_m)\partial_j-(\partial_j s_m)\partial_i.
}
Apply these operators to $F$ any finite number of times in any order and evaluate the resulting rows at $P$. Include the case of zero applications. These rows test tangential derivatives of all orders on the section, i.e., jets. Indeed, if $\partial_i s_m\ne0$, the coordinate partial derivatives on the section after solving for $x_i$ are $L_{ij}/(\partial_i s_m)$. By the product rule and Taylor expansion, a column $v$ is annihilated by all rows if and only if $f=Fv$ vanishes identically on the section near $P$.

On $\mathcal S$ denote the maximum rank of these rows by $r$. Since $s_m$ itself vanishes on the section, $r\le N-1$, and finitely many rows attain this maximum. Indeed, the dimension of the row span is an integer bounded by $N$. Pick a pair at which this dimension is maximal and take rows forming a basis there. We assume no a priori bound on the order of differentiation. Now consider
\eqn{
\mathcal T=\{(P,R,m):(P,m)\in\mathcal S,\ R\in X,\
           a(P),a(R)\text{ linearly independent},\ s_m(R)=0\}.
}
Start with $X\times X$ and remove the zero set on which the two vectors are dependent. Use the two equations to solve locally for two components of $m$ and finally impose the differential conditions at $P$. For the same reasons as before, $\mathcal T$ is connected. Indeed, at $(P,m)\in\mathcal S$ the restriction to the section leaves the rank of $d[a]$ at least $1$. Take a tangent direction in which $d[a]$ is nonzero and move in that direction in implicit function coordinates. Hence on the same section we can take a point near $P$, denoted by $R$, giving linearly independent vectors. Thus $\mathcal T$ is nonempty.

From the derivative rows at $P$ choose any $r$ rows and append the row $F(R)$. All minors of order $(r+1)$ of this matrix vanish identically on $\mathcal T$. First suppose $P,R$ lie in a single implicit function chart on the same connected patch of the section. Every column annihilated by all rows at $P$ is then annihilated by $F(R)$ as well. This gives a nonempty open patch on which $m$ can also vary slightly. Indeed, solve for $x_i$ as a function of the other coordinates and $m$, using a common small ball for the other coordinates. Since the minors are analytic, connectivity implies that they vanish everywhere.

Thus for any pair of rank $r$, say $(P,m)$, if on the section near $P$ a function $f\in V$ vanishes, then \textbf{throughout $X$, every point $R$ satisfying $s_m(R)=0$ also satisfies $f(R)=0$}. If $a(P),a(R)$ are independent, vanishing of the above minors puts $F(R)$ in the span of the rows at $P$. If they are dependent, keep $m,R$ fixed and move $P$ slightly on the same patch of the section to obtain independence. A nonvanishing minor preserves rank $r$, and $f$ still vanishes locally on the section there. No transversality hypothesis at $R$ is needed.

\subhead{Determining the rank by returning to one variable}

We have propagated local vanishing to all labeled zeros. We next choose finitely many lines along which we can ensure that all zeros of the denominator are simple. Since \textbf{it suffices to attain the maximal rank at one pair to determine its value}, we may take $m$ complex.

Choose a pair of rank $r$, say $(P,m)$. Keeping the minor nonzero and preserving $d_xs_m(P)\ne0$, solve for one component of $x$ by the implicit function theorem. We can then vary $m$ freely in a complex open ball. Write $P_m$ for the corresponding point.

\minor{Reusing the multiplicity hypothesis}

Take two independent tag directions $u_1,u_2$. Choose $(b,c)$ sufficiently close to $(u_1,u_2)$. Then for every $(\lambda,\nu)\ne(0,0)$,
\eqn[9:B4a]{
A_{A,\mathrm{even}}(\lambda b+\nu c)
 \quad\text{has all roots of multiplicity below }h.
}
Otherwise normalize by $|\lambda|^2+|\nu|^2=1$ and pass to a subsequential limit. Continuity of roots would then contradict the hypothesis in the tag directions. Here the labelings may include every ordering of the roots at exceptional points.

Choose a regular point in the sense of \gotoch{8}, denoted by $b$, near $u_1$, and fix one labeling above it. Take finitely many complex lines of the form $x=b+zc$. For each $c$ take a regular point near $u_2$ satisfying \eqref{eq:9:B4a}, and impose the following additional condition.

\noindent\emph{If a function in $V$ vanishes for the fixed labeling near $z=0$ on every line, it vanishes on $X$.}

Indeed, as long as the subspace of functions vanishing on all lines chosen so far is nonzero, take a nonzero function in that subspace. Add a line on which its first nonzero homogeneous Taylor term at $b$ is nonzero when evaluated at $c$. This lowers the dimension. Such a choice requires only avoiding the zero set of a nonzero polynomial. The procedure terminates after at most $N$ lines.

\minor{Making the zeros of the denominator simple}

On each line only finitely many $z$ are nonregular. At these points of each line, at the starting point $b$, and at the direction $c$ at infinity, impose $s_m\ne0$ for every possible ordering of the roots counted with multiplicities within their blocks. Since $I$ occupies, with multiplicities, $h$ distinct slots, \eqref{eq:9:B4a} implies $a\ne0$ for every ordering. It therefore suffices to avoid finitely many hyperplanes in the open ball above. At infinity we use homogeneity, by which $E(b+zc)/z$ is a tuple of eigenvalues at $c+b/z$.

Each labeled zero on each line is now isolated and there are only finitely many in total. Indeed, from any regular point we can return to the starting point by detouring around finitely many exceptions, so no branch vanishes identically. Continuity of roots excludes zeros near exceptional points and near infinity. Infinitely many zeros in the remaining compact part would give infinitely many on a single branch near an accumulation point, a contradiction.

Choose one direction with $s_v\ne0$ at every zero and call it $v$. On a small disk about each zero with its labeling fixed, $s_m/s_v$ is nonconstant. Shrink the disk until its derivative is nonzero away from the center. Replacing $m$ by $m+t v$ adds a constant $t$ to this quotient. Hence for small $t\ne0$ all zeros in the disk are simple. No new zeros can appear outside these disks. Otherwise, as $t\to0$ we could extract a convergent subsequence of positions and root tuples, giving an original zero or an already excluded exceptional point. At infinity use the same normalization as above. Perform this operation on all lines simultaneously and again denote the new coefficients by $m$.

\minor{Finitely many possible values of the quotient}

At $P_m$ take a column annihilated by all the tangential derivative rows and let $f\in V$ be the function it defines. By the two-point argument, at every regular point of every line where $s_m$ vanishes, $f$ also vanishes. Since the zeros of the denominator are simple, $f/s_m$ extends analytically across them. As we approach an exceptional point the numerator stays bounded and every possible limiting value of the denominator is nonzero. The same holds at infinity after dividing numerator and denominator by $z$.

On one line take the product over all labelings above the regular point $b+zc$ belonging to $X$,
\eqn{
\prod_{R\text{ above }b+zc}
                \left(T-\frac{f(R)}{s_m(R)}\right).
}
Permuting the branches leaves the coefficients unchanged. Each coefficient is single-valued and analytic away from finitely many exceptional points and bounded on its entire domain. Indeed, outside neighborhoods of the exceptional points and infinity we can bound it by covering the remaining compact part with finitely many local charts. Thus Lemma~\ref{p264} applies to each coefficient and all are constant. The quotient can therefore take only finitely many values. With the labeling fixed at the starting point, the quotient is continuous and hence constant nearby. On every line this constant is the same, namely $\alpha=f(b)/s_m(b)$. By our choice of lines we have $f=\alpha s_m$ on $X$.

We have thus found a pair for which the space of vanishing functions is one-dimensional. Hence $r=N-1$ and \eqref{eq:9:B4} holds at every pair of maximal rank. We used the quotient only to determine this rank. We make no assumption that all complex zeros are simple for the integer coefficients ultimately chosen.

\subhead{Returning to real points and primitive integer directions}

Among real regular points where $d[a]$ has rank at least $2$, choose $x_0$. Within the subspace given by $w\cdot E(x_0)=0$, the condition $w\cdot dE(x_0)=0$ defines a proper linear subspace. Hence if necessary we can perturb $w$ arbitrarily little within the former subspace to satisfy \eqref{eq:9:B1}.

There are real pairs of maximal rank arbitrarily near any real pair satisfying \eqref{eq:9:B1}. Indeed, on $\mathcal S$ fix a minor of order $(N-1)$ that does not vanish identically. Since the eigenvalues are real at real points, in $s_m=0$ we may solve for one component of $m$ and take the remaining coordinates real. If this minor vanished on a real open patch, it would vanish in a complex neighborhood as well, contradicting connectivity of $\mathcal S$.

Keep the minor nonzero and now solve for one component of $x$ as a real implicit function. This allows us to move the coefficients to a rational direction. Orient it consistently, clear denominators, and divide by the greatest common divisor. Restore the component at $i_0$ and denote the resulting primitive integer representative by $m$. Nonzero rescaling of the coefficients preserves the section and rank. Since we can choose distinct rational directions and there are only finitely many integer vectors of bounded length, the approximation and size requirements of \eqref{eq:9:B2} can be met simultaneously.

Fix this $m$ and parametrize the resulting real patch of the section by a small coordinate ball on which transversality persists. If $q\cdot E$ is not a constant multiple of $m\cdot E$, then by \eqref{eq:9:B4} and uniqueness of real Taylor coefficients its zero set has empty interior on this patch. There are only countably many integer vectors $q$. Applying Lemma~\ref{p262} in the real local coordinates of the section gives a point $x_*$ avoiding all these zero sets simultaneously. The patch may be arbitrarily small.

Finally, if $q\cdot E=\alpha m\cdot E$ holds identically, then $q-\alpha m$ is constant on $G$. Comparison with the integer value at the omitted label shows that every $\alpha m_i$ is an integer. The least positive number obtainable as an integer linear combination of the entries of $m$ divides every entry by the division algorithm, so it equals $1$. Hence $\alpha\in\mathbb Z$, proving \eqref{eq:9:B1}--\eqref{eq:9:B3}.\end{proof}

\lead{Normalizing the track coefficient}Denote the scale coordinate by $\omega>0$. Locally $E(\lambda x)=\lambda E(x)$ holds with the same labeling. Thus the differential of $[a]$ and, on $s_m=0$, the differential $ds_m$ annihilate the radial direction. The radial direction together with the space $d\omega=0$ spans the whole space, so restriction to scale $1$ preserves the required rank. Dilating a real open subset of the slice of scale $1$ by all positive factors gives a real open subset of the full coordinate space. Apply the preceding argument there and divide the resulting points by their respective scales to return to the original slice. By homogeneity of the eigenvalues the identities in \eqref{eq:9:B3} are preserved.

\subhead{An example distinguishing relations on a section from those at a point}

A small example where we can compute \eqref{eq:9:B4} explicitly illustrates why \eqref{eq:9:B3} requires one more step. For five real parameters $(\rho,x,y,z,t)$, let the first block be diagonal with the following five entries.
\eqn{
G=(\rho,\ \rho+x,\ \rho+y,\ \rho+z,\ \rho+x+y+z+8t).
}
Add two blocks for $c=1,4$,
\eqn{
\begin{pmatrix}x&\sqrt c\,t\\\sqrt c\,t&-x\end{pmatrix},
      \qquad E_{\pm,c}=\pm\sqrt{x^2+ct^2}.
}
From $G$ take the first four entries to form $I$. The coefficient triples in the tag directions $x,y,z$ are the origin, the three coordinate unit vectors, and $(1,1,1)$. No four are coplanar. Thus no nonzero combination gives a quadruple root.

For $m=(-3,1,1,1)$ we have $s_m=x+y+z$. On this section set $z=-x-y$ and take the point $(12,1,2,-3,1)$. With $r_c=\sqrt{(x^2+ct^2)/(1+c)}$ use the seven functions
\eqn{
(\rho,x,y,z,t,r_1,r_4).
}
Differentiating with respect to $x$ on the section to second and third order gives zero in all but the last two columns, which are
\eqn{
\begin{pmatrix}
 1/4&4/25\\ -3/8&-12/125
 \end{pmatrix},\qquad \det=9/250.
}
Append the row of values and the rows of first derivatives in $x,t,\rho$. The rank is $6$. Indeed, in the first five columns the point has $y$ coordinate $2$ and the other three rows have zero $y$ coordinate, while these three rows are independent. Adding the transverse derivative in $z$ raises the rank to $7$. Since $G$ spans the five linear coordinates, there is no identity on the full space with a nonzero coefficient on $G$, and the only additional relation on the section is $s_m$.

At \textbf{this particular point} we also have $y-2x=0$. The rank test detects relations holding throughout a neighborhood. The final step of avoiding the zeros of every relation that does not hold identically ensures that we gain precisely one integer relation at a point of the section.

\begin{cor}[Selected sequences and sequences of equal energy]\label{p92}
Fix $(m,x_*)$ as in Proposition~\ref{p91}. Consider two sequences of internal labels on the same positions, one consisting entirely of selected labels, and suppose their energies agree. Then the other also consists entirely of selected labels and the difference of the vectors of label counts by type belongs to $\mathbb Zm$. In particular, for a sequence whose type-$A$ count vector is $m^-=(\max(-m_i,0))_i$, any sequence of equal energy has unchanged type-$B$ counts and its type-$A$ counts are restricted to $m^-$ or $m^+=(\max(m_i,0))_i$. There is no restriction on the zero modes.
\end{cor}
\begin{proof} From the counts of internal labels of the initial selected sequence subtract the counts of any other product state of equal energy, and denote the difference by $q$. By \eqref{eq:9:B3}, $q-\alpha m$ is constant within each $G_c$ and nonpositive at an omitted label. It is also nonpositive outside these sets. Since its entries sum to zero, they all vanish. Thus $q=\alpha m$, no unselected label occurs, and the counts for $B$ remain unchanged. In particular, if the original counts for $A$ are $m^-$, the other counts are $m^--\alpha m$. Nonnegativity of the counts and integrality of $\alpha$ force $\alpha=0$ or $-1$. This proves the second assertion as well.\end{proof}

This conclusion holds on the resonance hypersurface. We must distinguish agreement of the counts at a generic point without a resonance constraint from classification into two groups on the resonance hypersurface.

%% file: proof/ch10.tex
\tech{10}{Perturbations on finitely many cells and boundary errors}{Finite-order transformations}

We use the cell matrices of \gotoch{4} on $\mathcal J=[-M_0,M_0]$. The cell types alternate with period two. We move a distance $t$ from the cut point and allow the other internal coefficients to vary linearly in $t$ as well. Fix $k$, the cut point, the direction of variation, and a positive integer $J$ in advance. At both ends take the same $A_j$ as in the bulk for the corresponding type, incorporating any missing terms at the ends into $V_{\rm e}$ of \gotoch{4}.
\eqn{
H(t)=H_0+\sum_{s=1}^{J}t^s V_s+O(t^{J+1}),\qquad
 H_0=\sum_j A_j .
}
Here $H(t)$ is the cell Hamiltonian $K(t)$ of \gotoch{4}. Each $V_s$ is a sum of terms acting within a cell or on two neighboring cells and preserves total parity. The first-order two-cell terms are sums of products of contact operators odd in their respective cells. In this section we write $D_*$ for $\mathcal B Q$.

\subhead{The transformation and two exponential bounds}

Discard the scalar part of an observable and write $D_I$ for its component with minimal cell interval $I$. We distinguish the following two bounds.
\eqn[10:L]{
\|D_I\|_2\le A e^{-\nu|I|},\qquad
 \|D_I\|_2\le A e^{-\nu(|I|+d(I,\partial\mathcal J))}.
}
We call the first the ordinary bound and the second the boundary bound. The constants are independent of $M_0$. By \eqref{eq:4:B0} of \gotoch{4}, $D_*$ satisfies the former and $[H(t),D_*]$ the latter. The required initial exponent can be fixed when choosing $k$ sufficiently large.

On each finite interval $I$ put $H_{0,I}=\sum_{j\in I}A_j$. With $P_E$ denoting the spectral projection for the corresponding energy, define
\eqn{
\Pi X=\sum_E P_EX P_E,\qquad
 \mathcal R X=\sum_{E\ne E'} \frac{P_EX P_{E'}}{E-E'} .
}
Both maps are compatible with enlarging the interval by tensoring with identities, since the common exterior energy cancels in the difference in a product eigenbasis. The HS orthogonal projection $\Pi$ preserves minimal intervals. We apply $\mathcal R$ only to known terms of bounded range. We never apply it to the candidate $D_*$ on long intervals.

For $s=1,\ldots,J$ in succession, let $B_s$ be the coefficient of $t^s$ in the Hamiltonian at that stage and apply
\eqn{
\exp(t^s\operatorname{ad}_{\mathcal R B_s})
}
truncated at order $J$. At each stage discard products of order higher than $J$. Write $\mathcal U$ for the product of transformations and set $F_s=\Pi B_s$. We use the convention $\operatorname{ad}_X Y=[X,Y]$.

Let $P_j$ project onto the selected labels in each cell, retaining both states of the zero mode. Require a selected fraction of at least $1/2$. Assume that on any finite interval every string degenerate in energy with a string of selected labels itself consists entirely of selected labels. Write $\mathcal C$ for compression to this product space.

\Needspace{10\baselineskip}
\begin{prop}[Finite-order transformation and the compressed conservation equation]\label{p101}
Assume the selection conditions above and let $D_*$ satisfy \eqref{eq:4:B0} of Lemma~\ref{p41} with exponent $\nu\ge40$.
Fix $2\log 2<\rho<(\nu-1-(\log 2)/2)/2$ and set
\eqn{
  K_s=\mathcal C F_s,\qquad q_t=\mathcal C\Pi\mathcal U D_*.
}
Each $K_s$ is a sum of local terms supported on connected intervals of at most $s+1$ cells. For sufficiently small real $t\ne0$ the following bounds hold uniformly in the box size and the candidate, for every nonempty interval $I\subset\mathcal J$.
\eqn[10:1]{
\begin{aligned}
  \left[\sum_{s=1}^J t^{s-1}K_s,\,q_t\right]&=E_t,\\
 \|(E_t)_I\|_2&\le C_* e^{-\rho |I|}
      \left(|t|^J+|t|^{-1} e^{-\rho d(I,\partial\mathcal J)}\right).
 \end{aligned}
}
\eqn[10:2]{
\|(q_t-\mathcal C\Pi D_*)_I\|_2\le C_*|t|e^{-\rho|I|},
 \qquad
 \|(q_t)_I\|_2\le C_k e^{-\rho|I|}.
}
The constant $C_*$ and the upper bound on $|t|$ may depend on $k,J$, the base point, and the perturbation direction. Once the initial bound and exponent are fixed, $C_k$ may be chosen in terms of $k$ alone. In particular, we may fix $C_k$ before choosing the resonance and the order of the transformation.
\end{prop}
\begin{proof} Commutation with a sum of terms of length at most $l$, bounded in operator norm and bounded in number at each position, preserves each bound in \eqref{eq:10:L} at the cost of an arbitrarily small decrease in the exponent. Indeed, each endpoint of the minimal interval moves by at most $l-1$. The bound on expansion follows from the support property. For contraction, move the commutator to the other argument of the HS inner product. Counting only terms meeting a given input shows that its contribution is bounded by $O_l(1+|I|)$ times its norm. Thus only a bounded number of inputs contribute to each output, and the difference of exponents absorbs the polynomial loss. The argument extends to a non-self-adjoint generator of the commutator by using its adjoint.

Since $[\mathcal R B_s,H_0]=-(1-\Pi)B_s$, the surviving coefficient at order $s$ is $F_s=\Pi B_s$. Subsequent transformations leave this coefficient unchanged.

In a nested commutator with the original perturbation terms as leaves, commutators between operators of disjoint support vanish. Neither of the maps $\Pi,\mathcal R$ enlarges the interval. Thus in any nonzero term the supports of the leaves are connected by overlaps, and at order $s$ their union fits inside $s+1$ cells. Here we use the support of the original perturbation term at each leaf. In the product eigenbasis, $\Pi,\mathcal R$ merely multiply matrix elements by functions of energy differences. They introduce no new changes of label in any cell and no new action on a zero mode. Thus all bulk local terms of each $F_s$ can be computed from matrices for finitely many interval lengths and two types of starting position. Intervals touching a boundary add only finitely many kinds of terms.

\minor{Transforming the commutator and estimating the error}

We never differentiate $D_*$ with respect to $t$. We apply the transformation to it as a single given matrix. By the Jacobi identity and polynomial identities through order $J$, we obtain
\eqn{
\left[H_0+\sum_{s=1}^{J}t^s F_s,\,\mathcal U D_*\right]
       =\mathcal U[H(t),D_*]+E,\qquad
             \|E_I\|_2\le C_* |t|^{J+1}e^{-\nu'|I|}.
}
Here $E$ consists of discarded higher-order products, and the estimate follows by a fixed finite number of applications of the bounds in \eqref{eq:10:L}. The constant $C_*$ depends on $k,J$, the base point, and the direction. The term $\mathcal U[H(t),D_*]$ satisfies the boundary bound. We may take $\nu'$ arbitrarily close to the initial exponent from below. Since there are only finitely many operations, we can keep the total loss within one, for example.

\minor{Loss under compression}

The selected space is a direct sum of eigenspaces of $H_0$, so $\mathcal C$ respects products and commutators of matrices commuting with $H_0$. Compression of a term of length $l$ increases its HS norm by at most a factor $2^{l/2}$. When we decompose again by minimal interval after compression, a given output $I$ has at most $q+1$ possible input intervals of length $|I|+q$. For the boundary bound, too, whenever an input $I'$ contains $I$, we have
\eqn{
|I'|+d(I',\partial\mathcal J)\ge |I|+d(I,\partial\mathcal J).
}
Consequently, subtracting $(\log2)/2$ from $\nu'$ and taking half the remainder suffices to retain both bounds. For the second bound we use the other half with $|I'|\ge q$ to sum over inputs.

Applying $\Pi$ to the transformed commutator kills the commutator with $H_0$ and allows the $F_s$ to pass through $\Pi$. Applying $\mathcal C$ next and dividing by $t\ne0$ gives \eqref{eq:10:1}. Moreover, each term of $\mathcal U-1$ contains at least one factor of $t$. Applying the same locality and compression bounds to $\mathcal C\Pi(\mathcal U-1)D_*$ gives the first inequality in \eqref{eq:10:2}. For the second we choose $C_*|t|\le1$, making $C_k$ independent of the order, the resonance, and the perturbation direction. Indeed, the estimate for $\mathcal C\Pi D_*$ depends only on \eqref{eq:4:B0} and the selected fraction. The number of selected labels and the constants used to extract matrix elements in a single cell are likewise bounded in terms of the fixed $k$ alone.\end{proof}

\begin{cor}[Two conservation equations in the inner box]\label{p102}
Let $J\ge2$. After specifying the inner box $I_0$, choose a margin in $\mathcal J$ satisfying
\eqn{
 d(I_0,\partial\mathcal J)\ge J+2,\qquad
 \rho d(I_0,\partial\mathcal J)\ge (J+1)|\log |t||.
}
For any $2\log 2<\rho'<\rho$ and $I\subset I_0$ the same $q_t$ satisfies
\eqn{
\begin{aligned}
 \|(E_t)_I\|_2&\le 2C_* |t|^J e^{-\rho|I|},\\
 \|([K_1+tK_2,q_t])_I\|_2&\le C'_* |t|^2 e^{-\rho'|I|}.
\end{aligned}
}
Only the bulk local terms of $K_s$ are needed for calculations in the inner box.
\end{cor}
\begin{proof} The first inequality follows by substituting the lower bound on the margin into \eqref{eq:10:1}. The local terms modified at the boundary do not intersect $I$, so commutators with them vanish under the partial trace onto $I$. Move each term with $s\ge3$ to the right-hand side. By \eqref{eq:10:2} and the commutator estimate at the start of the proof of the proposition, the second inequality follows upon lowering the exponent to $\rho'$.\end{proof}

Suppose that energy-preserving changes in the counts of internal labels must be multiples of an integer vector $m$. Assume that $m$ is supported only on internally even labels of type $A$, with $\sum_i m_i=0$ and $M=\sum_{m_i>0}m_i\ge4$. One cell of type $B$ separates consecutive cells of type $A$.

\begin{lem}[Minimum order for changing the counts]\label{p103}
If a matrix element of $K_s$ changes the internal label counts by $um$ with $u\ne0$, then $s\ge 2|u|M$. In particular all counts are conserved for $s<2M$. At $s=2M$, a term that effects a prescribed change on $M$ consecutive $A$ cells and acts on the zero modes at two positions a distance $2M$ apart uses each edge of a single interval with endpoints of type $B$ exactly once.
\end{lem}
\begin{proof} Give the disappearing $A$ labels weight $-1$, the newly appearing ones weight $+1$, and all others weight $0$. A change by $u m$ changes the total weight by $2|u|M$ in absolute value. A connected term with $u\ne0$ touches more than one $A$ cell. Each changed position necessarily involves an intercell term. If a position is touched just once, by a first-order vertex, this vertex acts on a neighboring edge and either leaves the internal label unchanged or flips internal parity. Thus the weight can increase by at most one there. At a position costing two or more orders, the increase is at most two. Each vertex touches at most one $A$ cell. The order is therefore at least $2|u|M$.

Consider the prescribed change on $M$ consecutive $A$ cells at order $2M$. The two zero modes are at most $2M$ apart. To attain this upper bound, all leaves must be first-order edges, all distinct. If an endpoint were an $A$ cell undergoing a change, the single first-order action there could not connect different even labels. Thus the interval attaining the maximum distance is unique and includes the two $B$ cells immediately before and after the prescribed string.\end{proof}

We compute this matrix element at maximum distance in \gotoch{15} and \gotoch{16} and substitute it into the conservation equation in \gotoch{18}.

%% file: proof/ch11.tex
\tech{11}{Separating internal labels by zero-mode scattering}{Reduction of the even component}

Shifting the auxiliary track parameters slightly away from the cut point induces free-fermion motion of the zero modes of the cells at first order. We use their second-order scattering to eliminate off-diagonal components of a conserved quantity. We state the spectral conditions on finite cells below.

\subsection{The cut and the first-order perturbation}\label{sub11:1}

We use the two-track rules. Take $\theta/\pi$ irrational and set
\eqn{
\delta_m=\cos((m+1)\theta)/\cos(m\theta),\qquad
 \kappa=\cos(m\theta),\qquad \delta=\delta_m+t.
}
We place the cut between cells at a fixed string of $m$ track letters $W$ flanked by ordinary sites. After multiplying the one-particle amplitude at position $r$ of the $W$ string by $R^r$, take the component belonging to the left along $(I-\delta_m R)e/\|(I-\delta_m R)e\|$ and the one belonging to the right along $R^{m+1}e$. Keep this basis fixed as $t$ varies.

The main chains inside the cells all have the same length, and the two cell types alternate. Denote the restriction of the protected vector to cell $j$ by $v_j$. The local protected vector at each site has unit norm, and the two open segments on the left and right contribute a total of $m$ to its squared norm. Hence $L=\|v_j\|^2$ is the same for all cells. Even when the number of auxiliary modes depends on the letter on the main chain, creation and annihilation in the protected direction at each site can be represented on a common fermionic factor. Specifically, make this vector the first mode in each Fock space before taking the direct sum over letters. Thus the annihilation operator $c_j$ corresponding to $\mathbf c_j=v_j/\sqrt L$ gives one fermionic factor per cell. At $t=0$ the cell Hamiltonian is the tensor product of $A_j$ on the internal space $\mathcal K_j$ with the identity on the zero mode.

At the cut between cells $j,j+1$, denote the output of the ordinary site at the left end by $x_j=B/b$ and the unit vector belonging to the right at the first track site by $y_{j+1}=R^{m+1}e$. Then $\langle v_j,x_j\rangle=1$ and $\langle v_{j+1},y_{j+1}\rangle=\kappa$. The derivative of the coupling at the left end of the track with respect to $\delta$ points along $Re$, so the only term crossing the boundary in the one-particle representation is
\eqn[11:1]{
t\kappa\big(|x_j\rangle\langle y_{j+1}|
                    +|y_{j+1}\rangle\langle x_j|\big).
}
The derivative of the diagonal correction at the first track site is $-I$ and does not mix the two directions. We also allow the other parameters to vary real analytically, provided that the only coupling across a cut is \eqref{eq:11:1} and the global protected mode stays fixed.

\subsection{Assumptions and conclusion}\label{sub11:2}

Arrange cells of alternating types $A,B,A,B,\dots$. Write $A_j$ for the internal Hamiltonian at the origin, $E_a$ for its eigenvalues, and $a$ for the eigenstate labels. We make the following assumptions.

\begin{enumerate}

\item For each type choose a set $\mathcal G$ of selected internal labels. Each selected eigenvalue $E_a$ is simple in the full internal spectrum of its type. Compare two strings on the same finite set of cells, one consisting entirely of selected labels and the other of arbitrary internal labels. If their total energies coincide, the second string also consists entirely of selected labels, and the two strings have the same total internal parity. For at most three cells, the counts of each label also agree separately for each type.

\item For each type, distinct selected labels have distinct values of the right-end susceptibility $g_j^R(a)$. This is the finite sum \eqref{eq:11:5} involving the internal component of the right contact. The sum includes unselected labels as well.

\item For each type select equal numbers of even and odd labels, with a selected fraction of at least $1/2$. Denote the compression of the second-order effective term to the selected space by $W=K_2$, and its normalized partial trace over the zero modes alone by $\operatorname{tr}_0 W$. Let $a,b$ be strings related by exchanging any two labels of opposite parity on cells of the same type two sites apart in the cell lattice. For every selected label on the intervening cell we assume
\eqn{(\operatorname{tr}_0 W)_{ab}\ne 0.}
This three-cell quantity can be computed from \eqref{eq:11:7}.

\end{enumerate}

Let $P_j$ be the selection projection in each cell and $P$ their product. Identify $P$ with the identity on the compressed space. Fix the order $J\ge2$ of the transformation. Under the hypotheses of Proposition~\ref{p101}, consider $q_t$ obtained from a candidate of even physical parity. Assume that the exponent after compression satisfies $\rho>2\log 2$.

For example, suppose that in every constant-coefficient linear relation among the eigenvalues, the coefficients agree within a sufficiently large set for each type and parity. Selecting the labels from each such set with at least one label omitted gives Assumption~1. Indeed, subtract the counts in the other string from those in the selected string. The differences are nonpositive on the omitted labels and hence throughout each set. They are also nonpositive elsewhere, and since the totals agree they all vanish. Assumption~1 also allows additional resonances on long strings as long as both sides of the resonance stay in the selected space and total parity is preserved.

\Needspace{10\baselineskip}
\begin{prop}[Finite-window approximation of the even component]\label{p111}
Under Assumptions~1--3, for any finite window $U$ and any $\eta>0$ there exists $t_0>0$ with the following property. For each $0<|t|<t_0$, if the box $\mathcal J$ is large enough, then for every candidate as above there are functions $q_A,q_B$ of mean zero for the respective types and a sequence $f$ such that
\eqn[11:2]{
\begin{aligned}
 Q^{\rm app}&=\sum_{j\in\mathcal J}q_{\mathrm{type}(j)}(a_j)
                 +\sum_{i,j\in\mathcal J} f_{i-j}c_i^*c_j,\\
 \|\mathsf P_U(q_t-Q^{\rm app})\|_2&<\eta,\qquad
 |f_d|\le C' e^{-\rho|d|}.
\end{aligned}
}
Here $\mathsf P_U$ is the orthogonal projection onto nonidentity words contained in $U$. The constant $C'$ is independent of the window and accuracy in \eqref{eq:11:2}, of $t$, and of the box length. The data $q_A,q_B,f$ are extracted from the same $q_t$.
\end{prop}
\begin{proof} The first-order conservation equation reduces the zero-mode dependence to a quadratic form (Sections~\ref{sub11:3} and \ref{sub11:4}). At this stage the terms acting on the internal space need not be one-body terms. In the second-order scattering, differences in susceptibility eliminate off-diagonal internal components (Section~\ref{sub11:5}), and exchanges of labels reduce the diagonal components to one-body terms (Sections~\ref{sub11:6} and \ref{sub11:7}).

\subsection{Terms at the cut at first and second order}\label{sub11:3}

Write the finite-order expansion as
\eqn{
H(t)=H_0+tV+t^2 V_2+O(t^3),\qquad H_0=\sum_j A_j.
}
Let $d^*(x)$ be the creation operator for the component of $x$ orthogonal to the protected vector. Define the right and left boundary operators and the differences of zero modes by
\eqn[11:3]{
B_{jR}^*=-\kappa^2d^*(x_j),\qquad
 B_{jL}^*=-\kappa d^*(y_j),\qquad
 D_{jR}=\frac{c_j-c_{j+1}}{\sqrt L},\quad
 D_{jL}=\frac{c_j-c_{j-1}}{\sqrt L}.
}
Then
\eqn[11:4]{
V=V_{\rm int}+T+
       \sum_{j,\sigma}(B_{j\sigma}^* D_{j\sigma}
                               +D_{j\sigma}^* B_{j\sigma}),\qquad
 T=-\frac{\kappa^2}L\sum_j(c_j^*-c_{j+1}^*)(c_j-c_{j+1}).
}
Indeed, decomposing \eqref{eq:11:1} into zero and internal modes gives the right-hand side of \eqref{eq:11:4} up to terms within individual cells. In each interior cell the intracell remainder commutes with the global protected mode $\sum c_j$ and its adjoint and hence with the zero mode of that cell. Here global commutation means that multiplying each original one-particle row by the concatenation of the protected vectors gives zero for every interior row. Residual terms at the ends are allowed. The remaining odd operators in a given cell cannot cancel those in other cells. Hence $V_{\rm int}$ consists of single-cell terms involving only internal modes and products of odd internal operators on neighboring cells. In this setting $V_2$ consists only of single-cell internal terms. We use both the first-order representation and the second-order one below in the interior. Any changes to terms at the ends are handled by \eqref{eq:10:1} of \gotoch{10}.

We use the following right-end susceptibility.
\eqn[11:5]{
g_j^R(a)=\sum_{b\ne a}
      \frac{|\langle b|B_{jR}^*|a\rangle|^2
              -|\langle b|B_{jR}|a\rangle|^2}{E_a-E_b}.
}
The labels in \eqref{eq:11:5} are eigenstate labels for the nonzero-mode sector alone.

On each finite interval let $\mathcal P$ be the orthogonal projection onto the commutant of $H_0$. Since the cells are independent, the projection does not enlarge the support of any local term or increase its normalized HS norm. If $X$ lies in the range of $\mathcal P$, Assumption~1 implies that $X$ does not mix the fully selected space on any finite support with its orthogonal complement. Thus compression to the selected space preserves products of operators in the range of $\mathcal P$. We have $P(\mathcal P V)P=T+D$, where $D$ is a sum of diagonal single-cell terms identical within each type. This follows from Assumption~1 and the fact that an odd operator has zero diagonal element in an eigenstate of a simple eigenvalue. Thus between two strings $a,b$ of internal labels, $[D,\cdot]$ acts by multiplication by the diagonal difference $d(a,b)$.

Let $S$ be the skew-adjoint solution of $[H_0,S]=(1-\mathcal P)V$ with $\mathcal P S=0$. Each term can be treated on its own finite interval. The second-order effective interaction is
\eqn[11:7]{
W=P\mathcal P\left(V_2+\tfrac12[S,(1-\mathcal P)V]\right)P.
}
Here compression follows evaluation of the commutator. The operator norm of $S$ can grow with the cell size, but we can choose the perturbation parameter sufficiently small after fixing the cell.

The part of $W$ that depends on the internal labels and contains one zero-mode creation and one zero-mode annihilation operator has the form
\eqn[11:8]{
\sum_{j,\sigma,\tau}G_j^{\sigma\tau}(a_j)
                                  D_{j\sigma}^*D_{j\tau},
              \qquad G_j^{RR}(a_j)=g_j^R(a_j)
}
and is diagonal in the internal labels. To see this, take two mixed terms from \eqref{eq:11:4}. If the internal operators are on different cells, they are both odd and anticommute, so only the anticommutator of the zero-mode operators survives in the commutator. This leaves a purely internal term. If the internal cell is the same, the diagonal block of \eqref{eq:11:7} for label $a$ receives, for each intermediate label $b\ne a$ including those outside the selected set of that cell, the product of the two vertices divided by $E_a-E_b$. In the coefficient of $D_R^*D_R$, the product in the order $D_R^* B_R$, $B_R^* D_R$ gives the first term and the reverse order gives the second by $D_R D_R^*=\{D_R,D_R^*\}-D_R^*D_R$, yielding \eqref{eq:11:5}. Using just one mixed term gives odd internal parity and nothing survives projection. Thus apart from \eqref{eq:11:8} the only possible terms are purely internal terms, pure zero-mode terms, and terms diagonal in the internal labels containing $cc,c^*c^*$.

\subhead{Matrix elements of the even component and partial traces}

On each finite interval of cells use the fermionic ordering that places the zero modes first and the internal spaces second. Interchanging two adjacent graded factors introduces a minus sign precisely when both states are odd. After this unitary transformation, zero-mode creation and annihilation have the usual Jordan--Wigner representation on the first factor, and odd internal matrices acquire the total zero-mode parity as a factor. Even internal matrices acquire no such factor. The normalized HS norm is preserved.

By Assumption~1 and even physical parity, $q_t,W$ on the selected space are even separately in the internal and zero-mode sectors. We may therefore use an ordinary tensor product of these sectors in the reordered representation. Embedding either even algebra is compatible with adding margins to an interval, since the leftward parity strings in each factor occur in even numbers and cancel. The same holds for products of even elements from both sectors on subintervals. Thus the orthogonal decompositions on finite intervals are consistent across intervals and we may use the norm bounds for each minimal interval. Below, internal matrix elements and $\operatorname{tr}_0$ denote, respectively, the internal matrix elements and normalized partial trace over the first factor after this reordering.

An example requiring this convention is an exchange generated by a product of two odd internal matrices at distance two. In the physical spin representation with the original cell order, a zero-mode parity string appears in the intervening cell, and directly tracing out the corresponding spin factors may give zero. After reordering, the product is an even internal matrix acting as the identity on the zero modes. Matrix elements between physical basis states with fixed zero-mode occupations differ from their reordered counterparts only by a sign and thus suffice to test nonvanishing.

\subsection{Solving the first-order equation on a finite window}\label{sub11:4}

Use the second inequality of Corollary~\ref{p102}. The first-order generator is $S$ above, and the second-order term remaining in the resonant part is \eqref{eq:11:7}. Indeed, $\mathcal P[S,\mathcal P V]=0$. Writing $q_t$ for the transformed matrix compressed to the selected space, we have in the interior cells
\eqn[11:10]{
[T+D,q_t]+t[W,q_t]=O(t^2).
}
The first-order estimate we need here is that the coefficients of $[T+D,q_t]$ are sufficiently small in a prescribed finite window. Below we choose the accuracy and window size first.

\Needspace{9\baselineskip}
\begin{lem}[Finite-window approximation for the first-order equation]\label{p112}

Let $h=\kappa^2/L>0$ and suppose that within the window the one-particle matrix of $T$ has entries $h$ at both nearest neighbors and $-2h$ on the diagonal. Let $D$ be a one-body term diagonal in the internal labels. On a finite alternating sequence of cells, consider a matrix $q$ even in the internal and zero-mode sectors separately. Suppose its normalized HS norm on each minimal cell interval of length $r$ is at most $C e^{-\rho r}$. Let $\mathsf P_s$ be the orthogonal projection onto the nonidentity words in $[-s,s]$.

For any integer $s\ge1$ and any $\eta>0$, there exist an integer $b>2s$ and a number $\varepsilon>0$ with the following property. If the sequence contains $[-b-1,b+1]$ and every orthonormal basis coefficient of $[T+D,q]$ supported in $[-b,b]$ has absolute value at most $\varepsilon$, then
\eqn[11:11]{
\left\|\mathsf P_s\left(q-q_{\rm int}-q_{\rm tag}\right)\right\|_2<\eta,
 \qquad q_{\rm tag}=\sum_{i,j} f_{i-j}c_i^*c_j,
 \qquad |f_d|\le C' e^{-\rho |d|}.
}
Here $q_{\rm int}$ is the normalized partial trace over the zero modes, and $i,j$ range over the finite sequence. The constant $C'$ is independent of $b,\varepsilon,s$. The norm in the same window of the components of $q_{\rm int}$ connecting different diagonal values of $D$ can also be made less than $\eta$ for fixed $D$. The center of the window can be shifted arbitrarily. We do not assume translation invariance of $q$.
\end{lem}
\begin{proof} For the internal sector use normalized off-diagonal matrix units, an orthonormal basis of mean-zero diagonal matrices, and the identity. For the zero modes use the exterior basis of fully antisymmetrized products of $\sqrt 2 c_j^*,\sqrt 2 c_j$. The product of the two letters at the same site is $2c_j^*c_j-1$. We also verify orthogonality of this basis in the finite-interval calculation in \gotoch{12}. For an internal basis word $B$, write $[D,B]=d_B B$. Fix the zero-mode degree $m$ and signs $\sigma_i=\pm1$ for creation and annihilation. Extend the coefficient at positions $x=(x_1,\ldots,x_m)$, denoted by $a(x)$, antisymmetrically in the position-sign pairs. Set it to zero for repeated letters. The endpoints of the minimal interval are the extreme positions among all sites of the internal word and the exterior letters. Thus, apart from the identity component,
\eqn[11:11a]{
|a(x)|\le C_m e^{-\rho\,\operatorname{diam}(\operatorname{supp} B\,\cup\,\{x_1,\ldots,x_m\})}.
}
Writing $e_i$ for the coordinate unit vector, we obtain the following expression for the corresponding coefficient of $[T+D,q]$, denoted by $g(x)$.
\eqn[11:11b]{
g(x)=d_B a(x)+h\sum_{i=1}^m\sigma_i
       \big(a(x+e_i)+a(x-e_i)-2a(x)\big).
}
Indeed, we take the commutator of $T$ with each letter and antisymmetrize the Leibniz rule. Antisymmetry gives the equation also for repeated letters. If $m=0$ and $d_B\ne0$, then $|a|\le\varepsilon/|d_B|$. In what follows suppose $m>0$.

\minor{Polynomial interpolation}

We first establish an estimate. Consider a finite trigonometric polynomial
\eqn{
F(\alpha)=\sum_y A_y e^{i y\cdot\alpha},
             \qquad |A_y|\le C_m e^{-\rho\|y\|_\infty}.
}
By making its supremum in absolute value over any fixed open rectangle $U$ sufficiently small, we can bring the supremum over the whole torus below any prescribed positive target. The required accuracy depends only on the number of variables, $C_m,\rho,U$ and the target, independently of the degree of the polynomial.

Indeed, take $a_0=\rho/2$. The derivative of order $k$ in each variable is bounded by $M k! a_0^{-k}$, as follows by using $|y_j|^k\le k! a_0^{-k}e^{a_0|y_j|}$ and bounding the remaining sum by geometric series. In the rectangle $U$ choose an interval of length $\ell<a_0/4$ in each coordinate. In one variable, interpolate at $N+1$ nodes spaced $\ell/N$ apart, including both endpoints of the interval, and extend to an adjacent interval of length $\ell$. If $|F|\le v$ on the original interval, Lemma~\ref{p274} applied in this variable gives the bound on the adjacent interval
\eqn[11:11c]{
|F|\le (4e)^N v+2M(2\ell/a_0)^{N+1}.
}
Repeating this operation finitely many times, uniformly in the other variables, covers the whole torus. Working backwards from the target at each step, choose first $N$ and then $v$. This proves the claim. Each coefficient can be recovered by discrete Fourier inversion using more equally spaced points in each coordinate than the span of the exponents in that coordinate. Hence its absolute value is bounded by the global supremum.

\minor{A nonidentity letter in the internal sector}

Let $B$ be a nonidentity word in $[-s,s]$ and choose one of its nonidentity sites as the origin. Using the coefficients with $\|x\|_\infty\le R$, put $F(\alpha)=\sum_x a(x)e^{i x\cdot\alpha}$. Take $b\ge s+R+1$ and sum \eqref{eq:11:11b} to obtain
\eqn{
\left|\left(d_B+h\sum_i\sigma_i(2\cos\alpha_i-2)\right)F(\alpha)\right|
 \le (2R+1)^m\varepsilon+
           C'_m(1+R)^m e^{-\rho(R-1)}.
}
The second term bounds the contribution from the boundary shifted one step inside or outside the box, by \eqref{eq:11:11a}. Changing the first angle from $0$ to $\pi$ changes the expression in parentheses by $4h$ in absolute value. Hence its modulus is at least $h$ on some fixed open rectangle. Choosing first $R\ge 2s$ sufficiently large and then $\varepsilon$ sufficiently small, we can make all the required mixed coefficients arbitrarily small by \eqref{eq:11:11c}.

\minor{Diagonal dominance for the zero modes alone}

Suppose now that $B=I$. The degree $m$ is even. If $m\ge4$, or if $m=2$ and the two letters have the same sign, we may reorder the letters so that $\sigma_1=\sigma_m$. Denote the last position by $n$ and form a finite Fourier polynomial in the relative positions alone.
\eqn{
F_n(\alpha)=\sum_{\|y\|_\infty\le R}
       a(n+y_1,\ldots,n+y_{m-1},n)e^{i y\cdot\alpha},
 \qquad u=\sum_{i<m}\alpha_i.
}
Take $|n|\le s+K$ and $b\ge s+K+R+2$. A single step in $x_m$ shifts all relative positions one step in the opposite direction. Dividing \eqref{eq:11:11b} by $h\sigma_m$ and estimating the boundary terms by \eqref{eq:11:11a} gives
\eqn{
\begin{gathered}
  |e^{iu}F_{n+1}+e^{-iu}F_{n-1}-A(\alpha)F_n|\le E_R,\\
  A(\alpha)=2+\sum_{i<m}\sigma_i\sigma_m(2-2\cos\alpha_i),\\
  E_R=(2R+1)^{m-1}\varepsilon/h+C''_m(1+R)^m e^{-\rho(R-1)}.
 \end{gathered}
}
At $(\pi,0,\ldots,0)$ we have $A=6$, so $A\ge4$ on a fixed open rectangle. For all $F_n$ the bound \eqref{eq:11:11a} implies a uniform estimate with constant $M_0$ on the absolute value. On this rectangle, removing one point from each end of the interval of indices bounds the new supremum by half the original supremum plus $E_R/4$. Iterating $K$ times gives
\eqn{
\sup_{|n|\le s}|F_n|\le 2^{-K}M_0+E_R/2.
}
To obtain the accuracy needed in \eqref{eq:11:11c}, choose $K$, $R\ge 2s$, $b$ and $\varepsilon$ in that order. This argument never takes a Fourier transform in the absolute position.

\minor{Translation differences for a creation-annihilation pair}

For the remaining case take the signs $(+,-)$. Putting $a_n(y)=a(n+y,n)$ and $b_n(y)=a_{n+1}(y)-a_n(y)$, we can write \eqref{eq:11:11b} as
\eqn{
b_n(y)=b_{n-1}(y+2)-g(n+y+1,n)/h.
}
Moving the difference one step to the left increases the relative-distance index by two. For $|n|,|y|\le 2s$, $K>2s$ and $b\ge 4s+K+2$, iterating $K$ times gives
\eqn[11:11d]{
|b_n(y)|\le 2C_2 e^{-\rho(2K-2s)}+K\varepsilon/h.
}
Thus in a fixed window we can make $a_n(y)$ agree to any prescribed accuracy with both $a_0(y)$ and $a_{-y}(y)$ at the same relative distance. Write the coefficient of $c_i^*c_j-\delta_{ij}/2$ as $u_{ij}=2a_j(i-j)$ and set
\eqn{
f_d=\tfrac12(u_{d,0}+u_{0,-d}).
}
Set it to zero for distances at which either index falls outside the sequence. This choice preserves self-adjointness, and \eqref{eq:11:11a} gives the required exponential bound.

Finally, only finitely many basis words fit in $[-s,s]$, and their zero-mode degrees are at most $2(2s+1)$. For each error, divide the desired accuracy by the square root of the corresponding word count. Taking the largest required $b$ and the smallest required $\varepsilon$ gives \eqref{eq:11:11}.\end{proof}

\subsection{Eliminating off-diagonal internal components by finite sums along antidiagonals}\label{sub11:5}

\lead{Continuation of the proof of Proposition~\ref{p111}}Lemma~\ref{p112} applies by \eqref{eq:11:10} and the uniform bounds on $q_t$. Indeed, each coefficient of $[W,q_t]$ is bounded on a fixed window, so the coefficients of the first-order expression are $O(|t|)$. From here on, a quantity is said to be ``arbitrarily small'' if, once the finite window under consideration and the desired accuracy have been specified, this accuracy can be attained for sufficiently small $0<|t|$ and a correspondingly large finite box. We may treat all coefficients in the window simultaneously. We keep the cell sizes and internal matrices fixed. For $q_t$ we use a uniform exponential bound on each minimal cell interval, and for the right-hand side of \eqref{eq:11:10} we use the bound $C|t|^2 e^{-\rho' r}$ on each minimal interval in the interior. Here $r$ is the number of cells and $\rho'>0$. If \eqref{eq:11:10} fails near the boundary, then for intervals not contained in the interior window specified below it suffices to have the exponential bound $C e^{-\rho' r}$ on the left-hand side. We decrease $\rho'$ if necessary.

In the internal labels of the finite box, fix a nonempty set $F$ of sites and prescribe distinct output and input labels $a_j$ and $b_j$ at each of them. Outside $F$ the labels coincide and we give all choices equal weight. For an internal matrix $X$ write $X_{ab}$ for this matrix element. Denote its root mean square by $\|\cdot\|_{\rm av}$, always calculated by a finite sum. We have $\|X_{ab}\|_{\rm av}\le C_F\|X\|_2$. Indeed, we can take $C_F$ to be the square root of the product of the internal dimensions on $F$.

Let $\operatorname{tr}_0$ denote the normalized partial trace over the zero modes alone, and set
\eqn{
B_{ij}=c_i^*c_j-\delta_{ij}I/2,\qquad
 X[i,j]=4\operatorname{tr}_0(B_{ij}^* X).
}
The $B_{ij}$ are mutually orthogonal and have squared norm $1/4$. We have $\|X[i,j]\|_2\le2\|X\|_2$, and every interval contributing to $(X[i,j])_{ab}$ contains $F\cup\{i,j\}$. Thus if the interval bound for $X$ is $C e^{-\rho r}$, then for every integer $u$
\eqn{
\sum_{i+j=u}\|(X[i,j])_{ab}\|_{\rm av}\le C'_F .
}
Indeed, at most $r$ intervals of length $r$ contain a fixed site of $F$, and each interval contains at most $r$ relevant pairs. Intervals of length $r\ge s$ contribute at most $C_F' e^{-c s}$, where we choose $c>0$ by reducing the decay rate. This estimate remains valid if we replace $X$ by its commutator with a sum of fixed finite range. The support grows by a constant and the number of terms grows at most linearly in the length.

Use the operators from Section~\ref{sub11:4}, namely $q_{\rm int}=\operatorname{tr}_0 q_t$ and the quadratic form $q_{\rm tag}$. If the difference $d(a,b)=\sum_{j\in F}(D_j(a_j)-D_j(b_j))$ of the internal diagonal entries is nonzero, we can make $(q_{\rm int})_{ab}$ arbitrarily small in $\|\cdot\|_{\rm av}$. Indeed, we can apply Section~\ref{sub11:4} in a fixed large window and use the preceding tail estimate for terms extending outside the window, since they contain $F$.

Suppose $d(a,b)=0$. Set $j_* = \max F$ and $v=j_*+1$. In \eqref{eq:11:10} sum the quadratic coefficients with
\eqn{
i=v+l,\qquad j=v-l,\qquad -R\le l\le R
}
and then take the prescribed matrix element. The contribution of $[D,q_t]$ vanishes exactly. In the interior the expression $[T,q_t][i,j]$, with $h=\kappa^2/L$, equals
\eqn{
h\big(q_t[i-1,j]+q_t[i+1,j]-q_t[i,j-1]-q_t[i,j+1]\big).
}
Indeed, projection onto the quadratic coefficients commutes with taking the free commutator. Consecutive values of $l$ give cancellations, leaving just four terms at the endpoints. Explicitly, with $x=v-R,\ y=v+R$ the sum is
\eqn{
h\big(q_t[y+1,x]+q_t[x-1,y]-q_t[x,y+1]-q_t[y,x-1]\big).
}
In each term the two zero-mode positions are separated by $2R+1$, so the sum has $\|\cdot\|_{\rm av}$ norm at most $C_F e^{-c R}$. For the right-hand side of \eqref{eq:11:10}, choose the window where the equation holds to extend at least $R$ cells beyond both $F$ and $[v-R-2,v+R+2]$. The interior contribution is then bounded by $C_F |t|^2$ and the exterior contribution by $C_F e^{-c R}$. Thus
\eqn{
\left\|\sum_{l=-R}^{R}
       ([W,q_t][v+l,v-l])_{ab}\right\|_{\rm av}
       \le C_F\left(|t|+|t|^{-1}e^{-cR}\right).
}
For instance, we may take $R\ge 2c^{-1}\log(1/|t|)+2$.

Only now do we replace $q_t$ on the left-hand side by $q_{\rm int}+q_{\rm tag}$. We can make the resulting error arbitrarily small. Indeed, the difference also satisfies a uniform exponential bound on each interval. Among the commutators contributing to the left-hand side, the terms whose original intervals have length at least $s$ contribute at most $C_F e^{-c' s}$, by enlarging $F$ by the range of $W$ and applying the preceding tail estimate. The remaining terms depend only on finite matrices in a fixed neighborhood of $F$ and can be made arbitrarily accurate by Section~\ref{sub11:4}. We choose $s$ first according to the desired accuracy and then take $R$ larger, depending on $t$. At no point do we divide the error of Section~\ref{sub11:4} by $t$.

The off-diagonal internal components of $[W,q_{\rm tag}]$ vanish. For the prescribed quadratic coefficient of $[W,q_{\rm int}]$, only \eqref{eq:11:8} contributes. The internal diagonal values can differ only at $j\in F$, and the two positions in \eqref{eq:11:8} sum to $2v$ only when $j=j_*$ and we take $RR$. Thus after the substitution the sum is
\eqn[11:12]{
L^{-1}\big(g^R_{j_*}(a_{j_*})-g^R_{j_*}(b_{j_*})\big)
                         (q_{\rm int})_{ab}.
}
The coefficient is nonzero by Assumption~2. Hence for every fixed $F,a,b$ we can make $(q_{\rm int})_{ab}$ arbitrarily small. Projection onto the internal matrices of a fixed window amounts to averaging over the common labels outside it, so the off-diagonal component of this projection is arbitrarily small in HS norm as well. Denote the diagonal part of $q_{\rm int}$ by $\mathsf p$. Then on any prescribed window we can approximate $q_t$ by $\mathsf p+q_{\rm tag}$.

\subsection{Adjacent exchanges of labels of opposite parity}\label{sub11:6}

Exchange two labels of opposite parity at consecutive sites of the same type, i.e., at two cells at distance two. Taking these sites as $F$ gives $d(a,b)=0$. Apply $\operatorname{tr}_0$ to \eqref{eq:11:10} and take the matrix element between $a,b$. The partial trace annihilates $[T,q_t]$, and the contribution from $[D,q_t]$ also vanishes. In the presence of a boundary, reduce the boundary error to $O(|t|^2)$ as above. After dividing by $t$, replace $q_t$ in $[W,q_t]$ by $\mathsf p+q_{\rm tag}$. As above the fixed-window approximation and the exponential bounds for intervals extending beyond it make the substitution error arbitrarily small. Since $\operatorname{tr}_0[W,q_{\rm tag}]=0$, the quantity
\eqn[11:13]{
\left\|(\operatorname{tr}_0 W)_{ab}
                 \big(\mathsf p(b)-\mathsf p(a)\big)\right\|_{\rm av}
}
is arbitrarily small. In both $\mathsf p(a),\mathsf p(b)$ the labels outside $F$ are the same.

We now use Assumption~3 (see \gotoch{14} and \gotoch{17}). Since $W$ has range at most three cells and this exchange is generated by a purely internal term, $(\operatorname{tr}_0 W)_{ab}$ depends only on these three cells. We may use the minimum of the absolute values of finitely many nonzero entries. Thus for all such exchanges in any finite range of positions and for each prescribed pair of labels we can simultaneously guarantee the bound
\eqn{
\|\mathsf p(b)-\mathsf p(a)\|_{\rm av}\le\delta
}
for any $\delta>0$. Here $\delta$ denotes the error. We choose the ranges of positions below in advance according to the final accuracy, independently of $t$.

\subsection{Reduction to one-body terms by finitely many exchanges}\label{sub11:7}

Suppose $\mathsf p$ has exponential decay rate $\rho>2\log 2$ on minimal intervals. On a fixed central window $J$ we approximate $\mathsf p$ to arbitrary accuracy by a sum of one-body terms common to all cells of each type. All averages are taken by choosing labels independently and uniformly at each site of the finite box.

\minor{Differences between labels of the same parity}

Index just the sites of type $A$ by consecutive integers. At one such site $x$ compare two labels $a,a'$ of the same parity. As a function of the remaining labels, set
\eqn{
F_x=\mathsf p(a)-\mathsf p(a')
}
and define $F_{x,m}$ to be the difference formed using only terms whose minimal intervals lie entirely within the interval of sites of type $A$ from $x-m$ to $x+m$ together with the intervening sites of type $B$. Since only terms containing $x$ contribute,
\eqn[11:14]{
\|F_x\|_{\rm av}\le C,\qquad
 \|F_x-F_{x,m}\|_{\rm av}\le
          T_m=C(1+m)^C e^{-2\rho m}.
}
The constant $C$ may depend on the dimensions of the two types, among other parameters. We fix the label at $x$ and as yet impose no conditions on the other labels.

Consider a fixed range containing $J$ and a reference site of each type. For all $x$ in this range we use a common site of type $A$ with index $y$ satisfying
\eqn{
2m+4<y-x\le 3m.
}
To do so, take $m$ sufficiently large and choose $y$ accordingly. From $x-m$ to $y+m$, prescribe the parity opposite to $a$ at all the sites of type $A$ except one distinguished site. Draw independent labels under this condition for a sequence shortened by one site. Compare inserting $a$ or $a'$ into it at $x$ with inserting the same label at $y$. Use the same independent uniform sequence for the labels of type $B$ and for those outside the range. Moving just the insertion point one step to the right at a time, we can apply the exchange of the preceding subsection at each step.

Denote the root mean square under this condition by $\|\cdot\|_{\rm cond}$. At each step the parity constraints increase the norm by a factor at most $2^{3m}$. Indeed, we prescribe at most $5m$ parities, each with probability $1/2$. We can average over all admissible values of the label exchanged with the inserted one. Thus
\eqn{
\|F_{x,m}-F_{y,m}\|_{\rm cond}
       \le C2^{3m}(T_m+m\delta)=:U_m.
}
The two variables on the left are independent. Indeed, even allowing for the shift by one site upon insertion, the two local ranges they use are disjoint. The mean square of their difference is therefore the sum of their two variances and the squared modulus of the difference of their means. Taking $c_m(a,a')$ to be the conditional mean of $F_{y,m}$ gives
\eqn{
\|F_{x,m}-c_m(a,a')\|_{\rm cond}\le U_m .
}
This constant is independent of $x$. The function $F_{y,m}$ sees only the $m$ sites of type $A$ on each side of $y$ and the intervening sites of type $B$, whose conditional distribution is the same for every $x$.

\minor{Returning to averages without parity constraints}

Under the original distribution consider the $3m$ sites of type $A$ on each side of $x$. Let $E$ be the event that each side has at least $m$ labels of the opposite parity. The count on each side has mean $3m/2$ and variance $3m/4$, so $\Pr(E^c)\le6/m$. On $E$, we can move the nearest $m$ labels of opposite parity on each side, in order, to the $m$ positions nearest $x$ on that side. Denote this operation by $R_m$. It uses at most $3m^2$ adjacent exchanges of labels of opposite parity on each side and leaves $x$ fixed.

Fixing the parity pattern at the $6m$ sites on the two sides determines the sequence of operations. At every step the labels are still independent and uniform within their parities. The cost of conditioning in each exchange error is at most $C2^{3m}$. The cost of fixing $a$ or $a'$ at $x$ is absorbed in the constant. For the tail outside the final range, multiply \eqref{eq:11:14} by the same factor. Hence
\eqn{
\|1_E(F_x-F_{x,m}\circ R_m)\|_{\rm av}
                 \le C2^{3m}(m^2\delta+T_m).
}
On $E$ the distribution of $F_{x,m}\circ R_m$ is the conditional distribution of $F_{x,m}$ obtained above. Consequently
\eqn{
\|1_E(F_x-c_m(a,a'))\|_{\rm av}
       \le U_m+C2^{3m}(m^2\delta+T_m)=:V_m .
}
By taking $m$ sufficiently large and then $\delta$ sufficiently small, we can make $V_m$ arbitrarily small. From $\Pr(E)\ge1/2$ and \eqref{eq:11:14} we have $|c_m(a,a')|\le\sqrt2(C+V_m)$. Applying Cauchy--Schwarz on the complementary event gives
\eqn{
\mathbb E|F_x-c_m(a,a')|
                        \le V_m+C'(1+V_m)m^{-1/2}.
}
This first absolute moment bound suffices since every basis function on a fixed finite window is bounded. The argument for type $B$ is identical.

\minor{Conclusion in the diagonal basis}

For each type, take an orthonormal basis of functions of the labels consisting of the constant, the parity $\pm1$ and functions of mean zero separately within each parity. A product basis coefficient in the window involving a factor of the last kind can be expressed using differences between labels of the same parity at that site. Upon substituting the constant approximation obtained above, the average vanishes if any other site has a nonconstant factor. A one-body coefficient is arbitrarily close to its counterpart at the reference site of the same type. The increase in the error depends only on the fixed window and the basis.

It remains to treat products of parities alone. A product basis coefficient changes by at most $C\delta$ upon exchanging consecutive positions of the same type. Indeed, when the parities agree the test function is unchanged, and when they differ we can interchange the variables in the average and use Section~\ref{sub11:6}. Move one-body coefficients to the reference site of the same type. For a coefficient involving at least two sites, move just one of them to a distant unoccupied site of the same type while leaving all other sites fixed. A transposition over distance $d$ requires $O(d)$ adjacent exchanges. The resulting coefficient is small by exponential decay in the diameter, and the error from the move is $O(d\delta)$. Choose $d$ first and then $\delta$.

\minor{Completion of the proof of Proposition~\ref{p111}}

Perform these operations on a fixed window containing the prescribed window $U$. Take the mean-zero one-body components of $\mathsf p$ at the reference sites of the two types as $q_A,q_B$, and choose $f$ by the construction of Lemma~\ref{p112}. Allow an error of less than $\eta/3$ for each of the three approximations, those for the diagonal components, the off-diagonal internal components and the zero modes. The triangle inequality gives \eqref{eq:11:2}. Indeed, fixing the locations of the required exchanges and their tolerances determines the windows and accuracies needed in Sections~\ref{sub11:5} and~\ref{sub11:6}. Since the number of basis elements in a window is finite, we can divide the tolerance for each coefficient by the square root of that number. Finally take $|t|$ small and enlarge the box enough to control the boundary error. The choice is uniform over all candidates.\end{proof}

%% file: proof/ch12.tex
\tech{12}{Eliminating odd parity from the first-order equation for alternating cells}{Elimination of the odd component}

Each cell $j$ has a finite-dimensional internal space $\mathcal K_j$ with parity and a single fermion mode. The cells may have period two. We impose no conditions on the dimension of the internal space or the dimensions of the eigenspaces of the internal parity $P_j^{\rm int}$. Take $P_j=P_j^{\rm int}(-1)^{n_j}$ as the total parity letter, and let $c_j$ be the annihilation operator with the intercell Jordan--Wigner string $\prod_{k<j}P_k$. Truncating the strings at a common left endpoint, we find that the even local term
\eqn{
T=J\sum_j(c_j^*c_{j+1}+c_{j+1}^*c_j)+\nu\sum_j c_j^*c_j,
                \qquad J\in\mathbb R\setminus\{0\},\quad\nu\in\mathbb R
}
is a nearest-neighbor interaction in the physical spin representation.

In addition, let $D=\sum_j D_j$, where each $D_j$ is a bounded self-adjoint single-cell term acting only on the internal space, with $[D_j,P_j^{\rm int}]=0$. The coefficients may have period two. The real diagonal internal term from \gotoch{11} satisfies these hypotheses. We also allow $D=0$.

\begin{lem}[Local bound on the odd component]\label{p121}Fix $A,\rho>0$ and let $R$ be a sufficiently large integer. On a finite box containing $[-3R-3,3R+3]$, set $K=[T+D,\cdot]$. Suppose that each minimal-interval component of a matrix $q$ of odd physical parity satisfies $\|q_I\|_2\le A e^{-\rho|I|}$, and that for $I$ contained in the indicated interior interval we have $\|(Kq)_I\|_2\le R^{-1}e^{-\rho|I|}$. Then for $2s+1\le R$
\eqn{
\|\mathsf P_{[-s,s]}q\|_2^2\le C_3(1+\log R)R^{-1/2}.
}
The constant is independent of the box length and $R$. We allow position dependence and include products of internal degrees of freedom and zero modes.
\end{lem}

\subhead{An auxiliary operator on a finite interval of cells}
\begin{proof} First work on a finite interval $I=[l,r]$. Take $l$ as the left endpoint for the Jordan--Wigner strings. Within each cell, order the internal degrees of freedom after the zero mode. Attach to each odd internal operator the Jordan--Wigner string of all preceding parities, including the zero-mode parity in its own cell. In this order the odd internal operators anticommute with every odd zero-mode letter. At each cell choose an internal matrix from a basis of definite parity orthonormal for the normalized HS inner product, and multiply in cell order.

In the zero-mode operator space take two orthogonal letters at each site,
\eqn{
e_{j,+}=\sqrt2\,c_j^*,\qquad e_{j,-}=\sqrt2\,c_j
}
and identify their exterior products with fully antisymmetrized Clifford products. In particular, the exterior product using both letters on a site is $2n_j-1$, and using neither gives the identity. Multiply each zero-mode product by the internal products above. This gives an orthonormal basis of the physical matrix space for the normalized HS inner product. Indeed, upon returning to the physical tensor product, the parity string acting on each cell is determined by the number of odd letters to its right modulo two. At the first site from the right where two basis words differ, the strings from the right coincide, so local orthogonality applies. The same argument applies to the order within a cell. The number of basis vectors equals the dimension of the matrix space.

Let $S$ be the right shift on $I$, vanishing at the right endpoint. Put $h=J(S+S^*)+\nu I$. Let $T_I$ be the Hamiltonian restricted to terms inside $I$. The zero-mode part of $K_I=[T_I+D_I,\cdot]$ leaves the internal product unchanged and acts on the exterior products of zero modes by
\eqn{
K_I-\operatorname{ad}_{D_I}=d\Gamma_{\wedge}\!\begin{pmatrix}h&0\\0&-h\end{pmatrix}.
}
Here $d\Gamma_{\wedge}$ applies the matrix to each exterior factor in turn and sums the results. Indeed, the commutator acts by $h$ on creation letters and by $-h$ on annihilation letters, and vanishes on internal operators. The Leibniz rule for commutators and antisymmetrization give the formula.

Define a self-adjoint auxiliary operator by
\eqn{
L_I=d\Gamma_{\wedge}\!\begin{pmatrix}i(S-S^*)&0\\0&-i(S-S^*)\end{pmatrix}
}
with the identity action on the internal products. Since $D_I$ is an even operator acting only on the internal sector, $\operatorname{ad}_{D_I}$ preserves each zero-mode exterior product and commutes with $L_I$. The auxiliary operator need not be a commutator with a physical Hamiltonian. The action on exterior products preserves Lie brackets. Hence, since $S^*S-SS^*=|l\rangle\langle l|-|r\rangle\langle r|$,
\eqn[12:1]{
[K_I,L_I]=2iJ\sum_{\sigma=\pm}
              (N_{l,\sigma}^{\wedge}-N_{r,\sigma}^{\wedge}),
}
where $N_{j,\sigma}^{\wedge}$ is the projection onto products containing the corresponding exterior letter.

\subhead{The left endpoint of an operator of odd physical parity}

Embed an operator of odd physical parity in an interval with margins on both sides of its support. The right margin has no exterior letters. Adding one cell to the left margin multiplies every existing odd letter by the total parity $P_{l-1}$ of the new cell. The original product contains an odd number of odd letters, so to represent the same physical operator we insert a single factor $P_{l-1}$ on the new cell. Its zero-mode part is $1-2n_{l-1}$, which occupies both exterior letters. This is independent of which odd internal letters occur. Thus both letters are occupied in the left margin of an odd operator and both are vacant in the right margin.

The operator $L_I$ is a sum of terms that move a letter to a vacant slot of the same type at a neighboring cell. On a bond entirely within a margin, the two slots are either both occupied or both vacant, so the action vanishes. Extending a margin leaves the action on existing bonds unchanged, since the two letters added on the left increase the exterior degree by an even number and the additional parity factor in the internal sector is also even. Thus, writing $L=L_I$ in a finite box with margins of at least two cells, its action on a local operator of odd physical parity is independent of any additional margins and enlarges the support by at most one cell on each side. The same support bound holds for $K=[T+D,\cdot]$. With margins of at least two cells on each side, \eqref{eq:12:1} gives
\eqn[12:2]{
[K,L]q=4iJ q
}
for every odd local operator with these margins.

\subhead{A finite-interval inequality in two steps}

In the finite box $\mathcal J$, suppose that on the interior interval $[-3R-3,3R+3]$ an odd matrix $q$ satisfies
\eqn[12:3]{
\|q_I\|_2\le A e^{-\rho|I|},\qquad
 \|(Kq)_I\|_2\le\epsilon e^{-\rho |I|}.
}
We require the first bound on all intervals. Here $K$ is the commutator $[T+D,\cdot]$ on the full finite box. The choice of coefficients at the ends does not affect the argument provided that the coefficients agree in the indicated interior. Assume $\epsilon\le 1/R$, where $R$ is a large integer.

Set $\chi_R(x)=\max(0,\min(1,2-|x|/R))$. Multiply each component whose minimal interval has left endpoint $x$ and length $r$ by $\chi_R(x)\mathbf{1}_{r\le R}$, and denote the resulting matrix by $v$. Its support lies in $[-2R,3R]$, so \eqref{eq:12:2} applies to $v$. Since $T+D$ is self-adjoint, $K$ is self-adjoint for the normalized HS inner product. Thus \eqref{eq:12:2} and $L=L^*$ give
\eqn[12:4]{
4|J|\|v\|_2^2\le 2\|Kv\|_2\,\|Lv\|_2 .
}
In the decomposition by minimal intervals, the matrix of the auxiliary operator $L$, like that of $K$, moves either endpoint by at most one cell. The preceding argument proves this for expansion, and symmetry gives it for contraction. To estimate the action on an input of length $r$, it suffices to calculate on an interval with margins of two cells on each side. The exterior degree is at most $2(r+4)$, so the block norm is $O(1+r)$. The same holds for $K$.

We claim that
\eqn[12:5]{
\begin{aligned}
 \|Kv\|_2 &\le C\left(\sqrt R\,\epsilon+R^{-1/2}
                      +R^{3/2}e^{-\rho(R-2)}\right)
                 \le C'R^{-1/2},\\
 \|Lv\|_2 &\le C\sqrt R .
 \end{aligned}
}
Indeed, denoting by $M$ the multiplier used to form $v$, write $Kv=M Kq+[K,M]q$. The estimate on the first term follows from \eqref{eq:12:3}. For the second, outputs away from the length cutoff acquire a factor $1/R$, and only lengths $r\ge R-2$ can cross the cutoff. Each output has a bounded number of inputs, and there are $O(R)$ possible left endpoints. Orthogonal summation gives \eqref{eq:12:5}.

First, \eqref{eq:12:4} and \eqref{eq:12:5} give $\|v\|_2\le C''$. Splitting the same $v$ into the parts with $r\le p$ and $r>p$ and estimating the action of $L$ again, we obtain
\eqn{
\|Lv\|_2\le C_1(1+p)\|v\|_2+
                    C_2\sqrt R(1+p)e^{-\rho p}.
}
Taking $p=\lceil(\log R)/\rho\rceil$ and returning to \eqref{eq:12:4} gives
\eqn[12:6]{
   \|\mathsf P_{[-s,s]}q\|_2^2
    \le \|v\|_2^2\le C_3(1+\log R) R^{-1/2}
          \qquad(2s+1\le R).
}
The constant is independent of the box length and $R$. Both steps of the estimate take place in a single finite box and require no spatial averaging.

When we use \eqref{eq:10:1} of \gotoch{10} through order $J=1$, the first-order term on the selected space is $T+D$, as verified in Section~\ref{sub11:3}. The expansion order and the hopping constant $J$ in this section are distinct quantities denoted by the same letter. Since we can take $\epsilon\le C_* |t|$ in the interior, we choose $R$ according to the desired accuracy, then $|t|$, and finally the margins.\end{proof}

%% file: proof/ch13.tex
\tech{13}{Distinguishing eigenstates by endpoint responses after removing the zero mode}{Endpoint responses}

\subhead{Setting}

Consider an analytic family $H$ of finite-dimensional self-adjoint matrices. Assume that the matrix entries admit holomorphic extensions from real to complex parameter values. We work on the space obtained by removing one known protected fermionic mode. Its energy $\mu$ may be zero. When the parity of the remaining fermions is conserved, $H$ is a direct sum of even and odd blocks, and the operator $B$ associated with the endpoint is odd. Let $E_i,\Pi_i$ denote a simple eigenvalue of interest and its projection. Taking the inverses only in the opposite parity sector, set
\eqn[13:1]{
\begin{aligned}
 g_i&=\operatorname{Tr}\!\left(\Pi_i B(E_i+\mu-H)^{-1}B^*\right)\\
    &\quad-\operatorname{Tr}\!\left(\Pi_i B^*(E_i-\mu-H)^{-1}B\right).
 \end{aligned}
}
In the spectral decomposition for real parameters, the numerators in the first and second terms are $|\langle j|B^*|i\rangle|^2$ and $|\langle j|B|i\rangle|^2$, respectively. For complex parameters we extend $B^*$ holomorphically in its own right from its matrix values at real parameters. Eigenvalues outside the set of interest may coincide with one another. The only requirement on the denominators is that the specified $E_i\pm\mu$ lie outside the spectrum of the opposite parity sector.

Choose a set of eigenvalues of interest in each parity sector. Assume that the monodromy acts doubly transitively on each set and can permute the two sets independently. For instance, it suffices that each set have at least four elements and that the monodromy group contain the direct product of the two alternating groups. This monodromy hypothesis must be established separately.

\begin{lem}[Separation of endpoint responses]\label{p131}To show that at a generic point all the expressions \eqref{eq:13:1} for the eigenvalues of interest are defined and pairwise distinct, it suffices to exhibit one pair in each parity sector for which the responses are defined and distinct. This test may be made in a limit in which the chosen eigenstates remain isolated and the required denominators are nonzero.
\end{lem}
\begin{proof} The derivative of the characteristic polynomial and the adjugate give the projection for a simple eigenvalue by
\eqn{
\Pi_i=\frac{\operatorname{adj}(E_i I-H)}
             {(\partial_z\det(z I-H))|_{z=E_i}}.
}
Thus a permutation of the branches acts by the same permutation on the determinants required for invertibility and on the $g_i$. One example in each sector suffices to show that none of the determinants vanishes identically. If two of the $g_i$ of the same parity coincide as functions, they all coincide within that sector, since the two indices can be taken to any ordered pair of distinct indices. If a single identity holds across the parity sectors, independent permutations in the two sectors force all the values in both sectors to coincide. Either conclusion contradicts the specialization. There are only finitely many nonvanishing conditions, so all hold simultaneously at a generic point. Even if degeneracies occur in the limit, the projection and the response vary continuously provided the chosen eigenvalue remains isolated and the inverses exist.\end{proof}

\subhead{Calculation at a free-fermion specialization}

Let $\alpha$ denote the frozen symbols and sensor labels. At the specialization let the Hamiltonian for each $\alpha$ be $C_\alpha I+d\Gamma(\mu I+J_\alpha)$, and let $B=d(r)$ be a label-preserving annihilation operator. Here $J_\alpha$ is an invertible one-particle matrix on the space with the known zero mode removed, and $r$ is a vector in that space. Write $u_j$ for the normalized eigenvectors and $\lambda_j$ for their eigenvalues.

In a state with occupation set $S$, if $j\notin S$, creation gives the denominator $-\lambda_j$. If $j\in S$, annihilation gives the denominator $\lambda_j$, but the numerator carries a minus sign. Thus the contributions in the two cases have the same form, giving
\eqn[13:2]{
g_{\alpha,S}
             =-\sum_j\frac{|u_j^*r|^2}{\lambda_j}
             =-r^*J_\alpha^{-1}r .
}
This formula alone cannot distinguish different occupation sets with the same label. Distinct values for two different labels, however, give the test needed above. Multiplying the endpoint operator $d(r)$ by total parity does not affect the calculation of squared absolute values.

\subhead{Dependence on the difference vector}

At an ordinary site, let $A_i$ be the input, $B_i$ the output, and $C_i$ the auxiliary vertex, and put $d_i=A_i/a-B_i/b$. The internal term at the site is
\eqn{
p_i d_i d_i^*+X_i C_i C_i^*
                    +u_i(C_i d_i^*+d_i C_i^*) .
}
Set $u_i=0$ if there is no auxiliary vertex. The remaining terms are tracks connecting adjacent ordinary sites or direct connections from one output to the next input. The internal term is the only term crossing from the input side of a site to its output side.

Let $J$ be the one-particle matrix including the zero mode, and let $v$ span its kernel. In $v$, the component at $A_i$ is $a$, the component at $B_i$ is $b$ and the component at $C_i$ vanishes. Thus $d_i^*v=0$. Set $P_v=vv^*/\|v\|^2$, and assume that an endpoint vector $s$ supported entirely on the input side of one ordinary site satisfies $v^*s\ne0$. Set $r=(I-P_v)s$. If $s$ is supported entirely on the output side of the site, the same argument applies with left and right interchanged. Assume that $s$ and $v$ are independent of $p_i$.

Put $x=J^+r$. The superscript $+$ denotes the operator that vanishes on the kernel and acts as the inverse on its orthogonal complement. Let $v_R$ be the restriction of $v$ to the output of this site and all vertices to its right, extended by zero elsewhere. By $Jv=0$ and the form of the term crossing the interior of the site,
\eqn{
Jv_R=-p_i d_i-u_i C_i .
}
Indeed, $v_R$ vanishes on the support of the input-side terms, while the output-side terms act on it just as they act on $v$. The internal term itself annihilates $v$, and $d_i^* v_R=-1$. Hence
\eqn{
-p_i d_i^*x-u_i C_i^*x
              =v_R^*Jx=-\frac{\|v_R\|^2}{\|v\|^2} v^*s .
}
The equation at the auxiliary vertex is $X_i C_i^*x+u_i d_i^*x=0$, so for $X_i\ne0$ we have
\eqn[13:3]{
\left(p_i-\frac{u_i^2}{X_i}\right)d_i^*x
          =\frac{\|v_R\|^2}{\|v\|^2}v^*s\ne0 .
}
In particular, $d_i^*x\ne0$. Differentiating the inverse on the orthogonal complement with $v$ fixed gives
\eqn[13:4]{
\frac{\partial}{\partial p_i}\big(-r^*J^+r\big)=|d_i^*x|^2>0 .
}
Hence two labels that agree in all other data and differ only in a binary tag at one site, giving two distinct nearby values of $p_i$ there, have different responses. There is no need to vary the parameters independently at each position. In comparing two labels, we simply match the tags at all but one position. The endpoint condition $v^*s\ne0$ is essential here. The conclusion of \eqref{eq:13:3} need not follow from this argument for arbitrary endpoint vectors orthogonal to the zero mode.

\subhead{Conditions for avoiding eigenvalue degeneracies}

For the one-particle spectra of the two chosen labels, assume the following property. In any linear identity with constant coefficients involving $C_\alpha$, $\mu$, and eigenvalues of other labels or short intervals, the coefficients of the $\lambda_{\alpha,j}$ are all equal within each chosen label. Assume that each label has at least three modes.

At a generic point of the free-fermion specialization, the eigenvalue $E_i$ of a partially occupied state of a chosen label is isolated from the eigenvalues of all other states, and $E_i\pm\mu$ do not occur in the opposite parity sector. Indeed, in a putative equality with a sum of energies for another label or for short intervals, the occupation indicator vector of the label in question is nonconstant. Within one label, the difference of the indicators of two distinct occupation sets is also nonconstant if one of them represents partial occupation. The argument still applies if splitting increases the number of protected modes for some labels, since these modes contribute integer multiples of $\mu$.

Thus, for the two labels in \eqref{eq:13:4}, take states with one occupied mode for odd parity and two for even parity. This gives two isolated states with distinct responses in each parity sector. We assume that the eigenvalues continuing from these partially occupied states belong to the sets of interest. The generic set on which the linear-identity argument applies has nonempty intersection with the set on which the nonvanishing conditions from \eqref{eq:13:4} hold simultaneously.

To realize this specialization by high-energy sensors, write $H=M S+D$ for finitely many labels and take $M\to\infty$. Transitions between distinct spectral clusters of $S$ contribute to \eqref{eq:13:1} only at order $O(M^{-1})$. Within each cluster we use the compression of $D$ and assume that the compression of $B$ is the label-preserving operator $d(r)$. Isolation and invertibility as established above imply convergence to the compressed response for each chosen state. If we also send small sensor parameters to zero within the compression, we first secure finitely many nonzero differences in that limit, then reverse the order of the limits by taking small positive parameters followed by large finite $M$.

%% file: proof/ch14.tex
\tech{14}{Second-order exchange across an intervening cell}{Second-order exchange}

\begin{lem}[Second-order exchange coefficient]\label{p141}Take the outer cells to be of the same type, with types $A,B,A$ in order. The case $B,A,B$ is identical. Exchange two selected labels of opposite internal parity in the outer cells, leaving any one selected label fixed in the middle. Assume that label counts are conserved on at most three cells. Then the coefficient for this exchange in \gotoch{11}, equation \eqref{eq:11:13}, is nonzero at a generic point of any family admitting the following test.
\end{lem}
\subhead{A free-fermion test}

\begin{proof} Up to a constant, the first-order term at a cut is the hopping between the right contact $x$ of one cell and the left contact $y$ of the next. The exchange requires both edges. At second order the only contribution uses each of these two hoppings once, with an intervening inverse at the energy $E$ before the exchange, namely $(E-H_0)^{-1}$. After one edge acts, one outer label has already reached its final value and the other retains its initial value. The counts of the two labels have changed, so the intermediate state avoids the pole of this inverse.

Take the main register to be free for each frozen label. For a fixed one-particle matrix of $A$, choose two Slater states, neither empty nor full, differing only in the occupation of one mode $u$. Let its eigenvalue be $\lambda\ne0$. Transfer $u$ from one outer cell to the other. Specify any partial occupation in $B$ as well. Write the one-particle matrix of $B$, \textbf{including} the zero mode, as $J_B$. Up to a basis sign and the product of the coefficients at the cuts, the desired amplitude is
\eqn[14:S]{
\langle x_A,u\rangle\langle u,y_A\rangle
                     \langle x_B,(\lambda-J_B)^{-1}y_B\rangle .
}
Indeed, let $\nu$ be the energy of an intermediate eigenmode. If it is empty, the first hop is from the left, giving the denominator $\lambda-\nu$. If it is occupied, the first hop is to the right, giving the denominator $\nu-\lambda$, but one extra anticommutation is required to put the outer creation and annihilation operators in the same order. Thus both cases yield $(\lambda-\nu)^{-1}$ with the same sign. Since the state to which the middle cell returns is fixed, we cannot use two different intermediate modes. This also applies to the zero mode. Gathering the exterior-product factors of the zero modes before taking the partial trace gives the amplitude \eqref{eq:14:S}. We never average in the physical spin basis while ignoring the signs of fermionic reordering.

\subhead{Nonvanishing}

For each type choose a word with no internal $W$. Eliminating the leaves at all ordinary sites gives a tridiagonal path including the left and right open tracks, with intrasite couplings that are nonzero constant multiples of $p_i+g_i^2/(z-X_i)$. Here $x_B$ is the right terminal of the path, and $y_B$ is the point on the left open track farthest from its terminal. Thus the inverse matrix element from $y_B$ to $x_B$ is, up to a nonzero constant, the product of the off-diagonal entries along this portion of the path times the determinant of the open track to the right of $x_B$, divided by the full determinant after elimination. This follows by expanding the cofactor along the unique path.

Initially, set the control-induced variation of the leaves to zero and take $p_i=p$, $X_i=X$, and $g_i=g$ at all ordinary sites, including the first leaf in this prescription. The argument for avoiding coincidences in \gotoch{5} still applies. In the decomposition at $p=g=0$ used to avoid track eigenvalues, we merely acquire one more isolated eigenvalue $X$. In the argument with $p,g\ne0$ and $X\to+\infty$, we add $gd_1$ to the columns coupling to the leaves. The columns remain independent since its support is disjoint from those of the other columns. The large eigenvalues are still $X+O(1/X)$, and the Schur complement at $X$ is invertible. Thus, by avoiding coincidences with the track eigenvalues, $X$, and $X-g^2/p$, we ensure that at every nonzero eigenvalue of $A$ the numerator of the last factor in \eqref{eq:14:S} is nonzero. The same tridiagonal equations imply that $u$ is nonzero at $y_A$. A zero at $x_A$ would require coincidence with an eigenvalue of the remaining track on the right. Otherwise the entire right side would vanish, and backward iteration would give the zero vector. This proves nonvanishing of the first two factors as well.

Now return to nearby generic values that distinguish the labels. The numerators above remain nonzero. Since $A$ and $B$ differ in their last record letter $D_\beta$, the two specified unsplit labels are distinct. By the one-particle linear independence property \hyperref[conditionFtwo]{(F2)}, the eigenvalue of $A$ denoted by $\lambda$ does not coincide with any eigenvalue of $B$. The specified partially occupied states at the two ends are also simple, for instance if we use occupation numbers one and two. Even with off-diagonal transitions turned off as we return from the sensor limit, the energies $E_{\rm mid}\pm\lambda$ entering the denominators generically do not coincide with another eigenvalue of the middle cell. Here $E_{\rm mid}$ is the energy of the specified middle label. Indeed, $\lambda$ has just one nonzero coefficient in a one-particle group distinct from those of every label of the middle cell. Thus contributions from different high-energy sensor clusters tend to zero, and the contribution from the same cluster converges to the inverse of the compression.

One pair of outer labels and one example for each parity in the middle suffice for this argument. The nonvanishing conditions expressed in terms of simple eigenprojections and inverses can be transported by monodromy acting independently on the even and odd sets at the ends and on each set in the middle. They therefore hold simultaneously for all choices at a generic point. To ensure that the specialized eigenvalues belong to the selected sets, first number them at a generic frozen point, then turn on sufficiently small word-transition coefficients and follow the same indices.\end{proof}

%% file: proof/ch15.tex
\tech{15}{Permutation sum over shortest paths}{Permutation sum over shortest paths}

Index consecutive cells by $0,1,\ldots,r$ and denote the unperturbed cell Hamiltonians by $A_j$. In this section indices indicate position irrespective of cell type. Let the input $I$ and output $F$ be product eigenstates with the same total energy $E$. On edge $i$ the first-order operator $V_i$ is a sum of products of matrices on the left and right cells,
\eqn{
V_i=\sum_\alpha R_{i-1,\alpha} L_{i,\alpha}.
}
We use ordinary tensor products and absorb fermionic signs into the definitions of the two factors. Let $Q_E$ be the orthogonal projection onto the space of total energy $E$. Let $G$ denote the restriction of $(E-H_0)^{-1}$ to its orthogonal complement, extended by zero on the range of the projection.

\begin{lem}[Sum over paths using each edge exactly once]\label{p151}
Suppose that parity requires each edge to be used once and that paths of this kind have energy $E$ only at their initial and final states. At order $r$ the $F,I$ matrix element of the connected expansion equals
\eqn[15:2]{
\langle F|V(GV)^{r-1}|I\rangle,
                \qquad V=\sum_i V_i .
}
We justify this equality explicitly to avoid overlooking intermediate degeneracies. Write $Y$ for the inverse formal transformation, so $HY=Y\widetilde H$. We have $Y_0=1$, and $\widetilde H_j$ preserves energy. As explained in the section on the local transformation, the coefficients of $Y$ are also sums of products of the original operators with scalar coefficients depending only on the intermediate energies. Using subscripts for orders and writing the term of order $l$ in the bare perturbation as $B_l$, we have
\eqn[15:3]{
(E-E_a)(Y_s)_{aI}
   =\sum_{l=1}^s(B_lY_{s-l}-Y_{s-l}\widetilde H_l)_{aI}.
}
Set $s=r,a=F$. Among the negative terms on the right, those with $l<r$ pass through total energy $E$ at an intermediate step and hence vanish. Among the positive terms, only edge terms with $l=1$ survive. Now expand $Y$ recursively by the same equation. On concatenating with the path already extracted, we have $E-E_a\ne0$ at intermediate steps, and again the negative terms do not contribute. This yields \eqref{eq:15:2}.

Write $a_j$ and $b_j$ for the input and output of each cell, and put $\Delta_j=E(b_j)-E(a_j)$ and $z_j=-\sum_{i<j}\Delta_i$. Define the endpoint column vectors by $u_\alpha=\langle b_0|R_{0,\alpha}|a_0\rangle$ and $v_\alpha=\langle b_r|L_{r,\alpha}|a_r\rangle$. In the interior, set
\eqn{
M_j(z)_{\beta\alpha}
  =\langle b_j|R_{j,\beta}(E(a_j)+z-A_j)^{-1}L_{j,\alpha}
       +L_{j,\alpha}(E(b_j)-z-A_j)^{-1}R_{j,\beta}|a_j\rangle .
}
Whenever the inverses exist on the required components, \eqref{eq:15:2} is given by the following product.
\eqn[15:4]{
v^{\mathsf T} M_{r-1}(z_{r-1})\cdots M_1(z_1)u.
}

\end{lem}
\begin{proof} Fix the index used at each edge. In each interior cell $j$ choose which of $L_j,R_j$ acts first and fix the eigenstate $c_j$ between the two actions. If $L_j$ acts first, set $\eta_j=E(c_j)-E(a_j)$. If $R_j$ acts first, set $\eta_j=E(b_j)-E(c_j)$. Taking $\eta_0=0,\eta_r=\Delta_r$, we obtain the energy increments for the edges,
\eqn{
\delta_i=\Delta_{i-1}-\eta_{i-1}+\eta_i,\qquad
 \delta_1+\cdots+\delta_j=\eta_j-z_j .
}
Their sum is zero. The product of matrix elements is the same for all permutations respecting the local order constraints.

Suppose that $R_j$ acts first at $l$ positions. For an admissible permutation $\pi$ put $s_k=\sum_{i\le k}\delta_{\pi(i)}$. Then
\eqn{
\sum_{\pi\ \text{admissible}}\prod_{k<r}s_k^{-1}
 =(-1)^l\prod_{k<r}(\delta_1+\cdots+\delta_k)^{-1}.
}
Indeed, expand each indicator of a reverse order constraint as one minus the indicator of the forward constraint. Every term with at least one missing constraint involves shuffling several sequences while preserving the order within each. If we include the final denominator $s_r$, the sum over shuffles is the product, over all sequences, of the products of the reciprocals of their partial sums. This follows by induction, grouping shuffles by the sequence containing the last entry. Multiply both sides by $s_r$ and then restrict to $s_r=0$. If there is more than one sequence, the result vanishes. Only the term with all constraints forward survives. The proof applies at generic points where all nonempty partial sums except the total are nonzero, and the resulting rational identity extends to every point where both sides are defined.

The operator $G$ contributes $-1/s_k$. Thus, if $L_j$ acts first, the denominator is $z_j-\eta_j$. If $R_j$ acts first, incorporating the sign from the permutation sum gives $\eta_j-z_j$. Summing over orders and intermediate states in each interior cell and then over the edge indices gives \eqref{eq:15:4}.\end{proof}

%% file: proof/ch16.tex
\tech{16}{Higher-order resonances coupling the two outer zero modes}{Higher-order resonances}

\subhead{The connected expansion and the two endpoint zero modes}

Arrange the cells in the order $B_0,A_1,B_1,\ldots,A_m,B_m$. Denote the internal input and output labels of the $A$ cells by $a_i,b_i$, respectively. Assume that they all have even internal parity and that the input and output sets are disjoint. At each $B$ cell the internal label is unchanged. Here $m$ is the number of $A$ cells, and there are $2m$ edges. At the origin set
\eqn{
\Delta_i=E(b_i)-E(a_i),\qquad
             S_j=\sum_{i\le j}\Delta_i,\qquad S_0=S_m=0 .
}
The two groups consist of states whose internal label counts agree with those of the input sequence and the output sequence, respectively. Assume that no other vector of counts gives this energy. The uniform fermion in each cell is an independent zero mode whose occupation is arbitrary in either group.

In the setting of the permutation sum over shortest paths, suppose that the part of the first derivative on each edge that changes parity on both sides is
\eqn[16:1]{
\gamma\,(c_R^* c_L+c_L^*c_R),\qquad \gamma\ne0,
}
where $R$ is the mode at the right contact of the left cell and $L$ is the mode at the left contact of the right cell. Here we use fermions that anticommute across the entire chain. Both contacts have nonzero components along the zero modes of their respective cells. The higher-order terms of the bare perturbation are also supported on a single cell or a single edge. The internal parameters of the closed cells may vary with the perturbation.

Consider a matrix element between the two groups that flips the zero-mode occupations at the two endpoints $B_0,B_m$ and leaves the remaining zero modes unchanged. At each endpoint we may independently choose $0\to1$ or $1\to0$. Since every edge must be used at least once, this matrix element vanishes below order $2m$. This is the lower bound on the order imposed by total parity that we also used for the transformation matrix in the connected expansion.

At order exactly $2m$, each edge is used only once. In every $A$ cell both actions must involve odd internal operators. Indeed, two actions on the zero mode would leave the label unchanged, while one action of each kind would change the internal parity. No intermediate state can belong to the input group. An $A$ cell acted upon once carries an odd label, and an $A$ cell acted upon twice carries a label outside the input set. Since every edge touches some $A$ cell, every nonempty initial segment of a path has one of these properties. The same argument in reverse applies to the output group. Thus in the recursion \eqref{eq:15:3} for the permutation sum over shortest paths, terms preserving the energy at an intermediate step do not contribute, and the shortest-path product \eqref{eq:15:2} applies as it stands.

Moreover, for $m\ge2$, all matrix elements of the connected expansion between the groups vanish below order $2m$. Here we assume that \eqref{eq:16:1} is the entire first-order two-cell term, including every contribution irrespective of parity. Indeed, each connected term must use all the edges from $A_1$ to $A_m$, numbering $2m-2$ in total. If the only action on either outermost $A$ cell is a single first-order term on the edge facing inward, it either changes the internal parity or preserves the internal label. It cannot take one even label to a different even label. The projections and inverse maps merely multiply matrix elements in the original product basis by scalars, so the argument still applies. Thus at each end we need either an additional action or a term of order at least two on the end edge. The two outermost $A$ cells are nonadjacent, so a single bare term cannot supply both extra actions. The total order is therefore at least $2m$.

Write $P$ for the parity of each cell. In the ordinary tensor product, we factor out the coefficient in \eqref{eq:16:1}, denoted by $\gamma$, and choose the two channels
\eqn[16:2]{
R_+=P c_R,\qquad R_-=-P c_R^*,\qquad
 L_+=c_L^*,\qquad L_-=c_L,
}
where henceforth $c_R,c_L$ act within their respective cells.

\lead{Domains of the inverses}For an interior cell, write $H$ for its closed Hamiltonian and $a,b$ for the input and output states, including the zero mode. In an $A$ cell, remove the zero-mode components from both contact operators. Fix the zero-mode occupation and write $P_-$ for the projection onto the subspace of odd internal parity. For an $A$ cell, the inverses used below at the two arguments $u=E_a+z, E_b-z$ are defined by
\eqn{
\mathcal R_A(u)=P_-\bigl(u I_{\operatorname{ran}P_-}-H|_{\operatorname{ran}P_-}\bigr)^{-1}P_-,
}
where we extend the inverse on the restricted space by zero to the original space. If both contacts use the zero mode, the internal label is unchanged. If only one does, the internal parity is wrong. Thus at regular points this restriction leaves the value unchanged. In particular, we need no inverse on the full space at $z=0$ or $E_b-E_a$. For a $B$ cell we retain the zero-mode contribution.

For a $B$ cell put $\mathcal R_B(u)=(u-H)^{-1}$ and evaluate it at arguments for which the inverse exists. Writing $C\in\{A,B\}$ for the cell type, define
\eqn[16:3]{
M^{ba}(z)_{\beta\alpha}
 =\langle b|R_\beta\mathcal R_C(E_a+z) L_\alpha
 +L_\alpha\mathcal R_C(E_b-z)R_\beta|a\rangle.
}
For $A$ cells the above restriction rules out poles from the zero mode even at $z=0,\Delta_i$.

The four matrix elements at order $2m$ agree, up to the common factor $\gamma^{2m}$, the nonzero zero-mode components at the endpoints and parity signs, with the four entries of the following $2\times 2$ matrix.
\eqn[16:4]{
M_{A_m}^{b_m a_m}(-S_{m-1})\,
 M_{B_{m-1}}^{cc}(-S_{m-1})\cdots
 M_{B_1}^{cc}(-S_1)\,
 M_{A_1}^{b_1 a_1}(0).
}
Here we have taken the internal labels of the interior $B$ cells all equal to $c$. The same formula holds for a general label sequence on replacing each $c$ by the corresponding label. This follows because each endpoint vector in the permutation sum \eqref{eq:15:4} has only one nonzero component. Consider the denominators associated with prefixes. An intermediate state in an $A$ cell has an odd label and so belongs to neither group. At an intermediate step in an interior $B$ cell, there is at least one output and one input among the $A$ cells, to the left and right respectively. Again the state belongs to neither group. Thus all the required inverses exist.

\Needspace{10\baselineskip}
\begin{prop}[Quadratic coefficient at the endpoints and nonvanishing on real arcs]\label{p161}
In the two-group setting above, suppose that \eqref{eq:16:4} is invertible. For the zero modes at positions $0,2m$ one can choose creation and annihilation signs $\sigma,\tau\in\{1,-1\}$ such that the Laurent polynomial $F(z,w)$ of the quadratic coefficient obtained by eliminating the interior zero modes has a nonzero coefficient of $z^0w^{2m}$ or $z^{2m}w^0$. Moreover, for any real $0<|c|<4$, every open arc of the curve
\eqn{
  |z|=|w|=1,\qquad \sigma(z+z^{-1})+\tau(w+w^{-1})=c
}
contains a point at which $F(z,w)\ne0$.
\end{prop}
\begin{proof} At least one of the four entries of \eqref{eq:16:4} is nonzero. Choose the corresponding pair of signs. We allow number-conserving hopping, pair creation and pair annihilation.

\minor{Elimination of the interior zero modes}

The entries of \eqref{eq:16:4} also give the coefficients of terms involving only the two outer zero modes. To see this, fix the internal labels and take the normalized trace over all interior zero modes, first removing the sign for the passage from the ordinary tensor product over cells back to fermions.

Indeed, in each interior cell write $p=\pm1$ for the parity sign of the internal label, $e=0,1$ for the zero-mode occupation and $\pi=p(-1)^e$ for the total parity. In \eqref{eq:16:3}, factor out the common sign $\pi$. In the row using $R_+$ the first and second terms then have signs $+,-$, respectively, and in the row using $R_-$ they have signs $-,+$. For the part in which both operators are internal, the remaining expression is independent of $e$. This follows immediately by ordering the internal modes first and the zero mode last. If just one operator uses the zero mode, the matrix element vanishes. If both do, we need only consider $B$ cells. Writing $\omega_L,\omega_R$ for the zero-mode components of the contact vectors, we find that the contribution to the $++$ entry after removal of the common factor is
\eqn{
\overline{\omega_R}\omega_L\left(\frac{1-e}{z}-\frac{e}{-z}\right)
 =\frac{\overline{\omega_R}\omega_L}{z}.
}
The contribution to the $--$ entry is $-\omega_R\overline{\omega_L}/z$, and there is no contribution to the other two entries. Thus the entire dependence of \eqref{eq:16:4} on the interior occupations is precisely the sign $\prod_{j=1}^{2m-1}(-1)^{e_j}$.

In the Jordan--Wigner representation, a fermionic monomial involving each outer mode once has the same interior parity sign in its matrix element flipping only the two endpoint occupations. All changes of internal labels preserve parity, so the matrix units implementing them are even and do not affect the comparison. Thus, after removing the sign and taking the normalized trace over the interior zero modes, a nonzero entry of \eqref{eq:16:4} gives a nonzero quadratic coefficient. This rules out apparent nonvanishing due solely to the choice of a single diagonal occupation configuration.

\minor{Support of the quadratic coefficient and the energy curve}

Even if we extract the same label changes on $A_1,\ldots,A_m$ in a longer finite interval, the connected terms of order $2m$ are supported between $B_0$ and $B_m$. Indeed, in addition to the $2m-2$ necessary interior edges, the two extra actions must touch $A_1,A_m$, respectively. There is no room for an edge farther out. Thus the calculation on this finite interval accounts for the entire coefficient at the endpoints. The spectral projections and inverse maps also give the same matrix elements because the contributions of states outside the support cancel in energy differences.

Number the cells $0,\ldots,2m$. Fourier transform the quadratic coefficient for the choice of creation and annihilation operators giving a nonzero entry above, and denote the resulting Laurent polynomial by $F(z,w)$. We use the same sign convention for the position exponents in both variables. For pair creation or annihilation we antisymmetrize the coefficients. The coefficient of $z^0 w^{2m}$ or $z^{2m}w^0$ is then nonzero, and all other exponent pairs also lie in $[0,2m]^2$. In the former case, for example, a unique term maximizes the linear functional $(i,j)\mapsto j-i$.

This property implies that for $\sigma,\tau=\pm1$ the Laurent polynomial
\eqn{
P(z,w)=\sigma(z+z^{-1})+\tau(w+w^{-1})-c
}
cannot divide $F$. Indeed, the leading part of $P$ with respect to the same linear functional has two terms. The leading part of a product is the product of the leading parts, and multiplying a binomial by a Laurent polynomial cannot yield a nonzero monomial. In the latter case we use the opposite linear functional.

In particular, if $-4<c<4,\ c\ne0$, then $F$ cannot vanish identically on any open arc in $|z|=|w|=1$ satisfying $P=0$. The polynomial $wP$, viewed as a quadratic in $w$, has discriminant $(c-\sigma(z+z^{-1}))^2-4$. The two values $c\pm2$ are distinct and neither equals $\pm2$, so the discriminant has four simple zeros. Since every zero of the square of a rational function has even order, the quadratic has no rational function root. If necessary, multiply $F$ by a power of $w$ and divide by $wP$, whose leading coefficient is constant. The remainder $A(z)w+B(z)$ has Laurent polynomial coefficients. On an open arc, $z$ takes infinitely many values. If $A$ were a nonzero polynomial, substituting $w=-B/A$ would give infinitely many zeros and hence make this rational function a root of the quadratic as an identity. Thus $A=0$ and then $B=0$, contradicting the nondivisibility just proved.\end{proof}

\subhead{Finitely many tests for nonvanishing of rational functions}

Assume henceforth that the monodromy group on the relevant set of even labels of $A$ contains the alternating group, and that we can independently fix the label of $B$ used in the argument. We need only be able to take the pair of $A$ labels chosen below to any ordered pair of distinct labels and to take one $B$ label to the desired label. We require no action on the entire spectrum of either type.

We use the two-track model with one protected mode. Let $k$ be the track length, take $\theta/\pi$ irrational and set
\eqn{
\delta_k=\cos((k+1)\theta)/\cos(k\theta),\qquad
 \delta=\delta_k+t,\qquad\kappa=\cos(k\theta).
}
In the basis used in the section on zero-mode scattering, the left contact $L$ of each cell is the mode $y$ assigned to the right at the far end of the left open track, and the right contact $R$ is $x=B/b$ at the last ordinary site. The contact vectors need not be normalized. We have $\langle v,L\rangle=\kappa,\ \langle v,R\rangle=1$, both nonzero. The coefficient in \eqref{eq:16:1} is $\gamma=\kappa$. Below, $A_i,B_i$ denote the input and output at a site of the one-particle matrix.

\begin{lem}[Nonvanishing of the transfer matrix determinants]\label{p162}In a parameter family containing the specializations below, for each fixed integer $d$ the following inequalities hold at a generic point.
\eqn[16:5]{
\det M_A^{ba}(d\Delta)\ne0
 \quad (a\ne b,\ \Delta=E_b-E_a),\qquad
 \det M_B^{cc}(d\Delta)\ne0 \quad(d\ne0).
}
Here $a,b,c$ are labels reachable by the above permutations. For $A$ this includes $d=0,1$.
\end{lem}
\minor{Specializations and test states}

\begin{proof} In the test we conserve the occupation number outside the protected mode for both types. For example, freeze the movable part to $U^n D_0^n$ and append the fixed letter $D_\beta$ for each type. There are no internal tracks, all sites are ordinary, and the protected vector, including the open tracks at both ends, is $v$. Take the $n$th ordinary site to be a tagged $U$ and choose two words differing only in the value of that tag. Take the same one-particle matrix $h$ for the two words. Assume we can vary the tag energy difference $\Delta$ independently. Set the remaining coefficients that change the word to zero, and set all other tags to down. To vary the difference we can use, for example, a scalar field multiplying the number of up tags on $U$ letters. Since we choose the two words as fixed frozen labels, we need not distinguish the words themselves from all others by classical energies alone.

In the one-particle eigenbasis with the protected mode removed, let $a,b$ be two states with the same nonempty proper occupation set of even cardinality. Give them the same zero-mode occupation as well. The test state for $B$, denoted by $c$, may also be a Slater state in a similar frozen word. Assume that these labels belong to the sets used for monodromy.

We perform the test on the compressed matrices in the high-energy limit of the sensors. The two sensors allow independent variation of the leaf potential and coupling at the first $U$, yielding the full symmetric group action on each one-particle spectrum with the protected mode removed. Taking the same $h$ for the two tag values below is a specialization used solely to compute a nonzero expression. To establish simplicity we return to a nearby point and use the property \hyperref[conditionFtwo]{(F2)} that in any such linear identity the coefficients of the eigenvalues within each chosen one-particle label are all equal.

\minor{First variation}

Set $D_n=|d_n\rangle\langle d_n|$ and $d_n=A_n/a-B_n/b$. On $U$ sites, let $X_i$ flip the auxiliary tag. Add the following sum of products of this flip with the gradient density,
\eqn[16:6]{
s\sum_{i:\,U} X_i\,d\Gamma(D_i),
}
which preserves the zero mode since $d_i\perp v$. First compute the derivative at a generic point where the chosen eigenvalues are separated from levels of other words. To first order, \eqref{eq:16:6} occurs only once and the remaining factors preserve the word. Restrict the expression to the two specified words before extending it to the specialization at which both tags have the same one-particle matrix. This avoids differentiating eigenlines of the full degenerate matrix at the point of equality. Set $G(z)=(z-h)^{-1}$. For zero arguments in \eqref{eq:16:7} use $G(0)d_n=-h^+d_n$ and its dual, where $h^+$ is the inverse on the orthogonal complement of the protected mode, extended by zero. Denote the common value of $P$ on $a,b$ by $\pi$. Number conservation makes the off-diagonal channels in \eqref{eq:16:3} vanish. Both diagonal channels vanish at $s=0$, and their first derivatives are
\eqn[16:7]{
\begin{aligned}
 \partial_s M_A^{ba}(z)_{++}\big|_0
   &=\pi\,\langle R|G(z-\Delta)|d_n\rangle
             \langle d_n|G(z)|L\rangle ,\\
 \partial_s M_A^{ba}(z)_{--}\big|_0
   &=\pi\,\langle L|G(-z)|d_n\rangle
             \langle d_n|G(\Delta-z)|R\rangle .
 \end{aligned}
}
The formulas are unchanged if we allow $\Delta$ to depend on $s$ and substitute $z=d\Delta$ before differentiating.

Indeed, the coefficients in the expansion of the $++$ entry at infinity are
\eqn{
\pi\,\langle b|\{c_R,(\operatorname{ad}_H)^j c_L^*\}|a\rangle .
}
At $s=0$, the anticommutator restricted to the two frozen words and the chosen sensor labels is scalar in both the tag and the fermionic degrees of freedom. The terms from differentiating the eigenstates therefore cancel by differentiation of orthogonality. When we use \eqref{eq:16:6} once in the commutators, only the term with $i=n$ connects the input and output tags. The preceding commutators act on the one-particle creation operator by $h$ and the subsequent ones by $h+\Delta$. Summation gives the first formula in \eqref{eq:16:7}. For $--$ we have an annihilation operator, so $-h^{\mathsf T}$ and $-D_n^{\mathsf T}$ act. Including the minus sign in \eqref{eq:16:2} gives the second formula. This is an identity of rational functions, and since $d_n\perp v$ there are no poles from the protected mode even at zero arguments.

The components of $G(0)d_n$ at both contacts are nonzero. To see this, solve $h u=d_n,\ u\perp v$. At site $n$, split the protected vector between $A_n$ and $B_n$ as $v=v_{\rm left}+v_{\rm right}$. Include each open track on its respective side. Write $p,g,X$ for the coupling coefficients within an ordinary site and $P_n$ for the auxiliary vertex. Take
\eqn{
u=\alpha v_{\rm left}+\beta v_{\rm right}+\gamma P_n,\qquad
  \alpha-\beta=(p-g^2/X)^{-1},\qquad
  \gamma=-g(\alpha-\beta)/X,
}
\eqn{
\alpha\|v_{\rm left}\|^2+\beta\|v_{\rm right}\|^2=0 .
}
On substitution, all couplings except the internal coupling at $n$ drop out, giving the required equation. The norms on both sides are positive, so $\alpha,\beta$ are nonzero, and $G(0)d_n=-u$ is nonzero at both ends. Thus each factor in \eqref{eq:16:7} is nonzero at zero argument. At a nonzero integer multiple of $\Delta$ it is nonzero for a generic value of the tag energy difference. The quadratic coefficient in $s$ of the determinant is therefore nonzero, proving the assertion for $A$.

For $B$ at $s=0$, the two diagonal entries of \eqref{eq:16:3} are $\pi G_{RL}(z),\pi G_{LR}(-z)$. Here $G$ includes the zero mode of the one-particle matrix of $B$. Since the protected vector is nonzero at both contacts, both functions have a pole at zero and neither vanishes identically. For $d\ne0$ both are generically nonzero at $z=d\Delta$.

\minor{Returning from the spectral specialization}

The two words of type $A$ above agree except for the tag. We justify the use of the limit in which $h$ is independent of the tag to compute \eqref{eq:16:7}. First set $s=0$ and decompose the matrix by word, following the projections of the eigenstates $a,b$ within their respective frozen labels. For generic one-particle parameters, the action of one-particle transpositions implies that within each label a nonempty proper occupation set cannot have the same energy as any other occupation set. Since we are free to choose the tag energy difference, even across the two labels we can isolate each of $a,b$ from all other states. In differentiating \eqref{eq:16:3} with respect to $s$ at $s=0$, we use \eqref{eq:16:6} only once, and the other operators preserve the word. Thus only matrices within these two labels contribute. Compare $E_a+d\Delta$ with the energies of intermediate states in the two labels. Even when the coefficients of $\Delta$ agree, equality at a generic point requires the same one-particle occupation set. The intermediate state is odd and the original state even, so the sets cannot be the same. The argument for the other inverse is identical. Thus the first derivative computed within the two labels extends continuously to the point where the one-particle matrices for the two tags agree. For $B$, the zero-mode terms act as the identity on the internal degrees of freedom, giving only the denominators $\pm z$. In the remaining terms we take the inverses only in the opposite internal parity sector. At $s=0$ only the chosen frozen label of $B$ occurs.

Now restore a small generic difference between the one-particle matrices for the two tags and choose a point satisfying \hyperref[conditionFtwo]{(F2)}. The nonvanishing conditions for the derivatives computed in \eqref{eq:16:7} and those for $B$ persist. At this point the chosen eigenvalues are simple and the inverses above exist even when all other labels are included. Indeed, $E_a+d(E_b-E_a)$ for $d\ne0,1$ has nonconstant occupation coefficients in two independent labels and thus cannot agree identically with the eigenvalue of any other single state. For $d=0,1$ use simplicity and the different parity of the intermediate state. For $B$ the expression $E_c+d(E_b-E_a)$ has nonconstant coefficients in three different labels. The same holds for the denominators with the opposite sign. Thus for finitely many $d$ we may choose a small positive $s$ satisfying the nonvanishing conditions simultaneously. We can reverse the sensor limits because all these conditions are finitely many strict inequalities involving isolated eigenprojections of finite matrices and inverses away from their poles. The contribution to the inverses from spectral clusters that recede as the sensor coefficients grow tends to zero, and the part within the same cluster converges to the inverse of the compression.

The calculation so far concerns one test pair. When extending the argument for the derivatives of matrix elements to complex parameters, we use right eigenvectors and their left duals. A choice of local bases of the eigenlines only rescales the entire matrix \eqref{eq:16:3} by a nonzero scalar, so nonvanishing of the determinant as a germ is preserved by analytic continuation. By the assumed permutations, none of the determinants vanishes identically for any of the specified ordered pairs and $B$ labels. This proves \eqref{eq:16:5}.\end{proof}

\subhead{Uniform estimates for long sequences}

Fix a generic reference point and consider a sequence of nearby resonance points. The lengths of the corresponding label sequences may grow, but we use a fixed finite set of labels. We may choose the reference point so that for every integer $d$ the inequalities \eqref{eq:16:5} hold, by excluding countably many proper analytic exceptional sets. Moreover, for each $\det M(z)$, clear denominators to obtain a polynomial and choose the point so that its highest-degree coefficient that is not identically zero remains nonzero. By the preceding argument these polynomials are all nontrivial. Thus we can choose a neighborhood and $R<\infty$ common to all the finitely many types and labels so that throughout this neighborhood, for $|z|>R$, the determinants are nonzero and have no poles. This follows from a bound on polynomial roots and local boundedness of the eigenvalues of finite matrices.

Order each sequence with all positive $\Delta$ first and all negative $\Delta$ last. At each end place a long run of repetitions of a single ordered pair. Suppose that both run lengths tend to infinity and that the two corresponding values of $\Delta$ are nonzero at the reference point. The intermediate sums $S_j$ are then positive, first increasing and then decreasing. Between the two runs the minimum of $S_j$ tends to infinity. In the portions of the initial and final runs where $|S_j|\le R$, the value of $-S_j$ is an integer multiple of the energy difference of the transition repeated at that end. The absolute value of this integer is uniformly bounded by a constant determined by the reference point. At the final end we use $S_m=0$. Thus the persistence of finitely many strict inequalities in \eqref{eq:16:5} throughout a neighborhood implies that every factor is invertible for sufficiently long sequences. Hence \eqref{eq:16:4} is invertible as well. The genericity assumption concerns the reference point alone. We impose no further genericity condition on the nearby resonance points themselves.

%% file: proof/ch17.tex
\tech{17}{Performing spectral tests on the same eigenvalue branches}{Choosing the eigenvalue indices}

Let the Dyck part of a cell have length $2n$, and let $W^k$ be the external track word. Finding one nonzero matrix element in each of several tests need not allow us to impose the hypotheses of Proposition~\ref{p111} on all selected labels if the eigenvalues in the different tests belong to different permutation orbits. We therefore return to the choice of test states.

\begin{prop}[A common numbering of eigenvalues for finitely many tests]\label{p171}
Use the cells of Sections~\ref{ch5}--\ref{ch8} and the tests of Sections~\ref{ch13}--\ref{ch16}. Fix $\theta/\pi$ irrational, set $n=k^3$ and take $k$ sufficiently large. Fix the geometric parameters outside the exceptional sets specified in the next subsection. Then for every finite set of integers $\mathcal D$ we can number the internal eigenvalues at a common regular point and choose a large set of labels for each type and internal parity with the following properties.

\begin{enumerate}
\item The alternating group acts on each large set while fixing all the others. For each type we can select equal numbers of even and odd labels, omitting at least one label from each large set, with the fraction excluded still satisfying the bound of \gotoch{4}, equation~\eqref{eq:4:B2}.
\item With this numbering, the differences of responses in Section~\ref{ch13}, the exchange coefficients in Section~\ref{ch14} and, for $d\in\mathcal D$, the determinants in Lemma~\ref{p162} are not identically zero for the respective prescribed tuples of labels. The same holds for the denominators.
\end{enumerate}

Nonvanishing here is a statement about germs of analytic functions. To obtain a common numbering for all integers we compare the finitely many choices of sets in \gotoch{19}.
\end{prop}
\subsection{Order of fixing the geometric parameters}\label{sub17:1}

\begin{proof} Initially allow $a^2\in(0,1)$ to vary as well and set $b^2=1-a^2$. For each finite interval, the noncoincidence, simplicity of eigenvalues and maximal rank of the cyclicity matrix obtained by varying $a^2$ in the track cyclicity argument can all be tested by nonzero rational expressions involving the other real coefficients. For example, put $a=2u/(1+u^2), b=(1-u^2)/(1+u^2)$. After clearing denominators, at least one coefficient of the resulting polynomial in the other real coefficients is a nonzero polynomial in $u$. Thus, outside a finite exceptional set of values of $u$, the expression remains nontrivial after we fix $u$. We also avoid $a^2=c_l^2$. There are only countably many choices of $k,n$ and finite words, so we can now fix a common pair $a,b$. We will have no need to vary the geometric parameters in the homogeneous matrix families or projective spaces used below.

For identification in the reconstruction from the rooted measure, we need only recover the ordinary site type and the sensor labels \textbf{given the preceding track length}. At the first site the track length is $k$, and at each subsequent site we have already reconstructed it from the preceding output. Even for a sensor in the vacuum, where the expectation of $L_l$ vanishes, no comparison with a different track length is needed. At each fixed length we can read off the occupation labels using \eqref{eq:7:S1} and two independent sets of coefficients. For $l=k$ we distinguish the two signs by the two-variable branching in \eqref{eq:7:S2} after restoring the leaf. The measure with the leaf removed need not distinguish them.

\subsection{Rewriting letters and connectivity of the sensors}\label{sub17:2}

Fix $\epsilon$ small and positive and work in the compression obtained by sending the overall sensor scale to infinity. When rewriting changes the $W$ part of a word, some overlaps between the sensor eigenbases before and after the change may vanish.

First specify a frozen word and an eigenstate label for each sensor. Starting at this vertex, consider removing the leftmost internal $W$. The nonnegative path preceding it ends at positive height. By repeatedly applying $UUD\to UDU$ in this prefix, we can make the letter immediately before the $W$ a $U$. Indeed, the sum of the up-step positions increases at every move, so the process terminates. If the last step were then a down-step, there could be no $UU$ and the height could not be positive. The part being modified contains no $W$, and the sensors remain unchanged.

When a $U$ is immediately followed by a $W$, we replace the latter by an ordinary down-step letter. In doing so, we may choose one of four computational basis covectors for the two sets of sensors. At least one of these covectors does not annihilate the original sensor state. Expanding in the sensor eigenbasis of the shortened track gives a nonzero coefficient for at least one output label. The sensors of the other tracks are unchanged. This operation creates no new long run of $W$. By iteration we can reach a word with no internal $W$ from any initial labels of the internal sensors. With only ordinary letters left we can reach the alternating word and choose the tags and colors of the up-steps freely by single-site operations. In the alternating word we can also change the color of each movable down-step. We leave the fixed terminal record letter unchanged.

Each sensor on the remaining left external $W^k$ is connected by all the matrix units at the rightmost site together with its own Hamiltonian $D_k(\epsilon)$. Indeed, if the graph of edges induced by all these matrix units in the eigenbasis were disconnected, the nontrivial projection onto a component would commute with $D_k$ and every matrix at the right endpoint. Thus it acts as the identity at the right endpoint. Taking its commutator with $D_k$ and reading off the $X,Y$ components at the right endpoint shows that it also commutes with $X,Y$ at the next site, since the nearest-neighbor coupling $(X_1X_2+Y_1Y_2)/2$ has nonzero coefficient. Induction from the endpoint makes the projection scalar, a contradiction. When these matrix units act, the accompanying tag flip on the first up-step can be undone by an operation on that up-step alone.

For each edge there is at least one nonzero Fock space matrix element of the main register in the prescribed parity, even after excluding the vacuum and the fully occupied state. Indeed, the map on the main register is the identity, a permutation of fermions or an isometry preserving the protected mode. After factoring out the nonzero sensor coefficient, its rank on the main register is large enough that removing at most two states each from input and output leaves a nonzero map. Furthermore, the first up-step tag flip and the pair creation operation connect all states in the large set with a given label through a label differing in the first tag. Here we use the nonvanishing of all minors of the Cauchy matrix obtained from cyclicity. Even when we sum the rewrites over translations, the specified input and output determine the site of action by the position of the changed tag or of the exchanged up-step and down-step. There is no cancellation between copies of the same term at different sites.

\subsection{Limits and generic points}\label{sub17:3}

Treat the finitely many types and parities simultaneously. Write $h$ for the tag field, $\eta V$ for the term changing words and tags, and $M_s$ for the sensor scale. The field $h$ is independent of the diagonal coefficients used in the Jacobi matrices of the sensors themselves. First set $\eta=0$.

\begin{enumerate}

\item Obtain the limiting test matrices by compressing at fixed $\epsilon>0$ as $M_s\to\infty$ and then taking $\epsilon\downarrow0$. This differs from compressing to the degenerate subspace at $\epsilon=0$ from the outset. As $\epsilon\downarrow0$, each sensor eigenprojection has a finite analytic limit, even at length $k$, for each sign chosen by the first-order splitting of the double degeneracy. Since each control term acts on only one track in one set of sensors at a time, the compression at fixed $\epsilon$ is a direct sum over sensor labels regardless of degeneracies of the total sensor energy.

\item In these limiting test matrices we can impose reconstruction from the measure, separation of crossings by \hyperref[conditionFtwo]{(F2)}, the rank-one change at the first tag, distinct endpoint susceptibilities and nonvanishing of the exchange at distance two at the same generic point. Here \hyperref[conditionFtwo]{(F2)} itself concerns \textbf{identities} with the addition of a single-valued function. For numerical exclusions we use only finitely or countably many specified integer-coefficient relations covered by this result. For each label, use the local numbering of the one-particle eigenvalues and include all occupation sets except the empty and full sets. Thus all partially occupied states belonging to the words and sensor labels in the tests lie in the large sets regardless of the numbering.

\item In the test for resonances involving several cells, the specialization equating the two one-particle matrices for different tag values serves only to compute the first derivative in the perturbation direction changing just the tag. The first derivative computed within the two words is continuous up to the point where the matrices agree. More precisely, at $s=0$ we also turn off all rewrites other than the direction \eqref{eq:16:6}. With a single differentiation there is only one place where the two tag values can be connected. Even in the terms obtained by differentiating the left or right eigenvector, derivative components along other words do not contribute, since the remaining operators preserve the letters. Thus we need separation and inverses only within the two words. If the quadratic coefficient of the determinant is nonzero at this specialization, we can restore a small difference between the two one-particle matrices and retain nonvanishing at a generic point satisfying \hyperref[conditionFtwo]{(F2)}.

\item In handling the infinitely many conditions indexed by integers $d$, we require no convergence uniform in $d$ in any of the limits. Follow the same occupation set of the two words chosen at the above specialization analytically in a common small connected neighborhood. At the specialization we can choose the scalar difference between the two words generically so as to make the test factors nonzero for every integer $d$. Indeed, for each fixed $d$ the factors at zero argument are nonzero and the others are nonzero rational functions of this difference. Near the point where the two matrices agree, the numerator of each required rational expression after clearing denominators is not identically zero. Avoid the countably many proper zero sets indexed by $d$. The two-word test does not require keeping the other one-particle matrices at special values. In the test at distance two, where we equate the coefficients at ordinary sites, we can first ensure nonvanishing of the numerator for the single path obtained by eliminating the leaves. We can impose these conditions simultaneously even before restoring the tag dependence that distinguishes the two words. For the test at distance two we obtain finitely many strict nonvanishing conditions at a point where all ordinary sites are identical and the variation in the coupling between sensors and leaves is zero. These conditions persist in a neighborhood, and a generic point in that neighborhood suffices for the others. We can obtain different endpoint susceptibilities by changing the type of just one up-step in the same ordinary word and varying its $p$ slightly.

\item To achieve the required inequalities, first take $\epsilon>0$ small and then take $M_s$ large but finite. For each fixed $d$, the required denominators and expressions that are nonzero in the limit give nonzero analytic germs in one variable, first in $\epsilon$ and then in $M_s^{-1}$. To treat countably many conditions at once, follow the chosen eigenvalues in a common small interval for each variable and avoid the countably many zero sets after clearing denominators. The eigenvalues we follow are finite in number and independent of $d$. Any two sums of sensor energies either agree as analytic functions of $\epsilon$ or differ for all sufficiently small positive $\epsilon$. In the linear combinations used to test crossings for large $M_s$, the term proportional to $M_s$ dominates if its coefficient is nonzero. Otherwise the $O(1)$ coefficient after compression decides the question. The two words differing in a tag in the multicell test have the same sensor labels, so there is no term proportional to $M_s$ in the frequency difference used in the test. For the connecting edges in the preceding subsection, let the chosen eigenvectors obtained by compression to each cluster at $\eta=0$ be $\psi_i,\psi_j$, and use the matrix element of the original rewrite term, $\langle\psi_i,V\psi_j\rangle$. This includes edges between different clusters of total sensor energy. We retain these edges by using $V$ on the full space. Convergence of the chosen eigenlines ensures that the matrix elements remain nonzero upon returning to large finite $M_s$. The crossing in \gotoch{8} at $h_0=e_j-e_i$ may diverge with $M_s$, so at this stage we fix $M_s$ finite before determining each crossing.

\item Finally choose a generic direction $V$. The conditions for the connecting edges require finitely many linear forms to be nonzero. The transfer matrix between two words differing in a tag vanishes at $\eta=0$, and the entries of its first derivative are linear functions of $V$. The determinant of this derivative is a quadratic form in $V$, nonzero in the direction given by the tag flip times the gradient density above. Thus we can choose a single $V$ that includes the terms needed for the other connections and makes all the specified determinant coefficients nonzero. At a base point away from the crossings take $\eta$ sufficiently small and positive. Here again we use analyticity in one variable for the countably many conditions indexed by $d$. All the two-level branchings at the crossings occur for $\eta$ chosen sufficiently small in this way.

\end{enumerate}

\Needspace{10\baselineskip}
\subsection{Passage to the full coefficient space}\label{sub17:4}

Apply the lemma on the number of distinct roots in \gotoch{8} to the direct sum of the internal matrices for each type and parity. Along the finitely many loops obtained on the tag-field line, all the chosen eigenvalues are simple and separated from the others. Perturb the common base point and each loop slightly as in that lemma so that they meet only regular points in the full coefficient space. The permutations of the chosen branches are unchanged. The number of new permutations of the remaining states is at most the product over types and parities of the factorials of the numbers of remaining states, counted with multiplicity.

A loop giving an edge for one type and parity fixes all chosen states for every other type and parity. Passing to the kernel of the action on the remaining states, we obtain independent alternating group actions on the large sets by Lemmas~\ref{p81} and~\ref{p283}. We can therefore transport the nonvanishing conditions tested above to any required choice of one or two labels. What is transported is \textbf{nonvanishing as an analytic function}, allowing the value to vanish at intermediate points. First clear the denominators of the inverses. For expressions involving adjoints, write them for real coefficients and then replace each real variable by a complex one. For example, for a matrix self-adjoint at real parameter values we may directly complexify the cofactor formula of \gotoch{13} for a simple eigenprojection. Extend $F(x)^*$ from real points by taking the adjoints of the matrix coefficients and leaving the variable $x$ unconjugated.

For each type the large set in odd parity has at least as many states as that in even parity, since we exclude the vacuum and full occupation of the main register. Indeed, if the number of modes after removing the protected mode is odd, one state of each parity is excluded. If it is even, both excluded states are even. To select equal numbers for each type, use the size of the large even set minus one for both parities. The fraction additionally excluded is again exponentially small in the cell length. At least one unused label in each large set remains for every type and parity.\end{proof}

\Needspace{9\baselineskip}
\begin{cor}[Prescribing the first-order shift]\label{p172}
At the point given by Proposition~\ref{p91} on $m\cdot E=0$, with the track parameter fixed at $w=1$, we may use a direction in which $m\cdot dE$ is nonzero. Thus we can keep the variation of the cut fixed and prescribe any real value of $m\cdot D$.
\end{cor}
\begin{proof} By homogeneity the radial derivative is $m\cdot E=0$, and the coefficient space is the direct sum of this radial direction and the tangent space $dw=0$. Hence the derivative is nonzero on some direction with $dw=0$. Adding a real multiple of this direction to the perturbation of the cut allows us to adjust $m\cdot D$ to any real value while keeping the protected mode fixed.\end{proof}

%% file: proof/ch18.tex
\tech{18}{Detecting higher-order resonances with finite-interval matrices}{Higher-order estimates}

\subsection{Parameters fixed before enlarging the box}\label{sub18:1}

Fix the size of the alternating cells and the selected labels. For each internal label, counting separately by type, define the change in multiplicity as the output count minus the input count. The primitive integer vector $m$ constructed in \gotoch{9} is supported only on the selected even labels of type $A$ and satisfies
\eqn{
\sum_i m_i=0,\qquad m\cdot E=0,\qquad
 M=\sum_i m_i^+\ge4,\qquad R=2M.
}
We assume that, given any finite sequence consisting entirely of selected labels, every sequence on the same sites with the same $H_0$ energy also consists entirely of selected labels and the change in multiplicities lies in $\mathbb Zm$. The two sequences have the same total internal parity.

On a finite interval $\Lambda$ of cells, carry out the transformation through order $R$, the energy projection, and the compression to the selected space of \gotoch{10}. Write $q_t$ for the transformed conserved quantity and $K_r$ for the effective Hamiltonian term of order $r$. In the interior, $K_1=T+D$, where the one-particle matrix of $T$ on the zero modes is tridiagonal and $D$ is a diagonal one-body term on the internal degrees of freedom. We use the notation
\eqn[18:1]{
e(z)=h(z+z^{-1}-2),\qquad h=\kappa^2/L>0,\qquad
       \lambda=m\cdot D\ne0.
}
Here $L$ is the length of a cell, and in the last expression $D$ denotes the vector of diagonal entries. At the ends, if necessary, use the truncation of the matrix of $T$ with diagonal entries $-2h$ and nearest-neighbor entries $h$. Differences at the ends do not enter the interior equations.

We now consider candidates of even physical parity. Applying Corollary~\ref{p102} with $J=R$ retains the equation of order $R$ while also giving us the second-order equation needed in the proof of Proposition~\ref{p111}. Thus we can require a fixed-window approximation for the very matrix $q_t$ we shall study. On such a window it agrees, to the prescribed accuracy, with
\eqn[18:2]{
Q^{\rm app}=\sum_j q_{\mathrm{type}(j)}(a_j)
                   +\sum_{i,j} f_{i-j} c_i^*c_j,
       \qquad f(z)=\sum_\ell f_\ell z^\ell.
}
Here the sums run over a finite interval, $f$ is a Laurent polynomial, and $|f_\ell|\le C e^{-\rho|\ell|}$. The choice of $q_A,q_B,f$ may depend on the candidate matrix. We fix the constants in the exponential bounds in advance.

In this section only, assign coordinate $0$ to the $B$ cell immediately preceding the central $A$ cell, so that the $A$ cells occupy odd positions. Write $B_*$ for the internal word obtained in \gotoch{16}. It changes the label at every $A$ cell in positions $1,3,\ldots,2M-1$ and has only identity or mean-zero diagonal letters on the internal degrees of freedom of the $B$ cells. Let $l$ be a common upper bound on the ranges of $K_1,\ldots,K_R$.

Suppose that one of the shortest-path matrix elements of \gotoch{16} is nonzero. Denote the creation and annihilation signs at the two ends by $s,s'\in\{1,-1\}$ and choose $\lambda$ in advance so that
\eqn{
0<|2(s+s')-\lambda/h|<4.
}
For opposite signs it suffices to take $0<|\lambda|<4h$, and for equal signs $0<s\lambda<4h$.

\begin{prop}[Estimate in the resonant direction]\label{p181}
Under the above assumptions, let $\varepsilon>0$ be given. We can choose an integer $P>2l+R$, then $\delta>0$, and then $t_0>0$, with the following properties. Set $U_P=[-P-l,R+P+l]$. For each $0<|t|<t_0$ one can take an inner box $I_0$ containing $U_P$ and of length $O_m(1+|\log |t||)$. Choose $\Lambda$ with the margins of Corollary~\ref{p102} on both sides of $I_0$, and require in addition that
$\rho\, d(I_0,\partial\Lambda)\ge 2(R+1)|\log |t||$.

Suppose that $q_t$ obtained by the transformation of Proposition~\ref{p101} and the matrix in \eqref{eq:18:2} satisfy
$\|\mathsf P_{U_P}(q_t-Q^{\rm app})\|_2\le\delta$.
Then
\eqn[18:3]{
|m\cdot q_A|\le 2\max_{|z|=1}|f(z)|+\varepsilon.
}
In particular, we need not make the approximation error in \eqref{eq:18:2} smaller than $|t|^{R-1}$. The box width and the required accuracy may depend on $m$.
\end{prop}
\subsection{Equations for finitely many coefficients}\label{sub18:2}

\begin{proof} Denote by $[\,\cdot\,]_m$ the orthogonal projection onto the component with multiplicity change $m$. This projection comes from the decomposition under conjugation by the unitaries generated by the diagonal operators counting each label. Put $u=[q_t]_m$. By Lemma~\ref{p103}, every $K_r$ with $r<R$ preserves all label counts. Thus the interior equation reads
\eqn[18:4]{
(\operatorname{ad}_T+\lambda)u
       +\sum_{r=2}^{R-1}t^{r-1}[K_r,u]
       =-t^{R-1}[K_R,q_t]_m+E_t.
}
Here $E_t$ is the remainder after division by $t$. All $K_r$ have finite range. Once the cell length, $m$, and the perturbation direction are fixed, the operator norms of the local terms are bounded independently of the box.

Reorder the zero modes and the internal degrees of freedom as in \gotoch{11}. In the resonant component of the selected space the internal parity is conserved. Hence a component of even physical parity is even separately in the zero modes and in the internal degrees of freedom. For the latter, use the ordinary tensor product basis consisting of off-diagonal matrix units, a basis of mean-zero diagonal matrices, and the identity. For the zero modes, use the exterior product basis of creation and annihilation operators. Take these bases orthonormal in the normalized HS inner product. For a word $U$, let $w(U)$ be the number of nonidentity internal positions plus the exterior degree in the zero modes, and let $d(U)$ be the diameter of the union of these positions. We use ordinary matrix units for the internal basis even when some of them are odd. We do not count the Jordan--Wigner parity letters between the creation and annihilation positions of the exterior product in $w(U)$.

For an interval $I\subset\Lambda$, an integer $b\ge1$, and $a>0$, define the following maximum over finitely many coefficients.
\eqn{
N_{b,a;I}(X)=\max_{\substack{0<w(U)\le b\\ \text{all positions of }U\text{ in }I}}
                        e^{a d(U)}|X_U|.
}
The fixed exponential HS bound on each interval gives $N_{b,a_0;\Lambda}(q_t)\le C_b$ for some $a_0>0$, and the same estimate holds for $u$. Indeed, the interval of any term contributing to a word must contain all its positions. Only finitely many values of $b$ are used below, independently of $t$ and the box size. On the prescribed inner box $I_0$, the remainder estimate we need is
\eqn[18:5]{
N_{b,a_0;I_0}(E_t)\le C_b |t|^R.
}
Indeed, by the first equation in Corollary~\ref{p102}, for a word of diameter $D_0$ the contribution from minimal support intervals containing the word and lying in $I_0$ is bounded by
$2C_*|t|^R\sum_{r>D_0} r e^{-\rho r}$.
We next consider intervals extending outside $I_0$. If an interval $I'$ contains a word in $I_0$, then
\eqn{
 |I'|+d(I',\partial\Lambda)\ \ge\ d(I_0,\partial\Lambda),
 \qquad |I'|>D_0 .
}
Thus for the boundary term in \eqref{eq:10:1} of Proposition~\ref{p101} the margin condition gives
\eqn{
 |t|^{-1}e^{-\rho(|I'|+d(I',\partial\Lambda))}
 \le |t|^R e^{-\rho |I'|/2}.
}
The remaining exponential factor allows summation over interval lengths and positions. Taking $0<a_0<\rho/2$ yields \eqref{eq:18:5}. If boundary errors or errors in the original conservation equation are treated separately, it suffices to fix $t$ and the finite box $I_0$ first and then make the additional error in each coefficient in that box at most $|t|^R e^{-a_0\operatorname{diam}(I_0)}$.

\lead{Evenness of each local term}We may take each local term of every $K_r$ to be even in the zero modes. Indeed, the perturbation and its local transformations preserve total physical parity, and the resonant components retained in the selected space also preserve total internal parity. The product of the two parities is the zero-mode parity. If necessary, average each local term under conjugation by this parity. This leaves the sum unchanged and increases neither the range nor the norm bound. We may therefore use commutation with distant zero-mode letters for each local term separately.

Let $I^{-d}$ be the interval obtained by removing $d$ cells from each end of $I$. For some integer $b_0$ we have
\eqn[18:6]{
N_{b,a;I^{-l}}([K_r,X])
                  \le C_{b,a}N_{b+b_0,a;I}(X).
}
To see this, transfer the commutator to the output word. A local term meeting neither a nonidentity internal position nor an exterior position of the zero modes gives no contribution, since a local term even in the zero modes commutes with each creation or annihilation letter outside its interval. Thus there are $O_l(b)$ possible local terms. The letters outside the support remain unchanged, and there are only finitely many letters inside it. Nor can all letters inside the support disappear, by the same commutation argument applied to the commutator in the reverse direction. The diameter can therefore change by at most $2l$, proving \eqref{eq:18:6}.

\subsection{Division of finite polynomials with the internal positions fixed}\label{sub18:3}

\begin{lem}[Coefficient bound for a fixed internal word]\label{p182}
Let $X$ lie in the component with multiplicity change $m$, and put $Y=(\operatorname{ad}_T+\lambda)X$. For $0<a\le a_0$ and $d\ge2$ we have
\eqn[18:7]{
N_{b,a/(16b);I^{-d}}(X)
 \le C_{b,a}\left(
 N_{b,a;I}(Y)+e^{-ad/4}N_{b,a;\Lambda}(X)\right).
}
The constant may depend on $h,\lambda$. This estimate requires no lower bound on the smallest eigenvalue of a finite matrix.
\end{lem}
\begin{proof} Since $m\ne0$, every word of $X$ contains a nonidentity internal word $B$. Suppose that all positions of $B$ lie in $I^{-d}$, and temporarily take the leftmost such position as the origin. When the exterior degree in the zero modes is zero we simply have $Y_B=\lambda X_B$. For degree $p>0$ fix the sequence of signs $\sigma_j=\pm1$ and extend the coefficients antisymmetrically in the zero-mode positions, setting coefficients with repeated identical letters to zero. Restrict all positions to $I$. Multiply the coefficients of $X,Y$ by $z_1^{x_1}\cdots z_p^{x_p}$ and sum to obtain the finite Laurent polynomials $F,G$. The action of the one-particle matrix on exterior products gives
\eqn[18:8]{
D(z)F(z)=G(z)+B_{\partial}(z),\qquad
 D(z)=\lambda+\sum_{j=1}^{p}\sigma_j e(z_j).
}
The residual term $B_{\partial}$ consists only of crossings of the boundary of $I$ in a single nearest-neighbor step. When $I$ reaches an end of $\Lambda$, include the outward step corresponding to the truncation of the matrix. The same $e$ applies to creation and annihilation because the one-particle matrix is real symmetric.

Set $\theta=a/(8b)$ and work on $e^{-\theta}\le |z_j|\le e^{\theta}$. For an input of diameter $D_0$, the absolute value of the monomial, allowing for a one-step displacement, is at most $e^{\theta}e^{aD_0/8}$. We have $D_0\ge d(B)$ and, for boundary terms, also $D_0\ge d-1$. For a fixed internal word, the number of position tuples of this diameter is at most $C_b(1+D_0)^b$. Summing the resulting geometric bounds gives
\eqn[18:9]{
\max |D F|
   \le C_{b,a}e^{-a d(B)/4}
   \left(N_{b,a;I}(Y)+ e^{-ad/4}N_{b,a;\Lambda}(X)\right).
}
On the smaller domain of width $\theta/2$, the modulus $|F|$ is bounded by a constant times the right-hand side of \eqref{eq:18:9}. Indeed, fix the other variables and draw circles of radii $r,3r,5r$ about any evaluation point of the first variable in the smaller domain. Take $r>0$ equal to one sixth of the distance from the smaller closed annulus to the boundary of the original annulus. Since $z_1D$ is quadratic with leading coefficient $\sigma_1 h$, at most one circle can pass within distance $r/2$ of any one root. Hence on at least one circle the distance to both roots is at least $r/2$. On that circle $|D|\ge h r^2 e^{-\theta}/4$. The disk excludes the origin, so the first estimate in Lemma~\ref{p275} applies to $F$. Finally, extract the coefficients by taking the radius of each variable to be $e^{\pm\theta/2}$ according to the sign of the exponent. This gives the additional factor $e^{-\theta\sum_j|x_j|/2}$. By $d(U)\le d(B)+\sum_j|x_j|$ we obtain \eqref{eq:18:7}. This coefficient extraction uses the second estimate of Lemma~\ref{p275} in each variable.\end{proof}

\subsection{Box width required for iteration}\label{sub18:4}

Let $b_*$ be the number of nonidentity positions in the internal word plus two. To use \eqref{eq:18:6}, start with degrees up to $b^{(0)}=b_*+Rb_0$ and set
\eqn{
b^{(j+1)}=b^{(j)}-b_0,\qquad
 a_{j+1}=a_j/(16b^{(j+1)})\qquad(0\le j<R-1).
}
Choose $d\ge2$ to be the smallest integer satisfying
\eqn{
e^{-a_{R-1}d/4}\le |t|^R.
}
Define the initial inner box $I_0$ by extending $[0,R]$ by $(R+1)(d+l+2)$ on each side, and set $I_{j+1}=I_j^{-(l+d)}$. We have $d=O_m(1+|\log |t||)$, where the implicit constant may also depend on the fixed cells and the perturbation.

\begin{lem}[Order of the resonant component]\label{p183}
Under \eqref{eq:18:4}, \eqref{eq:18:5}, and the uniform exponential bound on $q_t$, we have
\eqn[18:10]{
N_{b^{(j)},a_j;I_j}(u)\le C_j |t|^j,
                       \qquad 0\le j\le R-1.
}
The constants $C_j$ are independent of $t$, the candidate, and the box length.
\end{lem}
\begin{proof} The case $j=0$ is the known coefficient bound. By \eqref{eq:18:4} and \eqref{eq:18:6}, on $I_j^{-l}$ the seminorm of $Y=(\operatorname{ad}_T+\lambda)u$ with degree cutoff $b^{(j+1)}$ and exponent $a_j$ is $O(|t|^{j+1})$. For $[K_R,q_t]_m$ on the right-hand side we use only the original uniform bound on $q_t$. Applying \eqref{eq:18:7} to $I_j^{-l}$ gives a boundary term of order $O(|t|^R)$ as well, closing the induction.\end{proof}

\minor{Continuation of the proof of Proposition~\ref{p181}}

Set $J=I_{R-1}^{-l}$. In \eqref{eq:18:4} fix the internal word $B_*$, take zero-mode degree two and signs $s,s'$, restrict the two positions to $J$, and sum after multiplying by $z^i w^j$. Denote this finite sum by $\mathcal F_J$. Evaluate at a point satisfying
\eqn[18:11]{
|z|=|w|=1,\qquad
             \lambda+s e(z)+s'e(w)=0.
}
Here $z,w$ are variables at which we evaluate a finite polynomial and need not be allowed momenta of the box. By \eqref{eq:18:8} the first term contributes only a one-step boundary term. Since $B_*$ is at distance at least $d$ from the ends of $J$, this contribution is $O(|t|^R)$ by the same estimate as for the boundary term in \eqref{eq:18:9}. On the rest of the left-hand side, \eqref{eq:18:6}, \eqref{eq:18:10} and the factor $t^{r-1}$ give $O(|t|^R)$, and \eqref{eq:18:5} applies to the remainder. Since $B_*$ is nonempty, the sum of the exponential bounds over the two positions is independent of the box size. We conclude that
\eqn[18:12]{
|\mathcal F_J([K_R,q_t]_m)(z,w)|\le C_m |t|
                 \qquad\text{on \eqref{eq:18:11}}.
}
\subsection{When to use the finite-window approximation}\label{sub18:5}

Denote by $A(z,w)$ the polynomial formed from the same internal word and quadratic coefficients of $[K_R]_m$. With the internal word fixed, only positions within distance $l$ of it enter the coefficient calculation. Use the nonzero endpoint component of the shortest-path product in \gotoch{16}. Expanding the specified diagonal matrix elements of type $B$ in the identity and the mean-zero diagonal basis gives a nonzero component for at least one $B_*$. The same section shows that the parity sign due to intermediate zero-mode occupations can be removed before extracting the quadratic component. For the two positions to be separated by $R$, every edge must be used once, and no $A$ cell whose label changes can be an endpoint. Thus, ordering the variables suitably, the coefficient of $z^R w^0$ is nonzero and there is no other term with $i-j=R$. Taking $c=2(s+s^{\prime})-\lambda/h$ in Proposition~\ref{p161}, we may fix a point on \eqref{eq:18:11} at which $A(z,w)\ne0$.

Only now do we use the approximation in \eqref{eq:18:2}. Let $P>2l+R$ be an integer and suppose that on the window obtained by extending $[0,R]$ by $P+l$ on both sides the HS error in \eqref{eq:18:2} is at most $\delta$. Once $P$ is fixed, taking $|t|$ sufficiently small puts this window inside $J$. For pairs of positions within distance $P$ of $[0,R]$, transferring the commutator to the output word uses only this window, so each coefficient has error at most $C_m\delta$. For the remaining pairs of positions, \eqref{eq:18:6} and the exponential bound on $q_t$ give a total at most $C_m e^{-cP}$. The same tail estimate holds for the approximating matrix. Indeed, the commutator with the internal one-body term is confined to a neighborhood of $B_*$, and the quadratic term has the exponential bound on $f_\ell$.

In the calculation for the approximating matrix, if necessary, pad $[0,R]$ on each side by at least $l$ more than the largest absolute exponent of the finite Laurent polynomial $f$. This lets us sum over all pairs of positions on the approximation side. The commutator with the internal one-body term is determined by the multiplicity change, and the commutator with the quadratic form in the zero modes preserves the exterior degree. Acting on a single creation letter and summing over positions produces the multiplier $f(z)$, and an annihilation letter gives $-f(z^{-1})$. Since the approximating matrix preserves the label counts, $[K_R,Q^{\rm app}]_m=-[Q^{\rm app},[K_R]_m]$. Omitting the minus sign on the right, the polynomial for the component of interest of the commutator is
\eqn{
\big(m\cdot q_A+s f(z^s)+s'f(w^{s'})\big) A(z,w).
}
Combining this with \eqref{eq:18:12} gives
\eqn[18:13]{
\left|\big(m\cdot q_A+s f(z^s)+s'f(w^{s'})\big)A(z,w)\right|
       \le C_m\left(|t|+ e^{-cP}+(1+P)^2\delta\right).
}
Abbreviate $A=A(z,w)\ne0$. First take $P$ large enough that $C_m e^{-cP}\le\varepsilon|A|/3$, then require $C_m(1+P)^2\delta\le\varepsilon|A|/3$. Finally take $t_0$ small enough to ensure both $C_m t_0\le\varepsilon|A|/3$ and $U_P\subset J$. Divide \eqref{eq:18:13} by $|A|$ and bound each of the two values of $f$ on the unit circle by the maximum to obtain \eqref{eq:18:3}. Even if $A(z,w)$ is extremely small, its nonvanishing suffices for this order of choices. The perturbation radius, the gap, and the constant in \eqref{eq:18:13} can all depend on $M$.\end{proof}

%% file: proof/ch19.tex
\tech{19}{Combining the estimates and ordering the quantifiers}{Proof of the local estimate}

\begin{prop}[Exclusion for a fixed test]\label{p191}
Choose one test from Proposition~\ref{p12} and fix $C,\mu>0$ in \eqref{eq:1:C1} and a lower bound $\eta>0$ on the detected value. Let $S_R$ be the set of coefficients for which some candidate at radius $R$ attains the specified lower bound. Then
\eqn{
 \operatorname{int}\!\left(\bigcap_R S_R\right)=\varnothing .
}
Thus, in any nonempty open subset of coefficient space, we can choose a point and a finite radius for which every candidate gives a test value below the specified lower bound.
\end{prop}
\subhead{Choosing a reference point}

\begin{proof} Proposition~\ref{p44} gives the result for components that change the up-step number. For a neutral test, suppose henceforth that the intersection above contains a nonempty open set. We consider self-adjoint finite candidates neutral with respect to $N$. The absolute value of the pairing with the matrix in \eqref{eq:1:C4} in the even case or with $X$ in the odd case is at least $\eta$.

Work in the region where the common scale factor of the tracks is positive, and divide all coefficients by this factor to set it equal to one. This normalization leaves the conservation equation, \eqref{eq:1:C4}, and the test value unchanged. By shrinking the open set, we can maintain a positive lower bound on the absolute value of the pairing of $Y$ with $H$. Retain an open set in which all the other interaction coefficients, including the tag fields, can vary. As specified in \gotoch{20}, fix $\theta$ with $\theta/\pi$ irrational. Choose the geometric parameter $a$ to avoid the exceptional values excluded in the cyclicity and reconstruction arguments. Countably many conditions suffice even for all integer track lengths. Indeed, each resultant needed in the cyclicity proof is a nonzero function of $a$ and the remaining coefficients, so the values of $a$ for which it vanishes identically in the remaining coefficients form a proper algebraic exceptional set.

Denote the cut length by $k$. Within the open set we can arrange that
\eqn{
\delta=\delta_k=\cos((k+1)\theta)/\cos(k\theta)
}
for arbitrarily large $k$, by Lemma~\ref{p272}. Set $n=k^3$ and alternate the two types of cells defined in \gotoch{2}. For the time being, fix $k$. Use the large sets on which independent alternating groups act for each type and each internal parity, omitting at least one label from each set. Select equal numbers of even and odd labels for each type. We can do this while omitting exactly one even label. Indeed, when restricting to partial occupations, if the empty and full occupations have the same parity then both are even, and otherwise there is one of each parity. The additional fraction omitted is still within the bound in \eqref{eq:4:B2} of \gotoch{4}.

We use the following genericity properties.

\begin{itemize}

\item The sensor tests, cyclicity and reconstruction, and the tag connections yield independent alternating group actions on the large sets. These are properties of the finite matrix family after returning from the limits used in the tests.

\item For the same label sets we can take a generic point at which the right-end responses are distinct, the exchange coefficients for opposite parities are nonzero, and the determinants of the two-by-two matrices used for higher-order resonances are nonzero. The last condition includes the tests for all integer multiples and the absence of a degree drop in the numerators at infinity.

\item The rank required in the two-point comparison of \gotoch{9} is also attainable. To apply that lemma, temporarily restore the fixed track scale factor as a homogeneous variable, then return to coordinates in which the positive scale factor equals one. The differential of a differentiable homogeneous function at a zero annihilates the radial direction, so transversality is preserved.

\end{itemize}

\subhead{Choice of numbering and analytic continuation}

Fix the geometric parameters and work in coefficient space with track scale factor $1$. The following procedure gives a single numbering. We need no uniform smallness condition on the perturbation over all integer multiples.

\begin{enumerate}

\item First restrict the tests for integer multiples in \gotoch{16} to $|d|\le n_0$, where $n_0$ is a positive integer. By Proposition~\ref{p171} we can perform these finitely many tests and the endpoint response and exchange tests on the same selected sets. Since we take all partial occupations for each good frozen label, the numbering of the one-particle states does not affect these sets. Each test requires one nonvanishing example of the prescribed type and parity. After returning to finite sensor fields and introducing perturbations such as tag flips, we can preserve nonvanishing and the action of the loops even when moving the base point to a nearby regular point. By the independent permutations of \gotoch{17}, one example for each test shows that the expression in that test does not vanish identically for any of the required choices of labels. For example, even after prescribing the images of an ordered pair of distinct labels in the same set, we can use two other labels to adjust the parity of the permutation.

\item Fix a regular point in the sense of the opening of \gotoch{8}. For each $n_0$ transport the entire numbering obtained above to this point along a complex path. We can transport loops by adjoining the path and its reverse at the two ends, so the permutation group acts on the corresponding numbering as well. We transport nonvanishing of matrix elements by considering the analytic expressions obtained by clearing denominators and requiring that none vanish identically. In a representation using bases of the eigenlines, we can locally use a nonzero column of a simple eigenprojection and its dual. A change of basis only multiplies the determinant by a nonzero factor, so the choice of representation has no effect on whether the determinant vanishes identically. We also keep track of the denominators themselves as expressions that do not vanish identically.

\item At the fixed point there are only finitely many possible tuples of index sets for the large sets $G_c$ of each type and parity and the selected sets. This remains true when multiplicities are recorded. Hence one tuple occurs for arbitrarily large $n_0$. Since the tests are nested, all the test expressions for this tuple are nonzero as functions for every $d$. We need not fix either the coefficient values used in the tests or the paths.

\item Take a regular point in the real open set of our initial assumption and transport this tuple there along a single complex path. Such a regular point exists since a nonzero polynomial cannot vanish on a real open set. Number all the roots analytically in a single small ball about the endpoint. There we consider the tests with denominators cleared, the denominators themselves, and the highest coefficient that does not vanish identically in each numerator of \gotoch{16}. For the last condition, determine the degree of each polynomial by regarding its coefficients as analytic functions on the ball. To exclude accidental energy coincidences on products of finitely many cells, also include all integer linear combinations of energies that do not vanish identically. By the argument of \gotoch{9}, the rank condition on the differential of the ratios of eigenvalue differences in that section can also be imposed using a minor that does not vanish identically.

\end{enumerate}

Each nonzero germ remains nonzero as a function on the real open box at the end of the continuation. Indeed, vanishing on a real open subset would imply vanishing at the start by tracing the overlapping neighborhoods backwards, by Theorem~\ref{p261} and its consequence for real points. Thus Lemma~\ref{p262} allows us to choose a reference point $x_0$ satisfying all the nonvanishing conditions simultaneously. This gives a numbering without assuming that the labels of the frozen tests are still physically conserved at this point.

\subhead{Bounding the odd component in a single box}

At a generic point with no additional resonance imposed, the count difference between a selected sequence and any sequence of the same energy vanishes. Indeed, it is constant on each large set, nonpositive at the omitted labels and outside the large sets, and has sum zero. Set $P=1$ at the center and apply Proposition~\ref{p42}. First take $k$ large enough to make the error in returning to the physical test less than $1/4$ of the prescribed lower bound $\eta$.

After the first-order transformation of \gotoch{10}, the first-order Hamiltonian acting on the odd component is $T+D$. The calculation of the first-order term in \gotoch{11} concerns the Hamiltonian itself and is independent of the parity of the candidate. The matrix $q_t$ has odd physical parity. By \eqref{eq:12:6} of Lemma~\ref{p121}, we can make the HS norm of the traceless part at the center small enough that the covariance in \eqref{eq:4:B4'} is less than $\eta/4$ in absolute value. More precisely, first take $R$ in \eqref{eq:12:6} large, choose $0<|t|$ small, and then choose $M_0$ including the margins. The remaining errors in \eqref{eq:10:1} of \gotoch{10} and in \eqref{eq:4:B4'} can simultaneously be made as small as required, with the point $\delta=\delta_k+t$ in the original open set. Choosing the physical radius last gives $|\tau(XQ)|<\eta$ for every candidate, a contradiction.

\subhead{A single vector for testing the even component}

Enclose the tests $X,Y$ in a single fixed window, preserving their absolute positions, and place this window near the center of the central $A$ cell. At the reference point $x_0$ let $I$ be the set of selected even internal labels at the center. For $i\in I$ let $x_i,y_i$ be the normalized averages over the two zero-mode states of the diagonal entries of the two compressed tests at this label. A bar denotes the arithmetic mean over $I$. Let $E_i$ be the one-cell internal energy at the reference point. Define
\eqn[19:E1]{
\begin{aligned}
 b_k&=\frac{\sum_{i\in I}(x_i-\bar x)E_i}
            {\sum_{i\in I}(y_i-\bar y)E_i},\\
 w_i&=x_i-\bar x-b_k(y_i-\bar y).
 \end{aligned}
}
Dividing the denominator by $|I|$ gives $\tau(YH)+o_k(1)$ by applying \eqref{eq:4:B4'} to the physical Hamiltonian $H$ itself at the cut point. The same argument applies to the numerator. Hence the denominator is nonzero and $b_k=\tau(XH)/\tau(YH)+o_k(1)$. The vector $w$ is real, has sum zero, and satisfies $w\cdot E=0$. Here $o_k(1)$ is uniform over a fixed bounded parameter region, the choices of selected sets, and the eigenbases.

Now fix $k$ and move the coefficients to another cut point $x_*$ near $x_0$. The selected eigenvalues are simple, so the eigenprojections vary continuously. Let $w_*$ be the centered vector formed from $x_i,y_i$ at that point and \textbf{the original $b_k$}. We can thus make $\|w_*-w\|$ arbitrarily small. Write $H'$ for the physical matrix obtained by further perturbing $H$ at $x_*$ by $t$.

\subhead{Returning to the physical test value}

In Proposition~\ref{p111} take the reference position for type $A$ at the center and denote the restriction of $q_A$ to $I$ by $q$. Write $f(z)=\sum_d f_dz^d$ and let $\epsilon_0$ be the approximation error on a window containing the center. In what follows, $H$ is the physical Hamiltonian at the reference point $x_0$, and $Z_{H'}$ is the even test matrix of \gotoch{1}.

\Needspace{10\baselineskip}
\begin{lem}[Bounds prior to the choice of resonance]\label{p192}
For fixed $k$, we can choose a constant $B_k$ independent of the integer direction, the resonance order, and the perturbation direction. Once these directions and the order have been chosen, take $\epsilon_0$ and $|t|$ sufficiently small and $M_0$ sufficiently large. Then the following bounds hold simultaneously for every candidate.
\eqn[19:E2]{
\|q\|_{\ell^2(I)}\le B_k,\qquad
        \max_{|z|=1}|f(z)|\le B_k.
}
\eqn[19:E3]{
\begin{aligned}
 |\tau(Z_{H'}Q)|\ \le\ 
  &\frac{|w\cdot q|}{|I|}
   +\frac{B_k}{|I|}\|w_*-w\|
   +o_k(1)\\
  &+C\left|\frac{\tau(XH')}{\tau(YH')}
                    -\frac{\tau(XH)}{\tau(YH)}\right|
   +C_{k,*}\left(\epsilon_0+|t|+e^{-\rho M_0}\right).
 \end{aligned}
}
Here $o_k(1)$ tends to zero uniformly in these choices. The constant $C_{k,*}$ and the required accuracy may depend on the reference point, the resonance, and the perturbation direction.
\end{lem}
\begin{proof} We deduce \eqref{eq:19:E2} from \eqref{eq:10:2} of Proposition~\ref{p101}. Indeed, to bound the first quantity, multiply the normalized one-cell HS norm by the square root of the one-cell dimension. For the second, use the definition of $f_d$ in Lemma~\ref{p112} to bound each coefficient by a constant times $C_k$ times $e^{-\rho|d|}$ and sum over the coefficients. It is essential that we may reduce the upper bound on $|t|$ separately for each reference point, resonance, and order.

The bound on $f_0$ must also be uniform in $k$. By \eqref{eq:4:B5} of Lemma~\ref{p43}, after fixing $k,x_*$, the direction, and the order, we can take $\epsilon_0$ and $|t|$ small and $M_0$ large to ensure $|f_0|\le C_0+1$. The only contribution of the quadratic form in the zero modes to the central covariance comes from $f_0(c^*c-1/2)$. A two-point term with even one endpoint outside vanishes under the partial trace.

The covariance of this term with $Z=\mathcal B(X-b_kY)$ is $o_k(1)$. By \eqref{eq:4:B2} and the operator norm bound, restoring the omitted internal labels incurs an error of $O(\sqrt{\varepsilon_k})$. To remove the restriction to even internal parity, use the fact that the product of internal parity and $c^*c-1/2$ is a constant multiple of the total parity of the central cell. The trace vanishes on an unused main mode far from the test. For the product of the means, the mean of the centered occupation is zero because both zero-mode states are included. Finally, expand $c$ as a sum of site modes with normalization determined by $L_c=2n+1+k$. For two distinct sites, if either lies outside the physical test window, odd parity there makes the trace vanish. For coincident sites outside the window the term cancels upon subtraction of the mean $1/2$. The number of remaining pairs is at most the square of the fixed window width, and each coefficient is $O(1/L_c)$.

Finally, substituting the approximation into \eqref{eq:4:B4'} gives $w_*\cdot q/|I|$ for the internal one-body term. By \eqref{eq:19:E2} and Cauchy--Schwarz, the error in replacing this by $w\cdot q/|I|$ is bounded by the second term of \eqref{eq:19:E3}. When changing the ratio, we bound $|\tau(YQ)|$ by \eqref{eq:1:C1} on the fixed window. The term $o_k(1)$ includes only those quantities in \eqref{eq:4:B4'}, \eqref{eq:19:E1}, and the preceding zero-mode estimate that we can make small by choosing $k$ first. This proves \eqref{eq:19:E3}.\end{proof}

\begin{lem}[From an integer direction to the original test]\label{p193}
Suppose that $w,m\ne0$. Under \eqref{eq:19:E2} and $|m\cdot q|\le 2B_k+1$ we have
\eqn{
 \frac{|w\cdot q|}{|I|}\le
 \frac{\|w\|}{|I|}
 \left(B_k\left\|\frac{w}{\|w\|}-\frac{m}{\|m\|}\right\|
              +\frac{2B_k+1}{\|m\|}\right).
}
\end{lem}
\begin{proof} Write $w/\|w\|$ as the sum of $m/\|m\|$ and the difference of the two vectors, and apply Cauchy--Schwarz to the inner product of the difference with $q$.\end{proof}

\subhead{Choosing the resonance}

\lead{Continuation of the proof of Proposition~\ref{p191}}First take $k$ large enough to make the term $o_k(1)$ in \eqref{eq:19:E3} less than $\eta/8$. For this $k$ fix the constant $B_k$ of Lemma~\ref{p192}. When $w\ne0$, if needed for the transversality condition of Proposition~\ref{p91}, move $w$ slightly within the subspace of vectors of sum zero orthogonal to $E$. Accounting for both the displacement and the error in the rational direction, choose a primitive integer vector $m$ and a point $x_*$ so that
\eqn[19:E4]{
\begin{gathered}
 \frac{\|w\|}{|I|}
 \left(B_k\left\|\frac{w}{\|w\|}-\frac{m}{\|m\|}\right\|
                 +\frac{2 B_k+1}{\|m\|}\right)<\frac{\eta}{4},
 \qquad
 \frac{B_k}{|I|}\|w_*-w\|<\frac{\eta}{8}.
 \end{gathered}
}
In addition, make the term involving the difference of ratios in \eqref{eq:19:E3} less than $\eta/8$ at $t=0$. By Proposition~\ref{p91} and Corollary~\ref{p92} we have $m\cdot E(x_*)=0$ and $m\cdot dE(x_*)\ne0$. The count difference from a selected sequence to any sequence of the same energy belongs to $\mathbb Zm$, and the latter sequence also consists entirely of selected labels. We may take $M=\sum_i m_i^+$ sufficiently large. Total internal parity is preserved, and on at most three cells the label counts are unchanged.

Pair the inputs of multiplicities $m^-$ with the outputs of multiplicities $m^+$. The two supports are disjoint. We check the ordering required in \gotoch{16}. Normalize the positive and negative parts of the displaced weights separately to have sum one and take their product distribution on pairs from the negative side to the positive side. The mean energy difference is zero, and every difference is nonzero by simplicity, so each sign occurs with positive probability. Choose one pair of each sign and take the integer direction close enough to reserve a sufficiently small fixed fraction of $M$ copies of each such pair. Pair the remaining labels arbitrarily. Order the pairs with positive energy difference first and those with negative difference last, placing the reserved repetitions at the very beginning and end. The signs are unchanged if $x_*$ is sufficiently close. This gives the invertibility required in Sections~\ref{ch16} and~\ref{ch17}. First obtain uniform estimates for large arguments, then preserve the finitely many inequalities for the remaining bounded arguments in a neighborhood. We now fix a single $m$ satisfying both these requirements and \eqref{eq:19:E4}.

Let $t$ be the track displacement and take the other free coefficients to be $x_*+tu$. The terms coupling adjacent cells occur only at first order in $t$, and the additional derivatives within each cell commute with the protected mode. Writing $D$ for the first-order diagonal energies, we see that $m\cdot D$ is the sum of a fixed contribution from the change in the tracks and $m\cdot dE(u)$. By Corollary~\ref{p172} the latter can take any real value. This follows from transversality and the fact that the derivative of a simple eigenvalue is the expectation of the Hamiltonian derivative in the corresponding eigenstate. We can use a tangent direction that leaves the common scale factor fixed.

Fix a pair of creation and annihilation signs at the two ends for which the coefficient in Proposition~\ref{p161} is nonzero, and prescribe $\lambda=m\cdot D$ to satisfy the real-arc condition of \gotoch{18}. For example, we can take $2s h$ for equal signs and $2h$ for opposite signs. Since no intermediate single-cell derivative enters the shortest-path coefficient between the two ends, the choice of $u$ cannot make this coefficient vanish. However large $u$ is, once it is fixed we can take $t$ sufficiently small.

\subhead{A contradiction for a single finite candidate}

\minor{Completion of the proof of Proposition~\ref{p191}}

Suppose that $w\ne0$. We have already fixed $m$, $x_*$, and the direction $u$. Before choosing any candidate, we determine the required accuracy and a finite radius in the following order.

\begin{enumerate}
\item Apply Proposition~\ref{p181} with $\varepsilon=1$ to choose a window $U_P$ and accuracy $\delta$. On this window containing the center, require an accuracy $\epsilon_0\le\delta$ sufficient also for \eqref{eq:4:B5} and \eqref{eq:19:E3}. Keeping the transformation order at $J=2M$, determine the number of steps, the windows, and the accuracies needed for interpolation and exchange in Proposition~\ref{p111}.
\item Take $0<|t|$ small enough to meet the requirements of both propositions and Lemma~\ref{p192}. Make the ratio term in \eqref{eq:19:E3} less than $\eta/4$, and $C_{k,*}(\epsilon_0+|t|)$ less than $\eta/8$. The first bound follows from the margin at $t=0$ and continuity, the second from the preceding choice of $\epsilon_0$. Take $H'$ in the original open set.
\item Provide an inner box large enough for both the antidiagonals of \gotoch{11} and the iteration of \gotoch{18}, and add the boundary margins of Proposition~\ref{p181}. Increase $M_0$ further to ensure $C_{k,*} e^{-\rho M_0}<\eta/8$. This determines the physical interval $\Omega$. Finally choose a single $\Lambda_R$ containing $\Omega$ with sufficient margins. Here $R$ denotes the physical radius.
\end{enumerate}

By our assumption on the open set, for this $H'$ and this radius there is a candidate $Q$ with detected value at least $\eta$. For the single matrix $q_t$ obtained from this $Q$, Corollary~\ref{p102} makes both the second-order and the order-$2M$ equations available simultaneously. Thus \eqref{eq:18:3} of Proposition~\ref{p181} and \eqref{eq:19:E2} hold for the same $q,f$, so $|m\cdot q|\le 2B_k+1$. By Lemma~\ref{p193} and \eqref{eq:19:E4}, the first two terms of \eqref{eq:19:E3} are less than $\eta/4,\eta/8$, respectively. Adding the terms on the right in order yields
\eqn{
 |\tau(Z_{H'}Q)| <
    \eta/4+\eta/8+\eta/8+\eta/4+\eta/8+\eta/8=\eta,
}
and hence a contradiction.

When $w=0$, take $x_*=x_0$ and $J=2$ without imposing any additional resonance. Omit the requirements of Proposition~\ref{p181} from the procedure above and use \eqref{eq:19:E3} at the center. Its first two terms are both zero, giving the same contradiction.\end{proof}

\begin{cor}[Three-site version of Theorem F]\label{p194}
For the family with interactions on at most three sites in \gotoch{2}, there are coefficients in the interior of the parameter box of \gotoch{20} satisfying Theorem F.
\end{cor}
\begin{proof} Each closed set is the intersection of the sets of coefficients for which the finite problems are solvable. Its complement is the union over finite radii of the sets on which the corresponding problem is infeasible. Thus the points passing all tests form a dense countable intersection of open sets in coefficient space. By Lemma~\ref{p262} we can choose a single point for all rates and all tests. Proposition~\ref{p12} and \eqref{eq:1:F0} give the three-site version of Theorem F. We treat the four-site version in \gotoch{21}.\end{proof}

%% file: proof/ch20.tex
\tech{20}{A rule specifying one Hamiltonian to arbitrary precision}{Coefficient choice and finite tests}

The preceding sections suffice for existence. We now specify a single sequence of coefficients so that the order in which we test the exponential rates leaves no ambiguity in the model. We distinguish approximating a real number to finitely many digits from using that approximation itself as a coupling constant.

\subhead{Geometry and coordinates}

We may fix $\cos\theta=3/5,\ \sin\theta=4/5$. By Lemma~\ref{p272}, $\theta/\pi$ is irrational. This meets the requirement on the angle in the preceding section. Set $a=2u/(1+u^2), b=(1-u^2)/(1+u^2)$ and include $u$ among the variables. Set the track scale factor $w$ of \gotoch{2} equal to one. Start with the box in which $u$ ranges over $[1/4,1/2]$ and the other independent real coefficients range over $[1,2]$. When including tag-changing terms and their adjoints, a matrix may occur twice because of the reverse direction. We may include both copies with independent coefficients. The proof above remains valid with these redundant coordinates. The available directions include shifting the fields of all up-step letters by the same amount.

For a unique implementation, use the following ordering. Order the local basis according to the direct sum in \eqref{eq:2:P1} of \gotoch{2}, taking indices in increasing order and bit strings in lexicographic order. For the main Fock space, take the one-particle basis in the order given and use the corresponding occupation bit strings. Put $u$ first. For the remaining coordinates, use the self-adjoint coefficient matrices of the free local terms listed in \gotoch{2}. For terms with complex coefficients, use the two matrices $F+F^*$ and $i(F-F^*)$. Set aside the coefficient $w$. After substituting $a,b$, regard each matrix as a matrix of rational functions, merge identical matrices only when they have the same length, and discard zero matrices. Include the reverse operations even when directions are duplicated. Sort first by interval length, then lexicographically by the sequence of real and imaginary parts of the entries read in row-major order. Compare rational functions at sufficiently small values to the right of $u=0$. Since $(\|d\|)^{-1}=ab$, the normalized difference vector is also rational in the parameter. Apart from the fixed part with $w=1$, multiply the matrices by the coordinates in this order. We need only the freedom to vary all independent real coefficients, so two terms of opposite sign, for instance, may both remain on the list.

\subhead{Specifying the closed sets to exclude}

For a local self-adjoint orthogonal basis, represent the 64 states by six binary indices and use tensor products of Pauli matrices. Consider words with nonidentity letters at both ends of the minimal support interval. Writing $x$ for the left endpoint and $r$ for the length, order the words by increasing $|x|+r$, breaking ties by increasing $x$ and, on the same interval, lexicographically in the order $I,X,Y,Z$. A self-adjoint $Q$ is linearly independent of $H,N$ if and only if the matrix with the three coefficient vectors as columns has a nonzero three-row minor. In this box the independence of $H,N$ follows, for example, from the nonzero hopping on a $W,W$ pair along the track.

Specify positive integers $p,j$, an integer $b_0\ge2$, and row indices $i_1<i_2<i_3$. For each radius containing the three rows in its interior, consider the closed set of parameters for which there exists a finite matrix $Q$ satisfying
\eqn{
\begin{gathered}
 \|q_I\|_2^2\le p^2(1-1/b_0)^{2|I|}
                        \quad(I\subset\Lambda_R),\\
 \mathcal A_R Q=0,\qquad
  |\det(H,N,Q)_{i_1,i_2,i_3}|\ge 1/j .
 \end{gathered}
}
The intersection of these closed sets over all radii has empty interior. Indeed, points satisfying \eqref{named:F} for a fixed window containing the three rows are dense. At such a point we may subtract from the $Q$ column the best linear combination of $H,N$ on the window without changing the determinant. By Hadamard's inequality its absolute value is then at most $\eta p$ times the product of the norms of the first two columns. Taking $\eta$ sufficiently small makes the conditions infeasible at some finite radius.

\subhead{Successive choices}

Enumerate the specified sextuples in order of increasing sum, breaking ties by lexicographic order on $(p,j,b_0,i_1,i_2,i_3)$. At stage $l$ choose a closed box in the interior of the preceding closed box, with each side of positive length at most $2^{-l}$. Accept it only if the following \textbf{finite problem has no solution} for the current sextuple.

\begin{enumerate}

\item Require $[-R,R]$ to contain the supports of the words in the three specified rows. With $a_0$ denoting the maximum interaction length, introduce unknown coefficients for all finite words with specified positions in $[-R-a_0+1,R+a_0-1]$. Impose the norm bound on each minimal support interval in this region and the minor bound on the three specified rows.

\item Impose the conservation equation for every output word in $[-R,R]$. Moving the commutator to the test word ensures that these equations involve only the unknowns in the chosen interval.

\item Let the parameters vary throughout the proposed closed box. All unknown coefficients lie in $[-p,p]$. Require the squared norm bound minus the squared norm and the squared determinant minus $1/j^2$ to be nonnegative, and set each real coefficient of $i[H,Q]$ equal to zero. Reduce each left-hand side over the rationals, normalize the denominator to equal one at $u=1/4$, and retain only the numerator. The denominator depends only on $u$ and is positive throughout the initial box. Use denominator one for the zero expression.

\end{enumerate}

This choice can be specified by a terminating search. Take the endpoints of the box from the rational grid obtained by dividing each side of the previous box into $2^h$ equal parts. For each proposed box, further divide the product box of parameters and unknown coefficients into $2^v$ equal parts along each axis, and enclose the polynomial values by rational interval arithmetic. Collect like terms in each polynomial. To evaluate a monomial, start with the coefficient and multiply repeatedly by the closed interval of each variable as many times as its exponent specifies. Finally sum over monomials. The endpoints of each product are the minimum and maximum of the four endpoint products. Accept the proposed box if in each small box at least one equation has an interval excluding zero or at least one inequality has a negative upper endpoint. Enumerate the positive integer triples $(R,h,v)$ in order of increasing sum, breaking ties lexicographically. At each step test the proposed boxes in lexicographic order of their left endpoint vectors followed by their right endpoint vectors, and take the first successful box as the next box.

Three facts ensure termination. First, in the interior of the preceding box we can choose a point where the current conditions are infeasible at some single finite radius. Second, the feasible set at that fixed radius is closed, so a small grid box near that point also excludes these conditions. Finally, for a fixed finite problem with no solution, every point violates at least one condition, and the largest violation has a positive lower bound on the compact box. By the interval arithmetic estimate of \gotoch{27}, as the subdivision is refined the widths of the polynomial enclosures tend uniformly to zero. Thus some finite $v$ detects infeasibility.

The nested closed boxes have a unique common point. Substitute it into the construction of \gotoch{2}. Finitely many stages suffice to enclose each coefficient to any prescribed accuracy. A box at a finite stage guarantees the conditions imposed up to that stage. Arbitrarily rounded coefficients need not satisfy all subsequent conditions.

We also verify directly from the three-row conditions that the specified point satisfies \eqref{named:F}. Fix two rows on which $H,N$ are independent, and adjoin each row of $W$ in turn. Subtract from $Q$ the linear combination of $H,N$ matching the two fixed rows. Each residual is the three-row determinant divided by the fixed two-row determinant. The residual vanishes for a repeated row. Take $j$ sufficiently large for the finitely many triples of rows and take the maximum of the corresponding radii. Passing to real and imaginary parts and using homogeneity gives the required bound on $\ker\mathcal A_R$, so \eqref{eq:1:F0} applies.

\Needspace{10\baselineskip}
\subhead{Tests using linear combinations of finitely many rows}

The estimate \eqref{eq:1:F0} requires the nonzero singular values of $\mathcal A_R$. The next proposition lets us verify \eqref{named:F} by giving linear combinations of finitely many rows of the commutator map without determining the rank of $\mathcal A_R$.

On the window $W$ choose an orthonormal basis $Z_1,\ldots,Z_b$ of the traceless subspace orthogonal to $U_W$. If $b=0$, nothing is needed. Extend each $Z_j$ to larger intervals by tensoring with the identity.

\begin{prop}[Matrices certifying the finite-window estimate]\label{p201}
For the interaction specified by the rule above, suppose that $b\ge1$ and fix $\mu,\eta>0$. There exist a single finite radius $R$ and matrices $Y_1,\ldots,Y_b$ on $D_R$ such that for every $j$ we have
\eqn[20:D1]{
\sum_{I\subset\Lambda_R} e^{-\mu |I|}
       \| (Z_j-[H_{\Lambda_R},Y_j])_I\|_2
                          <\eta/\sqrt b.
}
In this case we may take $\Gamma=(\sum_j\|Y_j\|_2^2)^{1/2}$ in \eqref{named:F}.
\end{prop}
\begin{proof} We first deduce \eqref{named:F} from \eqref{eq:20:D1}. By $\mathcal A_R^*Y_j=[H_{\Lambda_R},Y_j]$ and Cauchy--Schwarz on each minimal support interval,
\eqn{
 |\langle Z_j,Q\rangle|\le
 \frac{\eta}{\sqrt b} M_{\mu,\Lambda_R}(Q)
       +\|Y_j\|_2\|\mathcal A_R Q\|_2 .
}
The square root of the sum of squares of the left-hand side over $j$ is $\|\mathcal D_W Q\|_2$. Apply the triangle inequality on the right.

We next prove the existence of the $Y_j$. On the traceless subspace the norm dual to $M_{\mu,\Lambda_R}$ is the weighted sum in \eqref{eq:20:D1}, as is seen by maximizing independently over the ball for each interval. Applying Lemma~\ref{p271} with $A=\mathcal A_R$, $M=M_{\mu,\Lambda_R}$, and $Z=Z_j$, we find that the norm of $\langle Z_j,\cdot\rangle$ restricted to $\ker\mathcal A_R$ equals
\eqn{
\min_{Y_j}\sum_{I\subset\Lambda_R}
                  e^{-\mu |I|}\|(Z_j-\mathcal A_R^*Y_j)_I\|_2.
}
In \gotoch{19} we already proved the estimate on the kernel at finite radius to arbitrary accuracy. Taking accuracy $\eta/(2\sqrt b)$ gives \eqref{eq:20:D1}.\end{proof}

The strict margin in the error bound lets us take $Y_j$ with rational real and imaginary parts. To construct the basis we may enlarge the window, if necessary, until it contains the two independent tests $Y$ and $N$. Projecting the result for the larger window onto the smaller one gives the original estimate. On the larger window, begin Gram--Schmidt orthogonalization with the two independent columns. Among the remaining standard basis vectors, identify those that extend the linearly independent set by testing for a positive Gram determinant. Finite-precision enclosures and a parallel search over candidates suffice. Thus, for the coefficients specified by the rule above, the search for a finite radius and an upper bound on the residual coefficient terminates for any rational target accuracy and positive rational rate. This gives no simple closed-form size bound.

\subhead{Checking the weights on a small matrix}

To check just the normalization of \eqref{eq:20:D1}, consider a different two-state model. Let $H=5\sum_i X_i+\sum_i Z_iZ_{i+1}$, where $X_i,Y_i,Z_i$ are Pauli matrices, and set $A=-iY_j/10$. At an interior site of an open interval of at least three sites we have
\eqn{
Z_j-[H,A]=(Z_{j-1}X_j+X_jZ_{j+1})/5.
}
If $e^{-\mu}=1/2$, the dual norm of the right-hand side is $2\cdot(1/4)/5=1/10$. Hence for every $Q$ we have
\eqn{
|\tau(Z_j Q)|\le \tfrac1{10} M_{\mu,\Lambda}(Q)
             +\tfrac1{10}\|\mathsf P_{\{j\}}[H,Q]\|_2.
}
This example verifies only that a single row controls the $Z_j$ direction to accuracy $1/10$.

%% file: proof/ch21.tex
\tech{21}{Global exclusion on periodic chains and two additional interactions}{Estimate G for periodic chains}

On a finite ring, for instance, $H_L^2$ is also exactly conserved. Once we isolate the component orthogonal to the known conserved quantities, the question is whether the contribution of long words can be bounded exponentially, uniformly in the system size. We retain the single-site dimension and the up-step number and allow interactions of length at most four.

\begin{theoremG}[Divergence of the exponential weight on the full periodic chain]\phantomsection\label{pG}
Classify all nonidentity words by the shortest arc length $r$ as in \gotoch{1}, and let $\Pi_r$ be the orthogonal projection onto the words of a given length $r$. Count each word only once even if it has several shortest arcs. Let $Q$ be any complex matrix on the finite chain. Use the inner product induced by the normalized infinite-temperature trace. We prove that there is a single interaction for which, given any $\mu,C>0$, there exists a finite $L_0$ such that for every $L\ge L_0$ the quantity $\mathcal R_{\mu,L}$ below exceeds $C$ on the indicated set. Equivalently,
\eqn[21:G]{
\lim_{L\to\infty}
   \inf_{\substack{0\ne Q\perp\{I,H_L,N_L\}\\ [H_L,Q]=0}}
       \mathcal R_{\mu,L}(Q)=+\infty,\qquad
   \mathcal R_{\mu,L}(Q)=
     \frac{\sum_{r=1}^L e^{2\mu r}\|\Pi_r Q\|_2^2}{\|Q\|_2^2}.
}
Passing to the orthogonal component removes the freedom to add an arbitrarily small nonlocal term to a known conserved quantity. Uniform boundedness of the weighted sum of squares is equivalent, up to a slight reduction in the rate, to exponential decay at some positive rate of the ratio of the total HS norm at each length to the full HS norm. The same interaction also satisfies Theorem F of \gotoch{1}.
\end{theoremG}
\subhead{Extending the model}

Add the following terms to the family of local interactions in \gotoch{2}. The new coefficients are again common to all sites.

\begin{enumerate}

\item Include $UUWW\to UUD_0D_0$ and its adjoint. Flip the tag of the first $U$ and leave the second $U$ unchanged. For each $W$ use $\Gamma(\iota)$ of \gotoch{2} and computational basis covectors for the two sets of sensors. Choose the covectors independently for the two $W$ letters. Allow a separate complex coefficient for every such choice together with every specification of the up-step letters. Include the reverse operation with the conjugate coefficient.

\item Let $A$ be the sum over all positions of the operation in the direction $UUDU\to UDUU$. Here $D$ ranges over all down-step letters, with a common coefficient for all letter colors and tags. Interchange the middle two letters together with their data, including the sign of the fermionic permutation defined in \gotoch{2}. No tag is flipped. Add $zA+\bar z A^*$ with one free complex coefficient $z$.

\end{enumerate}

Both operations preserve the up-step number, the main parity, the protected vector, and its creation and annihilation operators. In the first operation neither down-step takes the height below its initial value. In the second all prefixes have nonnegative height and the endpoints agree. Neither operation changes the strict record points. The interval on which either operation acts cannot contain a strict record point, so neither can cross any of the prescribed records. In particular, even the condition on the final $U$ in the second operation involves no other cell. Thus the two compressions, the cut, and the first-order intercell term of \gotoch{4} remain exactly the same. After the cut the new terms act only within cells.

To check that the expressions tested in Sections~\ref{ch5}--\ref{ch9} and~\ref{ch13}--\ref{ch17} do not vanish identically, we may set the new coefficients to zero. We explain why these tests remain valid for the larger family. The specified simple branches remain simple on a small neighborhood. Along the loops used for monodromy, the simple roots being tracked can be separated from all others, and small deformations of the paths preserve the prescribed permutations. Even if the unselected roots split further, the group estimate based on the number of unselected states is unchanged. Thus the permutation group of \gotoch{8} is still available in the complexification of the larger family. Nonvanishing of the matrix elements likewise means that they do not vanish identically on the same branches. Homogeneity is preserved, as is the freedom to vary the diagonal terms counting the three types of up-step letters used in \gotoch{9}. Hence the entire proof of \gotoch{19} applies to open sets of the extended family, and the interactions satisfying Theorem F form a residual set in this family. We impose the finite-chain conditions below within this same family.

\subhead{Normalization in each momentum sector}

Let $T$ be the one-site shift to the right and set $\theta Q=TQT^{-1}$. In what follows, consider an interaction satisfying Theorem F for which the spectra of distinct up-step number sectors are disjoint for each $L$. Varying the coefficient of the total up-step number field moves the finite spectra at different speeds, so for each $L$ the second condition holds outside a proper algebraic subset.

\begin{prop}[Reduction to nonzero momentum]\label{p211}
Fix $\mu,C>0$. For sufficiently large $L$, if a nonzero exactly conserved quantity orthogonal to $I,H_L,N_L$ satisfies $\mathcal R_{\mu,L}\le C$, we can normalize one of its components so that
\eqn{
\begin{gathered}[c]
 [H_L,Q_L]=[N_L,Q_L]=0,\qquad \theta Q_L=e^{ip}Q_L,\qquad
 e^{ip}\ne1,\quad e^{ipL}=1,\\
 Q_L\ \text{is even under main parity},\qquad
 \|Q_L\|_2^2=L,\quad\mathcal R_{\mu,L}(Q_L)\le C.
\end{gathered}
}
The required lower bound on the length is independent of $p$.
\end{prop}
\begin{proof} Decompose orthogonally under the conjugation $\theta$ and conjugation by main parity. Each component is conserved and remains orthogonal to the three known matrices. Since $\Pi_r$ commutes with both conjugations, $\mathcal R_{\mu,L}$ is the weighted mean of the ratios for the nonzero components, with weights given by their squared norms. Hence some nonzero component $Q_L$ satisfies the same upper bound. Write $\theta Q_L=e^{ip}Q_L$ and normalize it so that $\|Q_L\|_2^2=L$.

Since distinct up-step number sectors have no common eigenvalue, the exactly conserved quantity $Q_L$ commutes with $N_L$.

For $r<L/2$ decompose the corresponding component by the left endpoint of the shortest arc. The resulting components differ only by phase factors and translations. Thus at every position
\eqn{
\|q^{(L)}_{x,r}\|_2^2=L^{-1}\|\Pi_r Q_L\|_2^2\le C e^{-2\mu r}.
}
Choose an integer $R$ at least as large as the maximum interaction length and such that $C e^{-2\mu R}\le 1/4$. Take $L>2R$ and let $D_R$ be the orthogonal projection onto all components with left endpoint $0$ and length at most $R$. Then
\eqn[21:G1]{
\|D_R Q_L\|_2^2
  =1-L^{-1}\sum_{r>R}\|\Pi_r Q_L\|_2^2\ge 3/4.
}
If $Q_L$ is odd, so is $D_R Q_L$, which is therefore orthogonal to $D_R H_L,D_R N_L$. If $e^{ip}=1$, then for each of $B=H_L,N_L$ we have
\eqn{
\langle D_R B,D_R Q_L\rangle_2=L^{-1}\langle B,Q_L\rangle_2=0.
}
Indeed, every nonidentity component of $B$ has length at most $R$, and the inner product is the same at each left endpoint. In either case, letting $J=[0,R-1]$, we see that $D_R$ is a subprojection of $\mathsf P_J$, so
\eqn{
\inf_{\alpha,\beta}\|\mathsf P_J(Q_L-\alpha H_L-\beta N_L)\|_2
 \ge \|D_R Q_L\|_2\ge \sqrt{3}/2.
}
Applying \eqref{eq:1:F'} of \gotoch{1} with upper bound $\sqrt C$, rate $\mu$, width $R$, and $\eta=1/(2\sqrt C)$ gives a contradiction for $L$ at or above the corresponding threshold. Exact conservation automatically satisfies the commutator condition in Theorem F.

This leaves only neutral, even components with $e^{ip}\ne1$.\end{proof}

We treat all nonzero momenta simultaneously below, without using a lower bound on $|1-e^{ip}|$.

%% file: proof/ch22.tex
\tech{22}{Bounding the weight of the kernel using finitely many moments}{Upper bound on the kernel weight}

\begin{lem}[Weight of the kernel in a biased product state]\label{p221}

Consider a periodic chain of length $L$ with fixed local dimension $d$ and a fixed one-site projection $n$, and put $N_L=\sum_x n_x$. Denote conjugation by the one-site translation by $\theta$ and the normalized trace by $\tau_0$. As in \gotoch{21}, let $\Pi_r$ project onto words with a prescribed length of the shortest supporting arc. We do not require $Q_L$ to be self-adjoint. Suppose that
\eqn[22:T1]{
\begin{gathered}[c]
 [N_L,Q_L]=0,\qquad \theta Q_L=e^{ip}Q_L,\quad
 e^{ip L}=1,\quad e^{ip}\ne1,\\
 \|Q_L\|_{2,0}^2=L,\qquad
 L^{-1}\sum_{r=1}^L e^{2\mu r}\|\Pi_r Q_L\|_{2,0}^2\le C
 \qquad(\mu>0).
 \end{gathered}
}
Define $\tau_\delta(A)=\tau_0(e^{\delta N_L}A)/\tau_0(e^{\delta N_L})$ and $\|A\|_{2,\delta}^2=\tau_\delta(A^*A)$. We can choose $\delta_*>0$ depending only on $\mu,C$ such that for each $\gamma>0$ there exists a finite $L_*(\mu,C,d,\gamma)$ with
\eqn[22:T2]{
L\ge L_*,\qquad |\delta|\le\delta_*
  \quad\Longrightarrow\quad
  \tau_\delta(\mathbf 1_{\ker Q_L})<\gamma.
}
Below we give inequalities determining $L_*$. The crucial point is that we can fix the bias before choosing $\gamma$.
\end{lem}
\subsection{Tails in the biased state}\label{sub22:1}

\begin{proof} On the subalgebra defined by $[N_L,\cdot]=0$, the state $\tau_\delta$ is tracial. At each site, the decomposition into the identity and its $\tau_0$-orthogonal complement commutes with conjugation by $e^{isN_L}$. Hence the decomposition by $\Pi_r$ and its refinement by minimal support interval both preserve neutrality. For $r<L/2$ the minimal support interval is unique, so we may write
\eqn{
A_{L,r}=L^{-1/2}\Pi_r Q_L
 =L^{-1/2}\sum_{j=0}^{L-1}e^{-ipj}\theta^j X_{L,r},
 \qquad
 \|X_{L,r}\|_{2,0}^2=L^{-1}\|\Pi_r Q_L\|_{2,0}^2
 \le C e^{-2\mu r}.
}
Here $X_{L,r}$ is supported on $[0,r-1]$. Since the phases sum to zero, subtracting $\tau_\delta(X_{L,r})I$ from $X_{L,r}$ leaves $A_{L,r}$ unchanged. Once the terms have been centered, any two with disjoint supports are orthogonal by the product property. On $r$ sites the density of $\tau_\delta$ relative to $\tau_0$ is bounded above by $e^{|\delta|r}$. Thus
\eqn{
\|A_{L,r}\|_{2,\delta}^2\le
 (2r-1)\|X_{L,r}\|_{2,\delta}^2\le
 (2r-1)C e^{-(2\mu-|\delta|)r}.
}
We estimate the part with $r\ge L/2$ as a whole, without decomposing it by position, obtaining
\eqn{
\left\|L^{-1/2}\sum_{r\ge L/2}\Pi_r Q_L\right\|_{2,\delta}
 \le \sqrt C\,e^{-(\mu-|\delta|)L/2}.
}
For $|\delta|\le\mu/2$ and $L>2R$ we therefore have
\eqn[22:T3]{
B=Q_L/\sqrt L,\qquad A_R=\sum_{r\le R} A_{L,r},\qquad
 \|B-A_R\|_{2,\delta}\le C_1 e^{-\mu R/2},\qquad
 \|A_R\|_{2,\delta}\le C_1.
}
For instance, one can take $b=e^{-\mu/4}$ and $C_1=\sqrt C(1+2b/(1-b)^2)$. For short intervals we used $\sqrt{2r-1}\le 2r$ and a geometric series estimate.

\subsection{A uniform lower bound on the variance}\label{sub22:2}

Choose a positive integer $R_0$ such that $C_1 e^{-\mu R_0/2}\le1/8$. For $L>2R_0$ we have $\|A_{R_0}\|_{2,0}\ge7/8$. Setting $X=\sum_{r\le R_0}X_{L,r}$ gives
\eqn{
\|A_{R_0}\|_{2,\delta}^2=
 \sum_{|j|<R_0} e^{-ipj}
 \big(\tau_\delta(X^*\theta^j X)-\tau_\delta(X^*)\tau_\delta(X)\big).
}
On at most $2R_0$ sites the relative density differs from the identity in operator norm by at most $a=e^{2R_0|\delta|}-1$. Since $\tau_0(X)=0$ and $\|X\|_{2,0}\le1$, the Cauchy--Schwarz inequality bounds the change in each parenthesized term from its value at $\delta=0$ by $a+a^2$. Thus, setting
\eqn{
\delta_*=\min\{\mu/2,\ (2R_0)^{-1}\log(1+1/(32R_0))\}
}
ensures that for $|\delta|\le\delta_*$ the squared norm changes by less than $1/8$, giving $\|A_{R_0}\|_{2,\delta}\ge3/4$. Two applications of \eqref{eq:22:T3} yield
\eqn[22:T4]{
R\ge R_0,\quad L>2R,\quad |\delta|\le\delta_*
  \quad\Longrightarrow\quad
  1/2\le \|A_R\|_{2,\delta}\le C_1.
}
\subsection{Error in the pairing approximation at each order}\label{sub22:3}

Under the conditions of \eqref{eq:22:T4} write $A=A_R$ and $\tau=\tau_\delta$ for short. We have $A=L^{-1/2}\sum_j Y_j$, where $Y_j$ is a translate of the centered sum $\sum_{r\le R}X_{L,r}$ multiplied by a phase. It satisfies $[N_L,Y_j]=0$ and $\tau(Y_j)=0$, and its support has length at most $R$. The normalized Hilbert--Schmidt norm before centering is at most $1$, so $\|Y_j\|_{\rm op}\le 2d^{R/2}$.

Put $v=\tau(A^*A),\ u=\tau(A^2)$. We have $1/4\le v\le V=C_1^2$ and $|u|\le v$. For each pairing of the alternating string of $2m$ letters $A^*,A,\ldots,A^*,A$, take the product of the values $\bar u,v,u$ obtained by applying $\tau$ to the product of the letters in each pair. Denote the sum of these products over all pairings by $M_m$ and set $M_0=1$. Choosing a partner for the first remaining letter at each step gives $(2m-1)!!$ pairings, so $|M_m|\le(2m-1)!!V^m$.

For each integer $m\ge1$ we have
\eqn[22:T5]{
\begin{gathered}
 \left|\tau((A^*A)^m)-M_m\right|\le K_m/L,\\
 K_m=\big(1+(2m-1)!!\big)
       \big(2m(4mR+1)\,2d^{R/2}\big)^{2m}.
 \end{gathered}
}
Indeed, in both moments on the left, expand each $A^*,A$ as a sum over positions. Associate an interval of length $R$ to each position chosen, joining two vertices whenever their intervals intersect. If there is an isolated vertex, both contributions vanish by the product property. If every connected component has two vertices, the expectation of the original product factors into the expectations of the pairs. In $M_m$ the only pairing that can contribute is the one given by the edges. Traciality on the neutral algebra allows us to interchange the two letters within any pair.

All remaining configurations have at most $m-1$ connected components. There are at most $(2m)^{2m}$ ways of partitioning the vertices into components and at most $L^{m-1}$ ways in total to choose one position per component. Each other vertex lies within cyclic distance $2mR$ of the representative of its component. Bounding the absolute value of each product by $(2d^{R/2})^{2m}$ and multiplying by the normalization factor $L^{-m}$ gives \eqref{eq:22:T5}.

\minor{Evaluating pairings with finitely many signs}

Define a linear functional on polynomials by $\mathcal M(x^m)=M_m$. We evaluate it to arbitrary accuracy by a finite average. The only ingredient of the Gaussian Wick formula used here is the sum over pairings of a fixed order.

Set $\sigma^2=(v+|u|)/2,\ \beta^2=(v-|u|)/2$ with $\sigma,\beta\ge0$. Choose $\lambda$ satisfying $|\lambda|=1,\ \lambda^2|u|=u$. For $u=0$ we may take $\lambda=1$. For even $n$, denote the uniform average over all choices of $2n$ independent signs $\epsilon_j,\epsilon'_j$ by $\mathbb E_n$. Set
\eqn{
\xi_j=\lambda(\sigma\epsilon_j+i\beta\epsilon'_j),\qquad
 Z_n=\frac1{\sqrt n}\sum_{j=1}^n\xi_j .
}
Each $\xi_j$ has mean zero and satisfies $|\xi_j|^2=v,\ \mathbb E_n\xi_j^2=u$. Expand $\mathbb E_n|Z_n|^{2m}$ and group positions carrying the same index. Terms containing a singleton vanish. The terms consisting entirely of pairs contribute $n(n-1)\cdots(n-m+1)n^{-m}M_m$ in total. There are at most $m-1$ groups in any remaining term. Thus for $n\ge m\ge1$ we have
\eqn{
\big|\mathbb E_n|Z_n|^{2m}-M_m\big|
 \le \frac{V^m}{n}\left((2m)^{2m}+\binom m2(2m-1)!!\right).
}
The first term follows from upper bounds on the numbers of partitions and assignments of indices. The second follows because the proportion of choices of $m$ indices with at least one repetition is at most $\binom m2/n$. Thus for any fixed polynomial $P$ we can bound the absolute difference between $\mathbb E_n P(|Z_n|^2)$ and $\mathcal M(P)$ by summing the errors above, each weighted by the absolute value of the corresponding coefficient. The auxiliary integer $n$ is independent of the chain length.

\subsection{A polynomial of finite degree probing a neighborhood of zero}\label{sub22:4}

Fix an odd integer $r\ge3$ and define the Chebyshev polynomials of the first kind by
\eqn{
T_0(s)=1,\quad T_1(s)=s,\quad T_{j+1}(s)=2sT_j(s)-T_{j-1}(s).
}
Since $T_r(1)=1$, the function $F_r$ below is a polynomial of degree $r-1$.
\eqn{
F_r(t)=\frac{1-T_r(1-2t/r^2)}{2t},\qquad
 P(x)=F_r(Y^2x),\qquad Y>0 .
}
For all $t\ge0$,
\eqn[22:T6]{
\max(0,1-t/3)\le F_r(t)\le
 \min(1,1/t)+(4t/r^2)^r,\qquad F_r(0)=1 .
}
At $t=0$ we interpret the minimum as $1$. To prove the estimate, put $s=1-2t/r^2$. The recurrence gives $T_r(s)=(z^r+z^{-r})/2$ whenever $s=(z+z^{-1})/2$. For $0<t\le r^2$ we can choose $|z|=1$, and $|1-z|^2=4t/r^2$ gives
\eqn{
F_r(t)=\frac1{r^2}\left|\sum_{j=0}^{r-1}z^j\right|^2\le\min(1,1/t).
}
This is the Fej\'er kernel normalized to $1$ at the origin. Taking $z\to1$ also gives the constant term. By $|1-z^a|\le |a|\,|1-z|$,
\eqn{
1-F_r(t)=\frac1{2r^2}\sum_{j,k=0}^{r-1}|1-z^{j-k}|^2
 \le \frac{2t}{r^4}\sum_{j,k=0}^{r-1}(j-k)^2
 =\frac{r^2-1}{3r^2}t .
}
For $t>r^2$ we have $s<-1$, and taking $z=s-\sqrt{s^2-1}$ gives $1<|z|\le 2|s|<4t/r^2$. Since $r$ is odd, $T_r(s)\le-1$ and $0\le F_r(t)\le |z|^r/t\le(4t/r^2)^r$. This proves \eqref{eq:22:T6}.

Now put $U_n=\operatorname{Re}(\bar\lambda Z_n)$. We have $\sigma^2\ge1/8$, and the possible values of $U_n$ are integer multiples of the spacing $a=2\sigma/\sqrt n$. By the bound on the central binomial coefficient the probability at each point is at most $\sqrt{2/n}$. For every $b>0$,
\eqn{
\sum_{j=1}^N\min(1,b^2/j^2)\le2b .
}
Indeed, put $k=\lfloor b\rfloor$. For $j\ge k+2$ use $j^{-2}\le (j-1)^{-1}-j^{-1}$ to bound the entire sum by $k+b^2/(k+1)^2+b^2/(k+1)$. Subtracting this bound from $2b$ gives a concave quadratic whose values at $k,k+1$ are $k/(k+1)^2,0$, respectively. Now take $b=1/(Ya)$. In the following minima we assign the value $1$ when the denominator vanishes.
\eqn{
\mathbb E_n\min\left(1,\frac1{Y^2|Z_n|^2}\right)
 \le \mathbb E_n\min\left(1,\frac1{Y^2 U_n^2}\right)
 \le \sqrt{2/n}(1+4b)\le \sqrt{2/n}+8/Y .
}
Applying \eqref{eq:22:T6} to this finite average, and making the errors from the preceding subsection for $P$ and $x^r$ as well as $\sqrt{2/n}$ arbitrarily small, we obtain
\eqn{
\mathcal M(P)\le\frac8Y+\left(\frac{4Y^2}{r^2}\right)^r M_r
 \le\frac8Y+\left(\frac{8Y^2 V}{r}\right)^r,
}
where the last bound uses $(2r-1)!!\le(2r)^r$. Throughout this argument $A,L$ remain fixed. No convergence in distribution is needed. Writing $P(x)=\sum_{m=0}^{r-1}p_m x^m$ and applying \eqref{eq:22:T5} gives
\eqn[22:T7]{
\tau(P(A^*A))\le\frac8Y+\left(\frac{8Y^2 V}{r}\right)^r+\frac DL,
 \qquad D=\sum_{m=1}^{r-1}|p_m|K_m .
}
\subsection{Projection onto the kernel and the size threshold}\label{sub22:5}

The projection $P_0=\mathbf 1_{\ker Q_L}$ commutes with $N_L$ and satisfies $BP_0=0$. Apply the two lower bounds in \eqref{eq:22:T6} to each eigenvalue of $A^*A$. By traciality on the neutral algebra,
\eqn[22:T8]{
\begin{aligned}
 \tau(P_0)&\le \tau(P_0P(A^*A)P_0)+\tfrac{Y^2}{3}\tau(P_0 A^*A P_0)\\
 &\le \tau(P(A^*A))+\tfrac{Y^2}{3}\|(A-B)P_0\|_{2,\delta}^2\\
 &\le \frac8Y+\left(\frac{8Y^2 V}{r}\right)^r
       +\frac{Y^2 C_1^2 e^{-\mu R}}{3}+\frac DL .
 \end{aligned}
}
We do not need $P_0$ and $A^*A$ to commute. We make the four terms on the right smaller than $\gamma/4$ in succession. Choose $Y$ for the first term and then take an odd integer $r\ge\max(3,16Y^2V)$ sufficiently large, so that the second term is at most $2^{-r}$. Choose an integer $R\ge R_0$ for the third term and finally take $L_*>\max(2R,4D/\gamma)$. Then \eqref{eq:22:T2} holds for all $L\ge L_*$.\end{proof}

%% file: proof/ch23.tex
\tech{23}{A positive fraction of words and marker-preserving paths}{Marker-preserving paths}

On a periodic chain of length $L$, let $N$ be the total number of $U$'s and $b=2N-L$ the excess of up-steps over down-steps in the whole chain. There are three down-step letters $D_0,D_1,W$. By a \emph{marker of length $s$} we mean a maximal run of \textbf{exactly} $s$ consecutive $W$'s which is the only maximal run of that length on the ring and is immediately followed by a $U$. Runs of $W$'s of other lengths are allowed. We call the word obtained by reading from just after the marker to just before it in order of increasing site index the \emph{body}.

\subhead{Obtaining a positive fraction}

On the one-site space of \gotoch{2} fix $\omega_\xi(A)=\operatorname{Tr}(e^{\xi N}A)/\operatorname{Tr}(e^{\xi N})$ with $\xi>0$. The full $U$ space has dimension 32, each of $D_0,D_1$ has dimension 8, and $W$ has dimension 16. Thus the letters are independent with
\eqn{
p=\Pr(U)=\frac{e^\xi}{1+e^\xi}>\tfrac12,
 \qquad q=1-p,\qquad w=\Pr(W)=q/2.
}
We may take $\xi$ arbitrarily small. Fix $a>0$ and put
\eqn{
m=\lceil\log_{1/w}L+a\rceil.
}

\begin{lem}[Weight of words with a marker]\label{p231}
Put $c_0=1-q/p$ and choose $a$ so that $w^a<c_0/4$. For every $0<\varepsilon<\min(p-1/2,1-p)$ and all sufficiently large $L$, the $\omega_\xi$-weight of the words satisfying the following three conditions is at least
\eqn{c_\xi=p^2 c_0 w^{a+1}/2>0.}
Each such word has a translation orbit of length $L$.

\begin{enumerate}

\item There is a marker of length $m$, and all other runs of $W$'s have length less than $m$.

\item The first letter of the body is $U$ and the last is $U$. When the body is read from height zero, every prefix has nonnegative height.

\item We have $|N/L-p|\le\varepsilon$. In particular, $b\ge 2$ and the number $d=L-N-m$ of down-step letters in the body is at least one.

\end{enumerate}
\end{lem}
\begin{proof} Prescribe the starting position of the marker and require $W^m$ there, flanked on each side by a $U$. This event has probability $p^2w^m$, and the remaining letters are independent. Starting just after the initial $U$ of the body, the walk formed by the free letters stays nonnegative with probability at least $c_0=1-q/p>0$. Indeed, measure the height of the remaining $r=L-m-2$ steps from zero and let $S_j$ be the height stopped upon first reaching $-1$. For $u=q/p$ the identity $p u+q/u=1$ implies that the expectation of $u^{S_j}$ stays equal to 1 at each step. Hence $1\ge(p/q)\Pr(S_r=-1)$.

This nonnegativity condition ensures the prefix condition for the entire body. The two flanking $U$'s prevent any other run from joining the prescribed one. Thus the union bound shows that the conditional probability of a run of $W$'s of length at least $m$ elsewhere is bounded by $Lw^m\le w^a$. Choose $a$ so that $w^a<c_0/4$. Prescribing $m+2$ letters shifts the expectation of $N$ by at most $m+2$, and the variance is at most $L/4$. If $m+2\le\varepsilon L/2$, the conditional probability of violating condition 3 is at most $1/(\varepsilon^2 L)$, which we can make at most $c_0/4$.

Thus the probability of meeting the conditions at the prescribed position is at least $p^2w^m c_0/2$. Events at distinct positions are disjoint by uniqueness of the marker. Since $Lw^m\ge w^{a+1}$, the total probability is at least $p^2c_0w^{a+1}/2$. In this fraction each string is weighted by the dimension of its physical internal space. Since the position of the marker is unique, the orbit of each such word under one-site translation has length $L$.\end{proof}

\subhead{Paths via a word with two markers}

In addition to the letter changes of \gotoch{2}, we allow the following move, accompanied by a tag flip on the first $U$.
\eqn[23:M]{
UUWW\longleftrightarrow UUD_0D_0.
}
We describe the paths of \textbf{strings of letters} induced by these operations. We treat the choice of internal eigenvectors and the matrix elements separately. When necessary we adjust the tags and colors of up-step letters by one-site operations. Each operation flips one designated tag. Below, $D$ denotes an arbitrary down-step letter.

\begin{lem}[Marker-preserving paths]\label{p232}
Suppose $m\ge3$. From each word satisfying the three conditions of Lemma~\ref{p231} there is a finite path to the translation orbit of
$W(UD_0)^{L-N-1}U^{b+1}$. At both ends of each edge there is a common marker of length $m$ or $1$ at the same position, and every prefix of the body read from that marker has nonnegative height.
\end{lem}
\begin{proof} First consider a finite word with nonnegative prefix heights. Apply $UUD\to UDU$ as long as possible. If there are $d'$ down-steps and the excess of up-steps is $s'$, the resulting sequence of steps is $(UD)^{d'}U^{s'}$. The swaps preserve nonnegativity of prefix heights and decrease the sum of the positions of down-step letters, so the procedure terminates. At termination no down-step letter is immediately preceded by two or more consecutive $U$'s. Starting at height zero, there must then be exactly one $U$ before the next down-step, by nonnegativity. Iterating gives the claim.

\lead{First stage}Keep the original marker of length $m$ fixed and replace the $W$'s in the body by ordinary down-step letters one at a time, from left to right. The prefix ending just before the $W$ under consideration ends at positive height and contains no $W$. Applying the swaps above to this prefix alone brings a $U$ to its end, so that we can change the next $W$ to $D_0$. These operations leave the unprocessed $W$'s in place and create no new runs of $W$'s. The body still begins with $U$ and never ends in $W$. Hence the marker remains the unique run of length $m$. Once all down-step letters in the body are ordinary, reduce the body again and change all down-step letters to $D_0$. Reading the ring from just after the marker gives
\eqn{
(UD_0)^d U^{m+b} W^m.
}

\lead{A word with two markers}Changing the first $D_0$ to $W$ gives
\eqn[23:B]{
U W (UD_0)^{d-1} U^{m+b} W^m.
}
The original marker of length $m$ is preserved across this move. There is also a marker of length $1$ in \eqref{eq:23:B}, again immediately followed by a $U$. From now on we keep this single-letter marker fixed. We may assume $m\ge3$.

\lead{Second stage}Starting from \eqref{eq:23:B}, we construct the following words in order for $j=0,\ldots,m-2$.
\eqn[23:S]{
U W (UD_0)^{d-1+j} U^{m+b-j} W^{m-j}.
}
When $m-j\ge3$, change the first letter of the final run of $W$'s to $D_0$ and reduce just the preceding run of $U$'s together with this $D_0$. This increases $j$ by one. The remaining final run always has length at least two, and no other run of length one appears in the process. The fixed single-letter marker is always immediately followed by a $U$. Upon reaching $j=m-2$, the word ends in $U^{b+2}WW$. Use \eqref{eq:23:M} to replace the two $W$'s simultaneously by $D_0D_0$. It is crucial here to avoid replacing them one at a time.

In \eqref{eq:23:S} the body following the single-letter marker reads $(UD_0)^{d-1+j}U^{m+b-j}W^{m-j}U$, with all prefix heights nonnegative. The intermediate replacements preserve the sequence of up- and down-steps, and reduction also preserves nonnegativity. The same holds after the final simultaneous replacement of two letters. Reducing the body once more and starting at the marker gives
\eqn{
W (UD_0)^{L-N-1} U^{b+1}.
}
No two down-step letters are adjacent, even across the seam of the ring. We can also give all $U$'s the same color and set all tags to zero. This gives a single translation orbit for each pair $N,L$.

Thus both ends of each edge share a marker at the same position, of length $m$ through the edge entering \eqref{eq:23:B} from the first stage and of length $1$ from the edge leaving \eqref{eq:23:B} onwards. At each stage the marker is immediately followed by a $U$ and the body retains its nonnegative prefix heights.\end{proof}

%% file: proof/ch24.tex
\tech{24}{Separating energies in different momentum sectors on a finite ring}{Separation of momentum sectors}

We use the family with the two additional terms of \gotoch{21}. Let $A$ denote the sum of the moves $UUDU\to UDUU$ without tag flips. We work only with finite matrices on each ring and assume no lower bound on energy differences uniform in the system size.

\subhead{Counting separated eigenvalues}

For a chain of length $L$ write $H_K$ for the restriction to up-step number $N=n$, odd parity of the main register, and eigenvalue $e^{iK}$ of the one-site translation $T$. Fix $n$ and put $d_-=L-n$ and $b=2n-L\ge2$. Assume $m\ge3$ and $d_- -m\ge1$. Select words with a unique maximal run of $W$'s of length $m$ and all other runs shorter, such that the body read from just after this marker has nonnegative prefix heights and a $U$ at each end. Allow all colors and tags. Denote the set of their orbits under one-site translation by $\mathcal W$. Each orbit has length $L$. For a word $w$ let $a_w$ be the total number of $W$'s and $M_w=3L-a_w-1$ the number of main modes other than the protected mode.

\begin{lem}[Separation of state momenta]\label{p241}For all sufficiently large $L$, outside a proper real algebraic exceptional set in the coefficient family above, there are, for each $K$, at least
\eqn[24:F]{
B_{L,n,m}=\sum_{w\in\mathcal W}
       4^{a_w}\left(2^{M_w-1}-\mathbf{1}_{M_w\ {\rm odd}}\right)
}
distinct simple eigenvalues, none of which occurs in $H_{K'}$ for any $K'\ne K$. The count for each word is obtained by leaving the protected mode empty, occupying an odd number of the remaining modes, and excluding full occupation of the latter. All sensor states are allowed. Summed over $K$, the count is a fraction $1/4-O(2^{-M_w})$ of the full physical dimension of the word. We do not assume that the eigenvectors at a generic point are supported solely on these words.
\end{lem}
\subsection{Testing for common eigenvalues}\label{sub24:1}

\begin{proof} Let $P_K(E)$ be the characteristic polynomial. In what follows we rationally parametrize the geometric variables as in \gotoch{20} and complexify the real coefficients of each matrix. We call the analytic germ $E_i$ of a simple eigenvalue a common germ if
\eqn[24:C]{
P_{K'}(E_i)\equiv0.
}
Here the identity is a local identity in \textbf{all coefficients}. Coincidence on a specialized family alone does not suffice. The identity \eqref{eq:24:C} persists under analytic continuation of a simple branch. We need not choose individual branches on the $K'$ side.

Write $A=\bigoplus_K H_K$ for the entire matrix restricted to $N=n$ and odd parity of the main register, and apply the lemma on the number of distinct roots in \gotoch{8}. It suffices to choose, at a single specialization, as many distinct simple germs of $H_K$ as specified in \eqref{eq:24:F} and to show that none satisfies \eqref{eq:24:C} for any $K'\ne K$. Indeed, in some small ball the chosen branches remain distinct simple roots, and none of the functions $P_{K'}(E_i)$ or $\Delta_D(A)$ vanishes identically there. We can therefore take a nearby point where all are nonzero. At this point each chosen root has multiplicity $1$ at $K$ and $0$ at every other momentum. These multiplicity tuples can be transported simultaneously to any regular point. Thus the desired lower bound holds throughout $\Delta_D(A)\ne0$. Degeneracies between momentum sectors are allowed at the initial specialization itself.

\subsection{A single cut in the ring}\label{sub24:2}

On the odd-parity subspace of the main register, cyclic fermionic permutation agrees with ordinary site translation. Indeed, if $r$ particles cross the boundary and the total occupation is $t$, the permutation sign is $(-1)^{r(t-r)}=1$. Thus we can use periodic fermions in the main register for calculations with local even matrices on the ring. The protected one-particle vector is the concatenation of $v_{\rm O}$ or $v_W$ at each site, divided by $\sqrt L$.

Turn off all word changes and set $z=0$. Take $s=m$ or $s=1$ and consider words with a unique maximal run of $W$'s of length \textbf{exactly} $s$, immediately followed by a $U$. For $s=1$ we also allow runs longer than $s$. Starting just after the marker specifies a representative of each translation orbit. Each $K$ sector contains one copy of the internal space of this word. The frozen matrix is the same on each copy.

Set $w_{\rm rail}=1$ and $\delta=\delta_s=\cos((s+1)\theta)/\cos(s\theta)$. Cutting the double track as in \gotoch{5} turns the main one-particle matrix on the ring into a matrix on a single open interval. The open tracks at both ends come from the same marker. The sensors use this marker as a single interval of length $s$ and control the ordinary site immediately following it. With the word fixed, the diagonal fields on the letters are just scalars. The results of Sections~\ref{ch5}--\ref{ch8} on cyclicity, reconstruction of the rooted measure, and branching with two sets of sensors apply to this interval. We list the properties we need.

\begin{itemize}

\item Sections~\ref{ch5} and~\ref{ch6} require that each internal track length $k$ satisfy $k\ne s$. No condition $k<s$ is needed. The choices made in Sections~\ref{ch8} and~\ref{ch17} ensure $0<|c_k|<1$ and $a^2\ne c_k^2$. Both the initial and the final site are ordinary. We need not fix the last color. Since the reconstructed word is rooted at the marker, coincidences occur only up to translation.

\item The argument in \gotoch{5}, where open tracks were taken to have length at least two, extends to length one. With $c=3/5$ we have $\delta_1=2c-1/c=-7/15$, and the track matrix is $W_1=[1/c]$. The responses at the two ends are $G_1^L=G_1^R=F_1=(z-1/c)^{-1}$. In \gotoch{5}, equation \eqref{eq:5:Z2}, the formula for the inverse at zero, and the elimination of the terminals at track eigenvalues all apply directly to this one-dimensional matrix. The internal track compared in \eqref{eq:5:Z3} has length $k>1$, so $G_k^R-G_1^R=\delta_1 z^{-2}+O(z^{-3})$. Thus the left-hand side of \eqref{eq:5:Z3} is $-\delta_1 z^{-1}+O(z^{-2})$ and does not vanish identically. The same argument also allows us to avoid simultaneously the nonzero eigenvalues of the isolated terminals. This proves cyclicity for length one as well.

\item For the sensors in \gotoch{7}, when $s=1$ we have $\rho=h_s$. Each sensor on the marker has only a zero mode, and the two expectations of $X$ at the right endpoint are $\pm1$. For a different length $k>1$, let $\nu_i$ be the roots of the Jacobi matrix. If $\nu_i=h_s$ at a simple branch point, then $P_{k-2}(\nu_i)=0$. Since this polynomial has only real roots, this contradicts the nonreality of the branch point. Thus $f_i=(\nu_i-h_s)^2\partial_{h_s}\nu_i$ has nonzero divergent terms of opposite signs on the two colliding branches. The identity $\sum_i f_i=1$ follows from $(T_k(h_s)-h_s I)e_1=e_2$, and $\sum_i(\nu_i-h_s)=(1-k)h_s$ follows by taking the trace. Consequently, the distinction between partial sums in \gotoch{7}, equation \eqref{eq:7:S1}, holds. The rest of the two-variable argument is unchanged.

\item We include all competing periodic words in the comparison. If there are at least two maximal runs of length $s$, each interval obtained by cutting is strictly shorter than the target, and reconstruction distinguishes its rooted measure. If there is no run of length $s$, the coefficients of the two leaf control variables vanish in the sensor compression limit, so the eigenvalues are single-valued in these variables. Even for a word of shorter translation period, the momentum restriction simply selects part of the spectrum allowed on that word. Thus for each selected unsplit word and each of its sensor labels, the part spanned by linear combinations of one-particle eigenvalues with coefficients summing to zero is distinguished from all other labels. This is condition \hyperref[conditionFtwo]{(F2)} of \gotoch{8}.

\end{itemize}

Apply these results in the order of \gotoch{17}. We first compress at large sensor scale with small $\epsilon>0$ fixed and then test for nonidentity as $\epsilon\downarrow0$. The selected states, indexed by sensor labels and main mode occupations, leave the protected mode empty and occupy an odd number of the other modes without filling them all. The comparison at $K$ includes odd-parity states with the protected mode occupied. Once the set of occupied nonzero modes is specified, odd parity uniquely determines the occupation of the protected mode. Thus \hyperref[conditionFtwo]{(F2)} implies that the selected states have simple eigenvalues in the full matrix $H_K$. More explicitly, coincidence with another label would force the occupation vector of the selected label to be constant. For the same label, coincidence would force the difference of the two occupation vectors to be constant. Since one is partially occupied, the difference must vanish.

Write the frozen levels as $e_i+h t_i$, where $h$ is the tag field and $t_i$ the tag count. For selected states $i,j$ with $t_i-t_j=1$, we can isolate their crossing from all other levels at that energy. Indeed, if another state $l$ passed through the same point, we would have
\eqn{
e_i-e_l=(t_i-t_l)(e_i-e_j).
}
If the integer coefficient on the right is $0,1$, simplicity gives $l=i,j$, respectively. Otherwise the nonconstant occupation vectors of two distinct selected labels would have to be canceled by the single state $l$, contrary to \hyperref[conditionFtwo]{(F2)}. Even when we include the leading large sensor energy, any relation in which its coefficient does not cancel fails at sufficiently large finite scale. Relations in which it cancels can be tested by noncoincidence for the compressed matrix. There are only finitely many conditions. Choosing first a small positive $\epsilon$ and then a large finite sensor scale gives all the required simplicity and separation of crossings.

\subsection{Transporting a common germ}\label{sub24:3}

Suppose that along a path preserving the same marker two of the selected states above are joined by a nonzero matrix element changing one tag. If \eqref{eq:24:C} holds for one of them, it also holds for the other. Indeed, write the tag-changing term as $\eta V$ and put $h=h_0+\eta u$ near the crossing of the two levels. By the two-level reduction in Lemma~\ref{p266}, the discriminant divided by $\eta^2$ has limit
\eqn{
(u+V_{ii}-V_{jj})^2+4|V_{ij}|^2 .
}
Analytic continuation around either of the two simple zeros exchanges the branches. From the frozen base point we approach the crossing while avoiding the finitely many other crossings at $\eta=0$, locally take $\eta$ small and nonzero, follow this loop, and return. We use only the simplicity of the two branches being followed. Unselected eigenvalues may move simultaneously at other energies. The identity in all coefficients is transported by the simple eigenvalue functions defined on neighborhoods in the full coefficient space along the path. Hence for this purpose we do not require the selected states to constitute a majority of all states.

We now check explicitly the edges required for the paths of words in \gotoch{23}.

\begin{enumerate}

\item When the tag of the $U$ immediately following the marker changes, we can arrange for the change in the main one-particle matrix to be a nonzero multiple of $d_1 d_1^*$ from \gotoch{2}. By cyclicity in Sections~\ref{ch5}--\ref{ch8}, the overlap matrix between the one-particle eigenbases with the protected mode omitted is a Cauchy matrix up to nonzero row and column factors. Every square minor is therefore nonzero. Thus for each sensor label all states of the same occupation number are connected via the two tag values. Edges combining a tag flip with pair creation connect occupation numbers differing by two, so all odd partial occupations are connected.

\item The rank argument of Section~\ref{sub17:2} applies to ordinary letter changes, $UUD\leftrightarrow UDU$, and $W\to D_0$. It also applies to the additional move $UUWW\to UUD_0D_0$. Some computational basis covector on the two sensor sites does not annihilate the initial state. Expanding in the eigenbasis of the remaining sensors gives a nonzero component in at least one output. The map on the main Fock space is the map on the full exterior algebra induced by the direct sum of two one-particle isometries preserving the protected vector and the identity on the other sites. Even on the odd subspace with the protected mode kept empty, its rank is exponentially large, and it remains nonzero after excluding full occupation on both sides. We evaluate the matrix elements of these edges between eigenvectors on the two sides in the compression limit, including for edges connecting different sensor energy groups. The nonzero edges persist when we return to finite coefficients in the order of \gotoch{17}.

\item All matrix units of each sensor at the right endpoint of the marker are available in combination with a tag flip on the immediately following $U$. If the edges in the sensor eigenbasis formed a disconnected graph, the projection onto a component would commute with every matrix at the endpoint and with the sensor Hamiltonian. By the $XX+YY$ coupling at the endpoint, it would then commute with every matrix at the neighboring site and hence by induction would be scalar, a contradiction. A one-site operation can restore the tag. In \eqref{eq:23:B}, which has two markers, each is immediately followed by a $U$, so we can adjust the sensors on the two markers independently.

\item We check for interference in the translation sum. While the initial marker is fixed, we use no swap moving a $W$ and swap only ordinary $D$'s. When removing a $W$, removing part of the original long marker at a position other than the intended one would leave no run of length $m$. The edge entering \eqref{eq:23:B} adds a single $W$ to a word whose only run is $W^m$, creating a single-letter marker separated from the original marker. Joining the new letter to the original marker would give a different output. In the second stage, when shortening the old marker of length $k\ge3$ by one, removing the fixed single-letter marker would leave only the unique run of length $k$. This would fail to produce the desired two runs of lengths $1,k-1$. Finally there is a unique position where we can remove two adjacent $W$'s. Thus every placement of the same local map producing the target translation orbit preserves the position of the fixed marker. Once we choose representatives aligned with the marker, the position of the changed tag or letter determines the placement uniquely. The tag count also distinguishes the adjoint direction. Hence there is no cancellation under momentum projection.

\end{enumerate}

Thus, starting from any germ counted in \eqref{eq:24:F}, we can transport \eqref{eq:24:C} to all selected sensor labels and all odd partial occupations of the word in \eqref{eq:23:B} at the same $K$.

\subsection[Changing the cut length from m to 1]{Changing the cut length from $m$ to $1$}\label{sub24:4}

The word in \eqref{eq:23:B} has exactly two runs of $W$'s. The tests at $s=m$ and $s=1$ use the same cyclic word, differing only in the choice of marker. Keeping the word changes and $z$ at zero, consider the block for \eqref{eq:23:B} with all sensor states allowed and exactly one particle in the main register, its one-particle state orthogonal to the protected vector. This block is invariant throughout the frozen coefficient family. The sensors may interact with the main particle. At the base point for $s=m$, the preceding argument has reached \textbf{every} eigenvalue of this block, and each is simple in the full matrix $H_K$. At the base point for $s=1$, too, every eigenvalue of this block is simple in the full matrix $H_K$.

Fix a common generic choice of geometry for the two tests. This fixes the protected one-particle vector and its orthogonal complement as well. Denote the block in this frozen family by $B$ and its complementary block in $H_K$ by $C$. Impose
\eqn{
\Delta_{\dim B}(B)\ne0,\qquad
  \det\bigl(X\longmapsto BX-XC\bigr)\ne0.
}
The second determinant is taken on the space of all linear maps from the space of $C$ to that of $B$. Put $B,C$ separately in upper triangular form and order the matrix units by increasing row index and decreasing column index. The resulting operator is also upper triangular, with all pairwise differences of the two sets of eigenvalues on its diagonal. Thus the two conditions together are equivalent to simplicity of all roots of the block in $H_K$. Since they hold at both endpoints, we can detour around the finitely many exceptions on the complex line joining the two points. At each point of the path the roots we follow are also simple in the full coefficient space, so the identity \eqref{eq:24:C} of germs in all coefficients is transported along the path. Even though the order of the labels upon arrival is unknown, we obtain \eqref{eq:24:C} for all roots of the same block at $s=1$.

Follow the remainder of the path for $s=1$ by the method of Section~\ref{sub24:3}. We reach the standard word with a unique $W$, the remaining letters being $D_0$ and $U$'s all of the same color and tag, and with no adjacent down-step letters. Moreover, \eqref{eq:24:C} holds for \textbf{every cyclic word satisfying these conditions}. Indeed, in the body read from just after the $W$, each down-step letter is immediately preceded by at least one $U$ and all prefix heights are nonnegative. Swaps involving only ordinary down-step letters and tag adjustments bring us to the same standard word as before. Reversing the paths connects us to all these words, and we can also adjust the sensors on the $W$ as in Section~\ref{sub24:3}.

\subsection{The trace of paths making one circuit}\label{sub24:5}

For each momentum, let $\mathcal B_K$ be the block comprising all these cyclic words, allowing for each word all sensor states and one particle in the main register orthogonal to the protected vector. This block remains invariant in the family where only $z$ varies in addition to the frozen coefficients. Indeed, $UUDU\leftrightarrow UDUU$ never produces adjacent down-step letters, and the permutation on the main one-particle space preserves the protected vector.

At the frozen base point for $s=1$ all eigenvalues of this block are simple, and at $K'$ each of the same eigenvalues is also simple in the full matrix $H_{K'}$. Indeed, there is only one marker and the frozen matrix contains just one copy, identical in the two sectors. Suppose, therefore, that \eqref{eq:24:C} holds for every branch. Then locally in the family obtained by varying the frozen coefficients and $z$, the characteristic polynomials of $\mathcal B_K$ and $\mathcal B_{K'}$ coincide. This is because near the base point the only match for each branch lies in $\mathcal B_{K'}$. In particular, the traces of the $d_-$th powers are equal. Since $z$ and $\bar z$ are obtained from two real variables by an invertible complex linear transformation, comparing the coefficients of $z^{d_-}\bar z^0$ gives
\eqn[24:T]{
\operatorname{Tr}_{\mathcal B_K} A^{d_-}
          =\operatorname{Tr}_{\mathcal B_{K'}} A^{d_-}.
}
No limiting procedure for the other coefficients is needed.

Each application of $A$ moves one down-step letter one site to the left. Consider a path returning to a translate of the initial word in $d_-$ moves. The cyclic order of the down-step letters is unchanged, and the unique $W$ fixes their identification. Hence the numbers of leftward moves of the down-step letters are all equal modulo $L$. Each count $r_i$ satisfies $0\le r_i\le d_-<L$, and their sum is $d_-$, so each down-step letter moves exactly once. The endpoint is precisely the translate by one site to the left.

Such a path exists. For each down-step letter record the number of consecutive up-step letters immediately preceding it, minus one. These nonnegative integers sum to $n-d_->0$. Start at a positive entry and keep transferring one unit to the next entry. After one circuit each down-step letter has moved once to the left. This construction is equivalent to the availability of $UUDU\to UDUU$ at each step.

After translating the endpoint back by one site to the right, the resulting map on the main one-particle space is an unsigned permutation. It fixes both main modes of the unique $W$, so its trace is at least two. It also fixes the protected vector, hence its trace on the orthogonal complement is at least one. The map on the sensors is the identity, giving a factor of four. Thus all closed paths contribute positively, and with the convention that right translation has eigenvalue $e^{iK}$ we obtain
\eqn{
\operatorname{Tr}_{\mathcal B_K} A^{d_-}
                         =c_{L,n} e^{-iK},\qquad c_{L,n}>0.
}
Specifically, assigning to a representative vector $v$ of each orbit the vector $L^{-1/2}\sum_x e^{-iKx}T^x v$ yields this phase from the endpoint shifted one site to the left. The coefficient $c_{L,n}$ is independent of $K$. Thus \eqref{eq:24:T} contradicts $K'\ne K$.

This proves that none of the germs counted in \eqref{eq:24:F} is common to any different momentum sector. The algebraic counting criterion of Section~\ref{sub24:1} now proves the separation lemma. Since there are only countably many combinations of $L,n,m$ and momenta, we can impose all tests on the same coefficients.\end{proof}

\subhead{Direct calculation of the trace coefficient}

Positivity suffices for separation, but the coefficient has a closed form that can be checked on small rings. Write $D=d_-\ge2$ and $b=L-2D>0$. On a closed path each down-step letter moves once. After translating back by one site to the right, all data of the down-step letters are in their original positions. The data of up-step letters can move only to the right in each swap. Including the final one-site translation, the number of sites they move is at least $1$ and at most $D+1<L$. Thus the number of fixed one-particle modes is $3(D-1)+2$. Subtracting the protected mode and including the sensors gives a contribution of $4(3D-2)$ per path.

Number the down-step letters cyclically starting with the single-letter marker. Let $x_i$ count the up-step letters in excess of one immediately preceding the corresponding down-step letter. We have $x_i\ge0,\ \sum_i x_i=b$, with one orbit for each vector. If $r_i$ denotes the time of the move, then $r_1,\ldots,r_D$ is a permutation of $1,\ldots,D$. The move of letter $i$ decreases $x_i$ by one and increases $x_{i+1}$ by one, so the admissibility condition is
\eqn{
x_i\ge\mathbf 1_{\{r_i<r_{i-1}\}}.
}
Here $r_0=r_D$. There are $D$ choices of the last down-step letter to move. Cyclically relabel the indices so that $r_D=D$. Then $y_i=\sum_{j\le i}x_j$ for $i=1,\ldots,D-1$ form a nondecreasing sequence with values from $1$ to $b$, increasing strictly wherever $r_i$ is smaller than its predecessor. These data are in bijection with arbitrary maps $r_i\mapsto y_i$ from $1,\ldots,D-1$ to $1,\ldots,b$. Indeed, given a map, sort the arguments by increasing value of the map, breaking ties by increasing argument. This also determines the last entry $x_D=b-y_{D-1}$. Hence
\eqn{
c_{L,n}=4(3D-2)D\,b^{D-1}.
}
This sum counts each orbit once, with the physical position of the marker fixed. Distinguishing the positions would multiply the count by $L$.

%% file: proof/ch25.tex
\tech{25}{Conclusion for finite periodic chains and choice of a single interaction}{Conclusion for periodic chains}

\subhead{Contradictory bounds on the size of the kernel}

The two product states $\tau_\xi$ and $\omega_\xi$ used in the proof of Theorem~G are the same state, obtained by normalizing $e^{\xi N_L}$. We first give a lower bound on the weight of the kernel in this state.

\begin{lem}[Weight of eigenstates with no available target]\label{p251}
Fix $\xi>0$ and let $c_\xi$ be the constant in Lemma~\ref{p231}. Suppose that for sufficiently large $L$ the spectral separation of Lemma~\ref{p241} holds for the up-step numbers and marker length provided by the former lemma. Then every neutral, even, exactly conserved quantity $Q_L$ of nonzero momentum satisfies
\eqn{
\omega_\xi(\mathbf{1}_{\ker Q_L})
          \ \ge\ \frac{c_\xi}{4}\big(1-2^{2-2L}\big).
}
\end{lem}
\begin{proof} The density of the biased product state is scalar on each eigenspace of the up-step number. The words of \gotoch{23} have weight at least $c_\xi>0$ in this state. Since they have a unique marker, each translation orbit has length $L$. Decomposing the space of a fixed word and all its translates by state momentum $K$, we obtain at each $K$ a space of the same dimension as the internal space of the original word.

For each word the full fermionic space of the main register has dimension $2^{M_w+1}$. Restricting to odd physical parity and leaving the protected mode empty gives dimension $2^{M_w-1}$. Excluding full occupation costs at most one dimension. Since each site has at least two main modes, $M_w\ge2L-1$, and the ratio to the original dimension is at least $(1-2^{2-2L})/4$. The sensor dimension is a common factor in the numerator and denominator.

By \gotoch{24}, for each $K$ at the same up-step number and odd physical parity, there are at least this many independent eigenstates whose eigenvalues do not occur at $K+p_L$. This count follows by analytic continuation from the selected simple roots. We make no use of any assertion that the eigenvectors at a generic point are supported on the original words. Since $Q_L$ is neutral and even, preserves energy, and takes states of momentum $K$ to momentum $K+p_L$, it annihilates these states. Summing over all $K$ and up-step numbers gives the lower bound obtained by multiplying the weight of the words in Lemma~\ref{p231} by the above ratio of internal dimensions.\end{proof}

\begin{proof}[Completion of the proof of {\hyperref[pG]{Theorem G}}]
Take an interaction satisfying both Theorem~F and the spectral conditions above. We choose such coefficients below. Fix $\mu,C>0$. If there were a candidate with the ratio in \eqref{named:G} at most $C$, the operator $Q_L$ given by Proposition~\ref{p211} would satisfy \eqref{eq:22:T1} of Lemma~\ref{p221}. First use $\mu,C$ alone to obtain $\delta_*$ from that lemma and fix $0<\xi\le\delta_*$. Next obtain $c_\xi$ from Lemma~\ref{p231} and finally choose $\gamma=c_\xi/8$ in \eqref{eq:22:T2}. Take a finite $L_0$ exceeding the resulting $L_*$, the lower bounds required in Sections~\ref{ch23} and~\ref{ch24}, and those required by \gotoch{21}, equation \eqref{eq:21:G1}, and by \eqref{eq:1:F'}. For each $L\ge L_0$ the lower bound in Lemma~\ref{p251} is greater than $\gamma$, contradicting \eqref{eq:22:T2}. Thus for $\mu,C>0$ we have $\mathcal R_{\mu,L}>C$ at all these sizes. This proves \eqref{named:G}.\end{proof}

\subhead{Quantifiers in the choice of coefficients}

For each $L,n$ to which the specialization in \gotoch{24} applies, separation requires only that $\Delta_D(A)\ne0$ hold for the matrix $A$ with $N=n$ and odd parity of the main register, combining all momenta. This condition is independent of both the marker length and the pair of momenta. In addition, for distinct up-step numbers $n,n'$, take the matrices $H_n,H_{n'}$ now including both parities, and impose
\eqn{
\det\bigl(X\longmapsto H_n X-XH_{n'}\bigr)\ne0.
}
By the triangularization in Section~\ref{sub24:4} this is equivalent to disjointness of the two spectra. Adding $tN$ to $H$ shifts every difference by $(n-n')t$, so the determinant is not identically zero.

Both types of determinant can be computed using only subsets of the physical basis, without constructing a momentum basis. Using the sine and cosine fixed in \gotoch{20}, the expressions for $a,b$ in terms of $u$, and a scale factor of $1$ makes the real and imaginary parts of the matrix entries rational functions with rational coefficients. Examine $\Delta_s$ in descending order starting at $s=\dim A$. The first $s$ for which the numerator after clearing denominators is a nonzero polynomial gives $D$. The denominators do not vanish in the initial box. Taking the sum of the squares of the real and imaginary parts of each numerator and clearing denominators by multiplication by an integer gives a nonzero integer polynomial whose zeros are to be avoided. Here $D$ is from the outset the maximum over the free coordinates with scale factor $1$. Changing the overall nonzero scale factor affects neither multiplicities nor coincidences.

For each length there are only finitely many such conditions, and over all lengths there are countably many. The complement of each zero set is open and dense. By Lemma~\ref{p262} any real open box therefore contains a point satisfying these conditions together with those through \gotoch{19}. We can fix the model before choosing the bias or the decay exponent.

To specify a single model, set the interaction length in \gotoch{20} to four and include the independent real coefficients of the additional terms in the box. To retain the earlier prescription, order all nonzero primitive integer polynomials by increasing sum of the total degree, the maximum absolute coefficient, and the number of terms, breaking ties lexicographically. At each stage take one polynomial in this order and check by rational interval arithmetic that it is nonzero throughout the candidate box. Up to a constant integer factor, each polynomial obtained above occurs in this list. Every open box contains a smaller box satisfying the current nonvanishing condition, and the width of the interval enclosure tends to zero under subdivision. Hence the search of \gotoch{20} terminates at each stage. For existence alone we may restrict this list to the polynomials obtained from the two types of determinant above. This may change the coefficient values specified by the search.

\subhead{Order of determination of the finite threshold}

Having chosen the interaction, fix the admissible ratio $C$ and the exponent $\mu$. Use the larger of the thresholds for the two branches. Round all lengths below up to integers, increasing them by one more whenever a strict inequality is required.

\begin{enumerate}

\item Choose the detection window of \gotoch{21} so that $C e^{-2\mu R}\le1/4$ and $R\ge4$. Using \gotoch{20}, equation \eqref{eq:20:D1}, find one finite interval for window width $R$ and target $\eta<1/(2\sqrt C)$. A chain length greater than twice the length of this interval rules out the odd component and zero momentum.

\item Compute $R_0,\delta_*$ from \gotoch{22}, equations \eqref{eq:22:T3} and \eqref{eq:22:T4}, and choose $0<\xi<\delta_*$. Put $p=e^\xi/(1+e^\xi)$, $q=1-p$, $w=q/2$, and $c_0=1-q/p$. Arrange that $w^a<c_0/4$ and use $c_\xi=p^2 c_0 w^{a+1}/2$.

\item Choose $0<\varepsilon<\min(p-1/2,1-p)$. Work in the range where $m=\lceil\log_{1/w}L+a\rceil$ of \gotoch{23} is at least $3$ and $m+2\le\varepsilon L/2$, $1/(\varepsilon^2 L)<c_0/4$, $(1-p-\varepsilon)L\ge m+1$, and $(2p-2\varepsilon-1)L\ge2$ hold. For example, bounding $m$ above by $(\log L)/\log(1/w)+a+1$ gives a threshold beyond which all these inequalities continue to hold. For the connectivity argument by rank in \gotoch{24}, it suffices that the rank on the odd subspace of the main register be at least 5 before excluding the two fully occupied states. This condition holds with room to spare since for each word the one-particle dimension excluding the protected mode is at least $2L-1$.

\item Set $\gamma=c_\xi/8$ and make the four terms in \gotoch{22}, equation \eqref{eq:22:T8}, successively smaller than $\gamma/4$. Combine the resulting $L_*$ with all the preceding lower bounds. Spectral noncoincidence from genericity of the coefficients imposes no lower bound on size. No reciprocal eigenvalue difference enters this fourth step.

\end{enumerate}

This procedure is not intended to yield a practical threshold. In particular, the size of the finite interval in the first step is given by a search proved to terminate. Nor do we use any assertion that the same separation persists for all $L$ if the coefficients are fixed after rounding to finitely many digits.

\subhead{Relation to the finite-window estimate}

The local estimate of \gotoch{19} and the estimate for the entire ring in this section hold for the same interaction with the same real coefficients. The finite-window estimate also covers approximate conservation. For the ratio on the entire ring we used exact conservation. On any single finite ring there are of course also higher-order functions of $H_L$. Theorem~G says that after subtracting the known components, the relative exponential weight of the remainder cannot be bounded uniformly in the system size.

\lead{Consequence for the infinite chain}By Proposition~\ref{reduction}, on the infinite chain of an interaction satisfying Theorem~F, every exponentially quasilocal conserved quantity has the form $\alpha H+\beta N$ up to an identity component. This application does not use Theorem~G. Theorem~G gives an estimate over the full length of the chain for exactly conserved quantities that may be chosen independently on each finite ring.

%% file: proof/ch26.tex
\tech{26}{Zeros of analytic functions and branching of eigenvalues}{Zeros and eigenvalue branches}

\subhead{Satisfying analytic conditions simultaneously}

\begin{thm}[Holomorphic implicit function theorem and identity theorem]\label{p261}
Let $F\colon U\subset\mathbb C^d\times\mathbb C^m\to\mathbb C^m$ be a holomorphic map on an open set. If $F(a,b)=0$ and $\partial_y F(a,b)$ is invertible, the solution set near $(a,b)$ is the graph of a unique holomorphic map $y=\varphi(x)$. Moreover, a holomorphic function on a connected open set that vanishes on a nonempty open subset vanishes identically \cite[Theorems 1.3.8 and 1.2.7]{leblscv}.
\end{thm}
If the expansion at a real point has real coefficients, uniqueness implies that $\varphi$ takes real values on real inputs. A holomorphic function that vanishes on a real open box also vanishes in a complex neighborhood, by the one-variable identity theorem applied successively to each variable. It follows that on a connected real analytic coordinate domain the zero set of an analytic function that does not vanish identically is relatively closed and has empty interior.

\begin{lem}[Avoiding countably many exceptional sets]\label{p262}
Let $U\subset\mathbb R^d$ be open. If each $F_j$ is relatively closed in this set and has empty interior, then $U\setminus\bigcup_{j=1}^\infty F_j$ is dense in $U$. The same assertion holds in a coordinate chart of a real analytic hypersurface.
\end{lem}
\begin{proof} Inside any nonempty open subset choose a closed box $K$ with nonempty interior. Since the interior of $K$ is dense in $K$, each $K\cap F_j$ has empty interior even in $K$. Apply the Baire category theorem \cite[Theorem 34]{lin} to the complete metric space $K$. For a hypersurface, work in local coordinates.\end{proof}

In \gotoch{9} we apply this lemma after verifying that each function remains nonzero as a germ upon restriction to the hyperplane section. In \gotoch{19} we use it to choose a single interaction such that, for each test, some finite radius rules out every candidate meeting the prescribed detection threshold. In \gotoch{25} we also apply it to the zero sets of the exceptional polynomials for each chain length.

\subhead{Tracking roots and single-valued functions}

\begin{lem}[Continuity and labeling of roots]\label{p263}
The roots of a monic polynomial of fixed degree depend continuously on the coefficients as a multiset. If the coefficients are holomorphic, a simple root can be chosen holomorphically in a neighborhood. Suppose that near every point of a domain the distinct roots are represented by a fixed number of holomorphic functions. The correspondence between labels obtained by following a path is then invariant under homotopies fixing the endpoints. In particular, a global labeling exists on a simply connected domain.
\end{lem}
\begin{proof} Choose small disjoint disks, one around each distinct root. The modulus of the polynomial has a positive minimum on the union of the boundary circles. By Rouch\'e's theorem, sufficiently small changes in the coefficients preserve the number of roots in each disk, counted with multiplicity \cite[Theorems 3.3.11 and 5.4.2]{leblca}. For a simple root apply Theorem~\ref{p261}. Since the local graphs are disjoint, the projection of the pairs $(x,z)$ onto the coefficient parameter $x$ is a covering map. The conclusion follows from uniqueness of path and homotopy lifting \cite[Proposition 1.30 and the discussion immediately following it]{hatcher}.\end{proof}

Even if only the chosen branch is simple along a path, a finite chain of neighborhoods of that branch shows that small deformations of the path preserve the endpoint correspondence. The identity theorem on successive overlaps also preserves identities of germs. In \gotoch{24} we retain all variables in the germs even when the path varies only some of the parameters.

\begin{lem}[Bounded single-valued functions]\label{p264}
For a finite set $D\subset\mathbb C$, every bounded single-valued holomorphic function on $\mathbb C\setminus D$ is constant.
\end{lem}
\begin{proof} Boundedness makes each isolated singularity removable. The extension is a bounded entire function, so Liouville's theorem applies \cite[Theorems 5.2.2 and 3.3.10]{leblca}.\end{proof}

In \gotoch{9} it is the coefficients of the product over all labelings that are single-valued. We need no such assumption on the individual eigenvalue branches.

\subhead{Perturbation of an isolated cluster of eigenvalues}

\begin{lem}[Graph of an invariant subspace]\label{p265}
Let a finite matrix $H$ depend holomorphically on parameters and have the form $\operatorname{diag}(EI,D)$ at a base point, with $D-EI$ invertible. Near this point there are a holomorphic similarity transformation and a holomorphic spectral projection separating the cluster issuing from $E$ from the rest of the spectrum. In particular, if $H(t)=H(0)+tV+O(t^2)$, the matrix representing this cluster is $EI+tV_{11}+O(t^2)$.
\end{lem}
\begin{proof} The graph of a map $X$ from the first block to the second is invariant precisely when
\eqn{
H_{21}+H_{22}X-XH_{11}-XH_{12}X=0 .
}
At the base point $X=0$, and the derivative with respect to $X$ acts by $(D-EI)X$. Hence Theorem~\ref{p261} applies. For the graph in the opposite direction the same argument gives a map $Y$, with derivative in the graph equation given by $Y(EI-D)$. Thus
\eqn{
S=\begin{pmatrix}I&Y\\X&I\end{pmatrix},\qquad
 S^{-1}HS=\operatorname{diag}(H_{11}+H_{12}X,H_{22}+H_{21}Y).
}
Since $S$ is the identity at the base point, it is invertible nearby. The two clusters remain separated by Lemma~\ref{p263}, and the projection onto the first is $S\operatorname{diag}(I,0)S^{-1}$. At real points where $H$ is self-adjoint, the projection is orthogonal. Finally, since $H_{12},X=O(t)$, the first-order term in the first block is $V_{11}$.\end{proof}

\lead{Eigenlines and derivatives}The projection associated with a simple root $E_i$ also has the representation
\eqn{
\Pi_i=\frac{\operatorname{adj}(E_i I-H)}
 {(\partial_z\det(zI-H))|_{z=E_i}},
}
as one sees by comparing the block and adjugate formulas for the limit of $(z-E_i)(zI-H)^{-1}$. To extend an adjoint taken at real points holomorphically, take the adjoint of each coefficient in the real-variable expansion. At a self-adjoint base point the first derivative of a simple eigenvalue is the expectation of $V$ in a normalized eigenvector. Even in the degenerate case, subtracting $EI$ from the first block and dividing by $t$ gives a matrix that extends holomorphically with value $V_{11}$. The eigenlines and projections issuing from simple eigenvalues of $V_{11}$ can therefore also be chosen holomorphically. We use this for the twofold sensor degeneracy in \gotoch{7}.

\lead{Limit of a large coefficient}In Sections~\ref{ch7}, \ref{ch13}--\ref{ch17}, and~\ref{ch24}, for self-adjoint $A$ we study $M A+B$ by considering $A+tB$ with $t=M^{-1}$. On the original scale the cluster corresponding to the eigenvalue $E$ of $A$ is $MEI+B_{11}+O(t)$. Suppose that $\zeta(t)$ is continuous and consider $((ME+\zeta(t))I-MA-B)^{-1}$. If $\zeta(0)I-B_{11}$ is invertible, the first block converges to its inverse, while the second block is
\eqn{
t\big(EI-D+O(t)\big)^{-1}=O(t).
}
Since $S\to I$, the same limit holds in the original coordinates. If $\zeta,B$ depend analytically on auxiliary variables as well, the inverse extends jointly analytically wherever the stated invertibility condition holds. The same calculation then gives the limit after differentiation in those variables. To evaluate a perturbation matrix element between eigenlines in different clusters, transform both eigenlines back and use the original perturbation.

We apply this argument with $A$ fixed. We first fix the small sensor coefficient and then choose $M$ depending on its value. Even for countably many rational expressions involving a fixed finite set of eigenlines, we can follow the eigenlines on a common neighborhood. We examine each numerator and denominator separately, check that each has a nonzero limit, and then use Lemma~\ref{p262} to avoid countably many zero sets in this neighborhood. No uniform lower bound on the moduli of all denominators is required.

\begin{lem}[Two-level crossing]\label{p266}
Let $H(h,\eta)$ be a holomorphic matrix family that is self-adjoint at real points. Suppose that at the real point $(h_0,0)$ the eigenvalue $E$ has multiplicity two. Write the compressions of $\partial_h H,\partial_\eta H$ to its eigenspace as $\operatorname{diag}(t_i,t_j),V$, respectively. If $t_i-t_j=1$ and $V_{ij}\ne0$, then for sufficiently small real $\eta\ne0$ there are two simple branch points near $h_0$, each interchanging the two branches.
\end{lem}
\begin{proof} Set $h=h_0+\eta z$. Subtracting $EI$ from the first block of Lemma~\ref{p265} and dividing by $\eta$ gives
\eqn{
\begin{pmatrix}
 t_i z+V_{ii}&V_{ij}\\
 \overline{V_{ij}}&t_j z+V_{jj}
 \end{pmatrix}+O(\eta).
}
After substitution, all terms of order two or higher are divisible by $\eta^2$, so the remainder is uniform for bounded $z$. At $\eta=0$ the discriminant $(z+V_{ii}-V_{jj})^2+4|V_{ij}|^2$ has two simple zeros. By Theorem~\ref{p261} they remain simple for small $\eta$. Near each zero the discriminant is the product of $z-z_*(\eta)$ and a nonvanishing function. By the quadratic formula a single circuit around either point exchanges the branches. The other isolated simple roots are single-valued on this small disk.\end{proof}

%% file: proof/ch27.tex
\tech{27}{Estimates and matrix identities for finite windows}{Estimates for finite windows}

\subhead{Choice of coefficients and duality on finite intervals}

\begin{lem}[Norm of a functional restricted to a kernel]\label{p271}
Let $A\colon E\to F$ be a linear map between finite-dimensional complex inner product spaces. Equip $E$ with an arbitrary norm $M$ and denote its dual norm under the inner product pairing by $M^*$. For every $Z\in E$ we have
\eqn{
 \sup_{\substack{AX=0\\M(X)\le1}}|\langle Z,X\rangle|
       =\min_{Y\in F} M^*(Z-A^*Y).
}
\end{lem}
\begin{proof} Each functional on the right agrees on $\ker A$ with $\langle Z,\cdot\rangle$. Conversely, extend this restriction isometrically to $E$ by the complex Hahn--Banach theorem \cite[Theorem 48]{lin}. The vector representing the extension differs from $Z$ by an element of $(\ker A)^\perp=\operatorname{ran}A^*$, so the minimum is attained.\end{proof}

In \gotoch{20}, $M$ is a weighted maximum over minimal support intervals. Hence $M^*$ is a sum with reciprocal weights, and the minimum above yields the matrix in \eqref{eq:20:D1}.

\lead{Interval arithmetic}
For bounded real intervals $I,J$ write $w$ for the width and $b$ for the supremum of the absolute value. Changing one factor at a time in a difference of two products gives
\eqn{
w(IJ)\le b(I)w(J)+b(J)w(I),\qquad
 w(I+J)\le w(I)+w(J).
}
For a fixed polynomial and initial box, the absolute values of all intermediate quantities are uniformly bounded. The output width is therefore at most a constant times the largest input width.

\begin{lem}[Choice of track lengths]\label{p272}
Suppose $\theta/\pi$ is irrational. For any nonempty real open interval, the quantity
\eqn{
 \delta_k=\frac{\cos((k+1)\theta)}{\cos(k\theta)}
          =\cos\theta-\sin\theta\tan(k\theta)
}
lies in that interval for infinitely many positive integers $k$. The choice $e^{i\theta}=(3+4i)/5$ satisfies the irrationality condition.
\end{lem}
\begin{proof} Put $\alpha=\theta/\pi$. Distribute the fractional parts of $0,\alpha,\ldots,N\alpha$ among $N$ equal subintervals of the unit interval. For some $1\le q\le N$ the distance of $q\alpha$ to the nearest integer, denoted by $d$, satisfies $0<d<1/N$. Starting at any index and advancing by $q$ for $\lfloor1/d\rfloor$ steps leaves gaps of length at most $d$ on the circle. Thus every tail of the sequence $k\theta$ is dense modulo $\pi$, and $\cos(k\theta)\ne0$. The right-hand side of the displayed formula takes all real values as $k\theta$ runs through $(-\pi/2,\pi/2)$.

Define $C_0(X)=2,\ C_1(X)=X,\ C_{j+1}(X)=X C_j(X)-C_{j-1}(X)$. For $j\ge1$ these are monic polynomials with integer coefficients, and $C_j(z+z^{-1})=z^j+z^{-j}$. If $z=(3+4i)/5$ were a root of unity, then for some $j\ge1$ the number $6/5$ would be a root of $C_j-2$. Multiplying by $5^j$ and reducing modulo $5$ gives a contradiction. Thus for $z=e^{i\theta}$ the ratio $\theta/\pi$ is irrational.\end{proof}

\subhead{Reflection of walks and local counting}

\begin{lem}[Counting nonnegative walks]\label{p273}
For a simple symmetric random walk starting at the origin and taking $\ell\ge1$ steps, denote the probability of ending at $h$ by $p_\ell(h)$ and the maximum height by $M_\ell$. Let $D(\ell,h)$ count the walks that stay nonnegative and end at $h\ge0$. Unreachable endpoints have probability zero. Then
\eqn{
 2^{-\ell}D(\ell,h)=\frac{h+1}{(\ell+h)/2+1}p_\ell(h),\qquad
 \Pr(M_\ell<a)\le 2a\max_h p_\ell(h)\quad(a=1,2,\ldots).
}
There are absolute constants $c,C>0$ such that $p_\ell(h)\le C\ell^{-1/2}e^{-ch^2/\ell}$. For any $A>0$, at every reachable endpoint with $|h|\le A\sqrt\ell$ we have $p_\ell(h)\ge c_A\ell^{-1/2}$.
\end{lem}
\begin{proof} Among walks ending at $h\ge0$, those that hit $-1$ are in bijection, by reflection up to the first visit to $-1$, with all walks ending at $h+2$. Thus $2^{-\ell}D(\ell,h)=p_\ell(h)-p_\ell(h+2)$, and the first identity follows by taking the ratio of binomial coefficients. For a walk with maximum at least $a$ and endpoint $h<a$, reflection after the first visit to $a$ gives endpoint $2a-h$. Symmetry of the endpoint distribution yields $\Pr(M_\ell<a)=\sum_{-a\le h<a}p_\ell(h)$. The maximum of the walk with the steps read in reverse order equals the difference between the original endpoint and the original minimum.

By Stirling's formula \cite[Eq.~(5.11.3)]{dlmf} the central probability is $\asymp\ell^{-1/2}$. In particular, the probability of a Dyck word of length $2n$ is $p_{2n}(0)/(n+1)\asymp n^{-3/2}$. Moving from the center in the positive direction, we multiply successively by
\eqn{
 \frac{p_\ell(h+2)}{p_\ell(h)}=1-\frac{2h+2}{\ell+h+2}.
}
The fraction subtracted is at least $(h+1)/(\ell+1)$, so $1-x\le e^{-x}$ gives the upper bound. For $h\le A\sqrt\ell$ and sufficiently large $\ell$, each fraction is at most $1/2$ and their sum is bounded in terms of $A$ alone. Applying $1-x\ge e^{-2x}$ gives the lower bound. The remaining finitely many values of $\ell$ can be absorbed into the constants.\end{proof}

\lead{Application to the central window}
In the short central window of \gotoch{4} we have $\ell=n+O(\log n)$. For $n^{1/4}\le h\le n^{3/5}$, changing the height by $O(\log n)$ while preserving parity gives a product of the above ratios or their reciprocals equal to $\exp(O(n^{-2/5}\log n))$. The ratio of the prefactors in $D$ is $1+O(n^{-1/4}\log n)$. The combined ratio is therefore $1+o(1)$ uniformly. For the low heights, summing the product of the two factors $2^{-\ell}D$ for the free intervals on the left and right gives $O(n^{-3}\cdot n^{1/4}\cdot n^{1/2})$. For the high heights the sum is at most a polynomial times $e^{-c'n^{1/5}}$. The range $\sqrt n\le h\le2\sqrt n$ alone contains at least a constant times $\sqrt n$ admissible heights, and each product is bounded below by a constant times $n^{-2}$. For the sum of squares in \eqref{eq:4:B6}, when $\ell\asymp n$, group the terms $2^{-\ell}D$ into bands $j\sqrt n\le h<(j+1)\sqrt n$. Each band contributes at most $C n^{-3/2}(j+1)^2e^{-c j^2}$, and a geometric series bounds the sum.

\subhead{Polynomial estimates}

\begin{lem}[Interpolation into an adjacent interval]\label{p274}
On the union of two adjacent closed intervals of length $\ell$, let $f$ be a complex-valued $C^{N+1}$ function. Let $N\ge1$ and suppose that at $N+1$ equally spaced nodes including both endpoints of one interval we have $|f|\le v$. If $|f^{(N+1)}|\le M(N+1)!\,a_0^{-(N+1)}$ throughout the union, then on the neighboring interval
\eqn{
 |f(y)|\le (4e)^N v+2M(2\ell/a_0)^{N+1}.
}
\end{lem}
\begin{proof} Denote the nodes by $x_0,\ldots,x_N$. In the $j$th Lagrange basis polynomial the denominator has modulus $(\ell/N)^N j!(N-j)!$ and the numerator has modulus at most $(2\ell)^N$. The sum of the moduli of the basis polynomials is thus at most $(2N)^N2^N/N!\le(4e)^N$. Applying the interpolation remainder formula \cite[Eqs.~(3.3.4) and (3.3.5)]{dlmf} separately to the real and imaginary parts bounds each remainder in modulus by $M a_0^{-(N+1)}\prod_j|y-x_j|$. Each distance is at most $2\ell$, giving the result.\end{proof}

\begin{lem}[Bounds for Laurent polynomials]\label{p275}
Let $F(z)=\sum_{j=m}^n a_j z^j$ with $m,n\in\mathbb Z$. If $0<s<|a|$, then $|F(a)|\le\max_{|z-a|=s}|F(z)|$. Moreover, for any $r>0$ and $m\le j\le n$ we have $|a_j|\le r^{-j}\max_{|z|=r}|F(z)|$.
\end{lem}
\begin{proof} The first disk excludes the origin, so the maximum modulus principle applies \cite[Theorem 3.3.6]{leblca}. Take more than $n-m$ equally spaced points on the second circle and average $z^{-j}F(z)$ over these points. By the geometric sum formula only $a_j$ survives.\end{proof}

\subhead{Bases and identities for finite matrices}

\minor{Signs and minors in the occupation basis}

For $F_r$ in \gotoch{2}, index the occupation basis by subsets of $\{1,\ldots,r\}$. On the vector indexed by $S$, the operator $f_i^*$ gives zero if $i\in S$. Otherwise it inserts $i$ and multiplies by $(-1)^{|\{j\in S:j<i\}|}$. Its adjoint is $f_i$. With this convention,
\eqn{
\{f_i,f_j\}=\{f_i^*,f_j^*\}=0,\qquad
 \{f_i,f_j^*\}=\delta_{ij}I .
}
In site order, interchanging two blocks of occupations $a,b$ contributes a sign $(-1)^{ab}$. For an even number of operations the common parity factor from the exterior on the left cancels.

Put $f^*(v)=\sum_i v_i f_i^*$. On applying $f^*(v_1)\cdots f^*(v_k)$ to the vacuum, the coefficient of $i_1<\cdots<i_k$ is $\det(v_j(i_a))_{a,j}$. In the inner product of two such products, moving the annihilation operators to the right gives successive cofactor expansions along rows, yielding $\det(\langle u_i,v_j\rangle)$. Thus a change of one-particle orthonormal basis induces a unitary change of basis on the full space. The identity
\eqn{
[d\Gamma(K),f^*(v)]=f^*(Kv)
}
follows from the anticommutation relations above, since terms with three factors cancel. As $d\Gamma(K)$ vanishes on the vacuum, a product of creation operators for one-particle eigenvectors applied to the vacuum has eigenvalue equal to the sum of the corresponding eigenvalues. When one mode is singled out, even products in the remaining modes act as the identity on its occupation bit.

\minor{Block elimination and detection of common roots}

If $D$ is invertible, use the second block row of $\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$ to eliminate $B$ from the first row. This leaves the Schur complement $S=A-BD^{-1}C$. The determinant is $\det D\det S$, and if $S$ is also invertible, the upper left block of the inverse is $S^{-1}$. For a rank-one change put $R=(zI-K)^{-1}$. Whenever the denominator is nonzero, we use
\eqn{
(zI-K-\lambda dd^*)^{-1}
   =R+\frac{\lambda Rdd^*R}{1-\lambda d^*Rd}.
}
To verify this, multiply the right-hand side on the left by $zI-K-\lambda dd^*$. For $|z|>\|K\|$ the expansion $(zI-K)^{-1}=\sum_{j\ge0}z^{-j-1}K^j$ follows because multiplication of the partial sums by $zI-K$ leaves an error tending geometrically to zero. Expanding $(K^j)_{ab}$ gives a sum over walks of length $j$.

To test in \gotoch{5} whether two monic polynomials $P,Q$ have no common root, we use the determinant of the map on polynomials of degree less than $\deg P$ given by multiplication by $Q$ followed by reduction modulo $P$. This is the resultant used here. Evaluation at a common root annihilates the image. Conversely, if there is no common root and $P$ divides $Qf$, then at each root of $P$ the polynomial $f$ vanishes to at least the corresponding multiplicity. Hence $P$ divides $f$ and the kernel is zero. Since the divisor is monic, division gives remainders whose coefficients, and thus the determinant, are polynomial in the input coefficients.

\minor{Trace and momentum}

With the normalized trace, $\|AB\|_2\le\|A\|_{\rm op}\|B\|_2$ and, in dimension $d$, $\|A\|_{\rm op}\le\sqrt d\,\|A\|_2$. The normalized partial trace is an orthogonal projection in the Hilbert--Schmidt inner product. It is also the average of compressions to the individual basis vectors of the exterior. It therefore contracts both the Hilbert--Schmidt and the operator norm.

Let the unitary $T$ satisfy $T^L=I$ and put $\zeta=e^{2\pi i/L}$. The operators
\eqn{
P_j=L^{-1}\sum_{k=0}^{L-1}\zeta^{-jk}T^k
}
satisfy $TP_j=\zeta^jP_j$, $P_iP_j=\delta_{ij}P_j$, $P_j^*=P_j$, and $\sum_j P_j=I$ by finite geometric summation. This applies both to physical states and to the conjugation action on matrices. An orthogonal projection commuting with $T$ commutes with each $P_j$, so the squared norm after projection is the sum of the squared norms of the projected components. This is why the momentum decomposition in \gotoch{21} preserves the weights assigned to each length.

%% file: proof/ch28.tex
\tech{28}{Permutations of eigenvalues and separation of linear relations}{Eigenvalue permutations}

In \gotoch{7} we fix the roots of one label and average over those of each other label. In \gotoch{8} we fix all branches outside a prescribed set and average only within it. The first argument requires pairwise independence of labels, the second a comparison of cardinalities. We identify functions that agree near the base point and call the resulting equivalence classes germs.

\subhead{Inverse branches of a rational function}

\begin{lem}[Simple branching and the full symmetric group]\label{p281}
Let $R=P/Q$ be in lowest terms with $\deg P=n\ge1$ and $\deg Q=n-1$. Suppose all roots of $Q$ are simple, all zeros of $R'$ are simple, and the values of the function at these zeros are pairwise distinct. There are then $2n-2$ branch values. For any finite set $D\subset\mathbb C$ containing them and any base point $y_*\notin D$, continuing the roots of $R(z)=y$ along loops in $\mathbb C\setminus D$ based at this point realizes every permutation of the $n$ roots.
\end{lem}
\begin{proof} The polynomial $P'Q-PQ'$ has degree $2n-2$ and no common root with $Q$. All poles, including infinity, are simple. For $y\notin D$ all roots of $P-yQ$ are simple, so by Lemma~\ref{p263} the homotopy classes of loops act on the roots. The complex plane with the poles and $R^{-1}(D)$ removed is path connected. Thus any two roots over the base point can be joined by a path. Its image under $R$ is a loop taking one root to the other, so the action is transitive.

Choose small disjoint disks around the points of $D$, avoiding the base point. Radially pushing outward around each puncture gives a deformation retraction onto the plane with the interiors of the disks removed. Reattaching all disks gives the simply connected plane. By the theorem on attaching two-cells \cite[Proposition 1.26(a)]{hatcher}, the fundamental group is generated by conjugates of loops going once around the boundary circles. Conjugation corresponds to choosing a path from the base point to the circle and taking the reverse path back.

At the critical point $a$ over a branch value $b$ we have $R(a+w)=b+w^2g(w)$ with $g(0)\ne0$. Choose a square root by Theorem~\ref{p261}. Then $u=w\sqrt{g(w)}$ is a local coordinate and $R-b=u^2$. One circuit interchanges just these two branches. Since $w=cu+O(u^2)$ with $c\ne0$, the leading terms of the two derivatives are nonzero multiples of the inverse square root with opposite signs. A circuit around any additional excluded point acts trivially. Thus transpositions generate the action, and transitivity implies that the graph with these transpositions as edges is connected. Applying $(i\,j)(j\,k)(i\,j)=(i\,k)$ along paths yields all transpositions.\end{proof}

\subhead{Following several labels simultaneously}

For finitely many rational functions $R_a$ satisfying Lemma~\ref{p281}, take a common variable $y$ and include all branch values in $D$. Denote the roots of each equation $R_a(z)=y$ by $z_{a,j}$. Write $\Gamma$ for the group of tuples of permutations induced by a common loop.

\begin{lem}[Projection onto two labels and averaging]\label{p282}
If two labels have different sets of branch values, the projection of $\Gamma$ onto the pair is the direct product of the two symmetric groups. In particular, suppose the set of branch values for a label $a$ differs from that of every other label. If a constant-coefficient relation $\sum_{b,j}c_{b,j}z_{b,j}+T=0$ holds as an identity of germs and $T$ is unchanged by every loop, then $c_{a,j}$ is independent of $j$.
\end{lem}
\begin{proof} The projection onto each label is surjective. If, for example, a branch value belongs only to $b$ among the pair, some element acts on the two labels as $(1,\tau)$ with $\tau$ a transposition. Conjugating yields any transposition on $b$. Thus after realizing the desired permutation on $a$ we can adjust the permutation on $b$ arbitrarily without affecting the first one. The case of a branch value belonging only to $a$ is analogous.

Average the relation over the subgroup fixing every root of $a$. By the direct product property, for each $b\ne a$ every $j$ is sent to each index equally often. Thus the contribution of $b$ becomes the mean coefficient times the sum of the roots, invariant under all further loops. On $a$ realize the transposition $(i\,j)$ and subtract the resulting relation from the averaged one to obtain
\eqn{
(c_{a,i}-c_{a,j})(z_{a,i}-z_{a,j})=0.
}
The roots are distinct, proving the claim. Other labels may have the same branch value set as each other. For copies of the same root, add their coefficients.\end{proof}

\lead{Testing the sets of branch values}
In \gotoch{7}, equation~\eqref{eq:7:S2} gives $R_a=\sigma(F_b-X)$ with coefficients rational in the matrix entries. Canceling common factors of numerator and denominator leaves only the visible poles. We verify that comparisons at small coupling also apply at generic parameters.

For $R_a=P/Q$ normalize $C=P'Q-PQ'$ to be monic. On $\mathbb C[z]/(C)$ denote multiplication by $z$ by $Z$. All roots of $C$ are simple exactly when $C'(Z)$ is invertible, by the common-root test of \gotoch{27}. In this case evaluation at the roots gives an isomorphism under which $Z$ becomes diagonal with the critical points as entries. As $Q(Z)$ is invertible, the roots of the characteristic polynomial of $P(Z)Q(Z)^{-1}$ are the branch values. Thus, as long as degrees and simplicity of the roots are preserved, both coincidences of branch values and equality of two such sets can be tested by rational expressions. If the sets differ even once at small coupling, equality cannot hold identically. In \hyperref[conditionFtwo]{(F2)} of \gotoch{8}, terms single-valued in $u$, such as extra zero modes after cutting, can be included in $T$.

\subhead{Fixing the branches outside a chosen set}

\begin{lem}[Independent even permutations]\label{p283}
Suppose a family of loops preserves a set of $g\ge5$ distinct branches, denoted by $G$, and realizes on $G$ the transposition associated with each edge of a connected graph. Suppose the action outside this set in each cell $c$ permutes at most $b_c$ distinct germs, fixing all other branches. If
\eqn{
 g!>\prod_c b_c!,
}
then every even permutation of $G$ can be realized while fixing all outside branches. Moreover, if $\sum_{i\in G}c_i E_i+T=0$ is a constant-coefficient identity and $T$ is invariant under these loops fixing the outside branches, then all $c_i$ are equal.
\end{lem}
\begin{proof} Denote the permutation group obtained by composing and reversing loops by $\Gamma$. The projection of $\Gamma$ onto $G$ is $S_g$, and the image of the projection onto the outside branches has order at most $\prod_c b_c!$. Hence the latter projection has nontrivial kernel. Projecting this kernel onto $G$ gives a nontrivial normal subgroup of $S_g$. Since $g\ge5$, the classification of normal subgroups of the symmetric group \cite[Corollary 4.37]{milne} shows that it contains $A_g$.

The group $A_g$ acts transitively on ordered pairs of distinct indices, since exchanging two letters outside the prescribed target pair adjusts parity. From the identity averaged over the even permutations fixing $i$ subtract the identity averaged over all even permutations. Writing $\bar c,\bar E$ for the respective means over all indices, we obtain
\eqn{
\frac{g}{g-1}(c_i-\bar c)(E_i-\bar E)=0.
}
If $E_i=\bar E$ held as germs, transitivity would force all branches to agree, contrary to hypothesis. Hence $c_i=\bar c$ for every index.\end{proof}

\lead{Nonvanishing of matrix elements}Applying permutations on different sets in succession, each fixing the outside branches, allows us to vary the two indices of a matrix element in Corollary~\ref{p82} independently even when they belong to different sets. For example, at a real parameter point $|\langle v_i,Bv_j\rangle|^2$ equals $\operatorname{tr}(P_i B P_j B^*)$. For holomorphic extension take adjoints coefficient by coefficient in the expansion about the real point. Since continuation can be reversed, it cannot carry a nonzero germ to the zero germ. This proves nonvanishing as a germ at each destination.

\lead{Choice of loops}
In \gotoch{17}, before applying Lemma~\ref{p283}, we deform the loops slightly to pass through regular points as in \gotoch{8}. The outside action may change provided the permutation of the chosen branches is preserved. To continue the identity $P_{K'}(E_i)=0$ in \gotoch{24}, it suffices to interchange the two branches at each edge. We need neither a labeling of the roots of $K'$ nor an operation fixing the outside branches.

%% file: ending.tex
\clearpage
\bookmarksetup{startatroot}
\section{Discussion}\label{discussion}
\subhead{Scope of the classification}
Our classification imposes a uniform bound on the size of the formal sum at each position. Subject to this bound, it covers both conserved quantities concentrated near a single location and those whose spatial average vanishes. By \eqref{named:R}, this model admits no nonzero conserved quantity of finite support. Indeed, every conserved quantity is translation invariant. If any nonidentity word has a nonzero coefficient, the same coefficient occurs at all its translates.

The classification does not cover formal sums with coefficients growing without bound with position, formal sums whose interval norms decay only as a power, or tails that become small only in an inner product defined by a different state. Nor does the classification of conserved quantities imply conclusions about thermalization, eigenstate statistics, or the behavior of transport coefficients.

\subhead{Open questions about the construction}
\lead{Local dimension and symmetry}
The reduction to nearest-neighbor interactions gives a sufficient local dimension of $4096$. The construction leaves open whether the same conclusion holds for a specific chain with a two-dimensional single-site space, or whether one can arrange for energy to be the only conserved quantity. In particular, although $N$ does not appear in the requirements of the main theorem, the proof uses it to extract the neutral component and to represent configurations as walks.

\lead{Quantitative bounds and stability}
By \eqref{named:F}, once the window, exponential rate, and accuracy are specified, a single finite matrix problem suffices. Obtaining practically useful values for the radius and $\Gamma$ and guaranteeing the conclusion at every length under rounding of the interaction coefficients are separate problems. The proof of \eqref{named:G} also gives no lower bound on energy spacings uniform in the chain length.

\lead{A fixed window and the entire ring}
For sequences satisfying a uniform exponential bound and for which the local components of the commutator tend to zero, \eqref{named:F} controls the distance on a fixed window to the span of $H$ and $N$. The coefficients in this approximation may vary slowly as the window moves. In the \hyperref[phase]{example in Section~\ref*{road}}, the phase difference between neighboring windows is only $2\pi/L$, yet the phase changes by $2\pi$ over a full circuit of the ring. Proving \eqref{named:G} requires an argument that uses exact conservation to rule out such variations over the entire ring.

\clearpage
\markboth{Human and AI contributions}{}
\section*{\journalroman Human and AI contributions}\label{contributions}
\addcontentsline{toc}{section}{Human and AI contributions}
\begingroup
\journalroman\fontsize{10.6}{13.8}\selectfont
\noindent
The human contributor, Mizuki Sanatani, asked ChatGPT Astra 6.3 to address a question of longstanding personal interest, namely how to prove the absence of quasilocal conserved quantities in a quantum spin chain. After several exchanges, ChatGPT arrived at the proof on which this paper is based.

AI agents constructed the model, developed the proof, reviewed the literature, drafted the manuscript, and wrote and ran code to check the results for finite systems. AI agents also conducted an adversarial review independently of the construction of the proof, searching for counterexamples and gaps in the reasoning. The human contributor helped formulate the research question, specify the conditions on the model, and state the main theorem, and provided guidance on verifying the proof and preparing the manuscript.

This paper is being made available on Hexagon at this stage to share these AI-generated mathematical results with the research community. The proof is exceptionally long and has yet to be organized in a form readily accessible to human readers. The human contributor also expects to need considerable time to understand it in full.

The human contributor warmly welcomes further research aimed at verifying, explaining, and reconstructing these results in a form accessible to human readers. The human contributor hopes that the publication of this paper will not lead the research community to regard the problem as settled and thereby underestimate the scholarly value of such research.

The human contributor takes responsibility for the content of this paper.
\par\endgroup

\clearpage
\markboth{References}{}
\begingroup
\fontsize{10.2}{13.2}\selectfont

\endgroup